\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage{amsmath,amsthm,amssymb,mathtools,enumitem,booktabs,longtable,array}
\usepackage[margin=28mm,headheight=15pt,footskip=12mm]{geometry}
\usepackage{xcolor}
\usepackage{tikz}
\definecolor{ink}{RGB}{22,56,91}
\definecolor{refblue}{RGB}{27,78,108}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=refblue,urlcolor=refblue,bookmarksnumbered=true,pdfencoding=auto]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}

\allowdisplaybreaks[2]
\setlist{topsep=5pt,itemsep=2pt}
\usepackage{mathrsfs}

\hypersetup{pdftitle={Partial Compactifications of Coxeter Galleries and Unitary Staircase Series},pdfauthor={Yifeng Zhang},bookmarksdepth=2}
\title{\bfseries Partial Compactifications of Coxeter Galleries and Unitary Staircase Series}
\author{Yifeng Zhang\\
School of Mathematical Sciences \\
South China Normal University \\
{\tt calvinz314159@gmail.com}}
\date{}
\begin{document}
\maketitle

\begin{abstract}
A partial compactification of a Coxeter gallery allows successive
flags to coincide at a chosen set of positions.
The cohomology of each stratum is known in the split case,
but the alternating character does not determine the attaching
maps between strata.
We identify the maps for split Coxeter galleries and unitary
staircase series and obtain multiplicity formulas for
intervals, arbitrary sets at the first positive weight index
and several other families of cuts.
For arbitrary unitary words we give a sharp lower bound on
the total number of repetitions across diagram orbits required
by a given staircase series and describe the cohomology at
equality by the same incidence complex.
\end{abstract}

\section{Introduction}\label{intro}

A flag in a Deligne--Lusztig variety is constrained by its
relative position with respect to Frobenius \cite{DL}.
In type $A$, writing a Coxeter element as the product of
successive adjacent transpositions gives a gallery in which
each subspace of the flag is changed once. The open gallery
for the split group is Drinfeld's upper half-space. Lusztig
determined its cohomology, including the action of Frobenius
\cite{LusCox}. The relation to period domains is discussed
in \cite{OrlikRapoport}. Compactifications by rational
subspaces and their birational geometry have been studied in
\cite{Linden,Langer}. The quotient of a Coxeter variety by a
unipotent radical, and its extension to neighbourhoods of
boundary strata, play an important role in
\cite{DudasQuotient,MullerQuotients}. For a maximal parabolic
of a split general linear group, H.~Wang
\cite[Corollary~4.2.8]{HWang} identifies the quotient near
one rational boundary component with a product having an
affine-line factor. Muller \cite[Theorem~1.4 and Remark~3.3]{MullerQuotients}
treats arbitrary rational parabolics, with coordinate
hyperplanes for the boundary. This description explains
the local nonvanishing of a split connecting map. Computing
the homology for a set of cuts also requires compatible
identifications at faces shared by different maps.
For the coverings
and integral restriction statements see Bonnaf\'e and Rouquier
\cite{BRcompact} and H.~Wang \cite{HWang}. The structure
sheaf and the canonical sheaf of compactifications lead to
different cohomological questions, considered by Y.~Wang
\cite{YWang,YWangC}.

Closing selected steps of the gallery gives a variety between
the open and the smooth projective cases. For a closed step
we allow equality of the two flags and call its position an
allowed cut. At a point of the variety only some of the
allowed equalities need hold. The strata with prescribed
actual equalities are assembled by Harish--Chandra induction.
Digne, Michel and Rouquier \cite{DMR} give the positive braid
construction, the compact steps and a weighted trace formula.
The cohomology of complete and parabolic varieties is also
studied in \cite{PDM,DudasGL,BDR}. For the complete split
gallery the generating function for its unipotent
multiplicities agrees with the symmetric function series
for the permutohedral variety of Procesi and Stanley
\cite{SW}. The recursion is that of Shareshian and Wachs
\cite[Corollary~4.1]{SW2010} with the fixed-point variable
set to one. Liao \cite[Corollary~1.7(i) and Proposition~4.1]{LiaoChow}
obtains the same graded unipotent character for the Chow
ring of the lattice of subspaces. Orlik \cite[Proposition~3.4]{Orlik} computes the
complete split character by successive blow-ups. His graded
restriction complexes and the comparison for a single
boundary inclusion are given in
\cite[Propositions~3.11, 3.13 and Conjecture~3.12]{Orlik}.
Here we filter by the number of actual equalities. The maps
are connecting homomorphisms between open strata.
For an intermediate gallery one needs the ranks
of the individual connecting maps. Even when successive
groups are multiplicity free on the relevant Levi subgroup,
one must compare the intertwining lines from different Levi
subgroups inside the same induced representation.
At weight zero the relevant face complexes admit the
shelling of Bj\"orner \cite[Theorem~5.1]{Bjorner1984}.
At positive weight the coefficients vary with the face.

For the unitary group the ordinary character formula is due
to Lusztig and Srinivasan \cite{LSunitary}. The staircase
partitions index the cuspidal unipotent characters, and fixing
the staircase gives a type $B$ Hecke algebra with two parameters
\cite{LusChars,DVV,DVVU}. For the staircase $(2,1)$
the open spectrum in our family is exactly the odd-index
part of Muller's calculation for odd-dimensional unitary
Coxeter varieties \cite[\S\S4.2--4.3]{MullerUnitary}.
The next staircase also gives a twisted Coxeter word.
The main additional questions are how the spectra extend
to larger staircases and how the neighbouring strata attach.
The first occurrence of a cuspidal character is closely
related to minimum length in a twisted class. The general
concentration and uniqueness results are discussed in
\cite[Proposition~3.3.21]{DMR} and
\cite[\S\S4.1--4.4]{LusSuper}, the latter referring to
\cite[\S2.19]{LusRational}. The principal-hook calculation
for unitary characters occurs in \cite{Ohmori,DME}.
For fixed classes we use the perspective of Kim
\cite{KimMax} on maximal length and the twisted
representatives of \cite{GKP,HeDouble}. The order on elliptic classes
is treated by Adams, He and Nie \cite{AHN}. K\"onig
\cite{Koenig} describes the extremal permutations with
prescribed cycle type. We will use the connectivity of
minimal representatives \cite{HN}. To retain the equality
conditions at designated steps one must also control which
letters can enter a braid move. This will lead to a bound
for the entire Harish--Chandra series that counts the
repetitions in the word.

For the ordinary varieties one can study positivity on Weyl
group classes \cite{LusPos,ZClass,ZPart} and disjointness in
the cohomology of minimum-length representatives
\cite{ZDisjoint}. Cohomological concentration and explicit
degrees for induction with a fixed source are studied in
\cite{ZConcentration,ZDegrees}. For repeated cycles
\cite{ZRepeated} obtains multiplicities by summing over
intermediate labels. Here the inner word remains fixed
while arbitrary subsets of an outer string may be closed.
We use the scalar Frobenius action of
\cite{ZConcentration} and the split character calculation of
\cite{ZPositive}. Other approaches to questions of dependence
on the field include the trace categories of
\cite{EteveFM,EteveGeneric,Eteve} and the specialization
method of \cite[\S90]{BZhang}. The algebra used to calculate
the individual degrees below is parabolic induction together
with the linear resolutions of hook modules. Ribbon Schur
functors and their relation to resolutions over Koszul
algebras are studied in \cite{VandeBogert}. We will need
both the character of a ribbon and the position of its
defining kernel under refinement.

Here are the two families. Let $s_i=(i,i+1)$, with indices
local to the relevant symmetric group. In the split group
$\mathrm{GL}_n(q)$ use $s_1\cdots s_{n-1}$ and a set
$S\subseteq[1,n-1]$ of allowed cuts. Brackets denote integer
intervals. For the unitary group put $\delta_t=(t,t-1,\ldots,1)$, $n_t=t(t+1)/2$,
and use $t\ge2$, $p\ge0$. Write $\iota_b$ for inserting a word
on the central coordinates after adding $b$ letters on each side.
Starting with the empty words $w_0,w_1$ on zero and one letters,
respectively, set
\[
 a=n_{t-2},\qquad
 w_t=(s_1\cdots s_{t-1})\,\iota_{t-1}
      \big((1\oplus w_{t-2})(s_1\cdots s_a)\big),\qquad
 w_{t,p}=(s_1\cdots s_p)\iota_p(w_t).
\]
Here $1\oplus$ shifts all simple indices up by one. Write
$m_t$ for the word length of $w_t$. In
$\mathrm{GU}_{n_t+2p}(q)$ take $w_{t,p}$ with
$S\subseteq[1,p]$ in the initial string. Restrict to the
unipotent labels whose $2$-core, obtained by removing rim
dominoes, is $\delta_t$. Their two-quotient
$(\alpha,\beta)$ records the two partitions of bead moves on
the two parity classes of beta numbers. The runner extending
the first row is listed first. Write $\ell(\gamma)$ for the
number of positive parts of a partition $\gamma$. A column
has all its positive parts equal to one and we allow the
empty partition as a column.

A bidegree $(i,j)$ specifies the degree of compactly supported
cohomology and its Frobenius weight. We use the first power of
Frobenius in the split case and its square in the unitary case.
Use a nonnegative integer $E$ for half the weight in the split
case and half the weight in excess of $m_t$ in the unitary
case. In the following statement an interval can start and
end at any admissible positions.

For the last assertion consider any word $b$ on $n=n_t+2p$
letters, with open or closed steps. The orbit index of $s_i$
under diagram reversal is $\min(i,n-i)$. Let $x(b)$ count
the occurrences after the first of each orbit index.
Call indices $1,\ldots,p$ outer. Delete all outer letters
and lower the remaining subscripts by $p$ to get a word
on $n_t$ letters. Its effective permutation is its product
multiplied on the right by the reversal of these letters.

\begin{theorem}\leavevmode\label{summaryVI}
With characteristic-zero coefficients the following assertions
hold.
\begin{enumerate}
\item For every set $S$ the term of the incidence complex
at $l$ cuts contributes in bidegree
\[
 \begin{array}{c|cc}
       &i&j\\ \hline
 \mathrm{GL}_n &n-1+E-l&2E\\
 \mathrm{GU}_{n_t+2p}&m_t+p+E-l&m_t+2E .
 \end{array}
\]
At fixed $E$ the actual multiplicities are the homology of
the incidence complex in position $l$. After sign twist
its terms are induced exterior powers of the parabolic
reflection spaces of type $A_{n-1}$ and $B_p$, respectively.
Every edge is induced by the inclusion for a larger parabolic,
with its incidence sign.
\item For $S$ an interval, formulas in ordinary characters and
chains of integer points give the full table at every field
size. For arbitrary $S$ this conclusion holds for split labels
$\gamma$ of length $n-E$ and unitary labels with
$\ell(\beta)=p-E$. Larger lengths give zero in the respective
cases. In the unitary comparison $p$ and the two-quotient
are fixed and $m_t$ is subtracted from both indices.
\item At $E=1$ in either family, every cut set is allowed.
The only possible positions are $l=|S|$ and $l=|S|-1$.
The two characters are explicit sums of products of Schur
functions. The case $n-E\le3$ in the split family and all
pairs of columns in the unitary family likewise admit formulas
for arbitrary $S$ at the indicated weights.
\item Put $s=|S|\ge2$. Use the successive gaps between
$0$, the cuts and $n$ in the split case, and between $p$,
the cuts in decreasing order and $0$ in the unitary case.
Include the zero initial gap if $p\in S$ in the latter case.
Assume every interior gap is at least two. For the following
test only, add one to the initial gap in the unitary case.
If each pair of neighboring gaps then has sum at least
$E+2$, there is concentration at $l=s$, apart from a single
extra simple at $l=s-1$ for the following lists of
\emph{original} gaps.
\[
\begin{array}{c|cc}
 &E=1&E\ge2\\ \hline
 \mathrm{GL}&(1,2^k,1)&(1,E+1,1)\\
 \mathrm{GU}&(0,2^k,1)&(0,E+1,1)
\end{array}
\]
Here $2^k$ means $k\ge1$ copies of two. In the original
labelling the extra constituents are as follows. In the
unitary row we give the two-quotient and subtract $m_t$
from the cohomological degree.
\[
\begin{array}{c|cc}
 &E=1&E\ge2\\ \hline
 \mathrm{GL}&(2^{k+1})&(E+1,2)\\
 \mathrm{GU}&((1^{k+1}),(1^k))&((E,1),(1))\\
 \text{degree}& k+2&2E+1
\end{array}
\]
For $E=0$ there are no exceptions.
\item At fixed $p$ all unitary multiplicities for arbitrary
$S$ are constant outside finitely many rows and columns of
the $(q,t)$-grid. On each such row or column the value
is constant away from intersections with the others.
\item A nonzero projection to the unitary series requires
\[
                x(b)\ge m_t-\lfloor n_t/2\rfloor .
\]
At equality it occurs precisely when each outer index is
used at most once and the remaining word has length $m_t$
and effective cycle lengths $2t-1,2t-5,\ldots$ down to
the last positive part. Use the same incidence complex,
requiring the cuts at missing outer indices and allowing
the cuts at closed outer steps. This gives the full
cohomology in the series for every such word.
\end{enumerate}
\end{theorem}

Section~\ref{prelim} recalls the geometric and representation
theoretic inputs. Sections~\ref{split:edges} and~\ref{prf:section}
identify the split maps, give character tests and treat the
complete gallery. Sections~\ref{mid:section} and~\ref{edge3:section}
prove the interval and high-weight formulas.
Sections~\ref{one:section}--\ref{pair:ends-section} treat a
single mark and give the neighboring-gap bound.
Sections~\ref{lev:section}--\ref{ms:section} realize the same
split complex through Levi subalgebras and coherent sheaves.
Section~\ref{stair:section} gives the unitary open spectrum,
the attachment maps and all initial intervals.
Section~\ref{orbits:section} gives the sharp bound and
the comparison for arbitrary words attaining it.
Section~\ref{gu:sec} treats the maximal length for both forms
and the remaining unitary intervals. Section~\ref{gap:section}
determines degrees from the gaps, including the corresponding
neighboring-gap criterion in the unitary case. Section~\ref{guone:section} treats all
unitary cut sets at weight index one by a specialization
of symmetric functions. Section~\ref{holes:section} gives the
column-pair formula. Section~\ref{fields:section} describes
how the entire table varies when the field and the staircase
vary together.

\section*{Use of AI}

During the preparation of this work, OpenAI ChatGPT and Codex were
used to assist with literature searches, proof drafting and
revision, the development of computational checks, and manuscript
preparation.
The computational methods and their verification records are
identified in the text and the accompanying archive.
The author is responsible for the content of the submitted manuscript.

\noindent{\small\emph{Accompanying archive.} \texttt{Coxeter\_cuts\_checks.zip}.\par}
\begingroup
\setcounter{tocdepth}{1}
\tableofcontents
\endgroup

\section{Preliminary}\label{prelim}

\subsection{Flags, words and the rational structure}
Unless specified otherwise,
\(G\) is connected reductive over
\(\overline{\mathbb F}_q\), \(F\) is the Frobenius of
an \(\mathbb F_q\)-form and \(\Gamma=G^F\).
Choose an \(F\)-stable Borel subgroup \(B\) and an \(F\)-stable
maximal torus \(T\subset B\). Write \(U\) for the unipotent
radical of \(B\), \(\mathcal B=G/B\) for the flag variety,
\(W=N_G(T)/T\), \(S\) for the set of simple reflections,
\(\ell(w)\) for the length, and \(N=\dim\mathcal B\) for the
number of positive roots. A dot over a Weyl element denotes a
representative in \(N_G(T)\). The action on \(W\) induced by
\(F\) is written \(\theta\). For two flags represented by
\(gB,hB\) the relative position is \(w\) when
\(g^{-1}h\in B\dot w B\). This is well defined by Bruhat
decomposition. We use the conventions and the elementary
structure theory in \cite{Springer,GP,Bjorner}.

The Bruhat order \(x\le w\) means that a reduced expression
for \(w\) contains a reduced expression for \(x\) as a
subword. Equivalently \(B\dot xB\subseteq\overline{B\dot wB}\).
The set of second flags in position \(w\) from a fixed first
flag is an affine space of dimension \(\ell(w)\). In a product
of positions with additive lengths the intermediate flags are
uniquely recovered from the two ends. Indeed the multiplication
of the corresponding root subgroups in the order of a reduced
expression is the affine coordinate isomorphism onto the cell.
The flags which may differ at just one step of type \(s\)
form the projective line called an \(s\)-panel.
For \(I\subseteq S\), \(W_I\) is generated by \(I\) and
\(P_I=BW_IB\) is the corresponding parabolic subgroup, with
Levi subgroup \(L_I\) containing \(T\) and unipotent radical
\(U_I\). In formulas for a Poincar\'e polynomial we write
\(P_I(z)=\sum_{x\in W_I}z^{\ell(x)}\) with its argument.

The Artin braid group has one generator \(\mathbf s\) for
each \(s\in S\) and the alternating relations of length
\({\rm ord}(st)\) for \(s\ne t\). Its positive monoid uses the
same presentation without inverses. The positive lift
\(\mathbf w\) of \(w\) uses any reduced expression, by the
word theorem. Write \(\Delta=\mathbf w_0\) for the lift of
the longest element, \(\pi=\Delta^2\), and
\(\beta\) for the projection to \(W\). They are the half
twist, full twist and underlying Weyl element in the
terminology used below. A positive word \(\mathbf b\) has
length \(L\) given by its number of letters, which need not
equal \(\ell(\beta(\mathbf b))\).
Products of kernels and lists of steps are written in
chronological order. In explicit signed permutations the
rightmost map acts first on a vector.

For \(\mathbf b=\mathbf s_1\cdots\mathbf s_L\), the gallery
\(X_F(\mathbf b)\) is the locally closed subvariety of
\(\mathcal B^{L+1}\) on which
\(B_L=F(B_0)\) and
\(\operatorname{pos}(B_{i-1},B_i)=s_i\).
A closed step, occasionally underlined, replaces its last
condition by \(\operatorname{pos}(B_{i-1},B_i)\le s_i\).
A cut is an index at which equality of the flags is allowed.
An actual equality identifies the corresponding closed
subvariety with the gallery with that letter deleted.
The empty word gives \(\mathcal B^F\).
The action of \(\Gamma\) on all flags simultaneously
preserves each condition. For open steps the reduced-cell
isomorphism gives the braid relations on galleries and
identifies \(X_F(\mathbf w)\) with
\(\{A\in\mathcal B:\operatorname{pos}(A,F(A))=w\}\).
We omit the subscript when \(F\) is clear.
These are the gallery conventions of \cite{DL,DMR,PDM}.

\subsection{Cohomology and disjointness}
All varieties in cohomology are taken over the algebraic
closure. Put \(K=\overline{\mathbb Q}_\ell\) with
\(\ell\nmid q\). We use compact supports unless indicated
otherwise. A shift \([a]\) on a complex means
\(H^i(C[a])=H^{i+a}(C)\). Take a positive integer \(f\) such
that \(F^f\) is split and fixes all step types. Put
\(Q=q^f\) and \(\Phi=(F^f)^*\). The Tate twist \(K(-1)\)
has eigenvalue \(Q\). A weight \(j\) means the absolute
value \(Q^{j/2}\) at a complex embedding of the eigenvalues.
For the standard unitary form with \(f=2\) this is \(q^j\).
Taking a further power has no effect on the weight. It does
not change the finite group acting on the variety. In a
relative calculation one may need to take a further common
power to fix the chosen lifts.

Here are the cohomological facts we use
\cite{Milne,DeligneWeilII,DeligneCycles,BBDperverse}.
For an open set and its closed complement, extension by zero
on the open set, the constant sheaf on the whole space and
the constant sheaf on the closed set form a triangle in that
order. Applying compactly supported cohomology gives the
localization sequence. A finite stratification by successive
closed unions gives the corresponding filtration and spectral
sequence. Products use the K\"unneth isomorphism, with the sign
\((-1)^{ab}\) for interchanging classes in degrees \(a,b\).
Finite universal homeomorphisms induce equivalences on the
\'etale sites. Smooth and proper base change and the
projection formula are used with their usual derived
interpretations. For a smooth variety of pure dimension \(d\),
the dualizing complex is \(K[2d](d)\).
In particular \(H_c^{2d-i}(X)\simeq H^i(X)^\vee(-d)\).
Smooth proper cohomology in degree \(j\) is pure of weight
\(j\), and on an arbitrary variety \(H_c^i\) has weights at
most \(i\). Taking a generalized eigenspace is exact on finite
dimensional spaces, so one can work one weight at a time in
all the sequences used below. Purity by itself does not
exclude a Jordan block.

For a simple \(\Gamma\)-module \(\rho\) we use
\[
 m_\rho(X;i,j)=
 \dim_K \operatorname{Hom}_\Gamma
       (\rho,\operatorname{Gr}^W_j H_c^i(X,K)),\qquad
 P_\rho(X;z,t)=\sum_{i,j}m_\rho(X;i,j)z^it^j .
\]
Here \(\operatorname{Gr}^W_j\) is the weight-graded piece,
equivalently the sum of generalized eigenspaces of weight
\(j\) over \(K\). The coefficient \(\rho\) carries trivial
Frobenius action. We call \((i,j)\) a bidegree. In some
formulas for split groups we instead use a variable for the
Tate exponent \(j/2\), stating the change explicitly.
The ordinary character pairing is denoted by
\(\langle\, ,\,\rangle_\Gamma\). The virtual character
\(R_X=\sum_i(-1)^i[H_c^i(X)]\) will be written \(R_w\)
for \(X(w)\). An irreducible is unipotent when it has
nonzero pairing with some \(R_w\). Every irreducible constituent
of the cohomology of an open gallery is unipotent
\cite[Proposition~3.3.10(i)]{DMR}. Stratifying each closed
step into equality and strict change gives the same
conclusion for galleries with closed steps. In particular, one can detect
the labels using finitely many ordinary words.

\subsection{Hecke algebras, characters and induction}

The equal-parameter algebra \(\mathcal H_v(W)\) is free with
basis \(T_w\), multiplication \(T_aT_b=T_{ab}\) in additive
length and \((T_s-v)(T_s+1)=0\). In unequal parameters the
corresponding \(v_s\) are constant on conjugacy classes of
simple reflections. We use the ordinary split semisimple
deformation of a finite Weyl group algebra and its parabolic
subalgebras at positive real parameters
\cite{GP,MathasHecke,GeckMalle}. For example the functional
taking the coefficient of \(T_1\) gives a positive definite
form \((h,k)\mapsto[T_1](h^*k)\) with
\(T_w^*=T_{w^{-1}}\) and conjugation of scalars.
The \(T_w\) are orthogonal and their squared norms are
products of positive parameters. This follows by the simple
multiplication rule. Left multiplication is a faithful
star representation, giving semisimplicity. Specht
labelling and parabolic multiplicities transport from
parameter one. At other parameters we specify the
semisimplicity test separately.

The valuation \(a_\rho\) and degree \(A_\rho\) of a unipotent
label refer to the smallest and largest exponents with
nonzero coefficients in its generic degree, the polynomial
giving \(\dim\rho\) as a function of the defining field
size \cite{LusChars,GeckMalle}. For an ordinary word the
weighted virtual character is the polynomial with
coefficient \(\sum_i(-1)^i[\operatorname{Gr}^W_j H_c^i]\)
at \(v^{j/2}\). The formula of
\cite[Corollary~3.3.8]{DMR} expresses this polynomial in
orthonormal almost characters by traces of products of
\(T_s\) for open steps, \(1+T_s\) for closed steps and the
operator for \(\theta\) at the end. The almost character for
a \(\theta\)-stable simple \(E\) with a chosen extension
\(\widetilde E\) is
\[
  R_{\widetilde E}=
      |W|^{-1}\sum_{w\in W}
         \overline{\operatorname{Tr}(w\theta\mid\widetilde E)}
                 R_w .
\]
We use real extensions for involutions. The corresponding
trace conventions in higher order are fixed by the above
pairing. The uniform projection is orthogonal projection
onto the span of the \(R_w\). 
For an \(F\)-stable parabolic the ordinary Harish--Chandra
induction of a representation of \(L_I^F\) is inflation to
\(P_I^F\) followed by group induction. Its adjoint is
\(U_I^F\)-invariants. Both are exact in our coefficients.

\subsection{Partitions and characters}

We use the following notation from \cite{JamesKerber,Macdonald,FH}.
For a partition \(\lambda=(\lambda_1,\lambda_2,\ldots)\) let
\(|\lambda|=\sum\lambda_i\), \(\ell(\lambda)\) be its number
of positive parts and \(\lambda'_j=\#\{i:\lambda_i\ge j\}\).
The diagram has boxes \((i,j)\) with \(1\le j\le\lambda_i\),
of content \(j-i\). We put \(n(\lambda)=\sum(i-1)\lambda_i\).
An empty partition has size and length zero.
A skew shape \(\lambda/\mu\) is the difference of nested
diagrams. A horizontal strip has at most one box in each
column, a vertical strip at most one in each row. A rim
hook is a connected skew shape with no square of four
boxes. Standard tableaux use each number from one to the
size once and increase along rows and columns.
Semistandard tableaux increase weakly along rows and
strictly down columns.

Let \(s_\lambda,s_{\lambda/\mu},h_i,e_i,p_i\) denote Schur,
skew Schur, complete, elementary and power-sum symmetric
functions. The Hall inner product makes the \(s_\lambda\)
orthonormal. The coefficient \(c^\lambda_{\mu_1,\ldots,\mu_l}\)
of \(s_\lambda\) in \(\prod s_{\mu_i}\) is the corresponding
Littlewood--Richardson multiplicity for induction from a
Young subgroup. In the two-factor rule it counts semistandard
fillings of \(\lambda/\mu_1\) of content \(\mu_2\) whose
reading word, right to left in successive rows from the
top, has at least as many \(j\)'s as \(j+1\)'s at every
prefix. In particular multiplication by \(h_i\) or \(e_i\)
adds respectively a horizontal or a vertical strip of
size \(i\). The Kostka number
\(K_{\lambda,\alpha}=\langle s_\lambda,\prod_i h_{\alpha_i}\rangle\)
counts semistandard tableaux of content \(\alpha\).
For a partition \(\alpha\) of the same size this is
positive exactly when
\(\sum_{i\le j}\lambda_i\ge\sum_{i\le j}\alpha_i\)
for every \(j\). The coefficients of \(p_\nu=\prod_i p_{\nu_i}\)
in the Schur basis are the ordinary character values on
cycle type \(\nu\). We denote a simple module by \(S^\lambda\)
and add the parameter as subscript for its Hecke deformation.
On \({\rm GL}_n(q)\) and \({\rm GU}_n(q)\) we use the
unipotent labels \(\lambda\vdash n\) with \((n)\) trivial
and \((1^n)\) Steinberg \cite{LSunitary,DVV}.

For \(k\ge\ell(\lambda)\), its beta-set consists of the
\(k\) nonnegative integers \(\lambda_i+k-i\).
Occupied integers are called beads. Increasing \(k\) by
one adds one to every position and inserts zero.
Choose $k$ at least the number of rows both before and after
a proposed addition. Adding a rim hook of length \(b\) moves one bead \(x\) to an
unoccupied \(x+b\). Its height, the number of rows minus
one, is the number of beads strictly between those
positions. This follows by reordering the changed beta-set
and subtracting \(k-i\) in each position. The
Murnaghan--Nakayama rule for multiplication by \(p_b\)
uses sign \((-1)^{\rm height}\). The progressions of
positions modulo \(b\) are called runners. Sliding all beads
down each runner to the lowest available levels gives the
\(b\)-core. Reading the occupied levels on each runner as
a beta-set gives the \(b\)-quotient. Runner order is fixed
in statements where it affects a label.

\subsection{Cohomology and induction in the two families}

We use Lang's theorem \cite{Lang} for smooth connected
algebraic groups $H$ over a finite field. The map
$h\mapsto h^{-1}F(h)$ is a finite \'etale torsor for
$H^F$ acting on the left. In particular this applies
to the unipotent radical of a rational parabolic.

An interval $[a,b]$ of indices always means integers and is
empty if $a>b$. A hook partition $(r-a,1^a)$ consists of one
row of size $r-a$ and $a$ further boxes in the first column.
At parameter one the $a$th exterior power of the reflection
representation of $\mathfrak S_r$ has this label
\cite{JamesKerber,FH}. The unipotent representations of the
split group are in its ordinary principal series. Their
Harish--Chandra induction from a rational block Levi corresponds
to induction of the type $A$ Hecke modules
\cite{Carter,GeckMalle,DVV}. In particular the characters
at parameter one in this paper specify multiplicities of
the unipotent labels. Their dimensions as finite group
representations are not used in this convention.

For $\mathrm{GL}_r(\mathbb F_Q)$, Lusztig's Coxeter theorem
\cite{LusCox} gives precisely the labels $(a+1,1^{r-a-1})$,
$0\le a<r$, once each in degree $r-1+a$ with Frobenius
$Q^a$. The open variety is the space of lines outside every
rational hyperplane. Indeed the flags are obtained from
successive spans of a line and its Frobenius translates.
On a boundary defined by a rational subflag the same equations
hold on each successive quotient. The stabilizer of the
subflag acts through the product of the linear groups of the
quotients. We recall the details for the connecting maps in
Section~\ref{split:edges}.

Here is the local quotient description for a single split
cut. Let $P$ stabilize the chosen rational subspace, $U$ be
its unipotent radical and $Y$ the product of the two open
Coxeter varieties for the block Levi. The union of the open
stratum and this one boundary component, modulo $U^F$, is
$Y\times\mathbb A^1$, with reduced boundary
$Y\times\{0\}$ \cite[Corollary~4.2.8]{HWang},
\cite[Theorem~1.4]{MullerQuotients}. The boundary maps to $Y$
by a finite universal homeomorphism. A finite quotient gives
the invariant part on cohomology in characteristic zero,
by proper base change on the finite fibres and averaging.
Localization after taking invariants thus tensors the
cohomology of $Y$ with the isomorphism
$H_c^0(\{0\})\to H_c^1(\mathbb G_m)$ in the connecting
degree. We give the flag calculation below to track all
block identifications.

For the fully closed split Coxeter gallery, encode the label
$\lambda$ by its Schur function $s_\lambda$ and degree $2e$
by $T^e$. The character in rank $n$ is the coefficient of
$y^n$ in
\[
 \frac{\sum_{d\ge0}h_d y^d}
 {1-\sum_{d\ge2}h_d y^d(T+\cdots+T^{d-1})},
\]
where $h_d=s_{(d)}$ for $d>0$ and $h_0=1$. The successive
blow-ups of projective space along the transforms of rational
linear subspaces give the recursion for this character in
\cite[Proposition~3.4]{Orlik}. The trace calculation with
distinct simple reflections in the proof of
\cite[Lemma~11.2]{ZPositive} gives the displayed form.
Writing $Q_n(T)$ for the Eulerian symmetric function with
fixed-point variable one, \cite[Corollary~4.1, (4.1)]{SW2010}
gives the same recursion after combining the constant-rank
term with $h_n$. The graded characteristic of the full-rank
$q$-uniform matroid Chow ring equals $Q_n(T)$ by
\cite[Corollary~1.7(i) and Proposition~4.1]{LiaoChow}.
We will also need its exact Schur support.

For a unitary group the Frobenius on complete flags is the
composition of the $q$th power with reversal and annihilator
for the antidiagonal form. Its square is split with $Q=q^2$.
Denote the reversal permutation on $n$ letters by $w_0^{(n)}$.
For the open word with product $w$ the coefficient of the
unipotent label $\lambda$ in the ordinary Euler character is
$\epsilon_\lambda\chi^\lambda(ww_0^{(n)})$, for a fixed sign
$\epsilon_\lambda$, by \cite{LSunitary,DVV,DMR}.
Here $\chi^\lambda$ denotes the usual symmetric group character.
Every such label is self-dual. Put
\[
 \delta_t=(t,t-1,\ldots,1),\qquad n_t=|\delta_t|=t(t+1)/2 .
\]
For $t=0$ the core is empty. The labels with core $\delta_t$
in rank $n_t+2p$ form the Harish--Chandra series above the
cuspidal label $\delta_t$. The two-quotient $(\alpha,\beta)$
is ordered by the runner extending the first row and then
the runner extending the first column of this core. The
two-quotient has total size $p$. We use $t\ge2$ in the
assertions about these two runners and write $H,V$ for
the corresponding colours.

The relative Hecke algebra has type $B_p$, with parameter
$q_0=q^{2t+1}$ at node zero and $Q$ on the other nodes.
Its two initial eigenvalues are $q_0$ for $H$ and $-1$ for
$V$. Parabolic restriction removes boxes from the two
partitions. A split factor acts by ordinary type $A$
branching. These conventions are those of
\cite[(4.2)--(4.3), Lemma~4.7, Theorem~4.8 and
Corollary~4.9]{DVV}. More explicitly, multiply the two
charges in \cite[(4.3)]{DVV} by $(-1)^t q^{t+1}$, ordering
the charge $(-q)^t$ first. This gives $(q^{2t+1},-1)$.
The eigenvalues on branching lines use the same factor on
the residues of \cite[\S2.1.3, (2.1)--(2.2) and
Theorem~4.11(b)]{DVV}. See also \cite{DVVU}. Over the ordinary signed
permutation group, construct a bipartition representation by
inducing from the two groups of letters of fixed colours,
using the product of their Specht modules and the nontrivial
character of each sign change in the negative colour.
This description gives the restriction to the ordinary
permutation group by forgetting signs and inducing from the
two colour groups. It also shows that tensoring with the full
sign interchanges the colours and transposes both diagrams.
These rules transport by semisimple deformation.
The isotypic projection to a series is exact, since the finite
group algebra in characteristic zero is semisimple.

We need the following fact about closed galleries from
\cite[Theorem~5.1]{ZConcentration}, extending the scalar
calculation in \cite[Corollary~3.3.4]{DMR}. On a fixed label
the eigenvalues in weight $j$ are a common root of unity
times $Q^{j/2}$ for a split power with field size $Q$, and
the weights for that label have a single parity. In particular
a given label in the smooth projective closed gallery occurs
in just one degree parity, by purity. We use this assertion
also for words with some letters omitted. When using a
localization sequence for a smooth divisor we identify its
degree-two class with the Gysin image of $1$, with the
Tate twist understood. Restriction of the Gysin image to
another transverse divisor is the Gysin image on the
intersection. On the original divisor it is multiplication by
the first Chern class of the normal line
\cite{DeligneCycles,Fulton}.

At a first occurrence on words of minimum length $m$, the
degree and weight are both $m$ by
\cite[Proposition~3.3.21(ii)]{DMR}. For comparison, when
$t=2$ the open word of the introduction is
$s_1\cdots s_{p+1}$ on $2p+3$ letters. In
\cite[\S\S4.2--4.3]{MullerUnitary} take the rank parameter
to be $p+1$. The odd-index hooks have core $(2,1)$ and
quotients $((h),(1^{p-h}))$ for $0\le h\le p$, with a
zero part omitted. Each occurs once in degree $p+1+h$
with squared Frobenius eigenvalue $-q^{2h+1}$.
For $t=3$ the word is $s_1\cdots s_{p+3}$ on $2p+6$
letters. It uses one generator in each diagram orbit and
hence also lies in the scope of \cite{LusCox}.
We give an induction uniform in $t$.

\subsection{Paths, contents and the induction product}

For the type $A$ algebra at parameter $Q$, or type $B$ with
parameters $q_0,Q$, take the anti-involution fixing each simple
generator. An induced module has a basis over the inducing
module indexed by shortest right coset representatives.
Use pairwise orthogonal copies of an invariant positive form,
scaled by the product of the parameters along the shortest
word. This gives an invariant form by the multiplication
rule and is compatible with transitivity. Twisting by the
algebra automorphism $T_i\mapsto q_i-1-T_i$, with $q_i$ the
parameter at $i$, implements the sign operation. It equals
$-q_i T_i^{-1}$ by the quadratic relation and respects each
braid relation. In particular the split labels are transposed.
All statements made using positive forms can first be checked
over the real algebraic numbers for algebraic parameters,
and then transported to the coefficient field.

Here are the seminormal facts used below
\cite[Example~3.10 and Theorem~3.13]{HuMathas},
\cite{MathasHecke,Ram}. For two independent parameters we
use \cite[(4.16)--(4.18), Lemma~9, (4.23)--(4.25) and
Proposition~11]{OPdA}. In their notation use $\sqrt Q$ for
the Hecke parameter, $q_0,-1$ for the two cyclotomic roots,
and $\sigma_i=T_i/\sqrt Q$ at ordinary nodes.
A standard bitableau numbers the
two diagrams by $1,\ldots,p$ with increasing rows and columns
in each. Contents in multiplicative notation are $c_0 Q^{j-i}$
for a box $(i,j)$ of initial colour value $c_0$, equal to $1$
in type $A$ and $q_0,-1$ in type $B$. The Murphy operators
$J_1=1$ in type $A$, $J_1=T_0$ in type $B$ and
$J_{i+1}=Q^{-1}T_iJ_iT_i$ are diagonal in the branching
basis, with these contents as eigenvalues. For consecutive
entries of contents $x,y$ in that order, the diagonal entry
of $T_i$ is $d=(Q-1)y/(y-x)$. In an orthonormal choice
its off-diagonal coefficient on the interchanged tableau is
$\sqrt{(Q-d)(1+d)}$ if that tableau is standard. It is zero
otherwise. Indeed, in the unnormalized action the two swap
coefficients are $1+d$ and $Q-d$, both positive for a legal
interchange. Rescaling the orthogonal basis to unit length
equates the two coefficients and preserves their product.
For two boxes of one colour take the limit at
$Q=1$, using the ordinary diagonal indices. Equivalently one
uses the additive Murphy operator $(J_i-1)/(Q-1)$ in type $A$.
Opposite signs separate the two colours and distinct addable
boxes in one colour lie on different diagonals. These are
the separation conditions behind the formulas.

Write $\star$ for parabolic induction on successive intervals
and use transitivity to identify iterated products. A sequence
of modules has one entry in each nonnegative rank. Its product
with another sequence sums the inductions over ordered
decompositions of the rank. This product is exact in either
variable. For a unital graded algebra $P$ in such sequences
with $P(0)$ the scalar field $\mathbf k$, write $P_+$ for its
positive-rank part. The balanced product of a right and a left
module is the quotient identifying the two actions. Its derived
groups $\operatorname{Tor}_i^P$ are the homology of the normalized
bar complex with $i$ intermediate copies of $P_+$ and the
alternating multiplication differential. We use the elementary
resolution and double complex rules of \cite{Weibel}. In fixed
total rank the positive ranks bound the number of intermediate
factors. The required linear resolutions and regularity
estimates are proved in the text.

We recall the part of the type-selected Coxeter shelling
\cite[Theorem~5.1]{Bjorner1984} used below. For a set $S$
of types in a simple system $\Delta$, the faces of type
$D\subseteq S$ are the cosets of $W_{\Delta\setminus D}$.
A facet has type $S$. Order the facets by increasing length
of their minimal representatives. The types first seen on a
facet represented by $w$ are those containing every right
descent, meaning each $s$ with $\ell(ws)<\ell(w)$.
We will impose additional required types on this interval.

\subsection{Affine operators and coherent cohomology}

We use the polynomial presentation of the type $A$ affine
Hecke algebra \cite{Ram}. Besides the $T_i$ it has commuting
invertible elements $X_j$ with $T_i X_i T_i=Q X_{i+1}$ and
$T_i X_j=X_j T_i$ for $j\ne i,i+1$. Moving Laurent monomials
to one side gives the Bernstein basis. The argument in
Section~\ref{spec:section} includes the basis check needed
for parabolic induction. The coherent constructions in
Sections~\ref{spec:section} and~\ref{ms:section} use ordinary
cohomology of sheaves. We use the vanishing of all cohomology
of $\mathcal O(-1)$ on $\mathbb P^1$, the cohomology of
line bundles on projective space, the external product formula
and exactness of pushforward along finite morphisms
\cite{Hartshorne}. The symmetric power of $\mathbb P^1$ is
projective space via the binary form with the prescribed zero
divisor. For a bounded complex of vector bundles the spectral
sequence of its terms has first page their sheaf cohomology
and converges to hypercohomology. When a single row survives
we use its actual differential.

\subsection{Twisted classes and reduced expressions}

Let $\theta$ be the diagram involution on the symmetric group
on $n$ letters and let $R_0=w_0^{(n)}$. Twisted conjugation
$w\mapsto z^{-1}w\theta(z)$ is ordinary conjugation on
$g=w R_0$. Thus the cycle type of $g$ classifies twisted
classes, and $\ell(w)=\binom n2-\ell(g)$.
For comparison, the fixed-class formula of
\cite[Theorem~2.1]{KimMax} and
\cite[Lemma~3.2 and Theorem~3.3]{GKP}
for even cycle lengths $2a_i$ and odd cycle lengths
$d_1\ge d_2\ge\cdots$ gives the minimum
\[
 \sum_i(a_i-1)+\sum_j\left(\frac{d_j-1}{2}+(j-1)d_j\right).
\]
For the structure of the maximal representatives of $g$
see \cite[Theorems~18 and~84]{Koenig}. On odd types,
\cite[Proposition~3.5 and \S5.2]{AHN} identifies the
class order coming from Bruhat order with reverse dominance.
In dominance order one compares all initial sums of parts.
We need a bound which also records the cycle of a specified
coordinate and the orbits of generators used by a word.
We prove that bound directly.

A twisted class is elliptic if it misses every proper
$\theta$-stable standard parabolic. An effective permutation
with only odd cycles gives such a class. In fact, omitting
both $s_i$ and $s_{n-i}$, with $i\le n/2$, makes $g$ exchange
the first and last intervals of size $i$. This gives even
cycles. Equivalently $w\theta$ acts on the reflection space
as $-g$, which has no nonzero fixed vector for odd cycle sizes.
By \cite[Theorem~7.5]{HeDouble} and
\cite[Corollary~4.3]{HN}, any two minimum-length elements of
an elliptic twisted class are connected by simple twisted
conjugations without change of length. For reduced expressions
this gives braid moves and twisted cyclic shifts
\[
                  s b\ \longleftrightarrow\ b\,\theta(s).
\]
Indeed a nonstationary step $w\mapsto sw\theta(s)$ preserving
length has $s$ as a left descent of $w$ or $\theta(s)$
as a right descent. If both were ascents, right multiplication
by $\theta(s)$ would shorten the reduced expression $s w$.
The exchange condition would then delete the initial $s$,
since deletion within $w$ contradicts right ascent there.
This would make the step stationary. The word theorem
\cite{Bjorner} now exposes the required descent.

For the staircase $\delta_t$ the diagonal hook lengths are
$2t-1,2t-5,\ldots$ down to the last positive entry.
The ordinary character on this cycle type has absolute
value one. Indeed the largest rim hook is forced and leaves
$\delta_{t-2}$. See \cite{Ohmori} and
\cite[proof of Proposition~2.5]{DME}. For the uniqueness
of the minimum twisted class in the cuspidal case see
\cite[\S4.4]{LusSuper} and
\cite[Proposition~3.3.21]{DMR}. Let $\gamma_t$ be the list of these diagonal
hook lengths. If $\lambda$ has core $\delta_t$ and
two-quotient $(\alpha,\beta)$ of size $p$, then
\[
 \left|\chi^\lambda((2^p)\cup\gamma_t)\right|
      =\dim S^{(\alpha,\beta)},
\]
where the right side is the degree of the signed permutation
group representation labelled by the bipartition. This is
the case $d=2$, $a=b=p$ of
\cite[p.~47, after (3.4)]{BMM}.
Equivalently, successive domino removals count standard
bitableaux. Their common sign follows because the number
of vertical dominoes modulo two equals the change in the
number of boxes in even-numbered rows modulo two.

\section{The actual edge maps for a split Coxeter gallery}
\label{split:edges}

Let $G_n=\mathrm{GL}_n(\mathbb F_Q)$ and use characteristic-zero
$\ell$-adic coefficients $K$, with $\ell\nmid Q$.
Number the steps of the Coxeter gallery $s_1\cdots s_{n-1}$ in that
order.  Write $Y_n$ for its complete compactification and $X_n$ for
the open gallery.  Allow equality at the steps in $S\subseteq[1,n-1]$,
and let $C\subseteq S$ be the steps where equality actually occurs.
The gaps between $0$, the elements of $C$ and $n$ are denoted by
$r_1,\ldots,r_{|C|+1}$.

We use Lusztig's Coxeter calculation \cite{LusCox}.  In rank $r$ the open factor has one copy of
the unipotent hook
\[
 L_{r,a}=(a+1,1^{r-a-1})
 \quad\text{in degree }r-1+a,\qquad F=Q^a,\qquad 0\leq a<r .
\]
The case $r=1$ is a point.  In the initial flag $(V_i)$ the compact
gallery equations are $F V_i\subseteq V_{i+1}$, and step $i$ is an
equality exactly when $F V_i=V_i$.  Indeed, just before that step
the spaces of dimensions $<i$ have already been replaced by their
Frobenius transforms and the others are unchanged.  Prescribing the
rational subflag at $C$ therefore gives a product of open galleries
on its successive quotients.  Its stabilizer acts through the finite
Levi.  In particular the summand with indices $(a_j)$ at this face is
the Harish--Chandra induction of the tensor product of the $L_{r_j,a_j}$.
It has
\begin{equation}\label{split:degree}
 e=\sum_j a_j,\qquad F=Q^e,\qquad i=n-1+e-|C|.
\end{equation}
The gallery with every equality allowed is smooth and proper of
dimension $n-1$.  For instance the iterated projective-line
correspondence of compact steps is smooth over the last flag.
The graph condition on the endpoints is transverse since the
differential of Frobenius is zero.  Prescribing any collection of
equalities gives the same argument with those steps removed.

The filtration by the number of equalities has incidence differential
from $C$ to $C\setminus\{j\}$, of cohomological degree $+1$.
Formula \eqref{split:degree} rules out every higher differential by
Frobenius equivariance.  At a fixed cohomological degree and $Q^e$
there is only one filtration index, so it also rules out Jordan
extensions there.  Holding the other rational spaces fixed shows that
each edge is induced from the corresponding two-block connecting
homomorphism tensored with identities.  This follows by using the
open and closed pair on the one varying quotient flag and the
K\"unneth formula.  We will prove that none of its admissible local
components vanishes.

Write $\mathcal H_r=\mathcal H_Q(\mathfrak S_r)$ with
$(T_i-Q)(T_i+1)=0$.  We use the usual characteristic-zero principal
series equivalence, with Harish--Chandra induction corresponding to
parabolic Hecke induction.  This compatibility also follows by taking
the permutation module on rational complete flags as generator.
Inducing the analogous generator of a Levi gives this same module by
transitivity, and the endomorphisms changing one subspace inside a
fixed subflag are exactly the corresponding Hecke generators.
Twist all modules by the compatible involution
$T_i\mapsto Q-1-T_i$ that transposes partitions.

\begin{theorem}\leavevmode\label{split:edge}
For every $S$, the actual incidence complex at $Q^e$, after this
twist, has the following simultaneous description.  Let $V_r$ be
the reflection representation of $\mathcal H_r$ with simple-root
basis $g_1,\ldots,g_{r-1}$.  Use
$Q^{1-a}\bigwedge^a T_i$ on $\bigwedge^a V_r$, including the
trivial action $T_i=Q$ when $a=0$.  At $C$ take the direct sum,
over $\sum_j a_j=e$, of the inductions of
$\bigotimes_j\bigwedge^{a_j}V_{r_j}$.  To remove a cut between
blocks of lengths $l,r$, use the induced map adjoint to
\[
 \bigwedge^a V_l\otimes\bigwedge^b V_r
 \longrightarrow \bigwedge^{a+b}V_{l+r},
 \qquad u\otimes v\longmapsto u\wedge v ,
\]
where the two simple-root bases occupy the intervals before and
after the missing root $g_l$.  The sign for removing the $j$-th cut
in increasing order is $(-1)^{j-1}$.  All these maps are nonzero.
\end{theorem}

\begin{proof}
We first prove nonvanishing without choosing bases.  Work with all
cuts allowed, and fix $e$.  If $e<n-1$, the empty face is an
irreducible in degree $n-1+e>2e$.  It cannot survive since the
proper smooth $Y_n$ is pure.  Thus at least one single-cut component
maps onto it.

For $e=n-2$ put $d=n-1$ and $D=Y_n\setminus X_n$.
The components $D_{i,W}$ prescribe a rational $i$-space $W$ at
position $i$.  Each is a product of the two complete compactifications
on $W$ and on the quotient.  These factors are irreducible since their
open Drinfeld half-spaces are irreducible and the boundary has smaller
dimension.  The open identification follows by sending a flag to
its first line, whose successive Frobenius spans recover the flag.
The top group $H^{2d-2}(D)$ is the direct sum of the top groups of
the components, also computed by their disjoint open strata since
the omitted locus has dimension at most $d-2$.  The relevant part
of the localization sequence is
\[
 H^{2d-2}(Y_n)\longrightarrow H^{2d-2}(D)
 \xrightarrow{\partial} H_c^{2d-1}(X_n).
\]
On each single cut this is exactly the component with local indices
$i-1,d-i$.  Duality, up to the common Tate twist, identifies the
image of $\partial^*$ with the kernel of the divisor class map
\[
 \bigoplus_{i,W}K[D_{i,W}]\longrightarrow H^2(Y_n)(1).
\]
For distinct rational hyperplanes $H,H'$ pull the ratio of their
linear equations back along $\pi:Y_n\to\mathbb P^{n-1}$, the map to
the first line.  Its divisor is supported on $D$.  For every
$1\le i\le d$ choose $W\subseteq H$ of dimension $i$ with
$W\not\subseteq H'$.  The projection of $D_{i,W}$ is dense in
$\mathbb P(W)$ by the open description on $W$.  The numerator
therefore vanishes along $D_{i,W}$ and the denominator is a unit
at its generic point in a common local trivialization.  The principal
divisor yields a kernel vector with nonzero projection for every
$i$.  Consequently every single-cut component of $\partial$ is
nonzero.  This includes the initial case $n=2$.

Now induct on $n$ for $e\le n-3$.  Encode a vertex of the
single-cut problem by a cut $i$ together with the numbers of marks on
either side of $i$, where the $e$ marks occupy distinct positions
in $[1,n-1]\setminus\{i\}$.  The two numbers are exactly the two
local hook indices.  Join two vertices if a single set of marks
realizes both and avoids both cuts.  At the common two-cut face
use the numbers of marks in the three intervals as indices.
The two ways to remove the cuts sum to zero by $d_1^2=0$.
Both first maps onto their respective single-cut summands are
surjections by induction, irreducibility of the local target and
exactness of induction.  Hence the two final components vanish
simultaneously.  For a fixed set of marks all avoiding cuts are
joined.  Two sets differing by a single replacement have a common
avoiding cut because $e+1<n-1$, and they give the same vertex there
if the replacement stays on the same side.  For this last condition
it suffices to use replacements by an adjacent unmarked position.
Such moves connect all $e$-subsets, and no avoiding cut can separate
the two adjacent positions.  The graph is connected.  The
nonvanishing of at least one incoming component now proves the
claim for every vertex.

For the Hecke identification take the permutation representation
with basis $t_1,\dots,t_r$ and action
\[
 T_i t_i=(Q-1)t_i+Q t_{i+1},\qquad T_i t_{i+1}=t_i,\qquad
 T_i t_j=Q t_j\quad(j\ne i,i+1).
\]
The kernel of $t_j\mapsto Q^{r-j}$ has basis
$g_i=t_i-Q t_{i+1}$.  This is $V_r$.  The displayed exterior actions
obey the Hecke relations since the $-1$ eigenspace has dimension one
on $V_r$.  By semisimple deformation from $Q=1$ their labels are
$(r-a,1^a)$, exactly the transposed hooks.  Here the real interval
of positive parameters stays split semisimple, and the matrices and
the standard partition labels specialize along this interval.
On the product of two parabolics $V_{l+r}$ restricts to
$V_l\oplus V_r\oplus\mathbf 1$ with the first two summands as above.
The normalized exterior decomposition gives multiplicity one for
the indicated tensor factor with total index $a+b$.  Thus the
actual component is a nonzero scalar times the asserted adjoint.

Finally the model maps without incidence signs compose identically
around each square by exterior associativity and transitivity of
induction.  They are surjective along every path to the empty face.
After extracting the indicated incidence signs the actual scalars
therefore have equal products on the two sides of every square.
For a summand indexed by $C,(a_j)$ the product on a path to the
empty face is independent of the order of removal, as adjacent
interchanges generate all orders.  Using these products to identify
the summands gives the simultaneous isomorphism for the full set
of cuts.  The subcomplex supported on $C\subseteq S$ gives the
assertion for every $S$.
\end{proof}

\begin{example}[The cut square on three letters]\label{ex:cutsquare}
Let $n=3$ and $S=\{1,2\}$. In transposed labels, put
$M_{a,b}=\operatorname{Ind}_{\mathcal H_a\otimes\mathcal H_b}
 ^{\mathcal H_3}\mathbf 1$ for $a+b=3$, and let $H=\mathcal H_3$.
The exponent-zero diagram is
\begin{center}
\begin{tikzpicture}[x=2.45cm,y=.94cm,>=stealth,thick]
 \node (a) at (0,0) {$H$};
 \node (b) at (1,1) {$M_{1,2}$};
 \node (c) at (1,-1) {$M_{2,1}$};
 \node (d) at (2,0) {$\mathbf1$};
 \draw[->,ink] (a)--node[above left] {$-$} (b);
 \draw[->,ink] (a)--node[below left] {$+$} (c);
 \draw[->,ink] (b)--node[above right] {$+$} (d);
 \draw[->,ink] (c)--node[below right] {$+$} (d);
\end{tikzpicture}
\end{center}
The kernel at the left is the common sign eigenspace
of the two simple generators, a line. The map to the right
is onto. Since the dimensions are $6,6,1$, the middle is
exact. On undoing the transpose the surviving line represents
the trivial label in degree zero.

At exponent one the two-cut term vanishes. Each one-cut term
has character $s_{(2,1)}+s_{(1,1,1)}$ by Pieri. Both map onto
the no-cut term $s_{(2,1)}$ by Theorem~\ref{split:edge}.
The kernel gives the original labels $(2,1)$ once and
$(3)$ twice in degree two. At exponent two only the no-cut
term remains and gives the trivial label in degree four.
\end{example}

\section{Colour counts and individual split labels}
\label{prf:section}

We retain the transposed convention of Theorem~\ref{split:edge}.
All complexes in this section may be dualized.  In particular,
when writing the maps in the direction that inserts cuts we
compute the dual homology, keeping the degree assigned to each
face in \eqref{split:degree}.  This convention does not change
any multiplicity.

\subsection{Hooks}

\begin{proposition}\leavevmode\label{prf:hooks}
Let the transposed label be \((n-a,1^a)\).  For each face
\(C\subseteq S\), write down all lists \(h_b\) with
\(0\le h_b<r_b\), \(\sum h_b=e\), where \(r_b\) are the
successive block sizes.  Mark a subset \(D\subseteq C\) of
size \(a-e\), taking no terms for impossible sizes.  Give
each resulting record one line in degree \(n-1+e-|C|\).
The map removing a cut in \(D\) is zero.  For each other
removal add the two neighboring counts and use the incidence
sign.  The homology gives all multiplicities at weight \(2e\)
and is independent of \(Q\).
\end{proposition}
\begin{proof}
For the block parabolic \(W_C^{\rm bl}\) write \(Z_C\) for
the common \(Q\)-eigenspace of its simple generators on
\(V_n\).  Its dimension is \(|C|\), and
\[
 V_n=\bigoplus_b V_{r_b}\oplus Z_C
\]
on restriction.  This follows either from the permutation
matrices of Theorem~\ref{split:edge} or by taking the block
differences and the complementary trivial spaces.  Take a
nonzero vector \(v_i\in Z_{\{i\}}\) for each cut.  These give
a basis of \(Z_C\) for \(i\in C\).  Indeed \(T_i-Q\) kills
the other vectors and does not kill \(v_i\), since \(V_n\)
has no global trivial vector for \(n>1\).
By adjunction the multiplicity space for maps from the
given face summand to \(\bigwedge^a V_n\) is
\(\bigwedge^{a-e}Z_C\).  To see this, expand the displayed
direct sum in exterior degree \(a\).  The only possible
exterior degrees on the block factors are the specified
\(h_b\), since these exterior powers have distinct hook
labels.  An intertwiner wedges the input with the chosen
element of \(\bigwedge^{a-e}Z_C\) on the right.  Under a
refinement it is carried to the same wedge in the larger
fixed space.  With the \(v_i\) wedged in increasing order
this is the asserted map after dualizing.
\end{proof}

The records have a poset description.  At a cut after \(b\)
blocks write \(u=\sum_{j\le b}h_j\),
\(v=\sum_{j\le b}(r_j-h_j)\).  Between \((0,0)\) and
\((e,n-e)\) take points \((u,v)\) whose sum is an allowed cut,
with weak increase of \(u\) and strict increase of \(v\).
The differences recover the blocks and their counts.  Thus
one may first fix the marked points of the chain.  Between
consecutive fixed points, including the two ends, the
remaining differential is the augmented chain differential
of the open interval.  The whole summand is their tensor
product with degrees given by the total number of cuts.
Indeed deleting an unmarked point leaves all marked points
unchanged, and the contributions of the preceding intervals
and their right endpoints to its sign are exactly the tensor
product signs after counting those endpoints.

\subsection{Young permutation modules}

Let \(\mathbf a=(a_1,\ldots,a_l)\) be an ordered list of
nonnegative integers of sum \(n\).  Its Young permutation
module is the induction of the trivial module from the Hecke
algebra on the successive intervals of these sizes.  Colours
are ordered from \(1\) to \(l\).  Distribute the colours among
the consecutive blocks of a face, keeping the prescribed block
sizes and colour totals.  For one block of content
\(\mathbf m\) let \(U(\mathbf m)\) be the space of functions
on the colours present, modulo constants.  Write \(f_a\) for
the class of the indicator of the colours \(>a\).  Thus
\(f_0=f_l=0\) and \(f_{a-1}=f_a\) if \(m_a=0\).  These
relations present the space since successive differences
give the individual indicators.

\begin{proposition}\leavevmode\label{prf:young}
A complex for the multiplicity against the Young permutation
module has the term
\[
  \bigwedge\nolimits^e
     \Bigl(\bigoplus_b U(\mathbf m_b)\Bigr)
\]
for every distribution at \(C\), in degree \(n-1+e-|C|\).
To insert a cut, sum over all ways of splitting the appropriate
content into \(\mathbf l,\mathbf r\) of the required sizes.
Use the exterior power of the identity on the other factors
and of
\begin{equation}\label{prf:threshold}
       f_a\ \longmapsto\
       Q^{-\sum_{b\le a} r_b} f_a^L + f_a^R
\end{equation}
on the split factor, with the incidence sign.
Taking homology and then inverting the Kostka matrix in each
bidegree recovers the irreducible multiplicities.
\end{proposition}
\begin{proof}
Use the basis \(S_w=Q^{-\ell(w)}T_w\) and let
\(\mathcal H_{\mathbf a}\) be the Young subalgebra.
We take \(\mathcal H_{\mathbf a}\)-equivariant functionals
with trivial target.  This computes the required dimension by
Frobenius reciprocity, or its dual, since the modules are
semisimple and self-dual.  Restrict the induced module of a
face to this subalgebra.  Minimal double coset representatives
are indexed by the distributions.  The representative \(w\)
places each block in increasing colour order, using occurrences
of a colour in order across the blocks.  A functional is
specified on \(S_w\) times the block module, where it has
to be invariant for each consecutive run of one colour in
one block.  Indeed the coset basis splits by double cosets,
and in one of them the basis consists of \(S_v S_w\) for \(v\)
minimal modulo the stabilizer in the Young subgroup.  The
lengths add and the stabilizer generators pass through \(S_w\)
to the generators of the runs, proving the assertion directly.

Use absolute positions \(j\) in the word of sorted blocks.
A run-invariant covector on a block permutation representation
has values \(Q^{-j}u_b\) on its basis vectors of colour \(b\),
by the two-by-two matrices of Theorem~\ref{split:edge}.
Restriction to the reflection representation quotients by
the common constant in \(u_b\).  Invariant exterior covectors
are exactly the exterior powers of these covectors.  Indeed
each \(Q^{-1}T_i\) on the underlying space has a one-dimensional
exceptional eigenspace of eigenvalue \(-Q^{-1}\), so the fixed
exterior space is the exterior power of the fixed hyperplane.
Exterior powers of subspaces intersect in the exterior power
of the intersection, as is seen in a basis adapted to two
subspaces and then by induction.  This gives the term in
the proposition.

On a split, the refined representative is the coarser one
times the shortest shuffle sorting the two lists together,
with additive lengths.  Thus pullback of the covector uses
the normalized shuffle followed by restriction to the two
reflection subspaces.  On covectors it is convenient to
start with the combined sorted list and separate the left
list, moving successive left occurrences to the left across
strictly smaller right occurrences.  For a swap of a right
colour \(b\) and a left colour \(c>b\), the matrix gives
\[
 (u_b,u_c)\longmapsto
       \bigl((1-Q^{-1})u_b+Q^{-1}u_c,\ u_b\bigr),
\]
after extracting the factors \(Q^{-j}\) at the two positions.
The right occurrence keeps its value.  For the indicator of
colours \(>a\), a left occurrence of colour \(\le a\) stays
zero.  A left occurrence of colour \(>a\) first crosses the
smaller right occurrences of colour \(>a\), staying one,
and then crosses all right occurrences of colour \(\le a\),
acquiring a factor \(Q^{-1}\) at each crossing.  This proves
\eqref{prf:threshold}.  The normalization of the exterior
action makes \(S_w\) act by the ordinary exterior power of
its underlying normalized matrix, so the calculation applies
to all \(e\) simultaneously.  The last assertion follows by
Young's rule and exactness of taking multiplicities.
\end{proof}

\begin{corollary}\leavevmode\label{prf:twocolumn}
For an original label with at most two columns, equivalently
a transposed label \((n-j,j)\) with \(0\le j\le n/2\), the
answer for arbitrary \(S\) is independent of \(Q\).  Use two
colours of counts \(n-j,j\).  Mark \(e\) distinct blocks that
contain both colours.  On splitting an unmarked block keep all
marks.  On splitting a marked block put its mark on either
child containing both colours and sum over the allowed choices.
Use only incidence signs.  Subtract the corresponding homology
multiplicities for counts \(n-j+1,j-1\), interpreting them as
zero for \(j=0\).
\end{corollary}
\begin{proof}
For two colours the only possible basis vector is \(f_1\).
If \(s\) is the total count of the first colour in the blocks
strictly to its right, replace this vector by \(Q^{-s}f_1\).
The scalar in \eqref{prf:threshold} is then absorbed on
the left and no scalar changes on the right.  The exterior
basis records exactly the marked blocks.  Pieri's rule for
\(h_{n-j}h_j\) now gives the claimed difference after homology.
\end{proof}

\subsection{The complete compactification}

Let \(\mathcal B_{n,e}\) denote the unipotent characteristic
of \(H^{2e}(Y_n)\) in the original partition convention.
Put \(\mathcal B_n(T)=\sum_e\mathcal B_{n,e}T^e\),
\(\mathcal B_0=1\), and write \(h_a\) for the complete
symmetric functions.  A subscript outside the cohomological
range gives zero.

\begin{proposition}\leavevmode\label{prf:compact}
For \(n>0\) one has
\begin{equation}\label{prf:rec}
 \mathcal B_n(T)=h_n(1+\cdots+T^{n-1})
       +\sum_{d=1}^{n-2} h_{n-d}\mathcal B_d(T)
                                  (T+\cdots+T^{n-d-1}).
\end{equation}
The Schur function \(s_\lambda\), \(|\lambda|=n\), occurs
in \(\mathcal B_{n,e}\) if and only if
\(0\le e<n\) and
\(\ell(\lambda)\le1+\min(e,n-1-e)\).
\end{proposition}
\begin{proof}
The recursion is \cite[Corollary~4.1]{SW2010} at
fixed-point parameter one, with the geometric identification
also given by the blow-up calculation in
\cite[Proposition~3.4]{Orlik}. We use the distinct-letter
trace in \cite[Lemma~11.2]{ZPositive}, which gives
\[
 \sum_{n\ge0}\mathcal B_n(T)y^n=
   \frac{\sum_{n\ge0}h_n y^n}
        {1-\sum_{s\ge2}h_s y^s(T+\cdots+T^{s-1})}.
\]
Purity and the split Frobenius scalars give the actual
character here.  Equating coefficients proves \eqref{prf:rec}.
A term with \(b\) positive factors \(h_s\) has exponent at
least \(b-1\) and at most \(n-b\), since at most one factor
comes from the numerator.  By Pieri it contains only shapes
with at most \(b\) rows.

Conversely set \(b=1+\min(e,n-1-e)\), and divide \(n\) as
evenly as possible into \(b\) positive parts.  At most one
part equals one because \(n\ge2b-1\).  Use a smallest part in
the numerator, and all other parts in the denominator expansion.
If the chosen numerator part exceeds one, one must allow it
to contribute positive powers as well.  More explicitly group
the two cases of a nonempty numerator and an empty numerator
in the recursion \eqref{prf:rec}.  The last positive part \(s\)
carries the factor \(1+\cdots+T^{s-1}\), and each preceding
part \(l\ge2\) carries \(T+\cdots+T^{l-1}\).
All exponents from \(b-1\) to \(n-b\) occur.  The resulting
product of complete functions contains every shape of length
at most \(b\), since every partition of length at most \(b\)
dominates the balanced one.  The dominance assertion follows
by repeatedly transferring a box from a largest to a smallest
part whenever their difference exceeds one, padding with
zeros.  Now use the Kostka positivity criterion
\cite[Chapter~I, \S6]{Macdonald}.
\end{proof}

\begin{example}[The compact gallery on four letters]\label{ex:compact}
The three-letter calculation in Example~\ref{ex:cutsquare}
gives $\mathcal B_3=h_3(1+T+T^2)+h_1h_2T$.
For four letters the middle coefficient of \eqref{prf:rec}
is $h_4+h_3h_1+h_2^2$. Applying Pieri gives the full table
in original labels.
\[
\begin{array}{c|rrrr}
  &H^0&H^2&H^4&H^6\\ \hline
 (4)&1&3&3&1\\
 (3,1)&0&2&2&0\\
 (2,2)&0&1&1&0
\end{array}
\]
Each entry in the table is a multiplicity. The dimension
of the corresponding Hecke module weights the rows by
$1,3,2$ respectively, giving $1,11,11,1$.
\end{example}

\section{An interval of arbitrary position in the split Coxeter word}
\label{mid:section}

In Theorem~\ref{split:edge} transpose the desired partition as in
the Hecke model there.  Denote the resulting label by $\lambda$.
Put $u=n-e$ and use $d=i_{\rm coh}-2e$ for the degree in excess
of the weight.  We need only $0\le e<n$.  For a cut set $C$ let
$r_1,\ldots,r_l$ be its gaps, so $l=1+|C|$.  Choose integers
$0\le h_j<r_j$ with $\sum_j h_j=e$.  Write
\[
  b_\lambda(C,\mathbf h)=
     \left\langle s_\lambda,
                 \prod_{j=1}^l s_{(r_j-h_j,1^{h_j})}\right\rangle .
\]
The first-row bound for a Littlewood--Richardson product gives
$\lambda_1\le u$ on every face.

\begin{theorem}\leavevmode\label{mid:interval}
Suppose $\lambda_1<u$ and the allowed cuts are
$S=[a+1,n-1-c]$, with $a,c\ge0$ and $a+c\le n-1$.
For each $p,r\ge0$ with $p+r\le e$ put
\[
    D(p,r)=\max(0,a-p)+\max(0,c-r).
\]
The full contribution of this pair is
\begin{equation}\label{mid:formula}
 \sum_{\varnothing\ne C\subseteq S}
  (-1)^{u-1-|C|-D(p,r)}
  \sum_{\substack{\mathbf h\\ h_1=p,\ h_l=r}}
                  b_\lambda(C,\mathbf h)
       \qquad\text{in degree }2e+D(p,r).
\end{equation}
Each number is nonnegative.  Add the contributions at coincident
degrees.  This gives every multiplicity and is independent of $Q$.
\end{theorem}

\begin{theorem}\leavevmode\label{mid:top}
If $\lambda_1=u$, write $\lambda=(u,\nu)$.  For \emph{any}
set $S$ of allowed cuts, form the following complex of ordinary
$\mathfrak S_e$-modules.  On $C,\mathbf h$ take the induction of
$\bigotimes_{j=1}^l\operatorname{sgn}_{h_j}$ in degree
$d=u-1-|C|$.  On removing a cut use the natural projection to
the induction with the two neighboring sign blocks merged, with
the incidence sign of Theorem~\ref{split:edge}.  Zero-sized
blocks are allowed.  Take the multiplicity of $S^\nu$ in
cohomological degree $d$ of this complex to obtain the answer
in degree $2e+d$.  In particular this part of the table is
independent of $Q$ as well.
\end{theorem}

We prove both assertions by separating the unmarked and marked
positions.  We give the details of the algebra used in this
separation, since even for an interval the two end conditions
need not be independent on the unfiltered face terms.

\subsection{Induction, the two elementary algebras and the hook modules}

Use sequences of finite-dimensional $\mathcal H_j$-modules
over a characteristic-zero field, with $\mathcal H_j$ the
type $A$ Hecke algebra of parameter $Q>0$ as in
Theorem~\ref{split:edge}.  Write $\star$ for the product given
by parabolic induction, summing over all decompositions of the
rank.  Thus the component in ranks $i,j$ uses
$\mathcal H_{i+j}\otimes_{\mathcal H_i\otimes\mathcal H_j}(-)$.
We identify iterated products by transitivity.  The rank is the
number of letters permuted, so the unit $\mathbf k$ lies in rank
zero.  This category is semisimple in each rank and the product
is exact.  The ordinary rules of Littlewood--Richardson and
Pieri apply by split semisimple deformation to $Q=1$.  We give
some sequences an additional nonnegative grading, the number
of marks $h$.  In rank $j$ their unmarked count is $j-h$.

Let $P$ have the trivial representation $P_j$ in every rank $j$,
with no marks.  Let $E$ have the sign representation $E_j$ in
rank $j$, with $j$ marks.  Their multiplications are the
canonical projections, induced from the identity on the
one-dimensional modules.  In a product we also write $P_j,E_j$
for the objects supported just at their indicated rank.

Let $\widetilde V_j$ be the permutation representation with basis
$t_1,\ldots,t_j$ in the proof of Theorem~\ref{split:edge}.  Normalize
its exterior powers by the same $Q^{1-h}$ as there.  Set
\[
   B(j,h)=\bigwedge^h\widetilde V_j,\qquad
   M_h(j)=\bigwedge^h V_j,\qquad
   A=\bigoplus_{h\ge0} M_h,\qquad M_0=P .
\]
Here $B(0,0)=A(0,0)=\mathbf k$ in rank zero, and for $h>0$
the first nonzero rank of $M_h$ is $h+1$.  Multiplication in
$B$ takes the wedge in the two successive coordinate intervals,
using the induced map.  This is associative by transitivity of
induction.  It preserves $A$ and on $A$ is exactly the map for
removing a cut before the incidence sign.  The first $P$ and
last $E$ intervals give an isomorphism
\begin{equation}\label{mid:PE}
       P_{j-h}\star E_h \ \simeq\ B(j,h).
\end{equation}
Indeed the vector is the wedge of the last $h$ basis vectors.
The normalized generators $Q^{-1}T_i$ move a marked position
to an empty position on its left by a nonzero scalar.  Thus
all basis wedges are generated and the two dimensions agree.

We specify the interchange used to compute products in
\eqref{mid:PE}.  For factors of ranks $i,j$ with unmarked counts
$v,w$, interchange them by
\begin{equation}\label{mid:braid}
  g\otimes(x\otimes y)\longmapsto
        Q^{-vw} g T_\tau\otimes(y\otimes x),\qquad
  \tau=[i+1,\ldots,i+j,1,\ldots,i].
\end{equation}
The consecutive generators inside the two blocks pass through
$T_\tau$ by length-additive braid identities.  This proves
well-definedness, and the maps are invertible and natural.
Interchanging a block with a product is the composition of the
successive interchanges, by length additivity for block shuffles
and additivity of the unmarked counts.  On two $P$ factors the
interchange preserves multiplication.  On $E_h\star P_j$,
multiplication into $B$ agrees with interchanging and then
multiplying $P_j\star E_h$.  Indeed in the latter wedge the
last $h$ marked positions move across $j$ unmarked ones to
the left.  Every $T_i$ in this operation has coefficient $1$
by the permutation matrices and exterior normalization of
Theorem~\ref{split:edge}.  The prefactor in \eqref{mid:braid}
is one.  Thus for any factors of $B$ we can collect all the
$P$ intervals on the left, multiply them there, and multiply
the $E$ intervals in order on the right.

Write $\otimes_P$ for the balanced product of a right and a left
$P$-module, obtained by imposing equality of the two actions in
their induction product.  All $M_h$ are $P$-bimodules by
multiplication in $B$, with commuting actions.  The same is
true for their truncations $M_h^{\ge t}$ retaining ranks
$j\ge t$.  In particular for ranks $r_i$ and marks $h_i$ the
map just described, now leaving the $E$ factors separate, is
\begin{equation}\label{mid:collect}
  \mathop{\star}_{i=1}^l M_{h_i}(r_i)
     \longrightarrow P_u\star E_{h_1}\star\cdots\star E_{h_l}.
\end{equation}
It is balanced in consecutive $P$-actions if we vary the $r_i$
with fixed total rank.  It intertwines merging two adjacent
factors with projecting their two $E$ factors to the combined
sign representation.  Both statements follow from the product
rule in \eqref{mid:PE} and the successive-interchange identity,
so the maps apply simultaneously to every face.

\subsection{Linear resolutions over the unmarked algebra}

For clarity a right module generated in rank $g$ is called
linear here if $\operatorname{Tor}^P_i(Z,\mathbf k)$ is supported
in rank $g+i$ for every $i\ge0$.  Use the analogous definition
on the left.  We allow zero components at these ranks.  The
augmentation $P\to\mathbf k$ has kernel $P_+$.  The free right
modules are the products $V\star P$, whose maps into any module
are the maps of sequences out of $V$, so these modules are
projective.  The corresponding assertions hold on the left.
A bounded-below module has a minimal free resolution by taking
as generators a section of its quotient by the action of $P_+$,
using semisimplicity, then repeating on the kernel.  The map
from those generators is surjective by rank induction, and the
kernel lies in the part multiplied by $P_+$.  Consequently the
generators in the resolution are exactly the indicated Tor
spaces.  These constructions and all the tensor products below
are finite in each fixed rank.  The normalized two-sided bar
resolution computes $\operatorname{Tor}^P$ as usual, with middle
factors $P_+$ and differentials given by the successive
multiplications.  Indeed before balancing the resolution is
free on one side and the unnormalized version contracts by
inserting the unit.  Deleting the degenerate summands gives its
normalized form.

\begin{lemma}\leavevmode\label{mid:linear}
For $t\ge0$ the module $M_h^{\ge t}$ is linear on both sides
with generating rank
\[
       g(h,t)=
       \begin{cases}
          \max(t,h+1),& h>0,\\
          t,&h=0 .
       \end{cases}
\]
For a list $Z_i=M_{h_i}^{\ge t_i}$ of such modules put
$g=\sum_i g(h_i,t_i)$.  Their ordinary balanced product is
linear on the right with generating rank $g$.  The homology of
their iterated derived balanced product in each positive
homological degree $j$ is supported in rank $g+j$.
\end{lemma}

\begin{proof}
Contract the permutation exterior power with the covector
$t_i\mapsto Q^{n-i}$ in rank $n$.  This intertwines the
normalized Hecke actions since the covector is invariant
under $Q^{-1}T_i$.  Its kernel in exterior degree $h$ is
$M_h$, and its image is $M_{h-1}$ for $h\ge2$ or $P_+$ for
$h=1$.  It commutes with adjoining unmarked positions on the
left.  Thus it gives a left free resolution of $\mathbf k$
with terms $P\star E_h$.  On the right use instead the
covector $t_i\mapsto Q^{-i}$ and put the $E_h$ factor first.
This also gives a free resolution, by \eqref{mid:PE} and
\eqref{mid:braid}.  In each positive rank exactness is just
exactness of contraction by a nonzero covector on the full
exterior algebra.  The kernels $M_h$ for $h>0$ are therefore
linear of generating rank $h+1$.  The case $M_0=P$ is free.
For a linear module, increasing the truncation by one starting
at the generating rank preserves linearity with the new
generating rank.  Indeed the deleted quotient lies in the
former generating rank and is killed by $P_+$, hence is linear
there by the resolution of $\mathbf k$.  The long exact
sequence of Tor gives the upper rank bound for the kernel.
The lower bound follows from the normalized bar terms, since
each middle $P_+$ has rank at least one.

Now let $Z$ be any linear right module of generating rank $g_0$
and $Y=M_h^{\ge t}$ with $g_1=g(h,t)$.  We claim
$\operatorname{Tor}^P_j(Z,Y)$ for $j>0$ is supported in
rank $g_0+g_1+j$.  For $Y=M_h$ with $h>0$ this is dimension
shifting in the left free resolution above, giving
$\operatorname{Tor}^P_{j+h+1}(Z,\mathbf k)$.  For $Y=P$ it
is immediate.  When a genuine truncation is made,
$M_h/Y$ has ranks at most $g_1-1$.  A linear resolution of
$Z$ thus bounds the rank of $\operatorname{Tor}^P_i(Z,M_h/Y)$
above by $g_0+i+g_1-1$.  The long exact sequence and the bar
lower bound prove the claim.  They also show that
\begin{equation}\label{mid:trunc}
 Z\otimes_P Y\longrightarrow Z\otimes_P M_h
\end{equation}
is surjective in rank $g_0+g_1$ and an isomorphism above it.

To prove linearity of $Z\otimes_P Y$ as a right module, compute
the homology of
$Z\otimes_P^{\mathbf L} Y\otimes_P^{\mathbf L}\mathbf k$
using the two bar directions.  Taking the right direction
first gives
\[
 \operatorname{Tor}^P_i
   \bigl(Z,\operatorname{Tor}^P_j(Y,\mathbf k)\bigr)
\]
supported in rank $g_0+g_1+i+j$, since the inner term lies
in one rank and is killed by $P_+$.  Thus the abutment is
supported at that rank in degree $i+j$.  The opposite order
gives
\[
 \operatorname{Tor}^P_i
      \bigl(\operatorname{Tor}^P_j(Z,Y),\mathbf k\bigr).
\]
For $j>0$ the support is again exactly bounded by that one
rank, by the claim.  At $j=0$ every rank is at least
$g_0+g_1+i$.  No higher differential from this row can occur,
since the target in total degree $i-1$ has strictly lower
rank, and no differential can enter the row.  The abutment
bound proves linearity.  This proves the assertion on ordinary
products by induction.  For the iterated derived product,
add a last factor to a shorter derived product.  In positive
homological degrees the latter is supported in one rank by
induction and hence killed by $P_+$.  For degree zero use the
linearity just proved and the two-factor claim.  The Tor
sequence for adjoining the last factor gives the asserted
support in every positive total degree.
\end{proof}

\begin{lemma}\leavevmode\label{mid:stable}
With the list in Lemma~\ref{mid:linear}, let $H=\sum_i h_i$,
$n\ge g$ and $u=n-H$.  Assume that slots with $h_i=0$
and $t_i=0$ have been omitted, as they are just free factors $P$.
The ordinary balanced product in rank $n$ maps by
\eqref{mid:collect} onto the entire first-row-$u$ part of
$P_u\star E_{h_1}\star\cdots\star E_{h_l}$.
The map is an isomorphism on that first row.  For $n>g$
the balanced product has no other constituents.
\end{lemma}

\begin{proof}
Here and below a constituent with first row $u$ has shape
$(u,\nu)$, $|\nu|=H$.  All its multiplicities in the displayed
target are those of $S^\nu$ in $E_{h_1}\star\cdots\star E_{h_l}$
by Pieri.  In fact removing a horizontal strip of size $u$ from
$(u,\nu)$ must remove a box in every column.  The target has no
constituents with first row smaller than $u$, and the source has
none with first row larger than $u$ by the first-row bound on
induction.

Induct on the number of factors, and within that induction on
the number of marks in the last factor.  For the empty list the
product is $P$.  Write $Z$ for the preceding ordinary product
of generating rank $g_0$ and marks $H_0$, and put $h=h_l$,
$Y=M_h^{\ge t_l}$, $g_1=g(h,t_l)$.  The map factors through
\eqref{mid:trunc}.  When $h=0$ its target there is $Z$,
and the induction hypothesis gives surjectivity onto the
required part and the assertion above the generating rank.
For $h>0$, let $M'=M_{h-1}$ if $h\ge2$ and $M'=P_+$ if $h=1$.
The contraction sequence gives the exact sequence
\[
 \operatorname{Tor}^P_1(Z,M')\longrightarrow Z\otimes_P M_h
       \longrightarrow Z\star E_h
       \longrightarrow Z\otimes_P M'\longrightarrow0.
\]
The first term is supported only in rank $g_0+h+1$ by the
two-factor assertion of Lemma~\ref{mid:linear}.  In rank
$n\ge g_0+g_1$ the last term is already strictly above its
generating rank $g_0+h$.  By induction its constituents have
first row $u+1$ and the multiplicities assigned to the tails
by $E_{h_1}\star\cdots\star E_{h_{l-1}}\star E_{h-1}$.
On the other hand $Z_{n-h}$ is above its generating rank
as well.  Its constituents all have first row $u$ with the
prescribed preceding tails.  Multiplication by $E_h$ adds a
vertical strip of size $h$, so the middle term $Z\star E_h$
has first rows $u,u+1$ only.  The $u+1$ terms are exactly
the last term by Pieri.  Indeed the preceding tails have first
row at most $l-1$, and $u\ge l$ since each retained slot
contributes at least one unmarked position.  Adding to the
first row therefore imposes no extra condition on the vertical
strip of size $h-1$ in the tail.

It follows that $Z\otimes_P M_h$ maps onto the first-row-$u$
part of $Z\star E_h$ and is identified with it if $n>g$.
The collection map on $Z_{n-h}$ is an isomorphism to the part
with first row $u$ there, by induction.  No larger row in its
target can contribute to first row $u$ after adding the strip.
Thus the composite is the asserted collection map and proves
the statements for $n>g$ and surjectivity for $n=g$.

At $n=g$ there are no balancing relations of positive rank,
so the source is exactly the induction of the modules at their
generating ranks.  Its first-row-$u$ terms have precisely the
required tail multiplicities.  This uses the equality case of
the first-row bound in the Littlewood--Richardson rule.  When
the first row grows by the entire first row of the second
factor, all entries $1$ fill that new row segment, and the
remaining tableau is a Littlewood--Richardson tableau of the
tails with entries lowered by one.  Conversely inserting those
$1$'s preserves the lattice condition since the second partition
has weakly decreasing parts.  Iterating gives the assertion.
This proves injectivity on the required summands at $n=g$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{mid:top}]
In \eqref{mid:collect} use the truncations $t_i=r_i$.
Their total generating rank is exactly $n$.  The preceding
lemma identifies each face at first row $u$ with the same
part of the target in \eqref{mid:collect}.  These
identifications respect every incidence map.  By Pieri the
multiplicity functor at $(u,\nu)$ on modules $P_u\star W$
is naturally isomorphic to the multiplicity functor at $\nu$
on $W$.  Indeed the two agree on simples with a one-dimensional
value just at $\nu$, so one choice there suffices by semisimplicity.
This gives the claimed complex with Hecke sign modules.

At this point the whole complex of $\mathcal H_e$-modules,
before taking any multiplicity, has a vector space basis in which
its differential is independent of $Q$.  On each induced sign
module use the vectors $(-1)^{\ell(w)}T_w\otimes1$ for minimal
right coset representatives.  When a cut is removed write
$w=w'y$ length-additively with $w'$ minimal for the enlarged
parabolic.  The sign character of $T_y$ cancels the extra sign
of the basis, so this basis vector projects to the vector for
$w'$ with coefficient one before the incidence sign.
Consequently the total cohomology dimension in each degree
is constant.  The multiplicity of each simple is constant
as well.  For example over positive real parameters the
Hecke action on these fixed vector spaces varies continuously
by its multiplication rules.  It thus acts continuously on the
fixed cohomology spaces.  The Specht characters are continuous
and linearly independent throughout this interval.  Expressing
the cohomology character in this basis gives continuous integral
multiplicities, locally by an invertible minor of character
values.  This argument is unchanged by extension of the
characteristic-zero coefficient field.  Specialization to
$Q=1$ gives the stated formula.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{mid:interval}]
At first row smaller than $u$ the empty face is zero.  Thus
only faces with at least two blocks are relevant.  In these
faces the first block has rank at least $a+1$, the last block
has rank at least $c+1$, and every intermediate block has
positive rank.  These are exactly the restrictions for an
interval.  Filter by the sum of the numbers of marks $p,r$
in the first and last blocks.  Each can only increase, so
the associated complex at a fixed sum is a direct sum of
complexes at fixed pairs.

Fix such a pair.  Among the intermediate blocks, record in
order the positive numbers of marks $h_1,\ldots,h_m$ and
filter by their number $m$, which can only decrease.  At
fixed $m$ the sequence is unchanged by any surviving map.
Such a map must merge two neighboring blocks with at least
one unmarked intermediate block.  For a fixed sequence the
complex is therefore the iterated bar construction computing
\begin{equation}\label{mid:bar}
 M_p^{\ge a+1}\otimes_P^{\mathbf L} M_{h_1}
       \otimes_P^{\mathbf L}\cdots\otimes_P^{\mathbf L}
                 M_{h_m}\otimes_P^{\mathbf L}M_r^{\ge c+1}
\end{equation}
in rank $n$.  In fact each run of unmarked intermediate blocks
is exactly a string of $P_+$ factors, with all its possible
positive ranks.  Multiplications within such a string and into
its two ends are the normalized bar differential.  If the
strings are numbered $0,\ldots,m$, the incidence signs differ
from the total bar signs just by $(-1)^j$ on the differential
of string $j$, corrected by multiplying a term of string
lengths $b_j$ by $(-1)^{\sum_j j b_j}$.

Write $b=\sum b_j$ for the bar homological degree.  Then
$|C|=m+1+b$, and
\[
 d=u-2-m-b,\qquad
 g=e+2+m+D(p,r)
\]
is the corresponding degree formula and the total generating
rank in Lemma~\ref{mid:linear}.  For $b>0$ homology is possible
only at $n=g+b$.  For $b=0$ the terms start at $n=g$ and the
ordinary product above that rank has only first row $u$ by
Lemma~\ref{mid:stable}.  Thus in all cases under consideration
\[
                          d=D(p,r).
\]
No further differential at fixed $p,r$ can occur because it
would increase $d$ by one.  Nor can a differential increasing
the endpoint counts occur, since $D(p,r)$ is nonincreasing
in both counts. To see that incomparable pairs cannot
interact by a higher differential, use the subcomplex
on pairs $(p',r')$ with $p'\ge p,\ r'\ge r$. At the
initial pair its inclusion is an isomorphism on the
associated graded term, and every possible target within
it has degree at most $D(p,r)$. Naturality thus rules
out an outgoing differential there on every page.
We have proved the degree assertion on the
actual cohomology.  Taking the alternating sum at each fixed
pair now gives \eqref{mid:formula}.
\end{proof}

\begin{example}[Two excess degrees in one weight]\label{ex:interior}
Let $n=6$, $S=[2,4]$, $e=3$ and take the original label
$(5,1)$. Then $\lambda=(2,1^4)$, $u=3$ and $a=c=1$.
Here are all nonzero terms of the inner sum of
\eqref{mid:formula}, grouped by the two outside counts.
The middle columns give sums of the unsigned
Littlewood--Richardson coefficients.
\[
\begin{array}{c|c|rr|c}
 (p,r)&D(p,r)& |C|=1 & |C|=2 &\text{contribution}\\ \hline
 (0,3)&1&1&0&1\\
 (1,2)&0&2&2&0\\
 (1,1)&0&0&2&2\\
 (2,1)&0&2&2&0\\
 (3,0)&1&1&0&1
\end{array}
\]
For example, at $C=\{2,4\}$ all blocks have size two and
each must carry a mark. The requested coefficient in
$s_{(1,1)}^3$ equals the coefficient of $s_{(5,1)}$ in
$h_2^3$, which is two. For the single cuts the available
pairs are $(0,3),(1,2)$ at $2$, $(1,2),(2,1)$ at $3$ and
$(2,1),(3,0)$ at $4$. Each has coefficient one by the
branching of the reflection representation. Thus the
multiplicities at weight six are two in degree six and
two in degree seven. This label has zero Euler coefficient
in the weight.
\end{example}

\section{All split cut sets in the last three weights}
\label{edge3:section}

We keep $u=n-e$ and $d=i_{\rm coh}-2e$ from
Section~\ref{mid:section}.  Here we state the answer in the
\emph{original} partition labels $\beta$, so that the corresponding
label in Theorem~\ref{mid:top} is $\lambda=\beta^{\mathsf t}$.
That theorem covers $\ell(\beta)=u$, and larger lengths have
zero multiplicity.  For $\beta=(n)$ and any $u$, all the blocks
must be trivial, so there are exactly $u$ of them.  Thus the only
degree is $d=0$ with multiplicity $\binom{|S|}{u-1}$.  The next
result completes the answer whenever $u\le3$.

\begin{theorem}\leavevmode\label{edge3:theorem}
Let $e=n-3\ge0$, let $S\subseteq[1,n-1]$ be arbitrary, and let
$\beta=(n-j,j)$ with $1\le j\le\lfloor n/2\rfloor$.  Set
\[
 L=S\cap[j+1,n-j+1],\qquad R=S\cap[j-1,n-j-1].
\]
For a statement $P$ use $\mathbf 1(P)$ for its indicator.
The multiplicity in degree $d=1$ is
\begin{align*}
 b_1={}&\mathbf 1(\min S\in L)+\mathbf 1(\max S\in R)\\
      &+\mathbf 1\bigl(S=\{j-1,n-j+1\},\
                         j\ge2,\ \text{and }(j=2\text{ or }n=2j)\bigr),
\end{align*}
where the first two indicators are zero for $S=\varnothing$.
The multiplicity in degree $d=0$ is
\[
 b_0=
 \sum_{\substack{x<y\\x,y\in S}}
       K_{\beta,(x,y-x,n-y)}-|L|-|R|+b_1 ,
\]
where $K$ is the ordinary Kostka number.  All other degrees vanish.
\end{theorem}

We will need the relative positions of two lines in a multiplicity
space.  We prove the requisite calculation at general positive
parameter, to rule out exceptional specializations.

\begin{lemma}\leavevmode\label{edge3:lines}
Let $A,B,C$ be positive integers of sum $n$, and put
$H=\mathcal H_A\otimes\mathcal H_B\otimes\mathcal H_C$.
In the $H$-trivial subspace of the simple module of shape
$(n-j,j)$, consider the two subspaces given by imposing, respectively,
\begin{itemize}
\item the standard isotypic condition for $\mathcal H_{A+B}$
      on the first two blocks,
\item the standard isotypic condition for $\mathcal H_{B+C}$
      on the last two blocks.
\end{itemize}
Here standard means shape $(r-1,1)$ in rank $r$.  Each nonzero
subspace is a line.  When both are nonzero they are independent,
except when $A=C=j-1$ and either $j=2$ or $B=2$.  In these
exceptions they coincide.
\end{lemma}

\begin{proof}
Pieri gives the first line exactly when
$j+1\le A+B\le n-j+1$ and the second exactly when
$j+1\le B+C\le n-j+1$.  Indeed one first adds a horizontal
strip to a standard diagram, and the trivial subspace of the
standard on the two indicated blocks has dimension one.
Assume both inequalities.  Write $[a]=1+Q+\cdots+Q^{a-1}$ for
$a>0$ and $[0]=0$.

We use the induced module $U_{n,t}=P_t\star P_{n-t}$ with basis
$e_I$ on $t$-subsets.  For neighboring places $i,i+1$ the Hecke
generator sends the pattern $10$ to $01$, sends $01$ to
$Q$ times $10$ plus $(Q-1)$ times $01$, and acts by $Q$ on
equal bits.  This is the minimal coset representative basis.
Consequently the condition of being trivial within each block
means constant coefficients for each triple of counts.
Define
\[
 D e_I=\sum_{i\in I} Q^{|\{h<i:h\notin I\}|} e_{I\setminus\{i\}},
 \qquad
 U e_I=\sum_{i\notin I} Q^{|\{h>i:h\in I\}|} e_{I\cup\{i\}} .
\]
They intertwine the Hecke actions by the two-place rule just
given.  They are adjoint for the positive inner product with
orthogonal basis and squared norms
$Q^{|\{(h,i):h<i,\,h\notin I,\,i\in I\}|}$.  On $U_{n,t}$,
\[
                   DU-UD=([n-t]-[t])\,\mathrm{id}.
\]
Indeed the terms replacing one place by another cancel.  In the
diagonal coefficient read the bits in order, starting at height $t$,
increasing by one at a zero and decreasing by one at a one.
An up step from $h$ contributes $Q^h$ and a down step to $h$
contributes $-Q^h$, so the sum telescopes to the displayed
difference.  It follows from positivity that $U$ is injective
for $t<n/2$.  Hence $D$ is onto from $U_{n,j}$, and its kernel
is precisely the simple module of shape $(n-j,j)$ by Pieri.

Put $k=A+B$.  In $U_{k,t}$ the vector with coefficient
\[
                  g_t(p)=[p]-\frac{[A][t]}{[k]}
\]
at a subset with $p$ places in the first block spans the
two-block trivial line of the standard for $1\le t\le k-1$.
In fact $g_1$ is killed by $D$, and applying $U^{t-1}$ to it
gives $[1]\cdots[t-1]\,g_t$.  In this last computation an
initially chosen place in the final subset contributes a factor
$Q$ for each later insertion to its left, and summing over the
orders of the other insertions gives the indicated factorial.
The displayed vector is nonzero since the first-block count
has at least two possible values.  We also have
\[
                 Dg_t=Q[k-t]\,g_{t-1}\qquad(2\le t\le k-1).
\]
Indeed the coefficient at a subset of size $t-1$ with first
count $p$ is
$[A]-[p]+[k-t+1]([p]-[A][t]/[k])$.

Write $(p,v,w)$ for the three counts of a $j$-subset.  The
first line in the lemma has coefficients
\[
               c_t g_t(p),\qquad t=p+v,\quad 1\le t\le j ,
\]
and zero at $t=0$.  All these $t$ occur since $k\ge j+1$
and $C\ge j-1$.  The equation $D=0$ is
\begin{equation}\label{edge3:rec}
 Q[k-t-1]c_{t+1}
       +Q^{k-t}[C-j+t+1]c_t=0\qquad (1\le t<j).
\end{equation}
Here the second term is deletion in the last block, in which
the vector at fixed $t$ has constant coefficients.
In particular every $c_t$ is nonzero.  Likewise the second line
has coefficients
\[
              c'_s\left([v]-\frac{[B][s]}{[B+C]}\right),
                \qquad s=v+w,\quad 1\le s\le j ,
\]
and zero at $s=0$.  All the $c'_s$ are nonzero as well.
The corresponding recursion has the two coefficients
$Q^{A-j+s+1} Q[B+C-s-1]$ on $c'_{s+1}$ and
$[A-j+s+1]$ on $c'_s$, by deleting in the last two or
the first block.

If $A\ge j$, the triple $(j,0,0)$ gives a nonzero value for
the first line and zero for the second.  If $C\ge j$, use
$(0,0,j)$ in the reverse order.  Thus coincidence requires
$A=C=J=j-1$, whence $B\ge2$ and $k=B+J$.
The dimension of the entire $H$-trivial subspace is the
number of choices of $\ell$ with
\[
           \max(0,j-C)\le\ell\le\min(A,B,k-j,j)
\]
by applying Pieri first to the two left blocks and then to
the last.  This number is one for $J=1$ or $B=2$, proving
coincidence in those cases.

Suppose $J\ge2$ and $B\ge3$.  Compare the ratio of the
coefficients at $(0,2,J-1)$ and $(0,1,J)$ in that order.
For the first line \eqref{edge3:rec} gives the ratio
$-Q^{k-2}[2]/[k-2]$.  For the second line $s=j$ in both
triples, so the ratio is
$1-[k]/([B-1][J])$, using
$[B][J+1]-[B+J]=Q[B-1][J]$.
Equality would imply $[k-2]=[B-1][J]$ since
$[k-2]+Q^{k-2}[2]=[k]$.  But
\[
                   [B-1][J]-[k-2]=Q[B-2][J-1]>0.
\]
This proves independence and the lemma.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{edge3:theorem}]
The total of the block lengths minus their hook indices is
three.  Thus at most two cuts occur.  The empty face has
three rows and gives no copy of $\beta$.  At a single cut
$x$ there is a standard factor on the left and a trivial one
on the right, or the reverse.  By Pieri these give one row
of the differential for each $x\in L$ or $x\in R$ respectively.
At two cuts $x<y$ all three factors are trivial, giving the
Kostka number in the theorem.

Only the left-standard row at $y$ and the right-standard row
at $x$ can meet this two-cut term.  Every incident component
is nonzero.  Indeed the local map from two trivial factors to
the standard is surjective by Theorem~\ref{split:edge}, after
undoing the twist, and induction is exact.  By Frobenius
reciprocity the duals of the two rows are exactly the lines
of Lemma~\ref{edge3:lines} for $(A,B,C)=(x,y-x,n-y)$,
up to nonzero scalars.  Explicitly, precomposing a map from
the induced standard and trivial factors to the simple of
shape $\beta$ with the local surjection picks out the
two-block trivial line inside the standard.

In a relation among the rows each coefficient meeting a
nonexceptional pair must therefore vanish.  The only possible
exceptional pair is $(j-1,n-j+1)$ with $j=2$ or $n=2j$ and
both cuts present.  It gives a single relation between the
two coefficients with both scalars nonzero.  If any further
cut is present, it meets at least one of those rows in a
nonexceptional pair, forcing both coefficients to vanish.
Finally a left-standard row meets no pair exactly at the
smallest cut, and a right-standard row meets no pair exactly
at the largest cut.  This proves the formula for the
cokernel.  The kernel dimension follows by rank-nullity.
\end{proof}

\begin{example}[An isolated pair of extreme cuts]\label{ex:extremes}
At $n=6$, $e=3$, take $S=\{1,5\}$ and the original label
$\beta=(4,2)$. We have $L=\{5\}$, $R=\{1\}$. The two
extreme-point indicators vanish. The third indicator gives
$b_1=1$. The content $(1,4,1)$ has Kostka number one
against $(4,2)$, as is also seen from $h_4h_1^2$. Hence
$b_0=1-1-1+1=0$. This one copy in degree seven accounts
for the extra term even with no interior cut.

For comparison, at $S=[2,4]$ and $j=1$ both of the
extreme-point indicators contribute. There are three
two-cut contents, each of Kostka number two since three
letters occur and the lower box in $(5,1)$ may contain
either of the larger two. Therefore $b_0=6-3-3+2=2$ and
$b_1=2$, as in Example~\ref{ex:interior}.
\end{example}

\section{Every set of split cuts at exponent one}
\label{one:section}

Use the transposed labels and the product $\star$ of
Theorem~\ref{split:edge} and Section~\ref{mid:section}.
Our calculation works at every positive Hecke parameter $Q$ in
characteristic zero.  For the geometric application take $Q$ to be
the given field size.  We number the homological positions by the
number of cuts, with differential decreasing this number.
At exponent $e=1$ position $j$ gives cohomological degree $n-j$.

Let $n\ge2$, $S\subseteq[1,n-1]$, $s=|S|$, and write
$\mathbf t=(t_1,\ldots,t_{s+1})$ for the gaps of $S$.
Call these the elementary gaps.  Write $h_r=s_{(r)}$ and
$m_r=s_{(r-1,1)}$ for $r\ge2$, with $h_1=s_{(1)}$ and $m_1=0$.
A coarsening of $\mathbf t$ partitions the indices into consecutive
nonempty blocks $I$, of sizes in letters $r_I=\sum_{i\in I}t_i$.
For a set of indices $J$ put
\[
 \chi_J=\sum_{\mathcal C}
   (-1)^{s+1-|\mathcal C|}
   \sum_{\substack{I\in\mathcal C\\I\cap J\ne\varnothing}}
       m_{r_I}\prod_{I'\in\mathcal C\setminus\{I\}} h_{r_{I'}} ,
 \qquad \chi=\chi_{[1,s+1]} ,
\]
where $\mathcal C$ runs over all coarsenings.

Take all maximal consecutive runs $J$ of indices with $t_i\ge2$.
The following correction $D_J$ is zero unless the run is internal
and every entry on it equals $2$.  In that case write
$\mathbf t=(\alpha,2^k,\beta)$, with the indicated run of length
$k$ and both outside lists nonempty.  Put
\[
 L_k(a,b)=
 \sum_{j=k+1}^{k+\min(a,b)}s_{(a+b+2k-j,j)} .
\]
For a list $\gamma$, write $\ell(\gamma)$ for its length.
Use the lists $\gamma,\delta$ of sums in arbitrary coarsenings
of $\alpha,\beta$, respectively, and put $p=\ell(\gamma)$,
$r=\ell(\delta)$ in each summand.  Define
\begin{equation}\label{one:correction}
 D_J=\sum_{\gamma,\delta}
    (-1)^{\ell(\alpha)+\ell(\beta)-p-r}
     \left(\prod_{i<p}h_{\gamma_i}\right)
     L_k(\gamma_p,\delta_1)
     \left(\prod_{i>1}h_{\delta_i}\right).
\end{equation}

\begin{theorem}\leavevmode\label{one:main}
At $e=1$ the complete answer for arbitrary $S$ is
\[
 \begin{array}{c|c}
 \text{cohomological degree}&\text{character in transposed labels}\\ \hline
 n-s & \displaystyle T=\sum_J(\chi_J+D_J)\\[2pt]
 n-s+1 & T-\chi .
 \end{array}
\]
In particular these characters are independent of $Q$.
The correction \eqref{one:correction} itself is a character.
\end{theorem}

For instance with elementary gaps $(1,2^k,1)$ the correction is
the rectangle $s_{(k+1,k+1)}$.  An elementary gap of size at
least three anywhere on that run makes the correction vanish.

\subsection{Linear modules and two rows}

Write $P_r,E_r$ for the trivial and sign modules and $P$ for the
algebra of the $P_r$.  Put $M(r)=M_1(r)=S^{(r-1,1)}$ for $r\ge2$
and $M(0)=M(1)=0$.  Its left and right $P$-actions are those of
Section~\ref{mid:section}.  A module $Z(t)$ below may have a fixed
offset in rank, so that $Z(t)$ has rank $t+c$ and multiplication
by $P_a$ adds $a$ to $t$.  Set $Z[a](t)=Z(a+t)$ for $t\ge0$,
retaining the induced action.  This notation denotes truncation
and renumbering, with no change of homological degree.

Write $\operatorname{reg}Z\le b$ when
$\operatorname{Tor}^P_i(Z,\mathbf k)$ is supported in degrees
$t\le b+i$.  For a module vanishing below $b$, this says that
the module is linear starting in degree $b$, by the bar lower
bound.  If $\operatorname{reg}Z\le b$, then $Z[a]$ is linear
starting in zero for every $a\ge b$.  Indeed the discarded
quotient has regularity at most $a-1$, by the bar upper bound
using the linear resolution of $\mathbf k$ in
Lemma~\ref{mid:linear}.  Apply the long exact sequence of Tor.
For $0\to U\to V\to W\to0$ the same long exact sequence gives
\[
 \begin{split}
 \operatorname{reg} U&\le\max(\operatorname{reg} V,1+\operatorname{reg} W),\\
 \operatorname{reg} V&\le\max(\operatorname{reg} U,\operatorname{reg} W),\\
 \operatorname{reg} W&\le\max(\operatorname{reg} V,\operatorname{reg} U-1).
 \end{split}
\]
In particular, for a linear right module $Z$ starting at $g$
and $a\ge g$ the action $Z(a)\star P\to Z[a]$ is onto, and its
kernel is linear starting in degree one.  The same facts hold
on the left.

We recall a nonvanishing fact used in the proof.  In the Hecke
branching paths from $\lambda$ to $\nu$, a horizontal strip
has a trivial line on the added letters and a vertical strip
has a sign line.  The relevant line has nonzero coefficient
on every path.  Indeed in the seminormal basis the coefficient
interchanging consecutive entries is nonzero whenever the
interchanged tableau is standard.  We use \cite[Example~3.10 and Theorem~3.13]{HuMathas} at level one.
The separation hypothesis
holds since the contents of addable boxes are distinct and
their $Q$-integers are distinct for $Q>0$, with ordinary
integers at $Q=1$.  A standard interchange has axial distance
of absolute value at least two.  Thus the eigenvector equations
propagate a zero coefficient across every standard interchange,
and the linear extensions of the skew diagram are connected by
these interchanges.  We can also project to the line using the
reverse path pairing, since the Hecke generators are self-adjoint
for a positive invariant form and the branching paths are
orthogonal.  This form exists by the regular representation with
squared norms $Q^{\ell(w)}$ on $T_w$.  These arguments may be
made over the reals and transported by extension of scalars.
We use in particular that an allowed first step of a Pieri strip
gives a nonzero map upon projecting the remaining letters to
the appropriate trivial or sign module.

For a module $Z$, write $Z_{\ge c+1}$ for its submodule on
shapes with at least $c+1$ rows and $Z_{\le c}$ for the
quotient.  These are exact operations by semisimplicity and
the containment rule for induction.

\begin{lemma}\leavevmode\label{one:rows}
Fix $c\ge2$.  For a partition $\mu$ with exactly $c$ rows,
the right module $(S^\mu\star P)_{\le c}$ is linear starting
in degree zero.  Its Tor in degree $i$ is $S^{(\mu,1^i)}$
in internal degree $i$.  For a fixed module $W$, put
\[
    G_W^{(c)}=(W\star M_{c-1}[c])_{\ge c+1},
             \qquad G_W=G_W^{(2)}.
\]
This is linear starting in degree zero.  Its right Tor in
degree $i$ is the kernel of the surjection
\begin{equation}\label{one:Gtor}
 W\star E_{c+i}\longrightarrow
 \bigoplus_{\substack{S^\lambda\text{ in }W\\\ell(\lambda)\le c}}
         S^{(\lambda+(1^c),1^i)},
\end{equation}
with multiplicities, where $\lambda$ is padded by zeros.
The maps are the vertical-strip projections on the corresponding
summands.
\end{lemma}

\begin{proof}
For the first assertion take the free resolution with generators
$S^{(\mu,1^i)}$ in degree $i$.  The differential removes the
bottom box by the branching inclusion followed by multiplication
into $P$.  Two successive removed boxes are in the same column,
so the composite is zero.  By Pieri a shape of length $l>c$
that occurs appears in precisely the two terms $i=l-c-1,l-c$.
Indeed the rows below row $c+1$ must all be singletons and
row $c+1$ has length at most $\mu_c$.  The differential is
nonzero on this pair by the branching observation above.
This proves exactness and minimality.

For the second assertion it suffices to take $W=S^\lambda$.
The middle module $W\star M_{c-1}[c]$ is linear, with right
Tor $W\star E_{c+i}$ by the contraction resolution in
Lemma~\ref{mid:linear}.  If $\ell(\lambda)>c$ there is
nothing more to prove.  Otherwise its quotient on at most
$c$ rows is $(S^\mu\star P)_{\le c}$ for $\mu=\lambda+(1^c)$.
In fact it is generated by $S^\mu$, and equality of characters
follows on evaluating in $c$ variables, since
$M_{c-1}(c+t)$ has character $(x_1\cdots x_c)h_t$ there.

In the Koszul calculation of right Tor at the minimum internal
degree $i$ there are no boundaries.  On the source the cycles
are $W\star E_{c+i}$ inside $W\star E_c\star E_i$, by the
sign inclusion.  On the quotient the cycles are exactly
$S^{(\mu,1^i)}$ inside $S^\mu\star E_i$ by the first assertion.
The composite projects nontrivially on that shape, since the
vertical $(c+i)$-strip from $\lambda$ to $(\mu,1^i)$ admits
a path through $\mu$.  Indeed the sign line has nonzero
coefficient on such a path and its projection through $\mu$
still has sign on the last $i$ letters.  This proves
surjectivity for every $i$.  The long exact sequence of Tor
proves linearity of the kernel and \eqref{one:Gtor}.
\end{proof}

\subsection{Complexes with a prescribed range for the marked block}

A marked block of length $r$ carries $M(r)$, and every other
block of length $d$ carries $P_d$.  For a list of elementary gaps
and a consecutive set of eligible indices, retain the terms in
which the unique marked block meets that set.  This gives a
subcomplex, since merging preserves the condition.  In any
list let top position mean the number of available cuts.

We first record a consequence of linearity for arbitrary positive
gaps.  Suppose a terminal module $Z$ is linear on the left
starting in degree $g$, and prescribe a terminal gap $a\ge g$.
Use the complex in which the last block carries $Z$ at its
actual size and all preceding blocks carry $P$.  Its homology
is concentrated in top position.  To see this, with one
preceding gap $d$ the map $P_d\star Z(a)\to Z(a+d)$ is
surjective, and its kernel as a function of $d$ is linear
starting in degree one.  For several preceding gaps, first
take the differential at the last cut, with all earlier cuts
fixed.  This gives precisely the same kernel, where $d$ is
the size of the block immediately before that cut.  The other
maps on these kernels are the left actions by associativity.
Iteration proves the assertion.  Signs from the order of the
cuts are the usual total complex signs.  The right version
holds as well.  For $Z=P$ write $R_\alpha$ for the resulting
top homology on the list $\alpha$.  Its character is the
alternating sum of the products of complete symmetric functions
over the coarsenings of $\alpha$, with the finest term positive.

The full one-mark complex has homology only in the top two
positions.  Filter by the last elementary gap $j$ in the marked
block, which can only move to the right.  For fixed $j$ the
suffix is unmarked.  The prefix ends in $M$ with terminal
gap $t_j$.  If $t_j\ge2$, both complexes are concentrated at
the top by the preceding argument and Lemma~\ref{mid:linear}.
If $t_j=1$, the cut immediately before it must be absent,
and we apply the same argument with terminal gap $t_{j-1}+1$.
For $j=1$ in this last case there is no term.  This gives
the claimed range, with a loss of just one cut in the second
case.

For the computation with restricted marks, start with one
ineligible gap $a\ge1$, then $i$ eligible gaps
$d_1,\ldots,d_i\ge2$ and a final eligible gap $t\ge2$.
We also allow $a=0$, meaning that the first gap is omitted.
The same filtration by the last gap of the marked block has
only top homology, since this last gap is eligible and has
size at least two.  Let
\[
   B_i(t)=\text{top homology on } (a,d_1,\ldots,d_i,t),
   \qquad W_i=R_{(a,d_1,\ldots,d_i)} ,
\]
with the empty ribbon equal to the unit.  Extending the last
block on the right gives $B_i[2]$ a right $P$-module structure.

For $a>0$ there is an exact sequence
\begin{equation}\label{one:start}
 0\longrightarrow B_0(t)\longrightarrow
  P_a\star M(t)\longrightarrow M(a+t)\longrightarrow0 .
\end{equation}
For $a=0$ we have $B_0(t)=M(t)$.  If $i\ge1$, separating the
terms according to the presence of the cut before $t$ gives
\begin{equation}\label{one:step}
 0\longrightarrow B_i(t)\longrightarrow
 B_{i-1}(d_i)\star P_t\ \oplus\ W_i\star M(t)
 \longrightarrow B_{i-1}(d_i+t)\longrightarrow0 .
\end{equation}
Indeed, when the cut is present the mark can be earlier or in
the final block.  When it is absent the last two gaps are merged.
The three complexes have homology only at their respective top
positions.  The connecting map is the action on the first
summand, up to the incidence sign.  This construction is
compatible with extending $t$ on the right.

Instead make the last gap $b\ge1$ ineligible, keeping $i\ge1$.
The same separation omits the second summand of
\eqref{one:step}.  Only the top two positions can have homology,
and the lower one is
\begin{equation}\label{one:coker}
 \mathcal E_i(a,b)=
 \operatorname{coker}\bigl(
 B_{i-1}(d_i)\star P_b\longrightarrow B_{i-1}(d_i+b)\bigr).
\end{equation}
In particular this calculation includes $b=1$.

\begin{proposition}\leavevmode\label{one:central}
The module \eqref{one:coker} vanishes if $a=0$ or if any of
$d_1,\ldots,d_i$ exceeds two.  Otherwise its character is
$L_i(a,b)$.  For fixed $a\ge1$ in this second case it is, as a
right module in $b\ge1$, the two-row quotient
\[
 \bigl(S^{(a+i,i+1)}\star P_{b-1}\bigr)_{\le2}.
\]
\end{proposition}

\begin{proof}
First suppose $a\ge1$ and that all the $d_j$ considered so far
are two.  Write
\[
  H_j=(B_j[2])_{\ge3},\qquad U_j=(B_j[2])_{\le2}.
\]
We will prove by induction, including $j=0$, that $H_j$ is
generated in degree zero with regularity at most one, while
$U_j$ is linear starting in degree one with
\begin{equation}\label{one:small}
    \operatorname{ch} U_j(t)=L_{j+1}(a,t)
       \quad(t\ge1),\qquad U_j(0)=0 .
\end{equation}
In particular $B_j[2]$ has regularity at most one.

At $j=0$, \eqref{one:start} gives $H_0=G_{P_a}$.
It also bounds the regularity of $B_0[2]$ by one, since
$M[2]$ and $M[a+2]$ are linear starting in degree zero.
Lemma~\ref{one:rows} and the quotient bound give the same
regularity bound for $U_0$.

For the induction step suppose the assertion proved through
$j-1$.  Put $V=B_{j-1}(2)=H_{j-1}(0)$.  The map
$V\star P\to H_{j-1}$ is surjective.  Its kernel $K$ has
regularity at most two.  In \eqref{one:step} with $d_j=2$
the first summand therefore covers the entire part on shapes
of length at least three in the target, and has no other
shapes.  Projection to the second summand gives
\[
 \begin{split}
 0&\longrightarrow K[2]\longrightarrow H_j
        \longrightarrow G_{W_j}\longrightarrow0,\\
 0&\longrightarrow U_j\longrightarrow
      (W_j\star M[2])_{\le2}
          \longrightarrow U_{j-1}[2]\longrightarrow0 .
 \end{split}
\]
The first line proves the assertion for $H_j$, since $K[2]$
is linear starting in degree zero.  In the second line the
middle term has regularity at most zero by Lemma~\ref{one:rows}
and the quotient bound.  The last term is linear starting in
degree zero.  Hence $\operatorname{reg}U_j\le1$.

It remains to check \eqref{one:small} at the initial and
inductive steps.  Evaluate characters in two variables $x,y$,
which retains exactly the terms of length at most two.
Write $D=xy$ and $h_{-1}=0$.  Then
$\operatorname{ch} M(t+2)=D h_t$, and
\[
  L_i(a,b)(x,y)=D^{i+1} h_{a-1}h_{b-1}
\]
by Pieri, with value zero at $b=0$.  For $j=0$ use
\eqref{one:start} and
$h_a h_t-h_{a+t}=D h_{a-1}h_{t-1}$.
For $j\ge1$ we have
\[
       \operatorname{ch} W_j(x,y)=D^j h_{a-1}h_1 .
\]
More generally the ribbon on $(a,2^{j-1},c)$ has
two-variable character $D^j h_{a-1}h_{c-1}$ for $c\ge1$.
The case $j=1$ follows from the preceding product identity.
Separating the last cut gives the induction by
$h_1h_c-h_{c+1}=D h_{c-1}$.  The second exact line above now
gives \eqref{one:small} by this same identity, including at
$t=0$.  The regularity bound proves linearity and completes
the induction.

In \eqref{one:coker} the image is now exactly $H_{i-1}(b)$.
Thus the cokernel is $U_{i-1}(b)$.  Its degree-one generators
have label $(a+i,i+1)$, and their free module maps onto it.
By Pieri the whole two-row quotient of that free module has
precisely the character \eqref{one:small}, proving the module
assertion.

Finally, if $d_j\ge3$ then $B_{j-1}[d_j]$ is linear starting
in degree zero by truncation.  The same conclusion holds
for any $d_j\ge2$ as soon as $B_{j-1}[2]$ is linear starting
in degree zero.  In either case the restriction to the first
summand in \eqref{one:step} is onto the target for all $t\ge0$.
The kernel of this restriction as a module in $t$ is linear
starting in degree one.  Consequently $B_j[2]$ is
an extension of $W_j\star M[2]$ by the truncation of that
kernel at two, both linear starting in degree zero.  This
propagates the stronger bound and gives zero in
\eqref{one:coker} from that step onwards.  For $a=0$ the
stronger bound starts at $B_0[2]=M[2]$.
\end{proof}

\subsection{The two outside lists}

We explain why the two sides can be extended independently in
the alternating sum.  This requires control of the maps on
right Tor, in addition to the characters of
Proposition~\ref{one:central}.

\begin{lemma}\leavevmode\label{one:tails}
For a fixed string of $k\ge1$ twos, the nonzero family
$\mathcal E_k(a,b)$ with $a,b\ge1$ is a $P$-bimodule under
extension of the two outside gaps.  It is linear in $a$
starting at one for fixed $b$, and the same holds in $b$ for
fixed $a$.  Its right Tor in degree $j$ is supported at
$b=1+j$ and is itself a linear left module in $a$ starting
at one.
\end{lemma}

\begin{proof}
The actions commute by associativity on the marked complex,
even on a term in which the first and last blocks coincide.
Proposition~\ref{one:central} proves right linearity.  The
left assertion also follows by reversing the intervals.  For
clarity, reversal of the simple generators sends $T_i$ to
$T_{n-i}$ and preserves the labels.  On any marked interval
use $g_i\mapsto Q^{-i}g_{n-i}$ with absolute positions.
The reflection matrices of Theorem~\ref{split:edge} give an
intertwiner.  It commutes with merging and with extending on
the right, and extending on the left by $d$ changes it by
the common scalar $Q^{-d}$.  Reversing the incidence order
uses the sign of reversal of the ordered cuts.  These
nonzero scalars preserve generation and can be absorbed by
rescaling successive degrees.

Put $\mu=(a+k,k+1)$.  By Lemma~\ref{one:rows} the stated
right Tor has value $S^{(\mu,1^j)}$.  The left action
\[
   P_1\star S^{(a+k,k+1,1^j)}
       \longrightarrow S^{(a+1+k,k+1,1^j)}
\]
is nonzero.  To check this, compute right Tor by the
resolution of $\mathbf k$ with sign generators.  At the
minimal possible $b=j+1$ there are no boundaries in degree
$j$, and the cycles are the displayed summand of
$S^\mu\star E_j$.  The action on the first factor
$P_1\star S^\mu\to S^{(a+k+1,k+1)}$ is a nonzero branching
projection by the left generation just proved.

We give the path check for the resulting projection on cycles.
Commute the new singleton past $S^\mu$ by the block braid.
This only changes the branching projection by a nonzero
scalar.  By naturality and the successive-interchange identity
of \eqref{mid:braid}, the original inclusion of
$P_1\star S^{(\mu,1^j)}$ now uses the inverse block braid
moving the singleton from after $E_j$ to before it, starting
with $S^{(\mu,1^j)}\star P_1$.  In the desired final shape
there is one new box at the end of the first row and $j$
new boxes down the first column below $\mu$.  The initial
path puts the first-row box last, the projected path puts it
first.  In the braid of length $j$ only the term interchanging
at every step can do this.  Every interchange is standard, so
the coefficient is nonzero by the seminormal rule, also for
inverse generators by the quadratic relation.  This proves
the assertion for every $j$, including $j=0$.

Finally a left module with successive shapes
$(\lambda_1+t,\lambda_2,\ldots)$ for $t\ge0$, and nonzero
single-letter actions, is linear starting in degree zero.
Indeed in total added degree $N$ its Koszul terms are
\[
    E_l\star S^{(\lambda_1+N-l,\lambda_2,\ldots)},
          \qquad 0\le l\le N .
\]
If a final shape has $d$ added boxes below the first row,
it occurs only at $l=d$ and possibly $l=d+1$.  For $d<N$
both occur whenever either does.  The differential between
them is nonzero by the vertical-strip path observation, now
taking the first-row box first.  Equivalently one may reverse
the order of the factors by the diagram automorphism of the
Hecke algebras.  All homology is therefore at $l=N$.  Apply
this argument with $t=a-1$ to the right Tor modules above.
\end{proof}

\subsection{The upper group under extension at either end}

When a new gap is added on the left, the connecting maps on
\emph{both} old homology groups must be onto in order to
compute the new lower group by a kernel.  We give the
surjectivity argument here.

Consider $P$-bimodules $Y(a,b)$ for $a\ge1,\ b\ge v$, where
$v=0$ or $1$.  Use the condition
\begin{equation}\label{one:mixed}
 \begin{gathered}
 Y(a,-)\text{ is linear starting at }v,\\
 T_j(a)=\operatorname{Tor}^P_j(Y(a,-),\mathbf k)
       \text{ is linear in }a\text{ starting at one, for every }j .
 \end{gathered}
\end{equation}
In the second line the internal $b$-degree is $v+j$.
The condition implies left linearity starting at one for
each fixed $b$.  Indeed the right Koszul strand of total
degree $v+m$ is exact in
\[
 0\longrightarrow T_m(a)\longrightarrow Y(a,v)\star E_m
 \longrightarrow Y(a,v+1)\star E_{m-1}\longrightarrow
 \cdots\longrightarrow Y(a,v+m)\longrightarrow0
\]
for $m>0$.  Induction on $m$, starting with
$Y(a,v)=T_0(a)$, and the quotient bound prove the assertion.

Condition \eqref{one:mixed} is preserved under extensions with
the same starting degrees.  Indeed the long exact right Tor
sequence breaks into short exact sequences by the internal
degrees.  It is also preserved by increasing the right
truncation and renumbering.  For an increase by one, the
strand just displayed gives
\[
 0\longrightarrow T_{j+1}(a)\longrightarrow
  Y(a,v)\star E_{j+1}\longrightarrow
  \operatorname{Tor}^P_j\bigl(Y(a,-)[v+1],\mathbf k\bigr)
  \longrightarrow0,
\]
so the quotient bound again applies.  Finally the first
right syzygy
\[
       \ker\bigl(Y(a,v)\star P_b\longrightarrow Y(a,v+b)\bigr)
\]
satisfies \eqref{one:mixed} with starting degree one in $b$,
by the Tor sequence of a minimal free cover.

We will use a description of a left module $F$ generated in
degree one by $S^\mu$.  Suppose its values are exactly the
quotient of $P_{a-1}\star S^\mu$ retaining horizontal strips
entirely in the first two rows, where $\mu$ has at least two
rows.  Then $F$ is linear, and its left Tor in degree $i$
is the sum of the labels obtained from $\mu$ by a vertical
$i$-strip entirely below row two.  Here is a direct verification.
Reverse the factors to use the right Pieri paths.  In the
Koszul strand of total added degree $N$, fix the final shape
$\nu$.  The intermediate shape $\rho$ has lower rows equal
to those of $\mu$ and
\[
 \rho_1=\nu_1-\epsilon_1\ge\mu_1,\qquad
 \mu_2\le\rho_2=\nu_2-\epsilon_2\le\mu_1,\qquad
 \epsilon_1,\epsilon_2\in\{0,1\}.
\]
The added lower boxes must form a vertical strip.  The two
choices of $\epsilon_j$ are independent subject to the
displayed bounds.  Every allowed edge of this square of
choices has nonzero differential.  In fact splitting off the
chosen box from the vertical strip gives a nonzero coefficient
by the path observation, as does multiplication onto the
enlarged horizontal strip.  Both projections pass through
the single intermediate label in question.  If $\nu_1>\mu_1$
both choices of $\epsilon_1$ are available, and if
$\nu_1=\mu_1$ but $\nu_2>\mu_2$ both choices of $\epsilon_2$
are available.  Taking that differential first gives zero
homology.  Otherwise only lower boxes have been added and
the unique term is in degree $N$.  This proves the description.

\begin{lemma}\leavevmode\label{one:ribbon}
For fixed $m\ge1$, put $W(a)=R_{(a,2^m)}$.  Then
$G_{W(a)}$ satisfies \eqref{one:mixed} with $v=0$.
The same holds for $G_{P_a}^{(c)}$ for arbitrary $c\ge2$.
\end{lemma}

\begin{proof}
For $P_a$ the kernel in \eqref{one:Gtor} is
$S^{(a,1^{c+j})}$ in right Tor degree $j$.  Left extension by
a singleton is nonzero on the first-row increment.  Indeed
in the reversed order the final shape comes from $E_{c+j}$
by a horizontal strip of size $a+1$ with a path through
$(a,1^{c+j})$.  The path observation proves the assertion.
Thus the first-row argument in Lemma~\ref{one:tails} applies.

Now take $W(a)=R_{(a,2^m)}$.  This is linear in $a$ starting
at one.  More generally the same holds for $R_{(a,\delta)}$
with any fixed list $\delta$ of positive gaps.  For the empty
list this is $P_+$.  Separating the first cut for a list
starting with $d$ gives the first left syzygy of the shorter
module truncated at $d$, which proves the claim by induction.

For fixed $j$ the right Tor of $G_{W(a)}$ is the kernel in
\eqref{one:Gtor} with $c=2$ and $i=j$.  Denote its target by
$F(a)$.  This is a left module since the right Tor sequence
is functorial in the commuting left action.  It is generated
at $a=1$ since $W$ is.  The two-variable calculation in the
proof of Proposition~\ref{one:central} shows that $F(a)$
has exactly the horizontal additions to the first two rows
of $\mu=(m+2,m+1,1^j)$ from the free module on $F(1)=S^\mu$.
It is therefore linear with left Tor as just described.
To prove left linearity of the kernel in \eqref{one:Gtor}
it remains to show surjectivity on every left Tor.

Put $\lambda=(m+1,m)$.  On generators the map to $F(1)$
factors through the single copy of $S^\lambda$ in $W(1)$,
followed by the vertical projection
$S^\lambda\star E_{j+2}\to S^\mu$.  We check the two
projections on left Koszul cycles separately.

First, in left Tor degree $i$ the cycles of $W$ project
onto $S^{(\lambda,1^i)}$ in $E_i\star S^\lambda$.
To see this, realize the ribbon as a submodule of its
product of rows, cut out by the kernels of consecutive
mergers.  The cycles in $E_i\star W(1)$ are
$R_{(1^{i+1},2^m)}$.  Indeed the initial $i$ singleton
positions are alternating and the last Koszul map imposes
the remaining merger with the next singleton.  For $i=0$
this just means $W(1)$.  Consider the map
\[
 E_{i+2}\star E_2^{\star(m-1)}\star P_1
   \longrightarrow
 P_1^{\star(i+1)}\star P_2^{\star m}
\]
given by expanding the sign blocks and projecting the last
$m$ pairs to rows.  Its image is in the ribbon, since every
merger of two adjacent target blocks symmetrizes a pair
from a common sign block.

For precision we check that projection of this image onto
the suffix label $\lambda$ is nonzero.  Realize the induced
modules by the left ideals on their parabolic idempotents.
The map is right multiplication by the target row idempotent
after the source sign idempotent, up to nonzero normalization.
Test their product in the right permutation module on words
with letters $1,2$ and one occurrence of each letter
$3,\ldots,i+2$.  Use as input the word
\[
          1\,2\,3\cdots(i+2)\ (1\,2)^{m-1}\ 1 .
\]
In the sign projection every reordering of the distinct
letters in each sign block has nonzero coefficient, by the
two-letter rule for the induced trivial word module.
Keep the prefix $3,\ldots,i+2$.  The remaining letters have
sign on $m$ successive pairs, followed by a singleton.
Only the label $\lambda$ is possible there.  Indeed the
two-letter space has at most two rows by Pieri and
$E_2^{\star m}\star P_1$ has just that constituent on two
rows.  The row projection on the shifted pairs preserves
this label and is nonzero.  To see the latter, require the
last letter to be $1$, opposite letters in each sign pair,
and equal letters in each row pair.  Working backwards gives
a unique word.  Its coefficient is nonzero and cannot be
changed by the row projections, since a pair of equal
letters is already trivial and no unlike pair can contribute
to it.  This proves the asserted nonzero projection.  The
input has at least $i+2$ rows and $E_i\star S^\lambda$
has at most $i+2$.  The only possible common constituent
is $S^{(\lambda,1^i)}$, as required.

The second projection must hit every summand
\[
          \nu=(m+2,m+1,2^d,1^{i+j-2d}),
                 \qquad 0\le d\le\min(i,j),
\]
of the left Tor of $F$.  For each such shape we check nonvanishing of
the composite
\[
 S^{(\lambda,1^i)}\star E_{j+2}
  \longrightarrow E_i\star S^\lambda\star E_{j+2}
  \longrightarrow E_i\star S^\mu .
\]
The two arrows are the indicated Pieri inclusion and projection.
First braid $E_i$ past $S^\lambda$, then past $E_{j+2}$.
By naturality the required projection in the new order is
onto the path through $\mu$ on the first two factors.
Immediately before the second braid the first $i$ additions
to $\lambda$ are the bottom column of height $i$.  The next
$j+2$ additions form a vertical strip.  There is a nonzero
coefficient on paths adding the boxes of rows one and two
first in that strip, in this order, by the sign-line
observation.

Choose the braid moving each successive letter of the
right block left across $i$ places.  Here the positive
interchange $T_\tau$ acts on right multiplicity paths by
right multiplication, in word order. For column vectors
one uses its adjoint $T_{\tau^{-1}}$. To put the two upper
boxes first after the braid, in the specified order, the
first two moving letters must be precisely those boxes and
each must take every interchange.  No later move changes
these positions.  All the interchanges are standard, since
the upper boxes are in columns at least two and the lower
ones are in column one.  Their coefficients are nonzero.
Distinct lower paths give distinct paths after these two
moves.  The rest of the braid acts invertibly on the remaining
positions.  Hence the component with those first two boxes
is nonzero.  The resulting vector has sign on the first
$j+2$ additions to $\lambda$.  On paths with the two upper
boxes first, the next $j$ boxes must thus be a vertical
strip below them, hence a first column of height $j$.
This component passes through $\mu$.  The composite is
nonzero as claimed.

All these calculations are at the first internal degree
of the Koszul cycles, where there are no boundaries.
They prove surjectivity on left Tor and complete the proof.
\end{proof}

\begin{proposition}\leavevmode\label{one:both}
On the list $(a,d_1,\ldots,d_k,b)$ with $a,b\ge1$ and
$d_i\ge2$, let the eligible indices be the $k\ge1$ inner gaps.
Both the top and the next homology families satisfy
\eqref{one:mixed} with $v=1$.
\end{proposition}

\begin{proof}
The lower family has the stated property by
Proposition~\ref{one:central} and Lemma~\ref{one:tails}.
For the top family, first assume all inner gaps are two.
Regard the modules $H_j,U_j$ in the proof of
Proposition~\ref{one:central} as families in $a$ and their
displayed right degree.  Then $H_0=G_{P_a}$ satisfies
\eqref{one:mixed} at $v=0$.  The exact sequence for $H_j$
there proves the same by induction.  Indeed $G_{W_j}$ has
this property by Lemma~\ref{one:ribbon} and $K[2]$ is the
truncation of the first right syzygy of $H_{j-1}$.
The top group in \eqref{one:coker} is the kernel of the
map defining that cokernel.  Its image is $H_{k-1}(b)$,
so the top family is the first right syzygy of $H_{k-1}$,
as desired.

If $d_j$ is the first gap exceeding two, the family
$B_{j-1}[d_j]$ satisfies \eqref{one:mixed} at $v=0$.
Indeed it is an extension of the corresponding truncations
of $U_{j-1}$ and $H_{j-1}$, and $U_{j-1}$ is the lower
family for $j$ twos by \eqref{one:coker}.  The final step
of the proof of Proposition~\ref{one:central} now propagates
\eqref{one:mixed} for $B_j[2]$ and all subsequent $B_l[2]$.
At each step one takes the truncated first right syzygy
and an extension by $W_l\star M[2]$.  The latter satisfies
the condition since $W_l$ is left linear in $a$ starting
at one, as checked in Lemma~\ref{one:ribbon}.  For the
last gap the kernel in \eqref{one:coker} is again a first
right syzygy, proving the proposition.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{one:main}]
First take the subcomplex in which the marked block must meet
one prescribed run $J$.  If $J$ touches the right endpoint,
filter by the last elementary gap of the marked block.
Every such gap is eligible and has size at least two, so
only top homology occurs.  Reversal gives the left endpoint
case.

For an internal run start with just one outside gap on each
side, of sizes $a,b\ge1$.  The homology is in the top two
positions by \eqref{one:coker}, and both families satisfy
\eqref{one:mixed} by Proposition~\ref{one:both}.

Fix $a$ and add a new leftmost ineligible gap of length
$d\ge1$.  Denote the old top and lower families by $T,Z$
and the new ones by $T',Z'$.  Separating the first cut gives
\begin{equation}\label{one:outside}
 \begin{split}
 T'(d,b)&=\ker\bigl(P_d\star T(a,b)\longrightarrow T(a+d,b)\bigr),\\
 Z'(d,b)&=\ker\bigl(P_d\star Z(a,b)\longrightarrow Z(a+d,b)\bigr)
 \end{split}
\end{equation}
and no further homology.  Indeed the subcomplex without the cut
has its top one position lower than the new top.  The quotient
with the cut has the factor $P_d$ and the old complex shifted
by one.  The connecting maps on both the old top and the old
lower group are the displayed multiplications.  Both are onto
by left linearity.  In particular the cokernel of the top
multiplication contributes nothing to $Z'$.

The same properties hold for both kernels in
\eqref{one:outside}.  Indeed, if $T_j(a)$ denotes right Tor
of either old family in degree $j$, the map
$P_d\star T_j(a)\to T_j(a+d)$ is onto for every $j$.
The long exact sequence of right Tor therefore identifies
right Tor of the new family with the corresponding kernel
\[
    \ker\bigl(P_d\star T_j(a)\longrightarrow T_j(a+d)\bigr).
\]
This is supported at $b=1+j$ and is linear in $d$ starting
at one.  The induction can therefore be repeated for any
left list.  After this, right linearity of both families
permits the successive additions on the right by the same
kernel argument.  Taking characters in the lower short
exact sequences gives precisely \eqref{one:correction}, since
at every step the new outside gap is either separated or
merged with its neighbor.  For a zero lower family this
argument gives zero throughout.  Thus each run subcomplex
has only the top two positions and its lower character is
$D_J$.

In the full complex every summand at the top has its mark
in exactly one run, since $M(1)=0$.  The images of distinct
runs in the next position have disjoint sets of summands.
Indeed if two different elementary gaps can give the same
marked block after one merge, they are consecutive and hence
belong to the same run.  The top kernel is consequently the
direct sum of the top kernels of the run subcomplexes.  Each
has character $\chi_J+D_J$ by its alternating sum.  The
full complex has homology only in the top two positions as
proved above, so its other character is $T-\chi$.  This
proves the theorem.
\end{proof}

\begin{example}[A run with two singleton gaps on the left]
\label{ex:onemark}
Take $\mathbf t=(1,1,2,1)$, so $n=5$ and $S=\{1,2,4\}$.
There is just one run $J=\{3\}$. The left list has two
coarsenings, while the right one has only one. Hence
\[
 D_J=h_1s_{(2,2)}-s_{(3,2)}=s_{(2,2,1)} .
\]
For the marked block to meet $J$, it must contain the
original gap of size two. Grouping coarsenings by the size
of this block gives
\[
 \chi_J=h_1^3m_2-h_2h_1m_2-2h_1^2m_3
          +h_2m_3+2h_1m_4-m_5 .
\]
Thus $\chi_J=s_{(1^5)}-s_{(2,2,1)}$ by Pieri. The top
term has character $s_{(1^5)}$ in degree two. Including
all possible marked blocks in $\chi$ gives the lower term
in degree three,
\[
 T-\chi=s_{(3,2)}+s_{(3,1,1)}+
             2s_{(2,2,1)}+s_{(2,1,1,1)} .
\]
The correction has restored the coefficient that would
be negative in the isolated sum $\chi_J$.
\end{example}

\section{One prescribed block with an arbitrary number of marks}
\label{one:anchor-section}

For $h\ge1$ fix one elementary gap of size $r\ge h+1$ and
two lists of positive elementary gaps $\alpha,\beta$ on either
side.  On a coarsening of $(\alpha,r,\beta)$, put all $h$
marks on the block containing the prescribed gap.  Thus a block
of size $v$ carries $M_h(v)$ if it contains the prescribed gap,
and $P_v$ otherwise.  Use the signed maps removing cuts from
Theorem~\ref{split:edge}.  Call this the prescribed-block
complex.  The restriction on the marks is preserved by every
map.

\begin{theorem}\leavevmode\label{one:anchor}
Put $s=\ell(\alpha)+\ell(\beta)$.  The prescribed-block complex
has homology only at $s$ and $s-1$.  If $r\ge h+2$ or either
outside list is empty, only position $s$ can occur.  In the
remaining case the character at $s-1$ is given by
\eqref{one:correction} with the same two outside lists and with
$L_k(a,b)$ replaced by
\begin{equation}\label{one:anchor-sum}
        \sum_{j=1}^{\min(a,b)}
           s_{(a+b-j+1,j+1,1^{h-1})}.
\end{equation}
The top character is the alternating sum with the finest term
positive, plus the character at $s-1$.  In particular all
multiplicities are independent of the positive Hecke parameter.
\end{theorem}

\begin{proof}
Set $c=h+1$.  We use truncation, regularity and the branching
observation of Section~\ref{one:section}.  With just one gap
$a\ge1$ on the left, define the right module
\[
   B_a(t)=\ker\bigl(P_a\star M_h(c+t)
                 \longrightarrow M_h(a+c+t)\bigr),
       \qquad t\ge0 .
\]
The map is onto by the left generation of $M_h$ in degree $c$.
Both modules in the map are linear starting at zero on the
right by Lemma~\ref{mid:linear}, so
$\operatorname{reg}B_a\le1$.  In particular $B_a[d]$ is
linear starting at zero for $d\ge1$.  The action
$B_a(d)\star P\to B_a[d]$ then has kernel linear starting at
one.  With an additional outside gap $b\ge1$ on the right,
separation at the last cut, as in \eqref{one:coker}, gives
homology in the top two positions.  Its lower group is
\begin{equation}\label{one:anchor-coker}
   Z(a,b)=\operatorname{coker}
    \bigl(B_a(r-c)\star P_b\longrightarrow B_a(r-c+b)\bigr).
\end{equation}
This vanishes if $r>c$.  When either side is empty, the
one-sided argument in Section~\ref{one:section} already gives
the result for any remaining list.

Suppose $r=c$.  By Lemma~\ref{one:rows} the submodule
$H_a=(B_a)_{\ge c+1}=G_{P_a}^{(c)}$ is linear
starting at zero.  This equality holds since the target of
the map defining $B_a$ has exactly $c$ rows.

For the quotient $U_a=(B_a)_{\le c}$ compute characters
in $c$ variables, and put $D=x_1\cdots x_c$.  Since
$\operatorname{ch} M_h(c+t)=D h_t$ in these variables,
\[
       \operatorname{ch} U_a(t)=D(h_a h_t-h_{a+t}).
\]
In particular $U_a(0)=0$.  The regularity bounds for $B_a$
and $H_a$ show that $U_a$ is linear starting at one.  Thus
the image in \eqref{one:anchor-coker} is exactly $H_a(b)$
and $Z(a,b)=U_a(b)$.  Pieri gives \eqref{one:anchor-sum}.
Equivalently, as a right module this is the quotient of
$S^\mu\star P_{b-1}$, with $\mu=(a+1,2,1^{c-2})$, in which
only horizontal additions to the first two rows are retained.
Indeed the free module on $U_a(1)$ maps onto $U_a$ and the
specified terms are precisely those in its character, each
with multiplicity one.

We verify the maps needed for arbitrary exterior lists.
The actions increasing $a$ and $b$ commute on the complex,
and reversal interchanges their roles up to nonzero scalars.
For reversal one uses the exterior power of the map in
Lemma~\ref{one:tails}.  In particular $Z$ is linear on both
sides starting at one for a fixed value of the other variable.
For fixed $a$, right Tor in degree $j$ is supported at
$b=1+j$.  There it is
\begin{equation}\label{one:anchor-tor}
    \bigoplus_{\nu} S^\nu ,
    \qquad
    \nu/\mu\ \text{a vertical $j$-strip entirely below row two}.
\end{equation}
Indeed the initial term of the Koszul calculation in that
degree is $S^\mu\star E_j$, with no incoming map.  The
differential splits off one box of the vertical strip and
projects the first addition to the allowed rows of $Z(a,2)$.
If the strip meets the first two rows, at least one of its
boxes there can be added first.  That component is nonzero by
the branching observation.  If the strip avoids those rows,
the projection is zero.  This proves \eqref{one:anchor-tor}.

The left action of $P_1$ on the Tor modules in
\eqref{one:anchor-tor} increases the first row by one and
is nonzero for every fixed pattern of added lower boxes.
Indeed the action on $Z(a,1)$ is the nonzero first-row
projection by reversal.  To check the induced action, move
the new singleton across $S^\mu$ as in
Lemma~\ref{one:tails}.  The path appending the new first-row
box after the lower strip is changed by the inverse block
braid moving this box to the front.  Each lower-strip path
has nonzero coefficient on the sign line.  For each such path
the only term putting the first-row box first interchanges
it at all $j$ steps.  These are standard interchanges since
the new box is in column at least three and every lower
addition is in column one or two.  Different lower paths yield
different output paths, so their contributions cannot cancel.
This proves nonvanishing.  The resulting left module for each
fixed lower pattern is consequently linear in $a$ starting
at one by the first-row calculation at the end of
Lemma~\ref{one:tails}.

We still need to control the top family.  For $r=c$ the
image in \eqref{one:anchor-coker} is $H_a(b)$.  By
Lemma~\ref{one:ribbon} the family $H_a(b)$ satisfies
\eqref{one:mixed} with $v=0$.  Consequently the top kernel
in \eqref{one:anchor-coker} satisfies \eqref{one:mixed}
with $v=1$ as its first right syzygy.

Suppose instead $r>c$.  The top kernel is now the first
right syzygy of $Y(a,b)=B_a(r-c+b)$, which is right linear
starting at zero by truncation.  For $w\ge r$ put
\[
        K_j(w)=\operatorname{Tor}^P_j(M_h[w],\mathbf k).
\]
This is the sum of the shapes given by adding a vertical
$j$-strip below the first row of $(w-h,1^h)$.  Indeed the
minimum-degree Koszul calculation for \eqref{one:anchor-tor}
applies, with only first-row additions retained in the
module.  The possible lower patterns are independent of $w$
since $w-h\ge2$.  On each such pattern the left action
increasing $w$ by one is nonzero by the same braid argument.
The new box on the first row lies in column at least three,
while all the lower additions are in columns one and two.
It follows that $K_j(r+a)$ in $a\ge0$ is linear starting
at zero by Lemma~\ref{one:tails} and its first-row argument.

The three modules in the exact sequence defining $Y$
are right linear starting at zero, so in every degree $j$
right Tor of $Y(a,-)$ is the kernel of the surjection
\[
             P_a\star K_j(r)\longrightarrow K_j(r+a).
\]
It is linear on the left in $a$ starting at one by the
preceding calculation.  Hence $Y$ satisfies \eqref{one:mixed}
at $v=0$, and the top kernel satisfies it at $v=1$.

In both cases \eqref{one:outside} applies to the top and
lower families together.  In particular the old top
multiplication is onto at each step.  No further homology
positions occur, and expanding the successive lower kernels
gives the stated formula.
\end{proof}

\section{A bound from neighboring elementary gaps}
\label{pair:section}

Write $\mathbf t=(t_1,\ldots,t_l)$ for the elementary gaps of
the allowed cut set, and put $c_i=t_i-1$.  We use the transposed
labels as in Theorem~\ref{split:edge}.  Thus $c_i$ is the
largest number of marks possible on the $i$th elementary gap
when all cuts are present.

\begin{theorem}\leavevmode\label{pair:main}
Suppose $t_i\ge2$ for all $i$ and
\[
                     e\le c_i+c_{i+1}\quad(1\le i<l).
\]
At exponent $0\le e<n$ only cohomological degree $n+e-l$
can occur.  The full character there is
\[
  \sum_{\mathcal C}(-1)^{l-|\mathcal C|}
   [z^e]\prod_{I\in\mathcal C}
    \left(\sum_{a=0}^{r_I-1} z^a s_{(r_I-a,1^a)}\right),
         \qquad r_I=\sum_{i\in I}t_i ,
\]
where $\mathcal C$ runs over the coarsenings of the list
of elementary gaps.  In particular this is independent of $Q$.
\end{theorem}

\subsection{A kernel for the merger of two marked blocks}

Use the regularity convention of Section~\ref{one:section}.
The next lemma concerns the actual exterior merger, including
its position relative to a preceding unmarked block.

\begin{lemma}\leavevmode\label{pair:kernel}
Let $A,t\ge2$ and $1\le p\le A-1$, and let $h=p+t-1$.
For $d\ge0$ consider the exact sequence
\[
  0\longrightarrow Z(d)\longrightarrow
  M_p(A+d)\star E_t\longrightarrow
  M_h(A+t+d)\longrightarrow0 ,
\]
where $E_t=M_{t-1}(t)$ and the map is the merger.
As a left $P$-module in $d$, $Z$ is generated in degree
zero and has regularity at most one.
\end{lemma}

\begin{proof}
The merger is onto by Theorem~\ref{split:edge}.  It commutes
with extension on the left by associativity.  Both modules
in the map are linear starting in degree zero by
Lemma~\ref{mid:linear}, giving the regularity assertion.
For generation it remains to show surjectivity on the first
left Tor, by the long exact sequence.  Indeed the only
possible generators above zero are in degree one.

Write $X=P_1$, $r=A-p$, $\lambda=(r,1^p)$ and
$\mu=(r+1,1^{p+t-1})$.  The first Tor in degree one is
the kernel of multiplication by the initial singleton.
For the source it is the sum of all branches of
$X\star S^\lambda$ except $\lambda^+=(r+1,1^p)$, followed
by induction with $E_t$.  For the target the branches of
$X\star S^\mu$ required are precisely
\[
             \nu=(r+1,1^{p+t})\quad\text{or}\quad
             \nu=(r+1,2,1^{p+t-2}).
\]
The maps to these branches are obtained by projecting the
last two factors in $X\star S^\lambda\star E_t$ to
$S^\mu$.  This projection is unique up to scalar by Pieri.
If one of the required branches were missed, the copy of
$S^\nu$ in $X\star S^\mu$ inside the three factors would
be contained in $S^{\lambda^+}\star E_t$.
Here one uses the positive forms and adjoint embedding as
in Section~\ref{one:section}.  Induction preserves orthogonal
decompositions by using the minimal coset basis with squared
weights $Q^{\ell(w)}$.

We rule out this containment using the Murphy operators.
Write $b_{Y,Z}$ for the positive block braid of
\eqref{mid:braid} without its scalar factor, and set
\[
 J_{X,Y}=Q^{-\operatorname{rk}Y} b_{Y,X}b_{X,Y}.
\]
When $Y$ is simple the eigenvalue on the branch which adds
a box of content $d$ is $Q^d$.  Indeed the braid product
is the usual multiplicative Murphy element in reversed
order, with the displayed normalization.  Equivalently
$(J_{X,Y}-1)/(Q-1)$ is the additive Murphy element with
eigenvalue $[d]_Q$, by the level-one seminormal rule used
in Section~\ref{one:section}.  The latter operator is regular
at $Q=1$, where it is the sum of the transpositions of the
singleton with the letters of $Y$ and has eigenvalue $d$.
The two block braid identities give
\begin{equation}\label{pair:product}
 J_{X,Y\star V}=(J_{X,Y}\star 1_V)
     (b_{X,Y}\star 1_V)^{-1}
     (1_Y\star J_{X,V})(b_{X,Y}\star 1_V).
\end{equation}
At $Q=1$ the additive version has a sum of the first
operator and the conjugate of the second, either by the
transposition description or by subtracting one in
\eqref{pair:product} before division.

Apply this to $Y=S^\lambda$ and $V=E_t$ under the proposed
containment.  On the copy of $S^\nu$ the content for the
whole right block $Y\star V$ is nonpositive, whereas the
content for $Y$ alone is $r>0$.  After applying
$b_{X,Y}\star 1_V$, the content for $V$ alone must be
their strictly negative difference, by \eqref{pair:product}
or its additive version.  The only possibilities on
$X\star E_t$ are $1,-t$, so the image lies in
$S^\lambda\star E_{t+1}$.  It still lies in the branch
through $\lambda^+$ on the first two factors.  But
$\nu/\lambda$ is a vertical $(t+1)$-strip and a new bottom
box can be added first.  The sign line has nonzero coefficient
on this path by the branching observation in
Section~\ref{one:section}.  This contradiction proves
surjectivity on Tor and the lemma.
\end{proof}

\subsection{Pairing the terminal indices}

\begin{proof}[Proof of Theorem~\ref{pair:main}]
On each summand of a face place the marks of each block on
its last elementary gap.  This gives numbers $h_1,\ldots,h_l$
of total $e$, including zeros.  A positive $h_i$ requires
a cut after $i$ if $i<l$.  In particular, adjacent positive
entries $h_i,h_{i+1}$ satisfy $h_{i+1}\le c_{i+1}$.

Form a new list by making all replacements
\begin{equation}\label{pair:replace}
          (h_i,h_{i+1})=(p,c_{i+1})
                    \longmapsto (0,p+c_{i+1}),\qquad p>0.
\end{equation}
The indicated pairs do not overlap, since an overlap would
force at least $1+c_{i+1}+c_{i+2}>e$ marks.  Also
$p\le c_i$ by the hypothesis.  Give the face summand the
filtration index consisting of the partial sums of the new
list, compared from right to left in lexicographic order.

Here is the effect on the differential.  Write $H_i$ for
the original sum through $i$, $H_0=0$, and $K_i$ for the
new one.  For $i<l$ we have
\[
 K_i=
 \begin{cases}
 H_{i-1}&h_{i+1}\ge c_{i+1},\\
 H_i&h_{i+1}< c_{i+1}.
 \end{cases}
\]
Indeed if $h_{i+1}>c_{i+1}$ then $h_i=0$ already.
Removing a cut after an unmarked block leaves the list
unchanged.  Otherwise a positive entry moves from some
position $i$ to the next block endpoint $j>i$, with
$h_{i+1}=\cdots=h_{j-1}=0$.  All $K$ strictly to the right
of $j$ stay fixed and $K_j$ cannot increase.  If $j>i+1$,
then $K_{j-1}$ was $H_{j-1}$ and strictly decreases.
If $j=i+1$, then $K_i$ strictly decreases except for
\eqref{pair:replace}.  In that exception $K_j$ is unchanged
since the next entry, if present, is less than $c_{j+1}$.
Also $K_{i-1}$, if present, cannot change, since $p=c_i$
would exhaust all marks on the pair.  Thus the only extra
mergers preserving the filtration index are exactly
\eqref{pair:replace}.

Fix a resulting list.  Each of its entries $h>c_j$ at
position $j$ has $j>1$ and a zero immediately before it.
It is either left as is or split uniquely as
$(p,c_j)$ with $p=h-c_j$.  These choices are independent.
Indeed an entry exceeding its bound forces the preceding
endpoint to be absent before splitting.  Splitting cannot
produce another possible replacement on its left, since
$p=c_{j-1}$ would use all marks.  Nor can it do so on its
right, since $h>c_j$ leaves fewer than $c_{j+1}$ marks
when a next position exists.  This also shows directly
that the resulting list has no further replacements.

Between successive positive positions of the resulting list
there are arbitrary unmarked blocks followed by a terminal
marked block, with the possible split just described.  There
is a compulsory cut after each positive position except the
last position of the entire list, and any remaining suffix
is unmarked.  Thus the associated complex is a tensor
product under induction of these successive pieces, with
the ordinary total complex signs up to a fixed sign on each
piece from the compulsory cuts.  For a positive entry
$h\le c_j$ the piece has terminal module $M_h$ with
terminal gap $t_j\ge h+1$, hence has homology only at the
top by the one-sided argument in Section~\ref{one:section}.

For an entry $h>c_j$ put $A=t_{j-1}$ and $t=t_j$.
First compute the differential at the cut between these two
gaps.  For fixed preceding cuts, write $d$ for the total
size of any additional gaps absorbed from the left into
the block ending at $j-1$ on the split side.  The two terms
and their differential are exactly those of
Lemma~\ref{pair:kernel}, with $p=h-c_j$.  The homology is
$Z(d)$ in the position with that cut present.  The remaining
piece is the one-sided complex ending with this left module,
starting at $d=0$.  If there are earlier gaps in the piece,
first take the differential at the last of their cuts.
The action $P_v\star Z(0)\to Z(v)$ is onto by generation
in degree zero.  Its kernel as a function of $v$ has
regularity at most two.  The preceding elementary gap has
size at least two, so at that gap the kernel is already in
its linear truncation.  The one-sided argument therefore
applies to all remaining gaps.  This proves top concentration
also for these pieces.

Every associated complex has homology only in the position
with all $l-1$ cuts.  The filtration proves the same for the
original complex, and the alternating sum gives the stated
character.
\end{proof}

\section{The neighboring-gap bound with singleton ends}
\label{pair:ends-section}

The bound of Theorem~\ref{pair:main} can be imposed with
$t_1=1$ or $t_l=1$, still testing every adjacent pair,
including the end pairs.  There are two exceptions, each
with one explicitly determined lower constituent.

\begin{theorem}\leavevmode\label{pair:ends}
Let $0\le e<n$.  Suppose $t_i\ge2$ for $1<i<l$ and
\[
                 t_i+t_{i+1}\ge e+2\qquad(1\le i<l).
\]
Write $\chi_e$ for the alternating character in
Theorem~\ref{pair:main}.  In transposed labels put
\[
 D=
 \begin{cases}
  s_{(k+1,k+1)} & e=1,\quad \mathbf t=(1,2^k,1),\ k\ge1,\\
  s_{(2,2,1^{e-1})} & e\ge2,\quad \mathbf t=(1,e+1,1),\\
  0&\text{otherwise}.
 \end{cases}
\]
The only characters are $\chi_e+D$ in cohomological degree
$n+e-l$ and $D$ in degree $n+e-l+1$.  They are independent
of the positive Hecke parameter.
\end{theorem}

\subsection{A transfer to the prescribed block}

We first record the local calculation for $e\ge2$.
Take the list $(1,e+1,b)$ with $b\ge2$.  Let the middle gap
be prescribed as in Theorem~\ref{one:anchor}, with all $e$
marks.  The homology one position below the top is
\[
 Z(b)=S^{(b+1,2,1^{e-1})}
\]
by \eqref{one:anchor-sum}.  As a right module it has the
nonzero first-row actions of that theorem.  There is a
second assignment with $e-1$ marks on the middle gap and
one on the final gap, keeping the cut between them.  Put
\[
 X=P_1,\qquad Y=M_{e-1}(e+1),\qquad
 L=\ker(X\star Y\longrightarrow M_{e-1}(e+2)).
\]
The top homology for this second assignment is
$L\star M_1(b)$.  Deleting the cut before $b$ gives a map
\begin{equation}\label{pair:transfer}
       \phi_b\colon L\star M_1(b)\longrightarrow Z(b).
\end{equation}
More explicitly, merge $Y$ and $M_1(b)$ inside
$X\star Y\star M_1(b)$.  The image of $L\star M_1(b)$ is
in the kernel of merging the remaining two blocks, by
associativity.  Project that kernel to its quotient
\eqref{one:anchor-coker}.  This describes the connecting map
up to the incidence sign, and shows that it commutes with
right extension of $b$.

\begin{lemma}\leavevmode\label{pair:transfer-lemma}
For every $b_0\ge2$ the maps $\phi_{b_0+d}$, $d\ge0$, are
surjective.  Their kernel is a right module in $d$, generated
at zero with regularity at most one.
\end{lemma}

\begin{proof}
By Pieri the two constituents of $L$ are
\[
      \lambda=(2,2,1^{e-2}),\qquad \lambda'=(2,1^e).
\]
We check separately that each gives a nonzero map at $b=2$.
The target has shape $\nu=(3,2,1^{e-1})$.  Inside
$X\star M_e(e+3)$ there is one copy of this shape, and
it survives the kernel and quotient by
\eqref{one:anchor-coker} and \eqref{one:anchor-sum}.
The projection we need thus first takes
$Y\star E_2$ to $M_e(e+3)$ of shape $(3,1^e)$.

Use the branching paths from the shape $(2,1^{e-1})$ of
$Y$ to $\nu$.  Label the added boxes $A=(1,3)$,
$B=(2,2)$ and $C=(e+1,1)$, giving row and column.
Braid $X$ past $Y$ and then past $E_2$, as in the proof of
Lemma~\ref{one:ribbon}.  In the order $Y,X,E_2$ the first
box is $B$ for $\lambda$ and $C$ for $\lambda'$.  Both
orders of the other two boxes have nonzero coefficients by
the sign-line observation of Section~\ref{one:section}.
In the order $Y,E_2,X$ look at the path $A,C,B$, which
passes through the desired shape $(3,1^e)$.  From $\lambda$
it can only arise from $B,A,C$ by interchanging twice.
From $\lambda'$ it can only arise from $C,A,B$ by the
first interchange and the diagonal term in the second
step.  All three boxes are pairwise incomparable.  The
off-diagonal coefficients are nonzero and the diagonal
coefficient is nonzero too, since it is the negative reciprocal
of the axial $Q$-integer in the seminormal rule.  This proves
the two assertions at $b=2$.  As $Z$ is generated at $b=1$
and its successive maps are onto, both assertions propagate
to every $b\ge2$.

Both the source and the target in the lemma are linear in
$d$ from zero, so their kernel has regularity at most one.
As in Lemma~\ref{pair:kernel} it suffices to check surjectivity
on the first right Tor.  Suppose that a branch of
$Z(b_0)\star X$ off the first row were missed.  Its content
$s$ for the new singleton is at most one.  For each of
$\rho=\lambda,\lambda'$ use the adjoint of the nonzero
projection from $S^\rho\star M_1(b_0)$ to embed $Z(b_0)$
in this product.  The missed branch would be contained in
the summand of $S^\rho\star M_1(b_0)\star X$ on which
the new singleton adds to the first row of $M_1(b_0)$,
with content $b_0-1$.  Indeed the other branches of
$M_1(b_0)\star X$ are precisely the first Tor cycles.
Apply the reversed version of \eqref{pair:product}.
The difference $s-(b_0-1)$ must be the content of an
addable box of $\rho$, for \emph{both} choices of $\rho$.
For $\lambda$ the addable contents lie in
$\{2,-1,-e\}$ and for $\lambda'$ in $\{2,0,-e-1\}$.
Their only common value is $2$, whereas the difference
is nonpositive.  This proves the lemma.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{pair:ends}]
At $e=0$ use the unmarked one-sided argument.  If at most
one end is a singleton, reverse the list if necessary to
put it first.  The proof of Theorem~\ref{pair:main} still
works.  The first entry cannot carry any marks when it has
size one, and an entry exceeding its bound cannot occur at
the second position because $e\le t_2-1$.  In a piece
ending with the kernel of Lemma~\ref{pair:kernel}, a
preceding gap of size one can now occur only as the first
gap of the entire list.  If it immediately precedes the
kernel, generation at zero suffices for this single
remaining cut.  Otherwise all uses of truncation at two
are unchanged.

Assume then that both ends are singletons and $e>0$.
There is at least one interior gap by the pair condition.
At $e=1$ there is a single run of gaps of size at least two.
At every face a nonzero marked block must meet it, so
Theorem~\ref{one:main} gives exactly the stated answer.
If there is just one interior gap, it has size at least
$e+1$ and the full complex is the prescribed-block complex.
Theorem~\ref{one:anchor} gives the result.

Let $e\ge2$ and $l\ge4$.  Use the second gap as the
distinguished gap.  Its size is at least $e+1$.  Place all
marks of the block containing it at index two.  To its
right place the marks of each block at its first elementary
gap.  The initial gap of size one cannot itself be a
marked block.  The count at index two can only increase in
a merger.  At fixed count, apply the reversed filtration of
Theorem~\ref{pair:main} to the indices strictly to the right.
Here is a detailed description of the pieces.  When there
is a positive position to the right of index two in the
resulting list, the first such position has a compulsory
cut just before it.  If a pair splits as in the reversed
\eqref{pair:replace}, this first position remains positive.
Everything from that position to the right decomposes into
the reversed one-sided pieces of Theorem~\ref{pair:main},
with a possible singleton at the far right handled as above.
The remaining prefix is the prescribed-block complex at gap
two if its count is positive, or the unmarked complex if
its count is zero.  If there is no positive position on the
right, this prefix is the entire list.  These descriptions
also follow by reversing the prefix sums used for the
filtration, since marks cannot pass from the right to the
distinguished gap at fixed count.

By Theorem~\ref{one:anchor} all of these pieces are
concentrated at the top unless $t_2=e+1$ and all marks are
at the distinguished gap.  It remains to treat that case.
Put $b=t_3\ge2$.  Group the assignment with all marks at gap
two with the assignment having $e-1$ there and one at gap three.
They give a subcomplex.  In the second assignment the cut
between those gaps is compulsory and removing it leads to
the first assignment.  All other mergers within these two
assignments preserve them.  The two assignments are entire
parts of the filtration just used, since one mark on the
right cannot split into two positive counts.  The quotient
therefore has homology only at the top.

On the three initial gaps the connecting map from the top
group of the second assignment to the lower group of the
first is \eqref{pair:transfer}.  For the remaining right
gaps the same connecting map is obtained by applying the
one-sided construction to $\phi_{b+d}$ as a map of right
modules in $d$, initially at $d=0$.  Indeed, separating a
new outside cut identifies both groups with the kernels of
their respective right multiplications, by
\eqref{one:outside} on the first assignment and by one-sided
linearity on the second.  Projection to the terms retaining
the new cut commutes with deleting the cut between the
second and third gaps, up to the common incidence sign.
Thus the induced map is the restriction of the previous
one to these kernels at each step.

This induced map is onto.  To see this, apply the one-sided
construction to the short exact sequence of
Lemma~\ref{pair:transfer-lemma}.  Its kernel module is
generated at zero with regularity at most one.  The first
multiplication is onto, and its kernel has regularity at
most two.  If there is another cut, the first additional
gap has size at least two, so the remaining construction
is in the linear truncation.  If the first additional gap
is a singleton it is already the last gap.  In either
case the kernel complex has only top homology, and the
long exact sequence gives the desired surjectivity.
Consequently the two assignments together have only top
homology.  This finishes the last case, and the alternating
sum computes the asserted top character.
\end{proof}

\begin{example}[Both exceptional patterns]\label{ex:paired}
Use transposed labels. For $e=1$ and $\mathbf t=(1,2,2,1)$
the correction is $s_{(3,3)}$ and the alternating character is
\[
  s_{(3,1,1,1)}+2s_{(2,2,1,1)}
       +2s_{(2,1,1,1,1)}-s_{(3,3)} .
\]
Indeed the four-block term is $2h_1^2h_2m_2$ and the
other terms are obtained by merging consecutive blocks.
The rectangular term occurs once in degree four. All
other listed terms occur in degree three with the positive
multiplicities shown.

For $e=2$ and $\mathbf t=(1,3,1)$ the finest term has
character $h_1^2s_{(1,1,1)}$. The one-cut terms contribute
$2h_1s_{(2,1,1)}$ and the empty face contributes $s_{(3,1,1)}$.
Their alternating sum is $s_{(1^5)}-s_{(2,2,1)}$.
Adding the correction gives $s_{(1^5)}$ in degree four,
with $s_{(2,2,1)}$ in degree five.
\end{example}

\section{Reindexing the split complex by Levi subalgebras}
\label{lev:section}

Here $\beta$ denotes the original label, prior to the transpose
in Theorem~\ref{split:edge}.  Keep $u=n-e\ge1$ fixed.  The
auxiliary linear group in this section has rank $u$.  We give
an explicit version of its quantum tensor construction in order
to specify the inclusions and the weight projections simultaneously.

Use $v=\sqrt Q>0$ and let $T(w,d)$ be the $d$-fold tensor power
of the $w$-dimensional vector space on letters $1,\ldots,w$.
We use a right Hecke action.  Passage from left modules to
right modules is by the anti-involution fixing the generators.
On an adjacent pair $ab$ the generator acts by
\[
   ab\,T_i=
   \begin{cases}
      Q\,ab,&a=b,\\
      v\,ba,&a<b,\\
      v\,ba+(Q-1)\,ab,&a>b .
   \end{cases}
\]
Each weight space for letter counts $\mathbf r=(r_1,\ldots,r_w)$
is the induction of the trivial module from the corresponding
Young subalgebra.  Indeed multiplying the word with weakly
increasing letters by $T_\sigma$ for a minimal representative
modulo the stabilizer on the left gives its rearrangement times
$v^{\ell(\sigma)}$.  The rule on words is precisely the
induced action in this rescaled basis.

Use the quantum linear group operators in the following convention.
The diagonal operator $K_a$ acts by $v^{r_a}$, and we use all
projections to individual weights.  On a single letter $E_i$
takes $i+1$ to $i$, and $F_i$ takes $i$ to $i+1$, both zero on
the other letters.  On tensor products the rules are
\[
 \Delta E_i=E_i\otimes K_iK_{i+1}^{-1}+1\otimes E_i,\qquad
 \Delta F_i=F_i\otimes1+K_i^{-1}K_{i+1}\otimes F_i .
\]
The $K_a$ act diagonally by the tensor product rule.  For $v=1$
we retain the weight projections separately.  For consecutive
blocks of letters the Levi algebra means the operators generated
by the weight projections and by all $E_i,F_i$ whose two letters
lie in a common block.  All these operators commute with the
Hecke algebra.  This follows on a pair of places directly from
the three cases above, and the tensor rules then give the
assertion on the whole word.

Write
\[
  V_\eta^{(w)}=
       \operatorname{Hom}_{\mathcal H_d}(S^\eta,T(w,d)),
                 \qquad \eta\vdash d,
\]
where $S^\eta$ denotes the simple right Hecke module.  Thus
$V_\eta^{(w)}$ has the indicated linear group operators on
its target.  The following elementary facts also fix our
normalization of restriction to a Levi algebra.

\begin{lemma}\leavevmode\label{lev:weights}
The nonzero $V_\eta^{(w)}$ are exactly those with
$\ell(\eta)\le w$, and in fixed tensor degree they are pairwise
inequivalent simple modules for the full operator algebra.
Suppose $w=w_1+\cdots+w_l$ is a division into consecutive
nonempty blocks.  Write
\[
 C_\eta(\boldsymbol\alpha)=
   \operatorname{Hom}_{\mathcal H_d}
     (S^\eta,S^{\alpha_1}\star\cdots\star S^{\alpha_l}),
\]
where $\star$ denotes induction, now for right modules.
Restriction to the Levi algebra gives the decomposition
\begin{equation}\label{lev:restriction}
  V_\eta^{(w)}
   =\bigoplus_{\boldsymbol\alpha}
       C_\eta(\boldsymbol\alpha)\otimes
       \bigotimes_{b=1}^l V_{\alpha_b}^{(w_b)} .
\end{equation}
Here $\sum_b|\alpha_b|=d$, and the tensor factors on the right
are simple and mutually inequivalent as $\boldsymbol\alpha$
varies, omitting zero terms.  Refining a block uses the ordinary
composition of the induction intertwiners in this formula.

In particular put
\[
                \gamma=(e+1,1^{u-1}),\qquad Y=V_\gamma^{(u)}.
\]
The weights of $Y$ are all positive compositions of $n$ into
$u$ parts, each with multiplicity one.  In
\eqref{lev:restriction} for $Y$ there is one copy of the
tensor product with labels
\begin{equation}\label{lev:hook}
           \alpha_b=(h_b+1,1^{w_b-1})
        \quad (h_b\ge0,\ \sum_b h_b=e)
\end{equation}
for each such list, and nothing else.
\end{lemma}

\begin{proof}
For completeness the full operator algebra on $T(w,d)$ equals
the Hecke commutant.  Between a fixed source and a fixed target
weight, an intertwiner is determined by the image of the sorted
source word.  That image is trivial for the Young subgroup on
the equal-letter runs of the source.  It has a basis indexed by
matrices $A=(a_{ij})$ with the prescribed target row sums and
source column sums.  The corresponding vector has output letter
$i$ precisely $a_{ij}$ times on the $j$-th source run.  Within
those counts the coefficients are proportional to $v$ raised to
the number of inversions within the runs.  This is exactly the
trivial-eigenvalue condition in the two-letter rule, so these
vectors can be chosen with positive coefficients on their
supports.

Induct on $\sum (i-j)^2a_{ij}$, allowing all target weights
for a fixed source.  A diagonal matrix gives the identity
on that weight.  If some entry above the diagonal is positive,
take $j$ maximal among such column indices, and $i<j$ with
$a_{ij}>0$.  Move one unit from $(i,j)$ to $(i+1,j)$ to
obtain a matrix of smaller value.  Apply $E_i$ to its
intertwiner.  The desired matrix occurs with a positive
coefficient, since all the nonzero coefficients of the word
operator are positive.  Any other term takes the unit from
a column $k<j$ of row $i+1$ and moves it to row $i$.
Its value is smaller than that of $A$ by $2(j-k)$.
If there is no positive entry above the diagonal and the
matrix is nondiagonal, choose $j$ minimal among columns with
an entry below the diagonal, move one such unit from row $i$
to $i-1$ and apply $F_{i-1}$.  The competing columns $k>j$
give the analogous strict decrease.  This proves the claim
by subtraction and induction.  It suffices throughout to
work over a real closure of $\mathbb Q(Q)$ for the given
positive parameter, then extend scalars.

The simplicity statements for the full algebra now follow
from the isotypic decomposition for the semisimple Hecke
algebra.  The nonzero labels follow from Young's rule on the
weight spaces.  For the Levi decomposition, fix the numbers
$d_b$ of places assigned to the consecutive alphabets.  The
space of all such words is
\[
              T(w_1,d_1)\star\cdots\star T(w_l,d_l).
\]
The identification uses the concatenated word on the identity
coset and the right Hecke action for the other cosets.  The
minimal shuffles give all words up to the nonzero scalar above.
On the concatenated word the operators internal to a block use
only that block since the relevant diagonal ratios act by one
on all the others.  The identification is therefore equivariant
for the Levi algebra.  Different lists of block totals are
separated by its weight projections.  The preceding commutant
argument applies independently in each alphabet, giving the
remaining simplicity statements.  Decomposing the Hecke modules
and applying $\operatorname{Hom}(S^\eta,-)$ proves
\eqref{lev:restriction}.  The concatenation identifications are
associative by transitivity of induction, so refinement acts by
composition of intertwiners as claimed.

Finally a hook of length $u$ can occur here only when each
factor has the full length $w_b$, by the length bound in the
Littlewood--Richardson rule.  Each factor is contained in the
hook, giving \eqref{lev:hook}.  The multiplicities are one by
the equality case of the first-row bound applied to the
transposes, whose tails are columns and must produce a column.
Taking every alphabet of size one gives the weight assertion.
\end{proof}

For $J\subseteq[1,u-1]$ let $L_J$ denote the Levi algebra for
the division of the alphabet at $J$.  Define
\[
            \mathcal W_J=\operatorname{Hom}_{L_J}(Y,V_\beta^{(u)}).
\]
These spaces all lie in the space of weight-preserving maps.
Equivalently, $\mathcal W_J$ is the intersection of the
conditions of commuting with $E_i,F_i$ for $i\notin J$ in
that space.  For each $i\in[1,u-1]$ let $P_i^S$ be the
projection on $Y$ to the sum of its weight lines $\mathbf r$
such that
\[
                         r_1+\cdots+r_i\in S.
\]
The projections commute mutually.  Each $P_i^S$ also commutes
with every rank-one pair of operators $E_j,F_j$ for $j\ne i$,
by conservation of the indicated sum.

\begin{theorem}\leavevmode\label{lev:model}
For the original label $\beta$ at exponent $e$ in the split
complex, use the following terms in the direction of
\emph{inserting} cuts,
\begin{equation}\label{lev:terms}
    \mathcal W_J\Bigl(\prod_{j\in J} P_j^S\Bigr)
       \qquad\text{in the position labelled } n-1+e-|J|.
\end{equation}
The product denotes precomposition.  To add an index $i\notin J$
take the inclusion
$\mathcal W_J\subseteq\mathcal W_{J\cup\{i\}}$, precompose
by $P_i^S$, and multiply by $(-1)^{|\{j\in J:j<i\}|}$.
The homology gives exactly the desired multiplicities in the
positions indicated.  Equivalently the terms
\eqref{lev:terms} are the intersections of the commuting
conditions for the inactive indices and the specified
domain-weight restrictions for the active indices.
\end{theorem}

\begin{proof}
For a face with gaps $r_b$ and marks $h_b$ put $w_b=r_b-h_b$.
These positive integers sum to $u$.  Use their partial sums
for $J$, omitting the total.  At each such sum the corresponding
physical cut is the partial sum of the $r_b$.  Conversely the
division at $J$ and the list of nonnegative $h_b$ of sum $e$
recover the physical face and its marks.  By
Lemma~\ref{lev:weights} we have
\[
   \mathcal W_J=
     \bigoplus_{\mathbf h}
        \operatorname{Hom}
          (C_\gamma(\boldsymbol\alpha),C_\beta(\boldsymbol\alpha)),
\]
using \eqref{lev:hook}.  Each domain here is one-dimensional.
The weights in that Levi summand of $Y$ have block totals
$w_b+h_b$, so the projections keep precisely the physical
faces with cuts in $S$.

We check the inclusions, including the relative scalars for
different lists of marks.  Undo the transpose in
Theorem~\ref{split:edge} and take the adjoints of its merging
maps, omitting incidence signs temporarily. On induced
modules untwisting uses $a\otimes m\mapsto\sigma(a)\otimes m$,
where $\sigma(T_i)=Q-1-T_i$. Switching left with right
modules uses the anti-involution. On an induced module
it takes $h\otimes(m_1\otimes\cdots\otimes m_j)$ to
$(m_1\otimes\cdots\otimes m_j)\otimes h^*$, preserving
the order of the blocks.
Both identifications respect induction in stages. One can use
nondegenerate invariant forms with the Hecke generators
self-adjoint.  For example the word modules above have the
ordinary positive form and contain all the requisite simples
for large enough alphabets.  On an induction use orthogonal
minimal cosets, weighting the product form by $Q^{\ell(w)}$
on the $T_w$ coset.  The Hecke rule on two cosets and the
parabolic rule on a fixed coset give self-adjointness.  The
forms are compatible with successive induction by length
additivity.  Thus the maps inserting cuts are induced from
the adjoints for the affected block.  Passing to multiplicities
by $\operatorname{Hom}(S^\beta,-)$ in this adjoint diagram
computes the dual of the original complex on multiplicities,
since the induced pairings on the multiplicity spaces are
nondegenerate by semisimplicity.

Denote such an insertion by $\iota$.  It is injective by
local surjectivity and the insertions commute around squares
before adding the signs.  For every list let
$j_{\boldsymbol\alpha}\in C_\gamma(\boldsymbol\alpha)$ be
the map from $S^\gamma$ obtained by inserting all cuts of
the list from the empty face.  It is nonzero and independent
of the path by those two properties.  In particular a refinement
has $j_{\boldsymbol\alpha'}=\iota j_{\boldsymbol\alpha}$.
Under \eqref{lev:restriction} the new coefficient spaces for
a refinement use composition with the local intertwiner from
the one coarser hook into the two refined hooks.  Its line
has dimension one.  On choosing the local map defining
$\iota$ as its generator, the refined inclusion on a
homomorphism sending $j_{\boldsymbol\alpha}$ to $f$ sends
$j_{\boldsymbol\alpha'}$ to $\iota f$.  This is precisely the
adjoint incidence map on multiplicities.  All finer lists
occur in this way, and adding $P_i^S$ keeps exactly the
allowed ones.  The order of unmarked cuts agrees with that
of physical cuts, proving the sign assertion.
\end{proof}

\begin{example}[A single domain projection]\label{ex:levi}
For $n=4$, $e=2$ and $\beta=(3,1)$ we have $u=2$ and
$Y=V_\beta^{(2)}$. Its three weights $(1,3),(2,2),(3,1)$
have one-dimensional weight spaces. Thus $\mathcal W_\varnothing$
is the scalar line and $\mathcal W_{\{1\}}$ is the space of
diagonal matrices in a weight basis. If $S=\{1,3\}$ the
only arrow is
\[
      K\longrightarrow K^2,\qquad a\longmapsto (a,a).
\]
It gives one copy in degree four. More generally the target
has dimension $|S|$, and the arrow has rank one for
$S\ne\varnothing$. Each nonempty $S$ therefore gives
$|S|-1$ copies in degree four. The empty set gives just the
source in degree five.
\end{example}

\section{A one-parameter affine Hecke model of the split faces}
\label{spec:section}

We return to the transposed convention of
Theorem~\ref{split:edge}.  Assume $Q>1$.  The new variable $z$ is
independent of the parameter $Q$.  We use the affine Hecke
relations in the convention
\begin{equation}\label{spec:bernstein}
    T_i X_i T_i=QX_{i+1},\qquad T_iX_j=X_jT_i\quad(j\ne i,i+1),
      \qquad X_jX_k=X_kX_j ,
\end{equation}
with the $X_j$ invertible over $z\ne0,\infty$.

\subsection{The interval bundles and their operators}

For a nonempty interval $I=(p,p+r]$ of physical positions, use
symbols $b_j$ for $j\in I$.  Start on $\mathbb P^1_z$ with
$r$ copies of $\mathcal O(-1)$, using these as frames on the
finite chart and $z^{-1}b_j$ at infinity.  Enlarge the bundle
inside its rational vector space by adjoining, for each
$p<i<p+r$, the section
\begin{equation}\label{spec:g}
                       g_i=\frac{b_i-b_{i+1}}{z-Q^i}.
\end{equation}
Call the result $\mathcal D_I$.  It is a vector bundle and
\[
 \mathcal D_I=
     \mathcal O(-1)b_{p+1}\ \oplus\
          \bigoplus_{p<i<p+r}\mathcal O g_i .
\]
Indeed the $b_j$ are recovered successively by
\eqref{spec:g}, and at infinity the $g_i$ are independent
successive differences of the frames there.  Concatenating two
intervals at $i$ gives a natural inclusion of their direct sum
into the bundle of the union.  Its cokernel is the residue field
at $z=Q^i$ because only the generator $g_i$ is missing.

Define $T_i$ for each internal position by
\begin{equation}\label{spec:T}
\begin{aligned}
 T_i b_i&=Qb_i-Q(z-Q^{i-1})g_i,\\
 T_i b_{i+1}&=Qb_{i+1}+(z-Q^{i+1})g_i,\qquad
 T_i b_j=Qb_j\quad(j\ne i,i+1).
\end{aligned}
\end{equation}
On $\mathcal D_I^h=\bigwedge^h\mathcal D_I$ use
$Q^{1-h}\bigwedge^h T_i$.  A wedge $b_J$ in increasing order,
$J\subseteq I$, is encoded by marking its positions $1$ and
the others $0$.  To specify the $X_j$ on this block, let
$c_0,d_0$ be the numbers of unmarked and marked positions
to its left, with $c_0+d_0=p$.  Include these offsets in
the counts $c,d$ strictly before position $j$ in the word.
Define $X_j$ diagonally on the rational frames by the eigenvalue
\begin{equation}\label{spec:X}
             Q^c \text{ at a }0,\qquad zQ^{-d-1}\text{ at a }1 .
\end{equation}

\begin{lemma}\leavevmode\label{spec:local}
The operators $T_i$ are regular on the whole bundle, and give
the finite Hecke action.  On $\mathbb G_m$ the operators
\eqref{spec:X} extend across every $Q^t$ and satisfy the
affine Hecke relations.  The operators $X_j$ and $zX_j^{-1}$
are regular on the finite chart with at most simple poles at
infinity.
Moreover
\[
 H^0(\mathbb P^1,\mathcal D_I^h)
       =\bigwedge^h\langle g_{p+1},\ldots,g_{p+r-1}\rangle
       \simeq \bigwedge^h V_r .
\]
On these spaces the maps from concatenation are exactly the
wedges of Theorem~\ref{split:edge}.
\end{lemma}

\begin{proof}
Formula~\eqref{spec:T} gives
\[
 T_i g_i=-g_i,\qquad T_i g_{i-1}=Q g_{i-1}+Q g_i,\qquad
 T_i g_{i+1}=Q g_{i+1}+g_i
\]
on the available indices, with $Q$ on the other $g_j$.
These are the reflection matrices of
Theorem~\ref{split:edge}.  The formulas are regular on the
displayed splitting of the bundle.  On the rational fiber
the reflection space has an invariant complement with
generator
\[
             \sum_{j\in I}
               \frac{Q^{j-1}}{(z-Q^{j-1})(z-Q^j)}\,b_j .
\]
The two consecutive coefficients cancel the $g_i$ term in
\eqref{spec:T}.  Their total sum over the interval is nonzero,
as seen at infinity, so this gives a complement.  The Hecke
relations follow on the rational fiber and hence everywhere,
including on the normalized exterior powers.  The assertion
on sections follows by the splitting and the absence of
sections of $\mathcal O(-1)$.

On two equal bits $00,11$ the normalized action has eigenvalues
$Q,-1$, respectively.  On the bits $10,01$, with all other
positions fixed and $a=zQ^{1-i}$, the matrix in that order is
\[
       \frac1{Q-a}
       \begin{pmatrix}
            Q(Q-1)&Q^2-a\\
            Q(1-a)&a(1-Q)
       \end{pmatrix}.
\]
For $10$ the ratio of the two eigenvalues in
\eqref{spec:X} is $a/Q$, and for $01$ the eigenvalues are
exchanged.  The displayed matrix therefore satisfies
$T_iX_i-X_{i+1}T_i=-(Q-1)X_{i+1}$, which is equivalent to
\eqref{spec:bernstein}.  The same holds on equal bits by the
successive ratios in \eqref{spec:X}.  All other positions
retain their eigenvalues under the interchange.

At $z=Q^t$, $p<t<p+r$, the original lattice in exterior degree
$h$ needs only the following additional generators.  For each
fixed choice away from $t,t+1$, divide the difference of the
$10,01$ vectors by $z-Q^t$, and divide the $11$ vector by
$z-Q^t$ when present.  This follows by wedging with $g_t$,
since the other denominators in \eqref{spec:g} are units.
The eigenvalues of any $X_j$ on $10,01$ agree at $z=Q^t$,
so these generators are preserved.  The same argument works
for $zX_j^{-1}$.  The behavior at zero and infinity follows
directly from \eqref{spec:X}.
\end{proof}

\subsection{The complex of induced bundles}

For a physical face $C$ with intervals $I_1,\ldots,I_l$ take
the direct sum over $\sum h_b=e$, $0\le h_b\le|I_b|$, of the
parabolic inductions
\begin{equation}\label{spec:bundles}
 \mathcal D_{I_1}^{h_1}\star\cdots\star\mathcal D_{I_l}^{h_l}.
\end{equation}
Denote this bundle by $\mathcal B_C^e$.  On each factor in
\eqref{spec:bundles} take the offsets determined by the preceding
intervals and their marks.  Use the maps adjoint to concatenation
and exterior multiplication to remove cuts, with the signs of
Theorem~\ref{split:edge}.

\begin{theorem}\leavevmode\label{spec:affine}
The resulting complex on $\mathbb P^1_z$ has the following
properties.
\begin{enumerate}
\item On $\mathbb G_m$ it is a complex of affine Hecke modules,
      with the same central character at every face at fixed $z$,
      given by the multiset
      \[
                     1,Q,\ldots,Q^{n-e-1},
                \qquad zQ^{-1},zQ^{-2},\ldots,zQ^{-e}.
      \]
\item Taking $H^0$ term by term gives the actual split face
      complex of Theorem~\ref{split:edge}.
\item In the rational frame $T_w\otimes b_J$ of a summand
      \eqref{spec:bundles}, for $w$ a minimal coset representative
      and $|J\cap I_b|=h_b$, the coefficient vectors of the
      sections for $e>0$ are precisely
      \begin{equation}\label{spec:moments}
       \sum_{\substack{1\le t<n\\t\notin C}}
              \frac{\rho_t}{z-Q^t},
            \qquad
       \sum_{\substack{1\le t<n\\t\notin C}}
                  Q^{kt}\rho_t=0\quad(0\le k\le e-2).
      \end{equation}
      The residues belong to the spaces described by the
      $10,01$ differences and the $11$ vectors in the proof
      of Lemma~\ref{spec:local}, separately on each coset and
      for each choice outside $t,t+1$.  For $e=0$ the
      coefficients are constant.
\end{enumerate}
\end{theorem}

\begin{proof}
On the multiplicative group use induction for the affine
parabolic containing all the $X_j^{\pm1}$.  This restricts to
ordinary finite Hecke induction.  In detail,
$T_w X_1^{a_1}\cdots X_n^{a_n}$, $a_j\in\mathbb Z$, form a
basis.  The relations move all the $X$'s to the right.  For
independence act in the skew group algebra of the rational
functions of $x_1,\ldots,x_n$ and permutations, with $X_j=x_j$
and
\begin{equation}\label{spec:DL}
     T_i=Q+\frac{Qx_i-x_{i+1}}{x_i-x_{i+1}}(s_i-1).
\end{equation}
To verify the relations write
$T_i=A(x_i,x_{i+1})s_i+B(x_i,x_{i+1})$ with
$B(x,y)=(1-Q)y/(x-y)$ and $A=Q-B$.
Then $B(x,y)+B(y,x)=Q-1$ and
\[
 B(x,y)B(y,z)
   = B(x,z)\bigl(B(x,y)+B(y,z)-(Q-1)\bigr).
\]
These identities give the quadratic and three-place braid
relations upon expansion.  The leading permutation of $T_w$
is $w$ with nonzero coefficient, all other permutations
having smaller length.  This proves the basis claim and
hence the assertion on induction by taking minimal cosets.

Concatenation intertwines all the $X_j$ on a rational fiber
since the bit strings and their cumulative counts are
unchanged.  It intertwines the finite block actions by
\eqref{spec:T}.  These identities extend over $\mathbb G_m$
by regularity.  Thus affine adjunction gives the very same
maps as ordinary induction.  Symmetric Laurent polynomials
in the $X_j$ act by evaluation at the displayed multiset on
the inducing module, and therefore on the induction as well,
since they are central by the relations.  This proves the
first assertion.

Each exterior bundle splits as a sum of copies of
$\mathcal O$ and $\mathcal O(-1)$.  A tensor of these has
sections only from the product of the degree-zero parts,
so the second assertion follows from Lemma~\ref{spec:local}
and the finite coset basis.  On the chart at infinity the
frame of the tensor of exterior bundles is $z^{-e}$ times
the original frame.  Its coefficients on the finite chart
must thus be $O(z^{-e})$ at infinity.  At a finite point
only one internal position in one interval can require a
denominator.  The local generators of Lemma~\ref{spec:local}
give exactly the residue condition, and the expansion at
infinity gives \eqref{spec:moments}.
\end{proof}

\begin{remark}
The second assertion uses ordinary sections of the terms.
For several intervals their tensor product can contain
$\mathcal O(-j)$ with $j\ge2$, which has nonzero $H^1$.
Thus the assertion alone does not identify the answer with
the hypercohomology of the bundle complex.
\end{remark}

\subsection{A polynomial model of the regular underlying complex}

Choose distinct nonzero numbers $x_1,\ldots,x_n$ such that no
$Qx_i$ equals any $x_j$.  For $A\subseteq[1,n]$ use the
polynomials
\[
       P_A(t)=\prod_{i\in A}(t-x_i),\qquad
       P_A^+(t)=\prod_{i\in A}(t-Qx_i) .
\]
Write $K[t]_{\le a}=0$ for $a<0$.  The $x_i$ are auxiliary
and can in particular be independent indeterminates over the
coefficient field.

\begin{proposition}\leavevmode\label{spec:poly}
As vector spaces with differential, the regular underlying
complex of Theorem~\ref{split:edge} can be written as follows.
For each physical face use all ordered partitions
$(A_1,\ldots,A_l)$ of $[1,n]$ of the indicated block sizes.
Use the term
\[
         \bigwedge\nolimits^e
              \left(\bigoplus_{b=1}^l K[t]_{\le |A_b|-2}\right).
\]
To merge two consecutive sets $A,B$ take the exterior power
of the map given there by
\begin{equation}\label{spec:merge}
               (f,g)\ \longmapsto\ P_B f+P_A^+g ,
\end{equation}
using the identity on the other factors and the usual
incidence sign.  In particular this computes the sum of
the irreducible multiplicities with coefficients
$\dim S^\lambda$.
\end{proposition}

\begin{proof}
Take the finite Hecke action \eqref{spec:DL} on the functions
of all orderings of the $x_i$.  This is the regular module.
Indeed applying $T_w$ to the function supported on one fixed
ordering gives a nonzero coefficient at the ordering moved by
$w$, and the remaining terms come from shorter permutations.
This uses exactly the noncoincidence assumptions above.
For a block parabolic the functions split into regular modules
on the orderings inside each fixed list of sets.

In an interval $I=(p,p+r]$ write $y_j$ for the values in
their current order.  Consider the polynomial-valued functions
defined by sending $b_j$ to
\begin{equation}\label{spec:binary}
    \prod_{\substack{k\in I\\ k<j}}(t-Qy_k)
        (t-zQ^{1-j}y_j)
    \prod_{\substack{k\in I\\ k>j}}(t-y_k) .
\end{equation}
Under \eqref{spec:DL} these obey \eqref{spec:T}.  For example
for $b_i$ the difference between the swapped and unswapped
two-place factors is $(zQ^{1-i}-1)(y_i-y_{i+1})t$.
The calculation for $b_{i+1}$ gives
$(Q-zQ^{-i})(y_i-y_{i+1})t$.  On dividing the image of
$g_i$ by $t$ we obtain
\begin{equation}\label{spec:roots}
  -Q^{1-i}(y_i-Q^{-1}y_{i+1})
     \prod_{\substack{k\in I\\k<i}}(t-Qy_k)
     \prod_{\substack{k\in I\\k>i+1}}(t-y_k).
\end{equation}
For any ordering these form a basis of $K[t]_{\le r-2}$.
For instance evaluating at $Qy_j$ for $p<j<p+r$ is triangular
with nonzero diagonal.

Let $F$ denote the direct sum over the blocks of the maps
\eqref{spec:roots} on the reflection spaces, evaluated at
an ordering.  The pointwise exterior powers of $F$ are
intertwiners for the normalized actions.  To see this, write
$Q^{-1}T_i=1+c(s_i-1)$ on functions, with $c$ the corresponding
nonzero rational scalar.  On the source denote $Q^{-1}T_i$
by $S_i$.  At the swapped ordering the map is
$F\bigl(1+c^{-1}(S_i-1)\bigr)$.  Since $S_i-1$ has rank one,
\[
 \bigwedge\nolimits^e\bigl(1+c^{-1}(S_i-1)\bigr)
        =1+c^{-1}\left(\bigwedge\nolimits^e S_i-1\right).
\]
This proves the assertion.

Thus composing with a functional on the polynomial exterior
space gives a Hecke intertwiner from the block module to the
functions on that list of sets.  This gives all intertwiners,
by the pointwise invertibility and the dimension of the Hom
space into a regular module.  By adjunction we have computed
the dual of the required underlying vector space, naturally
in the maps.  More explicitly the finite Hecke algebra is
self-dual as a left module via its standard symmetrizing trace,
so mapping into the regular module gives the ordinary dual.
Fix the same ordering throughout and let $\delta$ be its
characteristic function. Identify the regular module by
$a\mapsto a\delta$ and write $\tau$ for the coefficient of
the identity. Under this identification the map $f\mapsto
\tau\circ f$ has inverse
\[
 \ell_0\longmapsto
   \left[m\longmapsto\sum_w Q^{-\ell(w)}
                     \ell_0(T_{w^{-1}}m)\,T_w\right],
\]
by the dual bases for the trace. This is natural in the
source module, so the dualities at all faces agree.
Under refinement, start at the concatenated list of the new
orderings.  Formula~\eqref{spec:roots} on the larger block
restricts on $A$ to its smaller-block version times $P_B$
and on $B$ to its version times $P_A^+$.  The absolute
position in the prefactor is unchanged.  Dualizing back proves
\eqref{spec:merge}.
\end{proof}

\begin{remark}\label{spec:node}
The formulas also give a geometric meaning to the single
parameter $z$.  The images in \eqref{spec:binary} are sections
of polynomials of degree at most $r$ with the endpoint relation
\[
            f(0)=(-1)^r\Bigl(\prod_{j\in I}y_j\Bigr)
                           zQ^{-p}\,[t^r]f .
\]
They identify the enlarged bundle $\mathcal D_I$ with this
family of subspaces.  Indeed \eqref{spec:roots} spans the
polynomials vanishing at both endpoints after multiplication
by $t$.  The remaining generator $b_{p+1}$ gives leading
coefficient one on the finite chart, and $z^{-1}b_{p+1}$ has
nonzero constant coefficient at infinity.  For $z\ne0,\infty$
this is the section space on the nodal rational curve obtained
by identifying $0$ and $\infty$ in $\mathbb P^1_t$, since a
line bundle is obtained by gluing the two endpoint fibers of
$\mathcal O(r)$ by the displayed scalar.  Multiplication by
$P_B$ or $P_A^+$ gives the corresponding gluing rule for the
adjacent intervals.  Vanishing at the node recovers the
constant subspace in \eqref{spec:roots} times $t$.
\end{remark}

\begin{example}[Two poles and a relation]\label{ex:poles}
Let $n=3$ and $e=2$ with the single block $(0,3]$.
Formula~\eqref{spec:g} gives
\[
 g_1\wedge g_2=
 \frac{b_1\wedge b_2-b_1\wedge b_3+b_2\wedge b_3}
 {(z-Q)(z-Q^2)} .
\]
In \eqref{spec:moments} the two residues have sum zero.
Indeed the partial fraction coefficients of the displayed
numerator are $(Q-Q^2)^{-1}$ and its negative.
The common central character is $[1]+[z/Q]+[z/Q^2]$.
The single global section spans the top exterior power
of the reflection module.
\end{example}

\begin{example}[A polynomial merger]\label{ex:merge}
Take $n=4$, $e=1$, $A=\{1,2\}$ and $B=\{3,4\}$.
On this ordered partition the two input spaces consist
of constant polynomials. The images of their units under
\eqref{spec:merge} are
\[
              (t-x_3)(t-x_4),\qquad
              (t-Qx_1)(t-Qx_2).
\]
Their roots are disjoint, so the map has rank two inside a
three-dimensional polynomial space. The image depends on
the ordered partition. Interchanging $A,B$
changes which roots are multiplied by $Q$.
\end{example}

\section{Independent spectral parameters and coherent cohomology}
\label{ms:section}

We give an affine Hecke realization in which ordinary
hypercohomology recovers the incidence calculation.  For this
purpose let all $e$ extra eigenvalues vary independently.  We
use the transposed convention of Theorem~\ref{split:edge}, with
$u=n-e\ge1$.  The coherent sheaves below are over a field of
characteristic zero. For the representation-theoretic
statements at a fixed parameter take $Q>0$. When considering
flatness we allow $Q$ to vary in $\mathbb G_m$. We write
$D_h=\operatorname{Sym}^h\mathbb P^1=\mathbb P^h$, identifying
an effective divisor with the line of binary forms defining it.
For $h=0$ this means a point.

\subsection{An ordered subsequence}

Fix $w\ge1$, $h,p\ge0$ and put $r=w+h$.  Use the list of points
\[
                  a_j=Q^{p+j-1}\quad(1\le j\le w)
\]
on the finite chart of $\mathbb P^1$.  Define $X=X(p,w,h)$
in $(\mathbb P^1)^r$ as the reduced union of the coordinate
subproducts on which $a_1,\ldots,a_w$ is a subsequence, in this
order.  In particular, the prescribed positions are distinct.
There is a finite map
\[
             \pi:X\longrightarrow D_h,\qquad
             x\longmapsto \sum_i[x_i]-\sum_j[a_j].
\]
Indeed the symmetric quotient to $D_r$ is finite and the
addition of the fixed divisor embeds $D_h$ as a linear subspace
of $D_r$.  Write $\mathcal L$ for the restriction of
$\mathcal O(-1,\ldots,-1)$.  Multiplication of binary forms
identifies $\mathcal L$ with $\pi^*\mathcal O_{D_h}(-1)$ up to
the fixed tensor of the lines at the $a_j$.  Trivialize the
latter using the monic forms on the finite chart throughout.

\begin{lemma}\leavevmode\label{ms:resolution}
The pushforward $\pi_*\mathcal O_X$ is locally free of rank
$r!/w!$.  The only nonzero cohomology of $\mathcal L$ on $X$
is in degree $h$.  There it has a basis indexed by
\begin{equation}\label{ms:repetition}
              a_1^{m_1}\cdots a_w^{m_w},
          \qquad m_j\ge1,\qquad \sum m_j=r ,
\end{equation}
where exponents indicate repetitions of the \emph{labels}.
The cohomology statement, with this basis, holds in families
as $Q$ varies in $\mathbb G_m$, including $Q=1$.
\end{lemma}

\begin{proof}
Consider lists of nonempty subsets
$I_1,\ldots,I_w$ of $[1,r]$ with
$\max I_j<\min I_{j+1}$, and write $X_I$ for the subproduct
fixing $x_i=a_j$ for $i\in I_j$.  In cochain degree
$k=\sum_j(|I_j|-1)$ take the direct sum of
$\mathcal O_{X_I}$.  To add one index $i$ to $I_j$ use
restriction with sign
\[
 (-1)^{\sum_{b<j}(|I_b|-1)+|\{b\in I_j:b<i\}|}.
\]
These are the cochain signs for products of simplices.  In
degree zero augment from $\mathcal O_X$ by all restrictions.

This is an exact augmented complex.  In fact, at a geometric
point $y$ use local coordinates vanishing at $y_i$ and pass
to the completed stalk.  The subproducts meeting $y$ are
coordinate subspaces.  For a fixed monomial a position $i$
can belong to $I_j$ precisely if $y_i=a_j$ and the corresponding
variable is absent from the monomial.  The coefficient complex
is the augmented cellular cochain complex of the union of
products of simplex faces specified by these allowable ordered
lists.  If there is no such list, all terms for this monomial
are zero, including the augmentation.  Otherwise, take the
earliest allowable position for the first label.  Its vertex
can be adjoined to the first face of every product, so straight
line contraction in the first factor retracts the union to
that vertex in the first factor.  Now take the earliest
allowable second position strictly to the right of the first
one, and repeat.  This contracts the union to a point even
if some values $a_j$ coincide.  The monomialwise calculation
proves exactness since products of exact complexes of vector
spaces are exact and completion is faithfully flat.

The same resolution works over the parameter curve.  Each
term is flat over it, and the complexes on the fibers are
exact in positive degrees.  Starting from the last term,
surjectivity onto each successive kernel follows by Nakayama's
lemma, and the next kernel is flat over the curve and commutes
with base change.  This also identifies the degree-zero
kernel with the structure sheaf of the family of unions.
Indeed the ambient sheaf surjects onto that kernel on each
fiber, hence surjects, and the kernel of this surjection is the
intersection of the component ideals.

For local freeness push the resolution forward along the
finite map to $D_h$.  A term of degree $k$ is a sum of
pushforwards from $(\mathbb P^1)^{h-k}$ to $D_{h-k}$ followed
by a linear inclusion in $D_h$ adding the repeated points.
The symmetric quotient is finite flat, by the polynomial
basis over the elementary symmetric polynomials on a chart
avoiding the support of the divisor at infinity.  Such charts,
with varying point at infinity, cover the target.  Thus each
term has local projective dimension at most $k$ by the
Koszul resolution of a linear subspace.  Descending through
the kernels gives projective dimension zero for
$\pi_*\mathcal O_X$.  A general residual divisor consists of
$h$ distinct points away from the prescribed ones.  It has
$\binom rw h!=r!/w!$ preimages, all reduced.

Now tensor the resolution by $\mathcal L$.  Each term with a
free coordinate has zero cohomology, because that coordinate
contributes $\mathcal O_{\mathbb P^1}(-1)$.  The only remaining
terms have $k=h$ and give exactly the lines
\eqref{ms:repetition}.  This computation also works relatively
over the parameter curve.
\end{proof}

\begin{lemma}\leavevmode\label{ms:action}
The vector bundle $\pi_*\mathcal L$ has an $\mathcal H_r$
action.  Over $\operatorname{Sym}^h\mathbb G_m$ this extends
to the affine Hecke algebra with relations
\eqref{spec:bernstein}, with spectrum given by the fixed
list together with the residual divisor.  As an
$\mathcal H_r$-module the group $H^h(X,\mathcal L)$ is the
hook $(w,1^h)$ for every positive parameter $Q$.
\end{lemma}

\begin{proof}
On the symmetric pushforward from the ambient product use
\eqref{spec:DL}, with $X_i=x_i$ on the torus.  The formula
for $T_i$ acts regularly on the entire pushforward.  In
homogeneous coordinates $x_i=u_i/v_i$ the denominator
$u_i v_{i+1}-u_{i+1}v_i$ defines the diagonal, on which
$s_i f-f$ vanishes.  The numerator of the fraction is
$Q u_i v_{i+1}-u_{i+1}v_i$.  The line bundle can be trivialized
from the symmetric base.  The Hecke relations hold on a dense
open set by \eqref{spec:DL} and hence everywhere.

The ideal of the union is preserved.  For $Q>1$, at a general
point of any component, swapping neighboring positions still
gives a point in the union unless they are both prescribed.
In that case $x_{i+1}=Qx_i$, so the coefficient of the
swapped value is zero.  This argument on the generic fiber
also gives preservation over the parameter curve by flatness
of the quotient.  Symmetric functions act by the asserted
divisor, proving the assertion on the spectrum.

At $Q=1$ the action is by permutations.  Compute the character
using the alternating \v Cech resolution on the components,
indexed by $w$-subsets of $[1,r]$ specifying positions fixed
at $1$.  This closed cover gives an exact augmented resolution
by the same monomial argument as in Lemma~\ref{ms:resolution},
now with a full simplex on the components admitting each
monomial.  After tensoring by $\mathcal L$, only intersections
whose indexing subsets cover $[1,r]$ contribute.  Thus the
cohomology is the relative cohomology of the simplex on the
$w$-subsets modulo its subcomplex of proper unions, with the
usual permutation action including the orientation signs.
For $h>0$ the latter subcomplex is covered by the simplices
specified by a missing position.  An intersection indexed by
$b$ missing positions is a simplex for $b\le h$ and is empty
otherwise.  The cochain complex of this cover, or its nerve,
therefore computes the cohomology equivariantly as that of
the $(h-1)$-skeleton of the simplex on $[1,r]$.  Its top
reduced cohomology is $\bigwedge^h V_r$, by the exterior
cochain complex with differential wedging by the sum of the
coordinate vectors.  The relative degree is $h$.  For $h=0$
there is just one point with the trivial action.

The free relative cohomology of Lemma~\ref{ms:resolution}
carries the resulting finite Hecke action in families.
Semisimple deformation on the positive axis therefore gives
the same hook label.  Equivalently, the ranks of the
symmetrizers for all Young subalgebras are constant there,
and Young's rule determines the multiplicities from these ranks.
\end{proof}

\subsection{Refinements and global cohomology}

Split $w=w_1+w_2$ into positive parts and $h=h_1+h_2$ into
nonnegative parts.  Put $r_b=w_b+h_b$.  There is a closed
inclusion given by concatenation
\begin{equation}\label{ms:closed}
         X(p,w_1,h_1)\times X(p+w_1,w_2,h_2)
             \longrightarrow X(p,w,h).
\end{equation}
The map on residual divisors is addition.  The pullback of
$\mathcal L$ is the external product of the two indicated
line bundles.  Restriction on the symmetric pushforwards is
equivariant for the finite parabolic and on the torus for the
affine parabolic containing all the $X_i^{\pm1}$.  This follows
by using the same ambient operators on the two sides.

\begin{lemma}\leavevmode\label{ms:map}
Restriction in degree $h$ to \eqref{ms:closed} is the
projection in \eqref{ms:repetition} onto the basis elements
with $m_1+\cdots+m_{w_1}=r_1$, using the two shorter strings
as target basis.  In particular it is nonzero.
\end{lemma}

\begin{proof}
Map the resolution of Lemma~\ref{ms:resolution} to the tensor
product of the two shorter resolutions.  Keep a term exactly
when every position in $I_j$ belongs to the first block for
$j\le w_1$ and to the second block for $j>w_1$.  A violation
persists under adding positions, and on the retained terms
the tensor product signs agree.  This is a map of augmented
complexes inducing restriction.  The terms with every
position fixed give precisely the stated projection.
\end{proof}

Let $C\subseteq S$ be a cut face with gaps $r_1,\ldots,r_l$.
Use all lists $\mathbf h=(h_1,\ldots,h_l)$ with
$0\le h_b<r_b$, $\sum h_b=e$, and put
\[
    w_b=r_b-h_b,\qquad p_b=\sum_{a<b}w_a,\qquad
    X_b=X(p_b,w_b,h_b).
\]
Write $\pi_{C,\mathbf h}:\prod X_b\longrightarrow D_e$ for
the sum of their maps, and let $\mathcal H_C$ be the finite
block parabolic.  In cochain degree $|C|$ take the sum of
the vector bundles
\begin{equation}\label{ms:bundle}
     \mathcal F_{C,\mathbf h}=
       \operatorname{Hom}_{\mathcal H_C}
       \left(\mathcal H_n,\,
        (\pi_{C,\mathbf h})_*(\boxtimes_b\mathcal L_b)\right).
\end{equation}
Here $\mathcal H_n$ is a left $\mathcal H_C$-module and
right multiplication gives the left $\mathcal H_n$ action on
the Hom.  Addition of residual divisors is finite flat.
Indeed it is the map from a quotient by a Young subgroup to
the full symmetric quotient, so its pushforward is a direct
summand of the locally free pushforward from the ordered
product.  Thus Lemma~\ref{ms:resolution} gives local freeness
in \eqref{ms:bundle}.

To insert a cut use \eqref{ms:closed} for all allowed splits
of the marks on that block.  Postcompose each Hom with the
corresponding restriction, now equivariant for the finer
parabolic.  Use sign $(-1)^{j-1}$ if the new cut is the
$j$-th in increasing order.  Successive restrictions commute
before the signs.  Denote this complex by $\mathcal F^\bullet$.

\begin{theorem}\leavevmode\label{ms:global}
On $\operatorname{Sym}^e\mathbb G_m$ the complex
$\mathcal F^\bullet$ has an affine Hecke action with common
central character
\[
                   [1]+[Q]+\cdots+[Q^{u-1}]+D
       \quad\text{at a residual divisor } D .
\]
For each $k$, the $\mathcal H_n$-module
$\mathbb H^{e+k}(D_e,\mathcal F^\bullet)$ is the dual of
the homology of the transposed incidence complex of
Theorem~\ref{split:edge} in homological position $k$,
corresponding to geometric cohomological degree $n-1+e-k$.
The dual uses the anti-involution fixing the finite generators.
\end{theorem}

\begin{proof}
On the torus use affine coinduction in \eqref{ms:bundle}.
Restriction of a Hom to $\mathcal H_n$ identifies it with
the displayed finite coinduction by the Bernstein basis
in the proof of Theorem~\ref{spec:affine}, now with the
Laurent monomials on the left. The left version follows by
the anti-involution fixing $T_i$ and $X_j$, which preserves
\eqref{spec:bernstein}. Postcomposition with
restriction to the smaller closed product is equivariant for
the finer affine parabolic, and the same identification carries
it to the specified finite map.  The assertion on the center
follows from the symmetric functions in the $X_i$.

Finiteness, the coset basis and the K\"unneth formula show
that every term has cohomology only in degree $e$.  There
it is the finite coinduction of the tensor product of the
hooks $(w_b,1^{h_b})$.  The spectral sequence of terms
therefore identifies the hypercohomology in question with
the cohomology of this single row in degree $k$.  The local
restriction maps are all nonzero by Lemma~\ref{ms:map}.

For clarity, finite coinduction of the dual is the dual of
induction.  Writing $\omega$ for the anti-involution, the
identification carries a functional $\lambda$ on an induction
to the map $a\mapsto(m\mapsto\lambda(\omega(a)\otimes m))$.
The dual of each exterior inclusion of
Theorem~\ref{split:edge} has the same parabolic type as the
local restriction on our row, and the relevant intertwining
line has dimension one.  Thus, after identifying the simple
block modules, the two insertions for each fixed refinement
agree up to a nonzero scalar.  In the dual incidence diagram
every path from the empty face gives an injection, by
surjectivity before duality.  Both diagrams commute before
the incidence signs.  The products of comparison scalars
are consequently equal around each square and independent
of the path from the empty face.  Rescaling by these products
gives the asserted simultaneous identification and proves
the degree formula.
\end{proof}

\begin{example}[A collision in the ordered subsequence]\label{ex:collision}
Take $w=h=1$, $p=0$. The space $X$ is the union of the
two lines $\{1\}\times\mathbb P^1$ and
$\mathbb P^1\times\{1\}$. Each maps isomorphically to $D_1$.
In local coordinates $x,y$ centred at the intersection,
the completed local equation is $xy=0$ and the map to
the residual point has parameter $s=x+y$. Hence the local
algebra is
\[
              K[[s]][x]/(x^2-sx).
\]
It is free of rank two, including at $s=0$, where the fibre
has one point of length two. The restrictions of $\mathcal L$
to the two lines are both $\mathcal O(-1)$. The exact
sequence of the union gives one copy of $K$ in $H^1$ from
the intersection and no other cohomology. The corresponding
word in \eqref{ms:repetition} is $a_1^2$.
\end{example}

\section{The unitary staircase series and all its outer attachments}
\label{stair:section}

Put $G_n=\mathrm{GU}_n(q)$, with its standard unitary Frobenius
$F$ on $\mathrm{GL}_n$.  On the complete flag variety $F$ is
reversal and annihilator with the $q$-power map.  We use $F^2$ and
$Q=q^2$, so a weight $j$ has eigenvalue of absolute value $q^j$.
Write $w_0^{(n)}$ for the reversal of $n$ letters.  The effective
permutation of a word with product $w$ is $w w_0^{(n)}$.

For $t\ge2$ let
\[
 \delta_t=(t,t-1,\ldots,1),\qquad n_t=t(t+1)/2,\qquad
 H_j=2t-4j+3\quad(H_j>0).
\]
Use $\delta_0=\varnothing$, $\delta_1=(1)$, and put
\begin{equation}\label{stair:length}
 m_0=m_1=0,\qquad m_t=m_{t-2}+n_{t-2}+t-1 .
\end{equation}
Thus $m_{2r}=r(r+1)(4r-1)/6$ and
$m_{2r-1}=r(r-1)(4r+1)/6$.
The series of interest consists of the unipotent characters of
$G_{n_t+2p}$ with $2$-core $\delta_t$.  We refer to taking the
sum of their isotypic parts as projection to the series.

\subsection{Character conventions and a length test}

For the unitary character and branching conventions we use
\cite[(4.2), Lemma~4.7, Theorem~4.8 and Corollary~4.9]{DVV}.
In particular, if $\lambda$ is a partition with unipotent
character $E_\lambda$ and ordinary symmetric group character
$\chi^\lambda$, its coefficient in the Euler characteristic of
an open word of product $w$ is
\begin{equation}\label{stair:euler}
        \epsilon_\lambda\chi^\lambda(w w_0^{(n)}),
        \qquad \epsilon_\lambda\in\{1,-1\}.
\end{equation}
For a positive word this follows by specializing
\cite[Corollary~3.3.8(i)]{DMR} at the weight variable $1$.
The same formula also follows by the braid relations and the
two-stratum reduction for a repeated simple reflection, since
the factor $\mathbb G_m$ has Euler characteristic zero.
The $E_\lambda$ are self-dual, as follows from the rational
character formula.  Induction with one outer $\mathrm{GL}_1$
adds a domino with multiplicity one.  Adding a horizontal domino
preserves $\epsilon_\lambda$ and adding a vertical one reverses it.
Indeed induction on a torus inserts a $2$-cycle in the effective
permutation.  Comparison of \eqref{stair:euler} on all residual
permutations with the Murnaghan--Nakayama rule gives this sign
relation by linear independence of the residual characters.

We order the two runners of the $2$-quotient by calling the one
extending the first row of $\delta_t$ the $H$ runner and the one
extending its first column the $V$ runner.  Write $(\alpha,\beta)$
in that order.  In the characteristic-zero Harish--Chandra
equivalence the relative algebra is of type $B_p$, with
parameters $q^{2t+1}$ at node $0$ and $Q$ at nodes $1,\ldots,p-1$.
The $H$ runner has the positive node-$0$ eigenvalue at its first
box and $V$ has eigenvalue $-1$.  Indeed with the beta numbers
$\lambda_i+1-i$ the two cyclotomic parameters of \cite[(4.3)]{DVV}
are $(-q)^t$ for the runner of the leading bead and $(-q)^{-1-t}$
for the other. By \cite[Theorem~4.11(b)]{DVV} these
are the residues at the two first boxes. Multiplying both by
$(-1)^t q^{t+1}$ gives $q^{2t+1},-1$ in the stated order.  These characteristic-zero identities can
be transported to any algebraically closed characteristic-zero
coefficient field, independently of restrictions on modular
coefficients.  We number relative nodes from the unitary end.
The outer $\mathrm{GL}$ factors give the ordinary type $A$
parabolics, by transitivity of induction and the action of the
finite Hecke generators on the rational subflags.  Restriction to
one fewer unitary pair removes a box on either runner.

\begin{lemma}\leavevmode\label{stair:probe}
If an open word has a nonzero projection to the series in actual
cohomology, some subword, possibly the whole word, has a nonzero
Euler coefficient in the series.
\end{lemma}

\begin{proof}
If all subword coefficients vanish, argue by induction on the word
length.  Every proper subword has zero actual projection by
induction.  In the compact gallery all strata except the open one
are such subwords, so the open and compact cohomologies have the
same projection by localization.  On a compact gallery every
irreducible has only one degree parity by \cite[Theorem~5.1]{ZConcentration}
and purity.  Thus zero Euler coefficients force the projection
itself to vanish.
\end{proof}

\begin{lemma}\leavevmode\label{stair:pointed}
Let $n=n_t+2p$ and $g=w w_0^{(n)}$.  If
$\chi^\lambda(g)\ne0$ for some $\lambda$ with core $\delta_t$,
then $\ell(w)\ge m_t$.  If $t\ge2$ and the cycle containing $1$
has odd length $d$, then
\begin{equation}\label{stair:bound}
 \ell(w)\ \ge\ (d-1)/2+n-d+m_{t-2}.
\end{equation}
\end{lemma}

\begin{proof}
The length is the number of pairs whose order is preserved by $g$.
We induct on $n$, with the unqualified bound immediate for $t=0,1$.
Let $A$ be the cycle of $1$.  Apply Murnaghan--Nakayama to this
cycle first, choosing a nonzero residual term.  Removing an even
rim hook preserves the $2$-core.  In this case the induction
hypothesis on the other cycles suffices.  For an odd rim hook
and $t\ge2$, the residual core is $\delta_{t-2}$ or $\delta_{t+2}$.
Indeed replacing one beta number by a number of opposite parity
transfers one bead between the two runners.  The runner charges
of $\delta_t$, in odd then even order, are
$(-t/2,t/2)$ for even $t$ and $((t+1)/2,-(t+1)/2)$ for odd $t$.
The change is therefore exactly as stated.  The residual cycles
contribute at least $m_{t-2}$ by induction.

The pairs inside the odd cycle $A$ contribute at least $(d-1)/2$.
Indeed the transposition length of a $d$-cycle is $d-1$, while
the reversal of its support in induced order has transposition
length $(d-1)/2$.  Now fix any other cycle $B$, and for $i\in A$
put $D_i=\#\{j\in B:j<i\}$.  At least
\[
                  |D_i+D_{g(i)}-|B||
\]
of the pairs between $i$ and $B$ preserve their order.  This is
the absolute difference between the number initially below $i$
and the number finally above $g(i)$.  Follow the cycle from $1$,
alternating the values $D_i$ and $|B|-D_i$.  The displayed
differences sum to the total variation from $0$ to $|B|$ since
$d$ is odd.  Thus all pairs between $A$ and its complement
contribute at least $n-d$, proving \eqref{stair:bound}.  Finally
$n-d\ge n_{t-2}$, so the right side is at least $m_t+p$ by
\eqref{stair:length}.  This completes the induction.
\end{proof}

\subsection{The word and its entire central boundary}

Let $\iota_b(u)$ place a permutation or word on the middle
coordinates after adding $b$ coordinates at each end.  On
$n_t$ letters choose $w_t$ by the following recursion.  Start
with the empty words at $t=0,1$, put $a=n_{t-2}$, and on $a+1$
letters use the word
\[
       u_t=(1\oplus w_{t-2})\, (s_1\cdots s_a).
\]
Here $1\oplus w$ shifts the simple indices by one.  Set
\begin{equation}\label{stair:word}
 w_t=(s_1\cdots s_{t-1})\,\iota_{t-1}(u_t),
 \qquad w_{t,p}=(s_1\cdots s_p)\,\iota_p(w_t).
\end{equation}
The representative agrees, after inversion, with the
one for odd parts in \cite[Lemma~7.13 and \S7.14]{HeDouble}.
Indeed commuting the shifted inner word to the front gives
\[
  w_t=\operatorname{sh}_t(w_{t-2})(s_1\cdots s_{n_t-t}),
\]
where $\operatorname{sh}_t$ adds $t$ to every simple index.
The same calculation for $w_{t,p}$ replaces the shift by
$t+p$ and the last index by $n_t-t+p$. Reversal of these
strings gives the successive decreasing strings for
$(t+p,t-2,t-4,\ldots)$, ending at the last positive entry,
with an empty string for a final one.

On any interior word $u$, adding $b$ pairs and prefixing
$s_1\cdots s_b$ lengthens the effective cycle of its first
coordinate by $2b$.  Indeed, before the prefix one has $b$
outer transpositions and the interior effective permutation.
The prefix cycle $(1,\ldots,b+1)$ joins each of these
transpositions to the distinguished cycle.  The effective
permutation of $u_t$ fixes its first coordinate and has the
old effective permutation on the others.  Thus $w_{t,p}$ has
cycle lengths
\[
                   H_1+2p,\ H_2,\ H_3,\ldots
\]
with the first coordinate on the longest cycle, and word length
$m_t+p$.  Repeatedly removing the principal rim hooks gives
$|\chi^{\delta_t}(w_t w_0^{(n_t)})|=1$.  The same holds for
the extension of the first row by $2p$ boxes on the enlarged
word.  Lemma~\ref{stair:pointed} shows the words are reduced.
The unqualified length bound also proves first occurrence
$m_t$ for the cuspidal character by Lemma~\ref{stair:probe}.
This is the minimum-length setting of
\cite[Proposition~3.3.21]{DMR} and \cite[\S4.4]{LusSuper}.

\begin{proposition}\leavevmode\label{stair:vanish}
Every subword of $w_{t,p}$ omitting at least one letter of
$\iota_p(w_t)$ has zero actual cohomology in the series.  In
particular the full outer prefix compactification, with the
central $w_t$ open, has the same projection as the smooth proper
complete compactification.
\end{proposition}

\begin{proof}
First retain an uninterrupted prefix of length $b$ on an interior
proper subword $u$ of $w_t$.  Write $d$ for the cycle length of
$1$ in $u w_0^{(n_t)}$.  If a series Euler coefficient were
nonzero, one could remove a rim hook of length $d+2b$ and have
a nonzero residual character.  An even $d$ is impossible, since
the residual partition would have size $n_t-d<n_t$ and the
same core.  For odd $d$ the residual core must be $\delta_{t-2}$
by the charge calculation, so $d\le H_1$ and the residual cycles
contribute at least $m_{t-2}$.  Applying the order-preserving
pair count of Lemma~\ref{stair:pointed} to the \emph{unextended}
permutation gives
\[
 \ell(u)\ \ge\ (d-1)/2+n_t-d+m_{t-2}
              \ \ge\ m_t ,
\]
contrary to the word length of $u$.  Here $\ell(u)$ refers to
the length of its product, whether or not the subword is reduced.

If outer letters were omitted, each gap of size $r$ ending at
an omitted letter contributes an effective cycle of length $2r$.
This follows by joining the reversal pairs in that gap.  After
these even cycles have been removed, preserving the core, one
has exactly the preceding uninterrupted suffix problem, with
$b$ the number of outer letters after the last omitted letter.
Thus every such Euler coefficient is zero.  The property persists
under further deletion, proving the actual assertion by
Lemma~\ref{stair:probe}.  The last claim follows by stratifying
the central boundary by its equalities.
\end{proof}

\subsection{A rational line and the open spectrum}

Denote the open gallery for \eqref{stair:word} by $X_p$, and set
\[
          \eta_{h,v}=((h),(1^v)),\qquad h+v=p .
\]
The only nonzero Euler coefficients of $X_p$ in the series are
those of $\eta_{h,v}$, and their signs are $(-1)^{m_t+v}$.
In fact the largest possible hook in a partition with this core
has length $H_1+2p$.  Each added domino increases
$\lambda_1+\ell(\lambda)-1$ by at most two.  Equality requires
every box added to lie on the first row or column.  These are
exactly the $h$ horizontal dominoes on the row and $v$ vertical
dominoes on the column, giving the two runners displayed above.
Removal of the unique largest hook leaves $\delta_{t-2}$ and
its height has the same parity as at $p=0$.  The sign claim
follows from the domino rule for $\epsilon_\lambda$ and the fact
that at $p=0$ the cusp occurs in degree $m_t$.  For this last
fact, all proper subwords have zero projection and the coefficient
has absolute value one.  The compact gallery is smooth proper
of dimension $m_t$, so one-parity occurrence and self-duality
put the unique copy in its middle degree.

We next determine the actual projection.  We include the geometry
needed for the rank-one map in the same calculation.

\begin{lemma}\leavevmode\label{stair:line}
For $p\ge1$, take Harish--Chandra restriction along the stabilizer
of a rational isotropic line.  On its unitary Levi factor project
to the series with the same core.  The resulting cohomology of
$X_p$ is computed by a punctured line bundle over $X_{p-1}$,
with the same projection.  The whole line bundle and its zero
section occur in the corresponding open part when equality is
allowed at the first step.
\end{lemma}

\begin{proof}
Choose a rational isotropic line opposite to the fixed one.
The hyperbolic plane they span and its orthogonal complement
give an $F$-stable Levi splitting. Write $P=LU$ for the
parabolic with this choice of Levi factor, so
$L^F=\mathrm{GL}_1(\mathbb F_Q)\times G_{n_t+2p-2}$.  Encode
relative position to the fixed subflag
$0\subset A\subset A^\perp\subset K_{\rm geom}^{\,n_t+2p}$
by a word in $a<c<b$, with one $a$ for the line, one $b$ for the
last quotient and all other letters $c$ for the middle quotient.
Here $K_{\rm geom}$ is an algebraic closure of the defining finite
field.  The letters are the successive graded pieces of the flag
in these three spaces.  The final word is the reversed initial
one with $a,b$ interchanged.  Record the word at each stage.
These data give a stratification filterable by closed subsets
using the componentwise Bruhat order on parabolic orbits.

There is a projected path in the flag variety of $L$ obtained
by keeping the middle graded flag.  When the two adjacent letters
are $c,c$, a strict step is exactly a strict simple step on this
middle flag, with the same rank counted among the $c$'s.  Given
the middle step and the previous flag there is a unique lift.
For unequal letters the projected flag stays fixed.  At an
ascent the letters must swap and there is an affine line of
choices.  At a descent they can swap with a unique choice or
stay with a punctured affine line of choices.  Indeed the
two-dimensional panel quotient has either a single graded
piece or a distinguished low line.  In the second case the
low line and, when different, the old line are ordered sections
of the projective-line bundle.  This proves the assertions
including their variation in families.

For clarity we justify the cohomological effect of the Frobenius
endpoint in this description.  Over the projected unitary gallery
choose the canonical initial lift $B_*$ by interleaving the graded
flag in a fixed Levi splitting according to the initial word.
It is algebraic and $L$-equivariant.  Let $Y$ be the space of
paths with this initial lift and the prescribed projected path
and orbit words, before imposing the full endpoint.  It is the
tower just described.  Put
\[
 Z=\{(y,g):y\in Y,\ g\in U,\ g F(B_*)=B_{\rm end}(y)\}.
\]
The unipotent radical acts transitively on lifts of a given graded
flag in one orbit.  This can be seen by choosing adapted bases,
or by writing the orbit as $P/(P\cap{}^{\dot x}B)$ for the minimal
parabolic coset representative $x$.  Thus $Z\to Y$ is a torsor
under the stabilizer of $F(B_*)$ in $U$.  Pull back by the Lang
map $a'\mapsto (a')^{-1}F(a')$ on $U$.  The result is a finite
\'etale $U^F$-cover of $Z$ and maps to the original path stratum
by $(y,a')\mapsto a'y$.  The latter map is the torsor of choices
of an initial lift transporter, under the stabilizer of $B_*$
in $U$.  Both stabilizers are smooth unipotent groups of the same
dimension, as is seen from the triangular matrix coordinates.
Their affine-space fibres give identical compact degree and Tate
shifts, canonically by the trace maps.  Taking $U^F$-invariants
therefore gives the compact cohomology of $Y$, compatibly with
$L^F$ and $F^2$.  The line torus acts trivially on the cohomology
of each graded fibre. An affine-line step has only the trace
sheaf $K(-1)$ in compact degree two. For a punctured step,
localization at the two ordered sections in the projective-line
bundle gives $K$ in compact degree one, from the cokernel of
the diagonal, and $K(-1)$ in compact degree two. By successive
compact pushforward and exactness of the series projection,
the tower contributes zero on the series if its projected
gallery has zero projection. This does not require the line
bundles to be trivial.
The same construction respects the closed and open pair of a
section and its complement.

Suppose a path contributes.  By Lemma~\ref{stair:probe} choose a
subword of its projected middle steps with a nonzero series Euler
coefficient.  In the original word keep these steps and all actual
swaps of unequal letters, omitting all unequal-letter stays.
The effective permutation of this selected subword has a
$2$-cycle on the original two distinguished positions.  On the
remaining positions in induced order its restriction is exactly
the effective permutation of the chosen middle subword.
Indeed tracking positions through the swaps preserves the order
of the middle slots except at the selected middle steps, and the
final reversal interchanges the two distinguished labels.
Equivalently one can track the inverse permutation, which has
the same cycle types.

Inserting a $2$-cycle into a permutation with a nonzero coefficient
in the smaller series gives some nonzero coefficient in the larger
one.  In symmetric functions multiplication by the power sum
$p_2$ is injective and preserves each core subspace by
Murnaghan--Nakayama.  Proposition~\ref{stair:vanish} therefore
forces the selected original subword to retain the entire central
word.  Its effective cycles now consist of the odd central cycles
with the first one extended, and the even cycles belonging to the
omitted outer cuts.  A $2$-cycle must come from a singleton outer
gap, on positions $i,n+1-i$ with $n=n_t+2p$ and $1\le i\le p$.
For $i>1$ both $s_{i-1}$ and $s_i$ must have been omitted.
The distinguished letter at $i$ consequently has to stay at
both panels, each of them a descent.  This would require it to be
both smaller and larger than $c$.  Hence $i=1$, and the initial
word is $b,c,\ldots,c,a$.  The first step is a stay and all other
steps are middle steps.

This is the open parabolic orbit for the initial flag.  Its
complement has zero projected cohomology by the filtration.
The unique surviving tower is the complement of a section in an
affine-line bundle over $X_{p-1}$.  Allowing equality at the first
step restores precisely that section.  Using it as the origin
gives the claimed line bundle.
\end{proof}

\begin{theorem}\leavevmode\label{stair:open}
The actual spectrum of $X_p$ in the series consists exactly of
one copy of each $\eta_{h,v}$ with $h+v=p$, in the degree and
weight
\begin{equation}\label{stair:openpair}
          (i,j)=(m_t+2h+v,\ m_t+2h).
\end{equation}
For every $h,v\ge0$ the rank-one connecting map from the induction
of the split $\mathrm{GL}_1$ and $\eta_{h,v}$ to
$\eta_{h,v+1}$ is nonzero.
\end{theorem}

\begin{proof}
The case $p=0$ was proved above.  Assume the spectrum at $p-1$.
After restriction and projection as in Lemma~\ref{stair:line},
the sum of multiplicities in all degrees is at most $2p$.
Indeed each of the $p$ predecessors contributes at most the two
compact cohomology groups of a punctured line, with shifts
$(1,0)$ and $(2,2)$ in degree and weight.  This follows from
the localization sequence and the trace isomorphism for the line
bundle.  On the other hand the Euler calculation already forces
all $p+1$ labels $\eta_{h,v}$ in $X_p$.  The two extreme ones
have one predecessor each and each of the others has two.
This accounts for $2p$ after restriction.  Every simple in the
series for $p>0$ has at least one predecessor by the box rule.
Exact restriction and semisimplicity therefore force each indicated
label to occur once, with no additional terms.  They also force the
line-bundle bound to be an equality on every predecessor.

For $v>0$ the predecessor $\eta_{h,v-1}$ gives the two shifts
just listed.  The required Euler sign $(-1)^{m_t+v}$ selects
$(1,0)$.  For $h>0$ the predecessor $\eta_{h-1,v}$ selects
$(2,2)$ by the same reasoning.  These choices give
\eqref{stair:openpair}.

For the assertion about the connecting map, use the open
parabolic orbit in the first-step compactification in
Lemma~\ref{stair:line}.  In its closed section the rational first
line is opposite the fixed line.  These lines are one free
$U^F$-orbit, by the open Bruhat cell, and the component over
the opposite standard line is $X_{p-1}$.  Its invariants on
this orbit are the diagonal copy of each predecessor inside
the corresponding induced summand.  In the bundle localization
sequence the connecting map from the zero section is injective
on the projected cohomology since the punctured-line dimension
bound is an equality.  Extension by zero from this open parabolic
orbit commutes with the connecting maps.  On the open gallery
side it induces an isomorphism after restriction and projection,
because the other strata have vanished.  On the closed side it
is the inclusion of the indicated union of components.  This
proves nonvanishing for the original connecting map.  By degree
and weight its target from $\eta_{h,v}$ is exactly
$\eta_{h,v+1}$.
\end{proof}

\begin{example}[The first two outer pairs]\label{ex:stair}
For $t=2$ the core is $(2,1)$, $n_t=3$ and $w_t=s_1$.
For $p=2$ the word in $\mathrm{GU}_7(q)$ is $s_1s_2s_3$.
Its open spectrum in the staircase series is particularly
short. Since $m_t=1$, Theorem~\ref{stair:open} gives
\[
\begin{array}{c|c|cc}
  (h,v)&(\alpha,\beta)&i&j\\ \hline
  (0,2)&(\varnothing,(1,1))&3&1\\
  (1,1)&((1),(1))&4&3\\
  (2,0)&((2),\varnothing)&5&5
\end{array}
\]
Each multiplicity equals one. For $t=3$ the word $w_t$ is
$s_1s_2s_3$ on six letters and $m_t=3$. The same three
quotients now lie in the indicated series for
$\mathrm{GU}_{10}(q)$, with both indices increased by two.
\end{example}

\begin{example}[The staircase on ten letters]\label{ex:stairten}
Keep the ambient group $\mathrm{GU}_{10}(q)$ and change to
$t=4$, $p=0$. Here $\delta_4=(4,3,2,1)$ and
\[
 w_4=s_1s_2s_3s_5s_4s_5s_6,\qquad
 w_4 w_0^{(10)}=(1\,10\,2\,9\,3\,8\,4)(5\,7\,6).
\]
Deleting the principal rim hook of length seven leaves
$(2,1)$, whose rim hook of length three exhausts the
diagram. The two heights are three and one. The Euler
coefficient therefore has absolute value one. By
Lemmas~\ref{stair:probe} and~\ref{stair:pointed} the first
occurrence has length seven. The cuspidal label occurs
once in bidegree $(7,7)$ by Theorem~\ref{stair:open}.
A twisted Coxeter word, with one letter from each orbit
of the diagram involution, has length five. Its entire
cohomology has zero projection to this series, as does
the cohomology of any of its partial compactifications
by stratifying at the equalities.

With one outer pair we obtain a word of length eight in
$\mathrm{GU}_{12}(q)$. Its open terms in the series have
two-quotients $(\varnothing,(1))$ and $((1),\varnothing)$
in bidegrees $(8,7)$ and $(9,9)$ respectively. Allowing
equality at the first step adds both labels in $(7,7)$.
The first maps isomorphically onto its copy in $(8,7)$
by the nonzero attachment in Theorem~\ref{stair:open}.
The second survives in $(7,7)$ and $(9,9)$ since its
target in degree eight is zero.
\end{example}

\subsection{Mixed attachments}

For an exact set $D$ of outer equalities, the last cut
$i_0=\max(D\cup\{0\})$ specifies a rational isotropic subflag
of final dimension $i_0$.  Indeed the mirror step to each outer
letter is absent.  Equality imposes $V_i=F(B_0)_i$ and then
$F^2V_i=V_i$.  The flag equations give the opposite spaces as
annihilators.  On a successive quotient of this subflag the
remaining steps form the split Coxeter gallery for $F^2$, and
on the unitary quotient they form $X_{p-i_0}$. To see the
inverse, for $j\le i_0$ the absent mirror forces
\[
 V_{n-j}=F(B_0)_{n-j}=(V_j^{(q)})^\perp,\qquad
 F(B_0)_j=F^2V_j ,
\]
where the perpendicular uses the fixed anti-diagonal form.
Lift the lower quotient flags by inverse image, recover the
upper spaces by this formula and insert the middle gallery
on the unitary quotient. These are regular operations and
preserve every remaining equality locus. Varying the
subflag is Harish--Chandra induction.  The same description holds
with any of the remaining steps compactified.  In taking the
projection to the series only the corresponding central series
can contribute, by ordinary Harish--Chandra series transitivity.

On the open stratum let $e_j$ be the split arm indices and let
the center be $\eta_{h,v}$.  The degree and weight now read
\begin{equation}\label{stair:faces}
   E=h+\sum_j e_j,\qquad
   (i,j_{\rm wt})=(m_t+p+E-|D|,\ m_t+2E).
\end{equation}
Consequently the incidence differential is the only possible
differential of the raw face spectral sequence.  Removing an
internal cut is the split edge of Theorem~\ref{split:edge}.
The last cut uses the attachment of a split $L_{r,e}$ to the
central $\eta_{h,v}$.  These assertions about the maps follow
by fixing all the other rational spaces and applying localization
on the varying quotient, then inducing.  The only possible
central target is
\begin{equation}\label{stair:attach}
                   \eta_{h+e,\,v+r-e}.
\end{equation}
It has local multiplicity one.  Indeed in the finite type $A$
restriction the skew pieces of the two runners are a row of
size $e$ and a column of size $r-e$.  Their product contains
the hook $L_{r,e}$ exactly once by Pieri.  This calculation can
be made at parameter one by semisimple deformation.

\begin{theorem}\leavevmode\label{stair:mixed}
For every $r\ge1$, $0\le e<r$ and $h,v\ge0$ the actual
connecting component to \eqref{stair:attach} is nonzero.
\end{theorem}

\begin{proof}
First prove all components with $e=r-1$ and $v=0$ simultaneously
for a fixed total $p=h+r$.  The case $p=1$ is
Theorem~\ref{stair:open}.  Assume $p\ge2$ and abbreviate
$m=m_t$, $\lambda=\eta_{p-1,1}$.  Let $C_p$ be the complete
compact gallery, including the central steps, let $D_i$ denote
its divisor of equality at outer step $i$, and put
$D=\bigcup_{i=1}^p D_i$.  Write $C_0$ for the compact central
gallery.  Central boundary strata may be added or removed in
all these spaces by Proposition~\ref{stair:vanish}.

The highest possible series weight on $C_a$ is $m+2a$.
At that weight its only label is $\eta_{a,0}$, once in the
degree equal to that weight, since \eqref{stair:faces} gives
$E\le a-|D'|$ on a face with equality set $D'$.  By duality
the bottom group in degree $m$ is the same label once.
An intersection of $s$ distinct outer divisors has series
weights at most $m+2p-2s$, by the product description.
Set $j=m+2p-2$.  The restriction map identifies the series part
of $H^j(D)$ with the sum of those of $H^j(D_i)$, as follows
from the alternating intersection resolution and the preceding
bound.  Each $H^j(D_i)$ contains $\lambda$ once by
\eqref{stair:attach}.  It is the top split term tensored with
the top central series term, then induced.  The localization
sequence gives a surjection on this label
\[
     \bigoplus_i H^j(D_i)_\lambda
       \longrightarrow H_c^{j+1}(C_p\setminus D)_\lambda .
\]
The target is one copy by Theorem~\ref{stair:open}, and
$H^{j+1}(C_p)_\lambda=0$ by purity and the common degree parity
of the closed galleries.  The components of this map are exactly
the single-cut arrows at issue, since no higher intersection
contributes at that weight.  Here a subscript $\lambda$ means
the multiplicity space.

By duality the kernel of the sum of Gysin maps
\begin{equation}\label{stair:gysin}
       \bigoplus_i H^m(D_i)_\lambda(-1)
           \ \longrightarrow\ H^{m+2}(C_p)_\lambda
\end{equation}
is one-dimensional.  Its projections are the duals of the
components just considered.  We prove that a nonzero vector
in this kernel has every coordinate nonzero.

Restrict \eqref{stair:gysin} to $D_p$.  On a fixed rational
isotropic $p$-space $W$ its component is the product of the
compact split Coxeter variety $Y(W)$ and $C_0$.  In the target
retain the trivial $\mathrm{GL}(W)^{{F^2}}$ part of $H^2(Y(W))$
tensored with the cusp in $H^m(C_0)$, and induce over $W$.
This procedure is uniform over the rational $W$.
The $p-1$ sums $B_i$ of split boundary divisors of type $i$,
$1\le i<p$, give a basis of
$H^2(Y(W))(1)^{\mathrm{GL}(W)^{F^2}}$.
Indeed $H^1$ and $H^2$ of the open split Coxeter variety
have zero trivial part by the open hook formula and duality.
Localization with supports therefore identifies the invariant
degree-two group with the invariant sum of the component
classes.  In degree two the supports group is just the direct
sum of these lines by purity, since the pairwise intersections
have codimension at least two.

The self-intersection term at $p$ acts on the indicated factor by
\begin{equation}\label{stair:normal}
                    -Q\,c_1(W/V_{p-1}).
\end{equation}
In fact immediately before step $p$ the $(p-1)$-space is
$F^2V_{p-1}$, and the $(p+1)$-space is still the initial one.
The normal of equality in the projective-line correspondence is
\[
       \operatorname{Hom}
       (W/F^2V_{p-1},\,V_{p+1}/W).
\]
Transversality of the compact flag equations preserves this
normal line, and the second factor belongs to $C_0$.  Projection
to the stated summand gives \eqref{stair:normal}.
Every coefficient of $c_1(W/V_{p-1})$ in the $B_i$ basis is
nonzero.  Project to the dual projective space by the hyperplane
$V_{p-1}$ and pull back the hyperplane of spaces containing a
fixed nonzero rational vector.  On the open variety $V_{p-1}$
contains no such vector.  Indeed its successive Frobenius
translates intersect in zero, by writing them as spans of
successive iterates of a cyclic line.  On a boundary component
prescribing a rational $i$-space containing that vector the
section vanishes.  Its divisor is effective, and averaging it
over the finite linear group gives strictly positive coefficients
at every type.  This proves the assertion.

For $i<p$ transverse intersection gives restriction to
$D_i\cap D_p$ followed by its Gysin map in $D_p$.  We check
that after the specified projection this term is a nonzero
multiple of $B_i$ on the $\lambda$ multiplicity line.
First the bottom $\eta_{a,0}$ of $C_a$ restricts nontrivially
to the simultaneous equality of all its outer steps.  Its
complement has no cohomology in degree $m$ in the series by
\eqref{stair:faces}, since each of its strata has minimum
degree at least $m+1$.  Thus restriction is injective.  It
factors through equality at the last cut, where the bottom
split group is trivial and the central group is the cusp.
Apply this to $a=p-i$ in $D_i$.  It follows that the restriction
to $D_i\cap D_p$ on the summand of interest inserts the
horizontal character $\eta_{p-i,0}$ into the induction of
the trivial split character of rank $p-i$ with the cusp.
This insertion is unique up to nonzero scalar.

For the remaining projection use the relative type $B_p$
module of $\lambda$.  Its orthogonal seminormal basis is indexed
by the position of the unique $V$ box in a word of $p-1$
horizontal boxes and one vertical box, numbered from the center.
One can use the positive real form of the finite Hecke algebra
here, or extend the resulting identities to $K$.  The
type $A$ trivial eigenspace on all $p$ positions is a line,
and a nonzero vector on it has all coordinates nonzero.
Indeed at a neighboring unequal pair the seminormal off-diagonal
coefficients are nonzero, so a zero coordinate propagates to
all positions. One can also see nonvanishing from the centers
along the branching chain. Each $T_j$ for $j>0$ commutes
with every center except possibly the one at rank $j$, so
it can mix only the two positions $j,j+1$. If one such
off-diagonal entry vanished, self-adjointness would give
the other vanishing, making the span on one side a proper
invariant submodule.  Its orthogonal projection onto the subspace with
the first $p-i$ boxes horizontal is nonzero.  This projection
commutes with the finite type $A$ generators on the final $i$
positions, so it spans precisely their trivial line in that
subspace.  This is the line of the insertion just described.
Taking the adjoint shows that its projection back onto the full
type $A$ trivial line is nonzero.  This checks the
Harish--Chandra multiplicity factor of the transverse Gysin
map.  On the split geometric factor the map sends the sum of
component constants to $B_i$.  Both factors are nonzero, as
claimed.

The kernel equation projected to $D_p$ thus has, in the basis
$B_i$, one nonzero coefficient at $i$ from the $i$-th term
and a nonzero coefficient at every $i$ from the $p$-th term.
If the $p$-th coordinate vanished, all would vanish.  Otherwise
every other coordinate is nonzero.  This proves every top-arm
attachment with initial $v=0$.

Finally let $T_r(h,v)$ denote the top-arm component.  Consider
the two possible ordered split blocks of ranks $1$ and $r$
with respective indices $0,r-1$, followed by $\eta_{h,v}$.
Removing the two cuts in either order gives the same composite
up to sign.  Merging the split blocks first maps onto the
irreducible split hook of arm $r-1$ and rank $r+1$ in either
order by Theorem~\ref{split:edge}.  All nonzero local maps
are surjective onto their simple targets, and induction is
exact.  Since the singleton attachments are nonzero by
Theorem~\ref{stair:open}, the two squares give the following
equivalence.  Write $A_{r+1,r-1}$ for the rank $r+1$ attachment
of arm $r-1$.  Then
\[
 T_r(h,v)\ne0
 \quad\Longleftrightarrow\quad A_{r+1,r-1}(h,v)\ne0
 \quad\Longleftrightarrow\quad T_r(h,v+1)\ne0 .
\]
This proves all top arms.  To get any $e<r-1$, merge a singleton
with a rank $r-1$ block of arm $e$ and use the same square,
inducting on $r-e$.  This proves the theorem.
\end{proof}

\subsection{A simultaneous complex for all outer cuts}

Write $\mathcal H=\mathcal H(B_p)$ with the positive parameters
$q_s$ specified above, and simple nodes $\Delta=\{0,\ldots,p-1\}$.
The cut $i$ has type $p-i$.  For simplicity identify a set of
cuts with its set of node types when forming complements in
$\Delta$.  The two possible orders on the cuts give isomorphic
oriented complexes.

Here is an explicit reflection representation $V$ over a real
algebraic coefficient field, transported to $K$.  Use a unit
basis in the sense of vectors $g_s$ of norm one, perpendicular
at nonadjacent nodes.  Their adjacent inner products are negative
and have squares
\[
 \frac{Q}{(Q+1)^2}\quad\text{on the ordinary edges},\qquad
 \frac{q_0+Q}{(q_0+1)(Q+1)}\quad\text{on the edge at }0 .
\]
The leading principal minor on the first $j$ nodes is
\[
 D_j=\frac{1+q_0 Q^{j-1}}{(1+q_0)(1+Q)^{j-1}}\qquad(1\le j\le p).
\]
Indeed $D_1=1$, $D_2=1-(q_0+Q)/((q_0+1)(Q+1))$ when
$p\ge2$, and expansion along the last row gives
$D_j=D_{j-1}-Q D_{j-2}/(1+Q)^2$ for $j\ge3$.
This proves positive definiteness for every $q_0,Q>0$.
Set $T_s u=q_su-(q_s+1)\langle u,g_s\rangle g_s$.  On each
adjacent two-plane direct multiplication gives the braid
relation.  More explicitly the normalized product
$T_sT_t/\sqrt{q_sq_t}$ on that plane has determinant one and
trace $-1$ on an ordinary edge and $0$ at the double edge.
At the double edge the square is scalar, giving the braid of
length four.  On an ordinary edge the two generators have the
same quadratic relation, and the identity
$T_sT_t+Q^2(T_sT_t)^{-1}=-Q$ gives
$T_sT_tT_s=T_tT_sT_t$ after substitution of their inverses.
Both generators are scalar on the common orthogonal complement,
and at a single edge these scalars agree.  This verifies the
presentation.  Write $V_I=\langle g_s:s\in I\rangle$.

On an exterior power of degree $E$ use the normalized generators
$q_s^{1-E}\bigwedge^E T_s$.  The quadratic relations hold
because the negative eigenspace on $V$ is a line.  After twisting
the original series by the full sign involution
$T_s\mapsto q_s-1-T_s$, the module of $\eta_{h,v}$ is the
normalized $\bigwedge^h V$ in rank $h+v$.  To verify the label,
specialize to parameter one.  The exterior power on signed
coordinates has the positive-color row of length $v$ and the
negative-color column of length $h$.  The full sign twist
interchanges colors and transposes both partitions.  The
identification transports by semisimple deformation, as in
Theorem~\ref{split:edge}.

\begin{theorem}\leavevmode\label{stair:complex}
For every allowed set of outer cuts $S\subseteq[1,p]$ and weight
$m_t+2E$, the actual cohomology in the series, after the indicated
Hecke equivalence and sign twist, is the homology of
\begin{equation}\label{stair:complexeq}
 \mathcal C_l(S,E)=
 \bigoplus_{\substack{D\subseteq S\\ |D|=l}}
       \mathcal H\otimes_{\mathcal H_I}\bigwedge^E V_I,
 \qquad I=\Delta\setminus D .
\end{equation}
The differential removes a cut by the natural inclusion of exterior
powers and the corresponding tensor quotient, with alternating
signs.  Homological degree $l$ gives cohomological degree
$m_t+p+E-l$.  These identifications can be made simultaneously
for all $S$.  Restricting to a prescribed collection of closed
cuts is projection onto the quotient complex retaining those cuts.
\end{theorem}

\begin{proof}
The parabolic decomposition of $V_I$ is the direct sum of the
split moving spaces and one type $B$ moving space.  Its exterior
decomposition gives exactly the summands of
\eqref{stair:faces}.  For a merger of two neighboring components
the smaller moving spaces inject in the larger one, giving the
nonzero adjoint on the corresponding exterior powers.  The
relevant Hom space is one-dimensional by the exterior branching
calculation, or by the split and unitary multiplicity-one
calculations above.  Theorems~\ref{split:edge} and
\ref{stair:mixed} make every actual scalar nonzero.  For a
given summand the new exterior indices after any merger are
uniquely obtained by addition.  All paths to the empty face are
surjections to its one simple module, and the model maps agree
around every unoriented square.  As in the proof of
Theorem~\ref{split:edge}, the incidence signs and $d_1^2=0$
therefore normalize the scalar system by paths to the empty
face.  Formula \eqref{stair:faces} excludes higher differentials.
For the last assertion use the filtration of the closed
intersection by its actual equality sets.  The restriction on
the corresponding stratum is the identity for each retained
set and zero otherwise, giving precisely the asserted quotient.
There is a single filtration degree at fixed weight and total
degree, so this also describes the induced cohomology map.
\end{proof}

\begin{lemma}\leavevmode\label{stair:band}
The complex in \eqref{stair:complexeq} has homology only in
homological degrees $l\ge |S|-E$.
\end{lemma}

\begin{proof}
Put $\overline T_s=q_s^{-1}T_s$ and define
$\overline T_w$ by a reduced word.  A face $F$ of type
$D\subseteq S$ in the rank-selected Coxeter complex is a coset
$wW_I$ with $I=\Delta\setminus D$, where $w$ is its minimal
representative.  Include the empty face.  In the ordinary vector
space underlying the induced summand use the normalized coset
basis.  The copy at $F$ is identified with
$\bigwedge^E U_F$ for $U_F=\overline T_w V_I$ in $V$.
Indeed $\overline T_s$ on the exterior representation acts by
the exterior power of $\overline T_s$ on $V$.  If $F'$ is a
subface, $w=w'u$ with length additive and $u\in W_{I'}$,
so $U_F\subseteq U_{F'}$.  The differential is the signed
inclusion.  Moreover $V/U_F$ has basis the classes of
$\overline T_w g_s$ for $s\in D$.  Projection to $V/U_{F'}$
forgets just the deleted types, since $\overline T_u$ is the
identity modulo $V_{I'}$.

Resolve each coefficient by the exterior--symmetric complex
whose term in cochain degree $k$ is
\[
       \bigwedge^{E-k} V\otimes \operatorname{Sym}^k(V/U_F),
                   \qquad 0\le k\le E .
\]
The differential projects one exterior factor to the quotient
and multiplies it into the symmetric power, with the exterior
sign.  A splitting of $V\to V/U_F$ reduces exactness to the
ordinary Koszul complex of a polynomial algebra, giving
$\bigwedge^E U_F$ in degree zero only.  This resolution is
functorial under the preceding projections.

We use the facet order of \cite[Theorem~5.1]{Bjorner1984}
with extra support conditions. In the face direction fix
a monomial of the quotient basis with
support $A\subseteq S$.  The chain complex keeps the faces of
types containing $A$, with deletion of a type in $A$ set to
zero.  Order the facets $wW_{\Delta\setminus S}$ by increasing
minimal length, breaking ties arbitrarily.  The new faces of
the facet represented by $w$ have exactly the types
\[
            A\cup\operatorname{Des}_R(w)\ \subseteq D
                       \ \subseteq S .
\]
In fact the subface of type $D$ is new precisely when $w$ is
minimal in $wW_{\Delta\setminus D}$, equivalently when there is
no right descent outside $D$.  Otherwise its shorter minimal
representative gives an earlier facet.  The successive quotient
on this interval of types is the augmented simplex on the
optional types, shifted by the number of required types.  It
is acyclic unless all types are required, in which case it is
in face degree $|S|$.  Hence face homology is concentrated in
that degree.  Total homological degrees are face degree minus
$k$, proving the bound.
\end{proof}

\subsection{All initial prefixes}

For a partition $\gamma$ let $s_\gamma$ be its Schur function.
Use the Hall inner product with this orthonormal basis.  Denote
by $\mathcal B_{i,e}$ the unipotent characteristic of degree
$2e$ of the complete split Coxeter variety of rank $i$, with
$\mathcal B_{0,0}=1$ and out-of-range indices zero.  These
characters need no unknown ranks.  For $i\ge1$ they can, for
example, be calculated by
\begin{equation}\label{stair:splitpoly}
 \mathcal B_{i,e}=
 \sum_{D\subseteq[1,i-1]}(-1)^{i-1+e-|D|}
   \sum_{\substack{0\le a_j<r_j\\\sum_j a_j=e}}
       \prod_j s_{(a_j+1,1^{r_j-a_j-1})},
\end{equation}
with gaps $r_j$ of $D$.  This is \eqref{split:degree} and
smooth proper purity, since the weight-$2e$ part is in degree
$2e$ only.

\begin{theorem}\leavevmode\label{stair:prefix}
Take $S=[1,s]$ with $0\le s\le p$ and any label
$(\alpha,\beta)$ in the series.  For $0\le h\le\alpha_1$,
$0\le v\le\ell(\beta)$, put $i=p-h-v$ and
\[
 C_{h,v}(E)=
 \begin{cases}
 \langle s_{\alpha/(h)}s_{\beta/(1^v)},\,\mathcal B_{i,E-h}\rangle
                         &0\le i\le s,\\
 0&\text{otherwise}.
 \end{cases}
\]
Here the first part of the empty partition is zero.  With
$v_h=\max(0,p-h-s)$, each $h,E$ contributes
\begin{equation}\label{stair:prefixcount}
   (-1)^{v_h}\sum_v(-1)^v C_{h,v}(E)
   \quad\text{copies in}\quad
   (i_{\rm coh},j)=(m_t+2E+v_h,\ m_t+2E).
\end{equation}
These are nonnegative integers.  Add coincident contributions.
The list is exhaustive and holds for all $t\ge2$.
\end{theorem}

\begin{proof}
Use the raw face complex with the filtration by the central
horizontal count $h$, which cannot decrease under a merger.
Write $l$ for its face degree and $d=p-E-l$ for the difference
between cohomological degree and weight.  In a fixed $h$ part,
$i$ is the last cut, and the positive split blocks give
$l\le i-(E-h)$.  Thus
\begin{equation}\label{stair:lower}
        d\ \ge\ v=p-h-i\ \ge\ v_h .
\end{equation}
The case $i=0$ is interpreted as the empty face.  For a fixed
last cut $i\ge1$ all earlier cuts are allowed.  Their complex
computes the complete split variety, so the corresponding
terms after taking this homology have multiplicities
$C_{h,v}(E)$ and $d=v$.  Indeed the two runner multiplicities
after central restriction are the skew characters in the
displayed formula.  This is the ordinary Littlewood--Richardson
restriction at parameter one, transported by deformation.

We need a simultaneous comparison of the fixed-$h$ complexes.
We describe it in the dual multiplicity spaces, before sign
twisting.  Choose the tableau on the central shape
$((h),(1^v))$ with $h$ initial horizontal boxes followed by $v$
vertical boxes.  Evaluation at this tableau identifies the
central Hom space with the subspace of seminormal bitableaux
with that prefix.  In the space with just the $h$ horizontal
boxes fixed the finite Hecke algebra on $p-h$ positions acts
by
\begin{equation}\label{stair:shuffle}
 \mathcal H_{p-h}\otimes_{
        \mathcal H_{|\beta|}\otimes\mathcal H_{|\alpha|-h}}
       (S^\beta\otimes S^{\alpha/(h)}).
\end{equation}
Here the algebras in this display are of type $A$ and the skew
space denotes the finite multiplicity module on fixing the row
$(h)$.  To see the identification, take the subspace filling
all remaining $V$ boxes first, then the remaining $H$ boxes.
Its two within-color actions give the displayed two factors
by the ordinary branching rule, or directly by their seminormal
contents.  For each minimal shuffle act on this subspace by
its Hecke word.  The resulting basis is triangular by the number
of cross-color inversions.  Every leading coefficient is nonzero
since a cross-color interchange is standard and the two contents
have opposite signs.  Thus the induced map is an isomorphism.
The subspace with $v$ initial $V$ boxes after the fixed row
uses exactly the shuffles on the remaining positions together
with the prefix column subspace in $S^\beta$.  This follows by
the same triangular argument confined to the suffix.

At a singleton vertical attachment the dual map is the nested
inclusion for the extended prefix, by multiplicity-one
branching and Theorem~\ref{stair:open}.  It can be normalized
simultaneously with the other maps as follows.  Choose the
central branching inclusions by evaluation on the tableaux
above and use the split exterior maps for internal mergers.
For a block of rank $r$ attaching at fixed $h$, the arm is zero.
Its dual inclusion is forced by refinement into singleton
vertical steps, since the dual of split sign refinement is
injective.  The successive vertical boxes transform by the sign
of the corresponding finite parabolic, so the repeated inclusion
indeed factors through this sign space.  These chosen maps
commute before inserting incidence signs.  The actual singleton
normalizations differ by a scalar depending on $(h,v)$ only,
which can be absorbed by scaling the central simple successively
in $v$.  The remaining block maps are then forced by the same
squares, using fixed split normalizations.  Equivalently one may
restrict the simultaneous normalization of
Theorem~\ref{stair:complex} and choose the same central tableau
coordinates.  This comparison uses the entire nested family of
subspaces in \eqref{stair:shuffle}.

Decomposing $S^{\alpha/(h)}$ into its simple summands now expresses
the fixed-$h$ complex as a direct sum of fixed-zero complexes
with first partition of size $|\alpha|-h$, rank $p-h$,
weight index $E-h$, and cuts truncated at $\min(s,p-h)$.
The face degrees and $d$ agree under this comparison.
Induct on $|\alpha|$.  All $h>0$ parts therefore have homology
only at $d=v_h$.  The $h=0$ part has $d\ge p-s$ by
\eqref{stair:lower}.  No differential in the $h$ filtration
can occur, because it would have to increase $d$ by one while
passing to a larger $h$, where the possible $v_h$ does not
increase.  Lemma~\ref{stair:band} bounds $d$ above by $p-s$
on the total complex and hence on the surviving $h=0$ part.
This also starts the induction when $|\alpha|=0$.
We have proved concentration at $d=v_h$ for every fixed $h$.
Taking its alternating sum over the last-cut terms proves
\eqref{stair:prefixcount}.
\end{proof}

\begin{example}[A cancellation at fixed horizontal count]\label{ex:prefix}
Take $p=4$, $S=[1,2]$, $\alpha=(2,1)$ and $\beta=(1)$.
The only possible pairs $(h,v)$ in Theorem~\ref{stair:prefix}
are $(1,1),(2,0),(2,1)$. The compact factors have rank at
most two. Using $\mathcal B_1=h_1$ and
$\mathcal B_2=h_2(1+T)$ gives
\[
\begin{array}{c|c|ccc}
 (h,v)&v_h&C_{h,v}(1)&C_{h,v}(2)&C_{h,v}(3)\\ \hline
 (1,1)&1&1&1&0\\
 (2,0)&0&0&1&1\\
 (2,1)&0&0&1&0
\end{array}
\]
For instance $s_{(2,1)/(1)}=s_{(2)}+s_{(1,1)}$, so its
coefficient against $h_2$ is one. At $E=2$ the last two
rows cancel in the alternating sum for $h=2$, and the first
row survives. Subtracting $m_t$ from both indices gives the
three bidegrees $(3,2),(5,4),(6,6)$, once each.
\end{example}

\subsection{Testing a vertex and testing the final spectrum}

There are two distinct tests in the prefix calculation. At a
vertex with \(1\le i=p-h-v\le s\), set
\(e=E-h\), \(a=\ell(\alpha)\), \(B=\ell(\beta)\), and write
\[
 L_\alpha(h)=
   \begin{cases}
   a-\mathbf1_{\{h\ge\alpha_a\}}&a>0,\\
   0&a=0 .
   \end{cases}
\]
As usual a missing part is read as zero.

\begin{corollary}\leavevmode\label{extra:vertex}
For the indices in Theorem~\ref{stair:prefix} with \(i\ge1\) as
above, one has \(C_{h,v}(E)>0\) precisely when \(0\le e<i\) and
\[
 \max\{L_\alpha(h),\beta'_2,B-v\}
                \le 1+\min(e,i-1-e).
\]
For the final spectrum of a label put
\(M_{h,E}=(-1)^{v_h}\sum_v(-1)^v C_{h,v}(E)\).
Parity disjointness for the label is equivalent to constancy of
\(v_h\bmod 2\) on \(M_{h,E}>0\), and degree disjointness to
constancy of \(2E+v_h\) there.
\end{corollary}

\begin{proof}
The evaluation \(s_{\xi/\eta}(1^k)\) is positive precisely
when each column of the skew diagram has at most \(k\) boxes.
Necessity follows from the strict column condition. For sufficiency
number each column starting at one at its top. The resulting
entries weakly increase along rows since the top of a column
can only move up as one moves to the right. For \(\alpha/(h)\)
the maximum height is \(L_\alpha(h)\). For \(\beta/(1^v)\)
it is \(\max(\beta'_2,B-v)\). By Schur positivity their product
evaluates positively precisely when some constituent has at most
\(k\) rows. Apply Proposition~\ref{prf:compact} with
\(k=1+\min(e,i-1-e)\) to get the vertex test. The two remaining
claims follow from the nonnegative actual contributions in
\eqref{stair:prefixcount}.
\end{proof}

\begin{example}\label{extra:cross}
For \(s=p\) every \(v_h\) is zero and all labels satisfy parity
disjointness. For a family exhibiting both parities take
\[
  \alpha=(A,L),\qquad A>L\ge1,\qquad
  \beta=(C,1^{B-1}),\qquad C,B\ge1,\qquad s=p-A-B+1.
\]
Here \(s=L+C\). Take the two pairs
\((h,v)=(A-1,B),(A,B-1)\), and in each case \(E=h+s-1\).
Both have \(i=s\), \(v=v_h\). Both skew shapes are horizontal
strips in each pair, so the top class of \(Y_s\) gives
\(C_{h,v}(E)=1\). Smaller \(v\) would require \(i>s\) and
larger \(v\) would require the top exponent \(s-1\) in a
smaller block. Thus both terms remain, in degrees
\(m_t+2(A+s-2)+B\) and \(m_t+2(A+s-2)+B+1\), respectively.
Their weights differ by two.
\end{example}

\subsection{The width for a general set of cuts}

Retain the filtration by \(h\) in the proof of
Theorem~\ref{stair:prefix}, with \(S\) now arbitrary. For its
fixed-\(h\) complex put \(p_h=p-h\), \(S_h=S\cap[1,p_h]\),
and \(d=i_{\rm coh}-m_t-2E\).

\begin{proposition}\leavevmode\label{extra:band}
The homology at fixed \(h\) is supported in
\[
    p_h-\max(S_h\cup\{0\})\ \le d\le\ p_h-|S_h|.
\]
In particular if \(M=\max(S\cup\{0\})\le|\beta|\), every
nonzero subsequent differential from \(h\) to \(h'>h\)
satisfies
\[
                      1\le h'-h\le M-|S|-1 .
\]
\end{proposition}

\begin{proof}
The first inequality follows from the count of split blocks in
\eqref{stair:lower}. The comparison \eqref{stair:shuffle} holds
for every subcomplex obtained by retaining prescribed cut types,
since it respects all nested prefix inclusions. Apply induction on
\(|\alpha|\) as in Theorem~\ref{stair:prefix}. It suffices to
prove the upper bound for \(h=0\), the positive \(h\) bounds
following by decomposition and induction. Since at most \(h\)
cuts are lost from \(S\) to \(S_h\), all positive \(h\) pieces
have \(d\le p-|S|\). An entry above this bound at \(h=0\)
has no source in a lower filtration piece and no target in
degree \(d+1\) in any higher piece. This contradicts
Lemma~\ref{stair:band}, since \(d=p-E-l\). This argument includes
the initial case \(|\alpha|=0\). Under the additional hypothesis
every relevant \(p_h\) is at least \(M\), so \(S_h=S\).
Combine the lower bound on the source with the upper bound on
the target at \(d+1\).
\end{proof}

\begin{example}\label{extra:second}
Take \(\alpha=(A)\), \(\beta=(1^B)\), \(A\ge1\), \(B\ge A+2\),
and \(S=[1,A]\cup\{A+2\}\). At \(E=0\) only \(h=0\) occurs.
Filter by the largest cut \(i\), retaining its actual integer
value. For \(i\le A\) the exterior factor is complete and
contributes just the trivial representation in weight zero.
The vertical count \(v=p-i\) requires \(i\ge A\), leaving a
single line at \(i=A\), \(d=B\). At \(i=A+2\) the exterior
factor has precisely its last cut forbidden. In weight zero
there is just one representation of shape \((A+1,1)\) in
degree one. Indeed remove the last equality divisor from
\(Y_{A+2}\). Its weight-zero cohomology is the permutation
module on rational hyperplanes, and the restriction of the
constant line is its trivial summand. The complete variety and
the divisor are smooth proper, so higher degrees have positive
weights. Pieri now gives a single copy against
\(s_{(A)}s_{(1^2)}\). This line has \(v=B-2\) and \(d=B-1\).
No other line is available. The upper bound of
Proposition~\ref{extra:band} is \(B-1\), so the differential
from \(i=A+2\) to \(i=A\) is an isomorphism. It is a second
differential for this integer filtration. All of this occurs
inside one fixed \(h\). In contrast, the filtration by the
number of actual equalities used in
Theorem~\ref{stair:complex} has only its first differential.
\end{example}

\section{The minimum number of repetitions across diagram orbits}
\label{orbits:section}

Fix $t\ge2$, $p\ge0$, $n=n_t+2p$ and the staircase series
of Section~\ref{stair:section}. We now allow an arbitrary
word $b$ on $n$ letters. At each position either require
a strict change or allow equality. Count the position in
the word in both cases. The diagram involution $\theta$
takes $s_i$ to $s_{n-i}$. Index its orbits by
\[
 j(i)=\min(i,n-i),\quad 1\le j(i)\le R=\lfloor n/2\rfloor.
\]
Write $U(b)$ for the set of orbit indices used and set
\[
 L=|b|,\qquad x(b)=L-|U(b)|,\qquad
 R_t=\lfloor n_t/2\rfloor,\qquad x_t=m_t-R_t .
\]
Thus $x(b)$ counts occurrences after the first in each
orbit. The orbits $1,\ldots,p$ are called outer, and the
remaining $R_t$ orbits central. The central word $b^\circ$
on $n_t$ letters is obtained by deleting all outer letters
and subtracting $p$ from each remaining simple index. Write
\[
 \mathcal D_t(h)=(H_1+2h,H_2,H_3,\ldots),\qquad
 H_j=2t-4j+3
\]
with only positive parts retained. The designation of open
and closed positions is forgotten when taking a product
of simple reflections.

\begin{theorem}\leavevmode\label{orbits:main}
If the compactly supported cohomology has a nonzero projection
to the staircase series, then all central orbits are used and
\begin{equation}\label{orbits:threshold}
                  x(b)\ge x_t .
\end{equation}
At equality the projection is nonzero if and only if the
following conditions hold.
\begin{enumerate}
\item Each outer orbit occurs at most once.
\item The central word has length $m_t$ and its effective
permutation $\beta(b^\circ)w_0^{(n_t)}$ has cycle type
$\mathcal D_t(0)$.
\end{enumerate}
These conditions allow either representative of each used
outer orbit, in any order and at any places among the central
letters. They imply that the word is reduced. The bound is
attained for each support containing all central orbits.

For such a word let $J=[1,p]\setminus U(b)$ and let $S$ be
the set of outer indices occurring at closed steps. In
\eqref{stair:complexeq} take the complex for $J\cup S$
and pass to the quotient retaining exactly
\begin{equation}\label{orbits:marked}
                         J\subseteq D\subseteq J\cup S .
\end{equation}
This computes the entire series, with the same sign twist.
A face $D$ is in homological position $|D|$ and the bidegree
at index $E$ is
\[
               (m_t+p+E-|D|,\ m_t+2E).
\]
The choice of closed central steps has no effect.
\end{theorem}

We first separate the support question from the geometry.
In the combinatorial arguments the Euler projection of a
word always refers to its fully open gallery, as in
\eqref{stair:euler}. For a partly closed gallery one must
sum over its exact equality strata.
For a permutation $w$ its orbit support is that of any
reduced expression. This is well-defined by the word theorem.
To omit an orbit $i$ is to preserve both the first and last
$i$ coordinates as sets. Indeed the stabilizer of these two
intervals is the standard parabolic obtained by deleting
$s_i,s_{n-i}$, using just one deletion when $2i=n$.

\begin{lemma}\leavevmode\label{orbits:odd}
Suppose $w$ has full orbit support and
$\chi^\lambda(g)\ne0$ for $g=w w_0^{(n)}$ and a partition
$\lambda$ in the series. Let $r$ be the number of even cycles
of $g$. Then
\[
                         \ell(w)\ge m_t+p+r .
\]
If $\ell(w)=m_t+p$, then $g$ has cycle type $\mathcal D_t(p)$
and its longest cycle contains both $1$ and $n$.
\end{lemma}

\begin{proof}
Remove the even cycles first by Murnaghan--Nakayama, choosing
a term with nonzero residual character. Let their sizes be
$2a_1,\ldots,2a_r$ and put $h=p-\sum_i a_i$. Every even
removal preserves the core, so $h\ge0$. The union of the odd
cycles has size $n_t+2h>0$. In its induced order the cycle
through its first coordinate is odd. The pointed bound
\eqref{stair:bound} gives at least $m_t+h$ order-preserving
pairs inside this union. An even cycle of size $2a$ contributes
at least $a-1$ internal pairs. Indeed the transposition lengths
of the cycle and the reversal of its support are $2a-1$ and
$a$, and their product has inversion number at least the
difference.

Make a graph whose vertices are the union of all odd cycles
and the $r$ separate even cycles. Join two vertices if at least
one pair between their supports preserves order under $g$.
Every edge contributes at least two such pairs. The number
of cross inversions is even by comparing the sign on the
union with the product of the signs on the two invariant
sets. The total number of cross pairs is even as one set
has even size.

The graph is connected. Colour each position by its component.
The permutation $v=w_0^{(n)}g$ preserves order between any
two different colours. It also preserves the relative order
of two positions of the same colour in distinct runs, by
comparing them with a position of a different colour between
them. Thus $v$ preserves every maximal consecutive run as a
set. Since $g$ preserves each colour, reversal carries
every position to one of the same colour. If there were
several components, the first and last runs would have
the same size $a\le n/2$. The permutation
$w=w_0^{(n)}v w_0^{(n)}$ would preserve both, missing
orbit $a$. This proves connectedness. Counting now gives
\[
 \ell(w)\ \ge\ m_t+h+\sum_i(a_i-1)+2r=m_t+p+r .
\]

At equality with $m_t+p$, all cycles are odd. If the first
cycle has size $d$, then $n-d\ge n_{t-2}$ and the bound
\eqref{stair:bound} reads
\[
 m_t+p\ \ge\ m_t+p+\tfrac12(n-d-n_{t-2}).
\]
Thus $d=H_1+2p$, and the remaining diagram after its
removal has size $n_{t-2}$ and core $\delta_{t-2}$.
The remaining order-preserving count is exactly $m_{t-2}$.
Repeat the same pointed argument on the remaining cycles.
It uses only their odd sizes and the saturated length.
The two terminating diagrams are empty and $(1)$.
This gives the asserted list. Reversing the numbering of
the positions proves the assertion about $n$, since
the largest part is unique.
\end{proof}

\begin{lemma}\leavevmode\label{orbits:witness}
A reduced word whose open gallery has nonzero Euler
projection in the series
uses every central orbit and satisfies \eqref{orbits:threshold}.
If it attains equality and omits some orbits, let $a$ be the
largest missing one. Its middle permutation on $n-2a$ letters
has full orbit support and satisfies Lemma~\ref{orbits:odd}
at length $m_t+p-a$. Each used orbit below $a$ occurs once.
\end{lemma}

\begin{proof}
For full orbit support this is Lemma~\ref{orbits:odd}. Otherwise the
effective permutation exchanges the two end intervals of
size $a$. Their cycles are even. Removing them first leaves
a nonzero character on the interior with the same core.
In particular $n-2a\ge n_t$, giving $a\le p$. The word
is in the parabolic at the omitted orbit. Its interior
subword is reduced, has full orbit support by maximality
of $a$, and contributes at least $m_t+p-a$ to the length.
With $d$ missing orbits, the two end intervals together
contribute at least $a-d$. Thus
\[
 \ell(w)\ge m_t+p-d,\qquad |U(b)|=R_t+p-d .
\]
Equality has the indicated implications for both counts.
\end{proof}

\begin{proof}[Proof of the lower bound in Theorem~\ref{orbits:main}]
Stratify the closed steps by exact equalities. If the series
occurs, it occurs in an open stratum. By
Lemma~\ref{stair:probe} some further subword has nonzero Euler
projection. Pass to a reduced subexpression for its product
using deletion. Formula~\eqref{stair:euler} preserves the
nonzero coefficient. The resulting word $c$ is a subword
of $b$ to which Lemma~\ref{orbits:witness} applies.
Deleting letters never increases $x$. This proves the bound
and necessity of the central orbits.

We record two consequences. If $x(b)=x_t$, the letters of $b$
absent from $c$ are single occurrences of distinct outer
orbits unused by $c$. Indeed each deletion must decrease
the number of used orbits by one. Also, any word at equality
whose own Euler projection on the open gallery is nonzero
is reduced. Otherwise, passing to a reduced subexpression
for its product would have to erase a singleton orbit.
A word with a single occurrence of $s_i$ cannot have product
in the parabolic omitting $s_i$, since the factors before
and after it lie in that parabolic. This precludes such
an erasure.
\end{proof}

\subsection{Moving the outer letters with their equality loci}

We use the partition $\lambda_*=(t+2p,t-1,\ldots,1)$.
It has two-quotient $((p),\varnothing)$ with a zero part
omitted. Upon removing an even rim hook of length $2a$,
$1\le a\le p$, the resulting partition is forced to be
the corresponding first-row extension by $2(p-a)$.
Indeed the core must remain inside the diagram and hence
only boxes to its right in the first row are available.
This removal has height zero. In particular the effective
cycle type $\mathcal D_t(p)$ has nonzero coefficient on
$\lambda_*$, by the principal-hook calculation following
\eqref{stair:word}. The same holds after replacing its first
part by $2a$ and $H_1+2(p-a)$.

\begin{lemma}\leavevmode\label{orbits:transport}
Suppose a word with full orbit support has length $m_t+p$
and its open gallery has nonzero Euler projection. It can be connected to $w_{t,p}$ by
twisted cyclic shifts, commutations and length-three braid
moves involving only central letters. Each outer orbit occurs
once throughout. Deleting all outer letters leaves a shortest
central word of effective type $\mathcal D_t(0)$.
\end{lemma}

\begin{proof}
The word is reduced by the lower bound argument. Its effective
type is $\mathcal D_t(p)$ by Lemma~\ref{orbits:odd}.
Every word in this twisted class has nonzero Euler projection
on $\lambda_*$ and every representative uses all orbits,
since an omitted orbit would give even cycles. Hence the
given word and $w_{t,p}$ are minimal in their class.
All effective cycles are odd. The twisted class is elliptic,
so the result of He and Nie recalled in Section~\ref{prelim}
connects the two expressions by braid moves and twisted
cyclic shifts.

Begin at $w_{t,p}$. It uses every outer orbit just once,
and deleting the letter in any one of them, say $j$,
leaves nonzero Euler projection. In fact the first $j-1$
letters join the exterior pairs into a $2j$-cycle and
the middle has effective type $\mathcal D_t(p-j)$.
The preceding calculation on $\lambda_*$ applies.
This property persists under commutations, cyclic shifts
and braids on central letters. After deleting the designated
letter, a shift of that letter leaves the shortened word
unchanged, and any other shift is still a twisted shift.
If there were a first braid of length three involving an
outer letter, that letter would have to be the middle one
since each outer orbit occurs once. Deleting it would
give an adjacent square in a word with $x=x_t$ and
nonzero Euler projection. This contradicts reducedness.
Thus no such move is needed. Deleting all outer letters
throughout the path leaves central braid moves and cyclic
shifts, or identical words. The central length and effective
type are therefore the stated ones.
\end{proof}

\begin{proof}[Proof of the classification and comparison in
Theorem~\ref{orbits:main}]
Suppose first that the projection is nonzero at equality.
Use the reduced subword $c$ from the lower bound proof.
If its orbit support is full, apply
Lemma~\ref{orbits:transport}. Otherwise apply that lemma to
the middle word of Lemma~\ref{orbits:witness}, with $p-a$
outer pairs. The other used orbits occur once. Restoring
the deleted letters adds only missing outer orbits, once
each. This proves necessity.

For sufficiency, insert one letter of each missing orbit
in $J$ at arbitrary places and require equality at all
these new positions. Forgetting the extra flags identifies
the result with the original gallery. For the moment consider
only the underlying word of this completion. We claim its
effective type is $\mathcal D_t(p)$. Induct on $p$, starting
with the stated condition on $b^\circ$. Rotate the sole
letter of orbit one to the front, applying $\theta$ to
the moved prefix. The central word has only undergone a
twisted rotation. On removing the first letter, the word
on the middle $n-2$ coordinates therefore satisfies the
induction hypothesis. Its effective permutation has type
$\mathcal D_t(p-1)$, so has nonzero Euler projection on
the corresponding first-row extension. This middle expression
has $m_t+p-1$ letters. Its all-odd type forces full orbit
support, so Lemma~\ref{orbits:odd} bounds the length of
its product below by the same number. Equality follows,
and both ends of the middle interval belong to the longest
cycle by that lemma. In the
ambient permutation there is also the transposition
$(1,n)$. Left multiplication by either $s_1$ or $s_{n-1}$
joins it to that longest cycle. This proves the claim.
The completion has full orbit support, since an omitted
orbit would force even cycles. It is reduced by the lower
bound argument. The given word is also reduced. Indeed
one may insert the missing letters at the beginning, so
that it is a suffix of a reduced word.

Force all central positions open before using
Lemma~\ref{orbits:transport}. This has no effect in the
series. On any stratum with a central equality, deleting
a letter either loses a required central orbit or decreases
$x$ strictly below $x_t$. Subsequent deletions cannot
repair either condition. Localization gives the assertion
simultaneously on every prescribed outer intersection.

Now carry the outer conditions, strict, optional or forced,
through a sequence from Lemma~\ref{orbits:transport}.
The central braid moves give isomorphisms by the reduced
Bruhat cell description. Commuting two distant letters
interchanges two independent subspace changes, preserving
both equality loci. A twisted shift is given by
\[
 (B_0,B_1,\ldots,B_L=F B_0)
             \longmapsto (B_1,\ldots,B_L,F B_1).
\]
Here $L$ in the display denotes the completed length.
After suppressing the redundant last flag it is a cyclic
permutation with Frobenius on one factor. The old gallery
is the reduced inverse image of the new one under this
finite universal homeomorphism, also on each marked
intersection. It gives an isomorphism on cohomology
compatible with the finite group, $F^2$ and localization.
After choosing a sequence we have therefore identified
all these maps with those for the standard word.
Indexing cuts by orbit gives the same incidence signs
after the usual change of orientation on each face.
Theorem~\ref{stair:complex} gives precisely the quotient
\eqref{orbits:marked}. For nonvanishing, take $E=p-|J|$. Only $D=J$ can
contribute since the reflection space at $D$ has dimension
$p-|D|$. Its highest exterior power is a line, so induction
gives a nonzero homology group.
\end{proof}

\begin{corollary}\leavevmode\label{orbits:binomial}
Under the two conditions of Theorem~\ref{orbits:main}, let
$k=p-|J|$ and $c=|S|$. For the first-row extension
$\lambda_*$ the complete list is
\[
\begin{array}{c|c}
  \text{degree and weight}&\text{multiplicity}\\ \hline
  m_t+2(k-j)&\binom cj\quad(0\le j\le c).
\end{array}
\]
The label with two-quotient $(\varnothing,(1^p))$ occurs
once in degree $m_t+k$ and weight $m_t$ if $c=0$.
It is absent if $c>0$.
\end{corollary}

\begin{proof}
The sign twist sends the first label to the full sign
character of the relative Hecke algebra. In the exterior
power on $I$ the simultaneous sign space is nonzero
exactly in exterior degree $|I|$, where it is a line.
Indeed the $-1$-space for a simple generator on the
reflection representation is its simple-root line, and
on the normalized exterior power the $-1$ condition
requires divisibility by that root. The simple roots
in $I$ are independent. By induction adjunction the
multiplicity on a face is therefore one precisely when
$E=p-|D|$. All these faces belong to the same position
at that weight. Counting them gives the first formula.

The second label becomes the trivial character. Its
multiplicity on a face is one at $E=0$ and zero elsewhere.
For the vanishing, the common fixed space on positive
exterior powers is zero by duality of complementary exterior
powers with the top sign line, or by specialization to
the signed permutation group and the same root argument.
At $E=0$ the canonical quotient to the trivial character
on every induced summand sends the tensor of the two units
to one. This normalizes all merger maps to the identity
before incidence signs. On the sets $J\cup D'$,
$D'\subseteq S$, the complex is the shifted augmented
simplex, after reordering $J$ before $S$. It is contractible
for $S\ne\varnothing$, and otherwise has one term at $|J|$.
\end{proof}

\begin{example}[Two optional cuts and a missing orbit]\label{ex:orbitcuts}
Take $t=4$ and $p=3$ on sixteen letters. Here $m_4=7$,
$R_4=5$ and $x_4=2$. Consider the following word. Underlining
allows equality, while the absent orbit two has no step.
\[
 b=s_4\,\underline{s_3}\,s_5s_6\,\underline{s_8}\,
            \underline{s_{15}}\,s_7s_8s_9 .
\]
The central word is the word of Example~\ref{ex:stairten}.
The nine letters use seven orbits. Thus $J=\{2\}$,
$S=\{1,3\}$ and the closed central step at $s_8$ does not
affect this series. The faces for the first-row extension
$(10,3,2,1)$ are
\[
\begin{array}{c|c|c|c}
 D & E & (i,j)&\text{total multiplicity}\\ \hline
 \{2\}&2&(11,11)&1\\
 \{1,2\},\{2,3\}&1&(9,9)&2\\
 \{1,2,3\}&0&(7,7)&1
\end{array}
\]
Changing either occurrence of $s_8$ to a forced equality
annihilates the whole projection.
\end{example}

\begin{corollary}\leavevmode\label{orbits:first}
The first length of occurrence of every label with core
$\delta_t$ in $G_{n_t+2p}$ is $m_t$. The shortest words
are the central insertions of length-$m_t$ expressions
whose effective permutation on $n_t$ letters has cycle
type $\mathcal D_t(0)$. On $n_t+2p$ letters the effective
type is $(2^p,H_1,H_2,\ldots)$ up to ordering. Every
choice of closed steps gives the same projection. For
two-quotient $(\alpha,\beta)$ the sole bidegree is
$(m_t,m_t)$ with multiplicity
\[
                 \binom p{|\alpha|} f^\alpha f^\beta ,
\]
where $f^\gamma$ counts standard tableaux of shape $\gamma$,
including one empty tableau. For $t\ge4$ no word using each
diagram orbit at most once has any constituent in this
series, even if an arbitrary subset of its steps is closed.
\end{corollary}

\begin{proof}
At least $R_t$ orbits must be used. Length $m_t$ therefore
requires equality and no outer letters. The word
$\iota_p(w_t)$ realizes this case. In \eqref{orbits:marked}
only $D=[1,p]$ occurs, with $E=0$. The term is the regular
module for the type $B_p$ algebra, so each simple occurs
with its dimension. Choosing which entries go to which
diagram of a standard bitableau gives the displayed number,
unchanged by the sign twist. This dimension also occurs in
the virtual character identity of \cite[proof of Theorems~3.2
and~3.3, p.~47 after (3.4)]{BMM} for cycle length two.
Finally $m_t=m_{t-2}+\binom t2$ gives $m_t>R_t$ for $t\ge4$.
The last assertion follows from \eqref{orbits:threshold}.
\end{proof}

\begin{example}[First length in rank sixteen]\label{ex:orbitfirst}
Keep $t=4$, $p=3$, and take only the seven central letters of
Example~\ref{ex:orbitcuts}. On the two-quotient
$((2),(1))$ the multiplicity in $(7,7)$ is three,
coming from the three choices of the entry in the second
diagram. On $((2,1),\varnothing)$ it is two, coming
from the two standard tableaux of shape $(2,1)$.
In the same rank a twisted Coxeter word has eight letters,
one in each orbit. Its value of $x$ is zero and the entire
series is absent.
\end{example}

\section{Arbitrary unitary intervals and the longest possible row}\label{gu:sec}

\subsection{Sign projections and chains with prescribed levels}
\label{guch:section}

We give two elementary reductions that will remove all matrix
ranks from the boundary case of the unitary formula. They also
apply to the boundary case in type \(A\).

Let \(W\) be of type \(A_{E-1}\) or \(B_E\), with node set
\(\Delta_E=[1,E-1]\) or \([0,E-1]\), respectively. In rank
zero we use the trivial group and the empty node set. Allow
arbitrary positive Hecke parameters constant on conjugate simple
reflections. For \(A\subseteq\Delta_E\) put
\[
 U_A=\operatorname{Ind}_{\mathcal H_{\Delta_E\setminus A}}
                      ^{\mathcal H_W}\operatorname{sgn},
 \qquad
 D_R=\sum_{A\subseteq R}(-1)^{|R|-|A|}[U_A].
\]
Here every generator of a sign module acts by \(-1\). For
\(B\subseteq A\) there is the quotient \(U_A\to U_B\) induced
by the identity on sign vectors.

\begin{lemma}\leavevmode\label{guch:des}
All \(D_R\) are actual characters. The entire system of
quotients is isomorphic to the projections
\[
        \bigoplus_{R\subseteq A}D_R\longrightarrow
        \bigoplus_{R\subseteq B}D_R.
\]
The multiplicities of the \(D_R\) can be calculated in the
ordinary group at parameter one.
\end{lemma}
\begin{proof}
Use duals and the anti-involution fixing the generators. The
dual of each \(U_A\) is a subspace of the dual of the regular
module. In the basis \((-1)^{\ell(w)}T_w\) of the latter's
source, the corresponding quotient merely identifies basis
elements in the same coset \(wW_{\Delta_E\setminus A}\).
Indeed the length-additive factor on the right acts by its
sign. For each \(w\in W\) take the indicator of the coset
\(wW_{\Delta_E\setminus\operatorname{Des}_R(w)}\).
Its first nonzero coordinate in order of increasing length is
\(w\). The indicators with \(\operatorname{Des}_R(w)\subseteq A\)
belong to \(U_A^*\) and are a basis by the count of minimal
coset representatives. In particular the sum of the spaces for
proper subsets of \(A\) is spanned by the indicators with
strictly smaller descent set. Choose an invariant complement
to this sum in each \(U_A^*\), using semisimplicity. Induction
on \(|A|\) gives a direct sum decomposition by these complements
simultaneously in every space. Indeed they span by construction
and their dimensions add by the indicator count. Duality and
M\"obius inversion give the assertion. The parabolic induction
characters specialize by semisimple deformation.
\end{proof}

Let \(X\) be any finite set of points \((x,y)\) with integer
coordinates. A chain has strictly increasing \(x\) and weakly
increasing \(y\). Fix a finite set \(J\) of required values of
\(y\). Form a complex of chains meeting every level in \(J\),
in degree the cardinality of the chain. The differential deletes
one vertex with the incidence sign, omitting deletions that
lose a required level. Include the empty chain when \(J\) is
empty.

Here is a recursion for its homology polynomial \(b(X,J;z)\),
where \(z\) records degree. First test whether the required
levels alone admit a chain. If they do not, return zero.
Otherwise discard the required levels and retain the optional
points admitting an extension through all the required levels.
Order two retained points \(p<q\) if they occur in that order in
such an extension of the pair. Call the resulting poset \(L\).
All these tests can be made by taking the smallest available
\(x\) at each required level between successive prescribed
points. In particular the pair test only has to check the
intervening levels once the endpoints have passed the individual
tests. Put
\begin{equation}\label{guch:rec}
 b(X,J;z)=z^{|J|}B(L),\qquad
 B(\varnothing)=1,\qquad B(\{p\})=0 .
\end{equation}
For two or more points let \(p,q\) be the first two in order
of increasing \(y\), breaking ties by increasing \(x\), and use
\[
 B(L)=
 \begin{cases}
 B(L\setminus\{q\}) & p<q,\\
 B(L\setminus\{p\})+zB(L_{>p}) & p\not<q .
 \end{cases}
\]
All subposets in this rule carry the induced order.

\begin{lemma}\leavevmode\label{guch:levels}
Formula \eqref{guch:rec} gives the dimensions of the actual
homology in each degree.
\end{lemma}
\begin{proof}
Filter by the number of optional vertices. For a fixed chain of
optional vertices the remaining choices are nonempty subsets of
each required level, ordered strictly in \(x\) between the
prescribed bounds. They are the cells of a union of products
of simplices, with a nonempty subset of size \(a\) giving a
simplex of dimension \(a-1\). The differential at fixed optional
vertices is the cellular boundary up to the fixed signs from the
preceding levels and optional vertices. If nonempty, this union
is contractible. Adjoin the smallest possible \(x\) to the first
required subset and contract that factor linearly to this vertex.
Every cell permits the adjunction, since it only decreases the
minimum and preserves the upper bound. Continue with the next
required level, using the bounds from the fixed optional vertices
and the previously chosen minima. Thus only one line remains,
in required degree \(|J|\), for each extendible optional chain.
Such chains are exactly the chains in \(L\), since extensions
on the consecutive intervals concatenate. This also proves
transitivity of the order.

Deleting an optional vertex induces the identity on the remaining
line before signs, as a choice of one vertex at each required
level stays such a choice. On these representatives the sign
differs from the usual optional incidence sign by
\((-1)^{|\{j\in J:j<y\}|}\) at a vertex of height \(y\).
Rescale a chain by the product of these signs over its vertices.
There is only one required degree, so this computes the desired
homology by the augmented chain complex of \(L\), shifted by
\(|J|\).

The deletion rule holds for every induced subposet. If \(p<q\),
the link of \(q\) is a cone on \(p\), since \(p\) is its only
possible predecessor and precedes all its successors. Deleting
\(q\) preserves homology. If \(p\not<q\), then every successor
of \(p\) is a successor of \(q\). Indeed, after starting at \(p\)
and passing greedily through the required levels below \(y_q\)
and above \(y_p\), the last \(x\), or \(x_p\) if there are no
such levels, is at least \(x_q\). Otherwise the pair would
extend. Any continuation to a successor of \(p\) lying later
in the list therefore works from \(q\) as well, after discarding
the intervening required levels below \(y_q\). Consequently the
inclusion of the link \(L_{>p}\) in the deletion of \(p\)
is null-homotopic on augmented chains by adjoining \(q\).
The cone exact sequence gives the second rule, including the
case of an empty link.
\end{proof}

\begin{corollary}\leavevmode\label{guch:split}
In Theorem~\ref{mid:top}, for the transposed split label
\((u,\nu)\), put
\[
 X=\{(x,y):1\le x<u,\ 0\le y\le e,\ x+y\in S\}.
\]
Use type \(A_{e-1}\) in Lemma~\ref{guch:des}. The multiplicity
in degree \(n-1+e-l\) and weight \(2e\) is
\[
       \sum_{R\subseteq[1,e-1]}
         \langle S^\nu,D_R\rangle\,[z^l]b(X,R;z).
\]
\end{corollary}
\begin{proof}
Record at every cut the cumulative unmarked and marked counts
\((x,y)\). Each split block has at least one unmarked position,
so the decorated faces are exactly the chains just described.
The parabolic on the marked positions has cuts at the distinct
interior values of \(y\). Applying Lemma~\ref{guch:des} to the
sign projections keeps a given summand precisely while every
level in its index set is met. Lemma~\ref{guch:levels} finishes
the calculation.
\end{proof}

\subsection{The maximal vertical length for arbitrary unitary cuts}
\label{gurow:section}

Keep \(E\) fixed and put \(u=p-E\). We use the original
two-quotient \((\alpha,\beta)\) to state the answer. The
global sign twist of Theorem~\ref{stair:complex} changes it to
the positive colour \(V\) of shape \(\beta'\) and the negative
colour \(H\) of shape \(\alpha'\). In these conventions the
central module \(N_{h,v}\) has a positive row of size \(v\)
and a negative column of size \(h\). Write \(P_a\) for a
trivial type \(A\) module and \(E_b\) for a sign module. The
split factors after twisting are \(M_b(a+b)\) of shape
\((a,1^b)\), with \(a\ge1\), as in \eqref{mid:PE}. We number
the factors from the unitary end. Thus an indexed face consists
of
\begin{equation}\label{gurow:list}
 N_{h,v},\quad M_{e_i}(a_i+e_i)\quad(1\le i\le l),
 \qquad v+\sum_i a_i=u,\quad h+\sum_i e_i=E .
\end{equation}
In particular \(\ell(\beta)\le u\) is necessary. Indeed,
restricting each split hook to the two colour groups gives
positive shapes with first row at most \(a_i\), and these
first rows add as upper bounds. This restriction rule follows
by deformation from the ordinary signed permutation group.

\begin{theorem}\leavevmode\label{gurow:answer}
Suppose \(\ell(\beta)=u\) and put
\(\gamma=(\beta'_2,\beta'_3,\ldots)\).
For arbitrary \(S\subseteq[1,p]\) put
\[
 X=\{(x,y):1\le x\le u,\ 0\le y\le E,\ x+y\in S\}.
\]
Use type \(B_E\) in Lemma~\ref{guch:des} and write
\(\chi_{\gamma,\alpha'}\) for its character with positive
shape \(\gamma\) and negative shape \(\alpha'\). At weight
\(m_t+2E\) the multiplicity in degree \(m_t+p+E-l\) is
\begin{equation}\label{gurow:answerformula}
 \sum_{R\subseteq[0,E-1]}
     \langle\chi_{\gamma,\alpha'},D_R\rangle\,
       [z^l]b(X,\{E-j:j\in R\};z).
\end{equation}
In particular this is a nonnegative recursion independent of
both Hecke parameters.
\end{theorem}

We first give a type \(A\) observation about the actual
intertwiners. We work with invariant positive forms for real
positive parameters, with each Hecke generator self-adjoint.
For a type \(A\) induction from a standard parabolic algebra
\(\mathcal H_I\), let \(\pi_I\) keep just the Hecke basis
elements in that parabolic. Use the form
\[
 \langle x\otimes v,y\otimes w\rangle
      =\langle v,\pi_I(x^*y)w\rangle,\qquad T_a^*=T_{a^{-1}}.
\]
Indeed the coefficient-of-one trace satisfies
\(\operatorname{tr}(T_{a^{-1}}T_b)=
\mathbf1_{a=b}Q^{\ell(a)}\) by the Hecke multiplication rule.
Therefore \(\pi_I\) is the orthogonal projection and a
parabolic bimodule map. Minimal cosets are orthogonal with
the form multiplied by \(Q^{\ell(a)}\) on the \(T_a\)-coset,
by length additivity. These forms are compatible with
transitivity. For a shortest block shuffle \(\tau\) from
the parabolic \(I'\) to \(I\), one has
\[
   \pi_{I'}(T_{\tau^{-1}} x)=
         \tau^{-1}\bigl(\pi_I(xT_{\tau^{-1}})\bigr)
\]
where the right-hand \(\tau^{-1}\) renames parabolic
generators. This follows by pairing with each basis element
of \(\mathcal H_{I'}\) under the trace and using
\(T_\tau T_b=T_{\tau b\tau^{-1}}T_\tau\), with additive
lengths. Hence the adjoint of the interchange in
\eqref{mid:braid} uses \(T_{\tau^{-1}}\) with the same scalar
normalization. The conclusions
over real algebraic parameters carry over by extension of the
coefficient field.

For positive \(a_i\) and nonnegative \(e_i\) put
\[
 a=\sum_i a_i,\quad b=\sum_i e_i,\quad
 M=\mathop{\star}_i M_{e_i}(a_i+e_i),\qquad
 R_0=\mathop{\star}_i E_{e_i}.
\]
Choose \(z_i\ne0\) on the \(P_{a_i}\otimes E_{e_i}\) line
in the corresponding hook, and write \(z_M\) for their tensor
on the identity coset. Let \(w\) be the shuffle moving all
the \(a_i\)-intervals to the beginning, retaining both orders.

\begin{lemma}\leavevmode\label{gurow:evaluation}
Suppose \(W\) is a type \(A\) module of rank \(b\) and
\(J:P_a\star W\to U\) is surjective and an isomorphism on
the part of first row \(a\). Suppose also that \(J\) on the
identity coset is an isometric inclusion of \(W\) in \(U\).
Then
\[
 f\longmapsto \operatorname{pr}_{W} T_w f(z_M)
\]
identifies \(\operatorname{Hom}(M,U)\) with
\(\operatorname{Hom}(R_0,W)\), the latter evaluated on its
sign generators on the identity coset. Here the projection is
orthogonal and the Hom spaces are taken in their respective
type \(A\) ranks.
\end{lemma}
\begin{proof}
Use the collection map \(C:M\to P_a\star R_0\) of
\eqref{mid:collect}. By Lemma~\ref{mid:stable}, applied with
each truncation at its displayed rank, this is an isomorphism
on first row \(a\). Its adjoint on the identity generator
\(1\otimes z_{R_0}\) of \(P_a\star R_0\) is a nonzero scalar
times
\[
                   e(P_a)T_w z_M ,
\]
where \(e(P_a)\) is the trivial projector on the first \(a\)
positions. In fact, the adjoint of multiplying the trivial
factors is the sum over their minimal shuffles, hence the
trivial projector up to scalar. The adjoints of the successive
interchanges in \eqref{mid:braid} give the positive braid
sorting the unmarked positions to the front, since
\(T_x^*=T_{x^{-1}}\). The adjoint of each local inclusion in
\eqref{mid:PE}, restricted to its hook, maps the identity
generator to a nonzero vector on the indicated line. It is
nonzero because that generator generates the entire induction.

The constituents of \(M\) have first row at most \(a\), and
those of \(P_a\star W\) have first row at least \(a\). Thus
there is a unique \(g:R_0\to W\) with
\begin{equation}\label{gurow:factor}
                J^* f=(1\star g)C .
\end{equation}
Indeed, Pieri identifies the first-row-\(a\) part of
\(P_a\star Z\) with the summands of \(Z\) of first row at
most \(a\), prefixing \(a\) to their shapes. All shapes in
\(R_0\) satisfy this bound, as \(R_0\) is a product of at
most \(a\) sign factors. This proves existence and uniqueness
and shows that \(f\mapsto g\) is an isomorphism.

Let \(i:R_0\to P_a\star R_0\) be the identity-coset inclusion.
The endomorphism
\[
                        i^*CC^*i
\]
of the rank-\(b\) module \(R_0\) is positive definite. If its
kernel contained a nonzero simple \(Z\), then \(C^*\) would
kill the submodule \(P_a\star Z\) generated by \(iZ\), which
has a nonzero first-row-\(a\) part. This contradicts the
isomorphism on that row. Now evaluate \eqref{gurow:factor}
after \(C^*i\) and project to the identity coset. The left
side on \(z_{R_0}\) is the vector in the lemma up to the
nonzero scalar above, since projection to \(W\) absorbs
\(e(P_a)\). The right side is \(g\,i^*CC^*i\) on that
generator. This proves the lemma, including the empty product.
\end{proof}

For the proof of Theorem~\ref{gurow:answer} write \(L\) for
the twisted simple of positive shape \((u,\gamma)\) and
negative shape \(\alpha'\). In the orthogonal seminormal
bitableau model let \(L^\circ\) be the subspace with the
first \(u\) entries in the positive row. The remaining
positions carry the type \(B_E\) simple of shapes
\((\gamma,\alpha')\) with parameters \(q_0/Q,Q\). Indeed
the positive contents of the remaining boxes are multiplied
by \(Q^{-1}\) on accounting for the removed row, and the
negative contents are unchanged. Equivalently, on this
subspace the new initial generator is the Murphy element
\[
         Q^{-u}T_u\cdots T_1T_0T_1\cdots T_u
\]
if \(E>0\), and the other generators are the shifted ordinary
ones. The seminormal formulas on consecutive entries are
exactly those for the residual bitableaux.

For the indexed face \eqref{gurow:list}, take
\(z_0\in N_{h,v}\) to be the tableau \(V^vH^h\). Let
\(w_D\) sort all the unmarked intervals of
\(V^vH^h,P_{a_1}E_{e_1},\ldots,P_{a_l}E_{e_l}\) to the
front, preserving the orders as before. Write \(e_u\) for
the projection to \(L^\circ\). On the dual multiplicity
space, with maps from the face induction to \(L\), set
\begin{equation}\label{gurow:psi}
       \Psi_D(f)=e_uT_{w_D}\,f(z_0\otimes z_M).
\end{equation}
All identity cosets are understood.

\begin{proposition}\leavevmode\label{gurow:functor}
The map \eqref{gurow:psi} is an isomorphism onto the
multiplicity space in \(L^\circ\) of the sign representation
of the parabolic
\[
             B_h\times\mathfrak S_{e_1}\times\cdots
                       \times\mathfrak S_{e_l},
\]
evaluated on a generator. After rescaling simultaneously for
all indexed faces, the maps inserting cuts are the natural
inclusions of sign spaces, with incidence signs.
\end{proposition}
\begin{proof}
First evaluate at \(z_0\) only. This identifies the original
multiplicity with \(\operatorname{Hom}(M,U)\) where \(U\)
is the continuation space after \(V^vH^h\) in \(L\).
Inside \(U\) let \(W\) have the next \(a=u-v\) entries
continuing the positive first row. The inclusion adjoints to
a surjection \(J:P_a\star W\to U\). To see surjectivity,
start with the row extension first, followed by the other
boxes in their intended order. Any allowed interleaving is
obtained by moving these other boxes left, one position at
a time, through the row extension. Both orders at each such
interchange are standard, so its off-diagonal coefficient is
nonzero. Induction on the shuffles proves the assertion.

The map \(J\) is an isomorphism on first row \(a\). In fact
the ordinary type \(A\) characteristics of \(U,W\) are
\[
 s_{(u,\gamma)/(v)}s_{\alpha'/(1^h)},\qquad
 s_\gamma s_{\alpha'/(1^h)},
\]
respectively, by restriction on the two colours. In the
first skew character every constituent has first row at
least \(u-v\), by removing a horizontal strip of size \(v\).
Equality requires removing all \(v\) boxes from the first
row, leaving \((a,\gamma)\) if it is a partition. Exactly
the same first-row-\(a\) part arises in \(s_{(a)}s_\gamma\)
by Pieri. Multiplication by the remaining skew character
cannot decrease the first row. This proves the claim.

Factor the sorting shuffle by first sorting the outer blocks
as in Lemma~\ref{gurow:evaluation} and then moving their
\(a\) unmarked positions across \(H^h\). The second shuffle
acts just on these \(a+h\) positions. Only \(W\) can
contribute after \(e_u\), because those positions must
contain all \(a\) missing boxes of the positive first row.
On \(W\) every interchange of an \(H\) and a \(V\) has a
nonzero off-diagonal coefficient. Only the term making all
the interchanges can give \(V^uH^h\), by inversion count.
Its coefficient depends only on the two strings and is
nonzero. Thus \eqref{gurow:psi} is precisely the evaluation
of Lemma~\ref{gurow:evaluation} followed by this nonzero
scalar and the identification of continuations. After
removing \(V^u\), the prefix \(H^h\) is the sign character
of \(B_h\). This proves the isomorphism.

We check all arrows before restoring the incidence signs.
When two neighbouring split blocks merge, factor the finer
sorting shuffle as the local sorting of those two blocks
followed by the coarser sorting shuffle. Lengths add, since
the two operations cross disjoint sets of pairs. Before the
second shuffle we may project onto the trivial character on
the locally collected unmarked positions. Indeed its internal
generators pass through the second shuffle by the braid
identities, and \(e_u\) absorbs the resulting trivial
projector. In the merged hook this projection is a line,
the \(P_{a_i+a_{i+1}}\otimes E_{e_i+e_{i+1}}\) line, by
Pieri. The projected local merger on the finer generator is
nonzero by Lemma~\ref{gurow:evaluation} applied with \(U\)
the merged hook, \(W\) its sign line and \(J\) the usual
projection from the trivial times the sign. The merger is
nonzero by Theorem~\ref{split:edge}. Hence this arrow in
\eqref{gurow:psi} is the inclusion of the coarser sign space
times a nonzero scalar.

At a central merger the same factorization uses first the
shuffle of \(H^h\) with the \(a_1\) unmarked positions.
The subsequent shuffle fixes the first \(v+a_1\) positions
pointwise, so one may project there to the positive row.
In \(N_{h+e_1,v+a_1}\) this leaves just the tableau
\(V^{v+a_1}H^{h+e_1}\). The local scalar is nonzero by the
isomorphism just proved, applied to this central target and
one outer block, since its local attachment is nonzero by
Theorem~\ref{stair:mixed}. This argument also covers \(v=0\)
or \(h=0\).

All these scalars were computed inside the merged local
factor and are independent of the ambient \(L\). To see
simultaneous compatibility, take \(L=N_{E,u}\), whose
residual module is the full sign. Every sign space is now
one-dimensional and every inclusion is the identity. The
incidence squares therefore give equality of the two scalar
products around every square. From any indexed face, removing
all cuts gives the same index at the empty face, and all
orders of removal differ by such squares. The products along
these paths give the required rescalings for all \(L\)
and all \(S\).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{gurow:answer}]
Read the cuts in physical order from the outside. At each
cut record the numbers \(x,y\) of unmarked and marked
positions already used. The conditions \(a_i\ge1\) and
\(e_i\ge0\) identify the indexed faces with chains in
\(X\). The central counts are the two remaining differences.
The nodes missing from the sign parabolic in
Proposition~\ref{gurow:functor} are exactly the distinct
values \(E-y\) in \([0,E-1]\). This includes node zero if
the initial marked block has size zero and \(E>0\).
Deleting a cut removes a missing node only when its last
occurrence disappears. Lemma~\ref{guch:des} now separates
the diagram by \(R\), and Lemma~\ref{guch:levels} computes
the resulting chain homology. The degree convention is that
of Theorem~\ref{stair:complex}.
\end{proof}

\begin{example}[A disconnected set of integer points]\label{ex:levels}
Let $p=5$, $E=2$, $S=\{1,3\}$ and
$(\alpha,\beta)=((2),(1^3))$. Here $u=3$, $\gamma$ is
empty and $\chi_{\gamma,\alpha'}$ is the full sign of type
$B_2$. By reciprocity it occurs once in each $U_A$, hence
only $D_\varnothing$ contributes to \eqref{gurow:answerformula}.
There are no required levels. The four vertices and the two
possible chains of size two are shown below, with $x$ increasing
to the right.
\begin{center}
\begin{tikzpicture}[x=2.5cm,y=.95cm,>=stealth,thick]
  \foreach \x/\y in {1/0,1/2,2/1,3/0}
    \node[draw=ink,rounded corners=3pt,fill=ink!5,inner sep=4pt]
          (p\x\y) at (\x,\y) {$(\x,\y)$};
  \draw[->,ink] (p10)--(p21);
  \draw[->,ink] (p10)--(p30);
\end{tikzpicture}
\end{center}
The point $(1,2)$ is isolated. The other component is a tree.
The augmented chain complex thus has one line at cardinality
one, giving one copy at $(m_t+6,m_t+4)$.
\end{example}

\subsection{Unitary intervals away from the maximal row}
\label{guint:section}

We retain \(u=p-E\) and return to the original partition
convention for the multiplicity formula. For a nonempty exact
cut set \(D\), let \(r_1,\ldots,r_l\) be the successive split
ranks numbered from the centre outwards, so \(l=|D|\),
\(\sum r_i=\max D\), and \(r_l=\min D\). Write
\[
 v=p-h-\max D,\quad
 B_{h,\mathbf e}(D)=
 \left\langle
      s_{\alpha/(h)}s_{\beta/(1^v)},
      \prod_{i=1}^l s_{(e_i+1,1^{r_i-e_i-1})}
 \right\rangle .
\]
Inadmissible skew diagrams and negative \(v\) give zero.

\begin{theorem}\leavevmode\label{guint:answer}
Suppose \(\ell(\beta)<u\) and \(S=[a+1,b]\) with
\(0\le a\le b\le p\). For each \(0\le h\le\min(E,\alpha_1)\)
and \(0\le z\le E-h\) put
\[
 d(h,z)=\max(0,p-h-b)+\max(0,a-z).
\]
The contribution of this pair at weight \(m_t+2E\) is
\begin{equation}\label{guint:answerformula}
 \sum_{\varnothing\ne D\subseteq S}
   (-1)^{u-|D|-d(h,z)}
   \sum_{\substack{\sum e_i=E-h,\ e_l=z\\0\le e_i<r_i}}
      B_{h,\mathbf e}(D)
 \quad\text{in degree}\quad m_t+2E+d(h,z).
\end{equation}
Each contribution is nonnegative and all multiplicities are
obtained by addition. Together with Theorem~\ref{gurow:answer}
this treats every interval and every two-quotient.
\end{theorem}

\begin{proof}
The empty face has zero multiplicity, since its only label is
\(\eta_{E,u}\). On the other faces filter by the sum of \(h\)
and the outermost mark count \(z=e_l\). Both counts can only
increase under a merger, so the associated complex is a direct
sum by pairs \((h,z)\). The excess degree is
\[
                  d=i_{\rm coh}-m_t-2E=u-l.
\]
We will prove concentration at \(d(h,z)\) on each pair.

\smallskip\noindent
\emph{Restriction to two colours.}
Use the category of sequences of type \(A\) Hecke modules and
its induction product \(\star\) from \eqref{mid:PE}. In its
two-colour analogue a term has ranks \((j,k)\) and algebra
\(\mathcal H_j\otimes\mathcal H_k\), in the order \(V,H\).
Use induction separately in each colour and total rank \(j+k\).
Write
\[
    (\Delta X)_{j,k}
    =\operatorname{Res}_{\mathcal H_j\otimes\mathcal H_k}X_{j+k},
    \qquad \mathcal P=\Delta P=P\boxtimes P .
\]
The functor \(\Delta\) respects products. Indeed the summand
of \(\Delta(X\star Y)\) for prescribed colour counts in each
factor is obtained by applying the shortest shuffle putting
the two \(V\) intervals first, using
\(\overline T_w=Q^{-\ell(w)}T_w\). Within each colour take
the remaining induction cosets. This gives an isomorphism
\(\Delta X\star\Delta Y\simeq\Delta(X\star Y)\) by the
length-additive double coset decomposition. These identifications
are associative since the shuffles for any number of factors
sort the same pairs once each. The normalization makes
multiplication in \(\mathcal P\) the ordinary trivial projection
in each colour.

Set \(v_0=\max(0,p-h-b)\) and take the right module
\[
                  Z=P^{\ge v_0}\boxtimes\mathbf k
\]
over \(\mathcal P\), where the second factor uses the
augmentation. At fixed \(h\) the diagram on a face, after
twisting, is the multiplicity of
\(S^{\beta'}\boxtimes S^{\alpha'/(1^h)}\) in
\begin{equation}\label{guint:diagram}
 (P_v\boxtimes\mathbf k)\star
       \mathop{\star}_i\Delta M_{e_i}(r_i).
\end{equation}
Internal mergers use \(\Delta\) of the split maps, and
merging an unmarked adjacent block into the centre uses the
action on \(Z\). To justify the assertion about maps, work in
the dual multiplicities. Evaluate the central map on the
tableau \(H^hV^v\). The continuation is the induction in
\eqref{stair:shuffle}, now twisted, with the remaining \(V\)
entries sorted before the remaining \(H\) entries. The minimal
shuffle construction there applies to the twisted generators
as well, since the cross-colour off-diagonal coefficients are
nonzero. Projecting to the identity coset gives Frobenius
reciprocity. In the \(V\)-factor this uses
\(\operatorname{Hom}_{\mathcal H_v}(P_v,S^{\beta'})
=S^{\beta'/(v)}\). This proves \eqref{guint:diagram} and the
internal maps by naturality.

For a central attachment preserving \(h\) the adjacent block
is \(P_r\). Before projection to the identity coset, the dual
map inserts \(r\) initial \(V\) entries continuing the row.
Indeed this is the unique continuation inside \(N_{h,v+r}\).
It occurs with nonzero scalar by Theorem~\ref{stair:mixed}.
These scalars may all be set to one by normalizing the
successive singleton extensions and comparing with refinement
of a trivial block into singletons. Every such refinement is
injective in the dual diagram, and the incidence squares
commute before signs. For the projection, suppose some
\(H\) positions have been assigned to this first split block
in the double coset decomposition. Its sorting shuffle moves
at least one of the initial \(r\) positions beyond the entire
\(V\)-interval. In the image all \(r\) entries there are
initially \(V\). When one of them crosses another \(V\) its
colour is unchanged, and on crossing an \(H\) to the right
the two coset letters \(VH\) go to \(HV\) with no stay
term. Thus every resulting term has a \(V\) in the
\(H\)-interval, and identity-coset projection kills it.
When the block is all \(V\) the shuffle across the following
factors is empty and the projection is exactly the inclusion
for extending the row. Dualizing gives the action of \(Z\)
claimed above.

\smallskip\noindent
\emph{Linear resolutions and the surviving row.}
We record the needed extension of Lemmas~\ref{mid:linear}
and~\ref{mid:stable}. Start with \(Z\) and append, in
order, the factors
\[
         Y_i=\Delta M_{c_i}^{\ge t_i},\qquad
         g_i=\max(t_i,c_i+1)\ \ (c_i>0),\quad
         g_i=t_i\ \ (c_i=0).
\]
Omit free factors with \(c_i=t_i=0\), and put
\(g=v_0+\sum_i g_i\), \(c=\sum_i c_i\).
The iterated derived balanced product over \(\mathcal P\)
has its positive homology in degree \(j\) supported in total
rank \(g+j\). Its degree-zero product is linear of generating
rank \(g\). In rank \(n>g\) the ordinary product has only
positive shapes of first row \(n-c\). More precisely the
remaining positive shape and the entire negative shape have
the multiplicities of
\begin{equation}\label{guint:tails}
                      \mathop{\star}_i\Delta E_{c_i}.
\end{equation}

Here are the details. The module \(Z\) is linear by taking
the external product of the linear resolutions of the
truncated trivial sequence and the augmentation module.
The exact monoidal functor \(\Delta\) sends the free
resolutions and contraction sequences of Lemma~\ref{mid:linear}
to free resolutions and contraction sequences over
\(\mathcal P\), with the same generating ranks. In particular
the proof of that lemma applies from the starting right
module \(Z\). Explicitly, for any linear right module of
generating rank \(g_0\), positive Tor against an untruncated
\(\Delta M_c\) for \(c>0\) is Tor against the augmentation
shifted by \(c+1\) via contraction. A truncation at
\(g_1\ge c+1\) has deleted quotient in ranks at most
\(g_1-1\). The long exact sequence and the normalized bar
lower bound therefore place positive Tor in rank
\(g_0+g_1+j\). The same argument works for truncations of
\(\mathcal P\) itself. The two orders of taking Tor with
the augmentation as a third factor now give linearity of
the ordinary product, exactly as in Lemma~\ref{mid:linear}.
The argument uses only total rank, since a module in one
total rank is annihilated by the positive augmentation ideal.
Induction gives the derived support assertion.

For the row assertion induct on the list and then on its last
mark count. The empty list gives \(Z\), with a single positive
row above its generating rank. Write \(Z'\) for the preceding
ordinary product of generating rank \(g_0\), and \(s\) for the
last mark count. In rank \(n>g\) removing the last truncation
does not change the product by the deleted-quotient bound
above. For \(s=0\) this proves the induction step. Otherwise
put \(Y'=\Delta M_{s-1}\) for \(s>1\) and
\(Y'=\Delta P_+\) for \(s=1\). Contraction gives in that rank
an exact sequence
\[
 0\longrightarrow Z'\otimes_{\mathcal P}\Delta M_s
   \longrightarrow Z'\star\Delta E_s
   \longrightarrow Z'\otimes_{\mathcal P}Y'\longrightarrow0 .
\]
The Tor term is zero since its possible rank is
\(g_0+s+1\le g\). In the middle term \(Z'_{n-s}\) is above
its generating rank. Its positive row has length \(n-c\).
The two-colour sign induction adds vertical strips, so the
positive row stays unchanged or increases by one. The
summands where it increases are precisely the character of
the last term, by the induction hypothesis on \(s\).
Indeed, removing the added first-row box from the positive
strip changes the two-colour sign factor from
\(\Delta E_s\) to \(\Delta E_{s-1}\), summing over both
strip sizes. No partition inequality is lost, since the
preceding tails have first row at most the number of
preceding factors and \(n-c\) exceeds the total number of
factors. The remaining summands have the tails
\eqref{guint:tails}. This proves the row assertion.

\smallskip\noindent
\emph{The two filtrations.}
At fixed \(h,z\) record the positive mark counts of the
intermediate split blocks from the centre outwards, followed
by \(z\) for the outermost block even if \(z=0\). Filter by
the length \(k\) of this list, which cannot increase. At
fixed length the list does not change under the remaining
differential. For one list \(c_1,\ldots,c_k\), all other
blocks are nonempty unmarked blocks. Thus the complex is the
iterated bar calculation just proved, with \(t_i=0\) for
\(i<k\), \(t_k=a+1\), and starting module \(Z\), taken in
total rank \(n=p-h\). This uses exactly the interval
conditions \(v\ge v_0\) and \(r_l\ge a+1\).
As in \eqref{mid:bar}, each bar direction differs from the
incidence differential by a fixed sign accounting for the
preceding retained blocks, absorbed by rescaling according
to the lengths of the unmarked strings.

With \(j\) unmarked intermediate blocks one has
\[
 l=k+j,\qquad c=E-h,\qquad
 g=c+k+v_0+\max(0,a-z),\qquad n-c=u .
\]
If \(j>0\), homology forces \(n=g+j\). If \(j=0\), the
same equality is necessary, since \(n<g\) is impossible and
\(n>g\) requires \(\beta'_1=u\), excluded by hypothesis.
In either case \(d=u-l=d(h,z)\). No further differential
at fixed \(h,z\) is possible. To retain the two separate
inequalities on transfers, split off contractible pairs of
the fixed-\((h,z)\) differentials by semisimplicity. In
eliminating a pair, a new matrix entry is the previous entry
minus a composite through the inverse of the cancelled block.
This inverse preserves both indices, whereas every other
factor weakly increases each index. Hence all remaining
arrows weakly increase both \(h\) and \(z\). In particular
a strictly increasing path cannot return to its starting
pair, so these cancellations retain the fixed-pair homology
spaces as terms. Any remaining arrow would increase \(d\)
by one, whereas \(d(h,z)\) is nonincreasing in both counts.
Thus the filtration gives the actual multiplicities.
The alternating sum of the raw
dimensions at each pair is \eqref{guint:answerformula}.
\end{proof}

\begin{example}[A unitary interval with two degrees]\label{ex:guint}
Set $p=5$, $E=2$, $S=[3,4]$, $\alpha=(3,1)$ and
$\beta=(1)$. Now $u=3$ and $\ell(\beta)=1$. Here are
the terms of Theorem~\ref{guint:answer} before taking signs,
with the last column giving the signed total.
\[
\begin{array}{c|c|rrr|c}
 (h,z)&d(h,z)&\{3\}&\{4\}&\{3,4\}&\text{total}\\ \hline
 (0,2)&1&0&1&1&0\\
 (1,1)&1&1&1&4&2\\
 (2,0)&2&1&0&0&1
\end{array}
\]
For the entry four, $v=0$ and the split factors have ranks
$1,3$ with marks $0,1$. The desired inner product is
\[
 \big\langle(s_{(3)}+s_{(2,1)})s_{(1)},
                  s_{(1)}s_{(2,1)}\big\rangle=4.
\]
The multiplicities at weight $m_t+4$ are two in degree
$m_t+5$ and one in degree $m_t+6$. Their difference
alone would lose the second degree.
\end{example}

\subsection{Sorting a mixed attachment}
\label{gumix:section}

We give all components of the mixed arrows in the two-colour
coordinates of \eqref{guint:diagram}. These coordinates give
a triangular calculation in which the parameter \(q_0\) enters
only in the terms below the diagonal. These terms need not
vanish.

Fix an attachment from \(N_{h,v}\) and \(M_e(r)\) to
\(N_{h+e,v+a}\), where \(a=r-e\). All remaining split
factors are grouped in \(Z'\). Work in the dual multiplicities
as in \eqref{guint:diagram}. Put
\[
  B=|\beta|-v,\quad A=|\alpha|-h,\quad
  Y_v=S^{\beta'/(v)},\quad X_h=S^{\alpha'/(1^h)},\quad
  U_{h,v}=Y_v\star X_h .
\]
We take the three modules on the right to be zero for
inadmissible central shapes. Identify \(U_{h,v}\) with
the continuation after \(H^hV^v\) by mapping its identity
coset to the seminormal tableaux with all remaining \(V\)
entries before the remaining \(H\) entries. This identification
and its inverse use the positive Hecke shuffles. Projection
\(\pi\) to the identity coset is taken in this induction basis.
It differs in general from orthogonal projection to those
seminormal tableaux.

For a positive box \(b=(i,j)\) and a negative box
\(c=(i',j')\), write
\[
 x_b=q_0Q^{j-i},\qquad y_c=-Q^{j'-i'},\qquad
 d_{bc}=\frac{(Q-1)y_c}{y_c-x_b},\qquad
 s_{bc}=\sqrt{(Q-d_{bc})(1+d_{bc})}.
\]
Choose the real seminormal matrices with positive coefficient
on each allowed adjacent interchange. Thus \(T_i-d_{bc}\)
on consecutive boxes \(b,c\) in that order interchanges
them with coefficient \(s_{bc}\). In particular all these
numbers \(s_{bc}\) are positive.

The following rule specifies a linear map \(J\) on the
identity generators of \(U_{h+e,v+a}\). Extend the sorted
tableau to \(U_{h,v}\) by putting the next \(a\) positive row
boxes first in its positive string, and the next \(e\) negative
column boxes first in its negative string. Its new word reads
\[
                  V^a\,V^{B-a}\,H^e\,H^{A-e}.
\]
Move the new \(H^e\) left across \(V^{B-a}\), using
\(T_i-d_{bc}\) at every crossing of boxes \(b,c\).
Here the indices are relative to the continuation, and the
boxes are read before the interchange. Extend by the action
of the Hecke algebra on the last \(B+A-r\) positions. This
is well-defined. Indeed, on the initial seminormal generators
the output is the tableau with \(V^aH^e\) first, times
\begin{equation}\label{gumix:K}
 K=\prod_{\substack{b\in\beta'\setminus(v+a)\\
                 c\in(1^{h+e})\setminus(1^h)}}s_{bc}.
\end{equation}
The product is independent of both the shuffle order and the
filling of the two residual shapes. Thus the extension is the
pure tableau inclusion times \(K\).

Let \(\mu:M_e(r)\hookrightarrow P_a\star E_e\) be the usual
exterior inclusion \eqref{mid:PE} and write
\(\mu(m)=\sum_\sigma c_\sigma(m)T_\sigma\otimes1\) with
minimal shuffles \(\sigma\) on the first \(r\) positions.
The use of \(T_\sigma\) here is unnormalized. For
\(0\le k\le r\) let \(\tau_k\) be the shuffle sorting
\[
                    V^{r-k}H^k\,V^{B-r+k}H^{A-k}.
\]
Omit any component with a negative exponent.

\begin{proposition}\leavevmode\label{gumix:matrix}
After simultaneous choices of scales, the mixed arrow on a
map \(f':Z'\to U_{h+e,v+a}\) is given on the component with
\(k\) negative positions in the attached block by
\begin{equation}\label{gumix:formula}
 (m,z)\longmapsto
       \pi\,\overline T_{\tau_k}
           \left(\sum_\sigma c_\sigma(m) T_\sigma\right)
             J f'(z).
\end{equation}
The internal split maps are those of \eqref{guint:diagram}.
The incidence signs are understood. Components with \(k>e\)
are zero. For \(k=e\) the rule is the tensor of the two
prefix extensions with the ordinary projection
\(\Delta M_e(r)\to P_a\boxtimes E_e\) given by the identity
coset of \(\mu\).

All entries in these coordinates use only \(Q\) and the
numbers \(d_{bc}\), without the square roots \(s_{bc}\).
For \(k<e\) the coefficient is a sum of terms containing
at least \(e-k\) of the factors \(d_{bc}\), counting
repetitions. It is therefore \(O(q_0^{k-e})\) at fixed
\(Q\) as \(q_0\) tends to \(+\infty\).
\end{proposition}
\begin{proof}
Evaluation on \(H^hV^v\) in the target central simple
\(N_{h+e,v+a}\) gives an ordinary induction \(P_a\star E_e\)
on the attached positions. Its identity generator is exactly
the pure extension by \(V^aH^e\). The indicated hook embeds
in that induction by \(\mu\) and occurs once. By
Theorem~\ref{stair:mixed} the true map on these continuations
therefore differs from \eqref{gumix:formula} by a scalar
\(c(h,v,a,e)/K\). The scalar \(c(h,v,a,e)\) is local, since
the pure extension uses a fixed central tableau in every
continuation. The last shuffle and projection in
\eqref{gumix:formula} are the double coset map and adjunction
of \eqref{guint:diagram}.

In the positive-shuffle coset basis, the leading term in
\(J\) moves exactly \(e\) negative entries into the first
\(r\) positions. Each term omitting \(s\) interchanges
before reduction has at most \(e\) there. It has at least
\(e-s\) there after reduction, as we now check. Each round
of the shuffle moves one new \(H\) left across the intervening
positive string. If a crossing is skipped, the resulting
reduced term is a subword of the leading shuffle. More
precisely, the positive-shuffle generators act on unlike
letters by the swap alone on \(VH\), and by a swap and a stay
on \(HV\). Equal letters keep their colours. Compare the
colour string in a term to the string in the leading shuffle.
Their number of differing places never increases at a
crossing where \(T_i\) was retained. The leading pair is
\(VH\), going to \(HV\). For the other string a swap preserves
the number of differences, an equal pair leaves one difference,
and a stay on \(HV\) removes two differences. An omitted
interchange can add at most two differences. Hence at least
\(e-s\) negative entries remain in the first \(r\) places.
Actions on the block and on the suffix separately preserve
that count.

If the last \(k\) places of the block contain a \(V\), this
letter is carried to the final \(H\)-interval by the positive
shuffle \(\tau_k\), since \(VH\) swaps without a stay and
equal colours keep their value. If the initial \(r-k\)
places contain an \(H\), it remains in the final \(V\)-interval.
Thus survival requires exactly \(k\) negative entries in the
block, proving the bound and the lower estimate on the number
of scalar factors. For \(k=e\) all \(e\) new negative letters
must reach the block. They have to cross all \(B-a\)
residual positive letters, which takes the full
\(e(B-a)\) interchanges. Only the leading term can do this.
The block and suffix must both be sorted before \(\tau_e\),
so only their identity cosets contribute. Moving the new
negative letters back across the positive string contributes
exactly the reciprocal of the normalization in
\(\overline T_{\tau_e}\). This proves the diagonal formula.

For completeness, the scalar \(c(h,v,a,e)/K\) can be
removed without changing the internal maps. In the
\((h,v)\) space divide coordinates by
\[
 F(h,v)=\prod_{b\in\beta'\setminus(v),\ c\in(1^h)}s_{bc}.
\]
The additional scalar in the arrow is
\(F(h+e,v+a)/F(h,v)=K/K_0\), where
\[
             K_0=\prod_{\substack{b\in(v+a)\setminus(v)\\
                                   c\in(1^h)}}s_{bc}.
\]
The remaining scalar \(c(h,v,a,e)/K_0\) is independent of
the ambient shapes. To compare all such scalars use the
ambient label \(N_{E,u}\). Its positive shape is a row,
so in each block at least \(e_i\) negative entries are
needed, since a row in its split hook has size at most
\(a_i\). Their total forces equality in every block. All
multiplicity spaces are lines, given by the identity-coset
projections of the respective \(\mu\)'s. The diagonal rule
acts by one on these generators. The internal maps do so as
well. Indeed the unnormalized shuffles of
\eqref{mid:PE} applied to the last-position wedge give the
ordinary coordinate wedges. When sorting the first block's
marked interval past the second block's unmarked interval
by \(\overline T\), the coefficient of the final last-position
wedge can come only from the two local last-position wedges.
The unshuffled outer intervals force this by the two mark
counts. Every crossing moving a mark right then has
coefficient one by the permutation matrices of
Theorem~\ref{split:edge}. Thus the local scalars have equal
products around squares by the actual incidence identities.
Rescaling by paths to the empty face removes them
simultaneously. Internal scalars were already one, so
internal maps are unchanged.
\end{proof}

\begin{example}\label{gumix:residual}
Take \(p=3\), \(E=1\), \(\alpha=(1)\), \(\beta=(2)\),
\(h=v=0\), \(r=2\), and the other block a singleton. In the
twisted labelling the positive boxes \(V_1,V_2\) form a
column. In the shuffle basis write
\[
 b_0=V_1V_2H,\quad b_1=T_2b_0,\quad b_2=T_1T_2b_0,\qquad
 d=\frac{Q-1}{1+q_0/Q}.
\]
The local sign line has image generated by
\[
             (T_1-Q)(b_1-d b_0)
            =b_2-Qb_1+(1+Q)d b_0 .
\]
Here \(T_1b_0=-b_0\). Thus the component \(k=0<e=1\)
is nonzero. Discarding the terms below the diagonal would
change the actual diagram in these coordinates.
\end{example}

\section{Degrees from the gaps between successive cuts}
\label{gap:section}

We now allow arbitrary sets of cuts and both forms of the group.
A filtration by the locations of the marks gives a degree bound
that uses every gap, together with a character formula when the
possible transfers between these degrees vanish. In particular
it gives concentration for widely spaced cuts in both forms.

For the split diagram take the gaps of $S$ in increasing order
and denote them by $t_0,t_1,\ldots,t_s$, where $s=|S|$.
Here $t_i\ge1$ and $\sum t_i=n$. Use $E=e$. For the unitary
diagram list the cuts as $p\ge b_1>\cdots>b_s\ge1$ and put
\[
 t_0=p-b_1,\quad t_i=b_i-b_{i+1}\ (0<i<s),\quad t_s=b_s .
\]
If $s=0$ put $t_0=p$ in this case. Thus $t_0$ is the central
gap and is allowed to be zero. In this order we always move
away from the unitary end. A coarsening is a division of the
index list $0,\ldots,s$ into nonempty consecutive intervals.
The block containing $0$ is central in the unitary case.
We work in the transposed or sign-twisted labels of the two
complexes. The degree in both is denoted by $l$, the number
of cuts retained.

Assign nonnegative integers $\mathbf c=(c_0,\ldots,c_s)$ of
sum $E$ to the gaps. Use as starting indices $0$ and all $j>0$
with $c_j>0$. A segment begins at a starting index $j$ and goes
through the index immediately preceding the next starting
index, or through $s$ for the last segment. In the segment
beginning at $j$ put
\begin{equation}\label{gap:min}
 \begin{aligned}
 \epsilon(j)&=
 \begin{cases}
 0&\text{for the unitary central segment},\\
 1&\text{otherwise},
 \end{cases}\\
 d_j&=\min\left\{d\ge0:
   t_j+\cdots+t_{j+d}\ge c_j+\epsilon(j)\right\}.
 \end{aligned}
\end{equation}
Only indices in the segment are used. Discard the assignment
if a minimum does not exist. Put $d(\mathbf c)=\sum_j d_j$
over starting indices.

Here is a character $A(\mathbf c)$ expressed by ordinary
induction. In each segment take all coarsenings in which the
first block includes the first $d_j+1$ gaps. Assign $c_j$
marks to the first block, and none to the other blocks.
Take the face character, as follows. A split block of length
$r$ with $a$ marks carries the hook $(r-a,1^a)$. A central
block of length $r$ carries the positive row of size $r-c_0$
and the negative column of size $c_0$. Induce the product of
these characters to the full group and sum over the coarsenings
of all the segments, with sign
\[
                     (-1)^{s-d(\mathbf c)-l}.
\]
All cuts between segments are retained. We write
$\mathbf c\succcurlyeq\mathbf c'$ when each prefix of
$\mathbf c$ has sum at least that of the corresponding prefix
of $\mathbf c'$.

\begin{theorem}\leavevmode\label{gap:profile}
Every $A(\mathbf c)$ is an actual character. The homology
at position $l$ is a subquotient of the direct sum of
$A(\mathbf c)$ with $l=s-d(\mathbf c)$, using semisimple
deformation to identify characters. For any fixed irreducible,
the formula is the sum of its multiplicities in those characters
provided there are no two contributing assignments with
\begin{equation}\label{gap:transfer}
      \mathbf c'\succcurlyeq\mathbf c,\qquad
           d(\mathbf c')=d(\mathbf c)+1 .
\end{equation}
The absence of such pairs for the irreducible is tested in
the entire list of characters. In particular if all admissible
$d(\mathbf c)$ coincide, the homology is concentrated in the
corresponding position and is given by the signed sum of
all face characters.
\end{theorem}

\begin{proof}
In a decorated face put all the marks of each block at the
first elementary gap in that block. Upon merging, the marks
of the right block move to the initial index of the left one.
Thus the differential weakly increases the assignment in the
prefix order. Use a linear extension for the filtration.

At fixed assignment, the cuts at the segment boundaries must
be retained. Inside a segment only the first block can carry
marks. Its size has to be at least $c_j+\epsilon(j)$, so
the first $d_j$ cuts in the segment must be absent.
Combine these initial gaps into one. The remaining diagram
in a split segment has its initial block in the module
$M_{c_j}$, starting at a permissible length, and every later
block in $P$. It has homology only when all remaining cuts
are retained, by linearity in Lemma~\ref{mid:linear}.
More explicitly, for a right module $Z$ linear starting at
$g$, with a prescribed initial size $a\ge g$, the first
merger is
\[
                Z(a)\star P_b\longrightarrow Z(a+b).
\]
It is onto. Its kernel in the variable $b$ is linear starting
at one, by the minimal presentation of the truncation of $Z$
at $a$. Taking homology first at that cut replaces the initial
module by this kernel and shifts the position by one. The
actions at all remaining cuts are induced by associativity.
Iterate to get the assertion for arbitrary positive subsequent
gaps.

For the central segment the rank already consumed by its
$c_0$ negative boxes is fixed. In the remaining rank the
initial module is $P\boxtimes\mathbf k$ over
$\mathcal P=P\boxtimes P$, and the subsequent unmarked
blocks are $\Delta P_b=\mathcal P_b$. This is the fixed
central-count comparison \eqref{guint:diagram}, using only
attachments with no marks. It applies to every terminal label
of this segment prior to induction with the other segments.
The module is linear starting at zero by the external product
resolution used there. The combined initial rank less $c_0$
is nonnegative. The same kernel argument therefore applies,
also when this remaining rank is zero.

Induction between the segments is exact. The tensor product
of their complexes consequently has homology in the single
position $s-d(\mathbf c)$, and the Euler calculation gives
exactly $A(\mathbf c)$. To check the prefix condition on
possible further maps, split off the contractible pairs of
each fixed-assignment differential separately, using
semisimplicity. Elimination of an invertible block replaces
a remaining matrix entry by its old value minus a composite
through the inverse block. This inverse preserves the
assignment. Consequently every new entry still weakly
increases it in the prefix order. The eliminations can be
performed in any linear extension, since no strictly increasing
path can return to the same assignment. All surviving arrows
lower $l$ by one. This proves \eqref{gap:transfer} and the
formula.
\end{proof}

\begin{corollary}\leavevmode\label{gap:wide}
In the split case assume $t_0,\ldots,t_{s-1}\ge E+1$,
or assume the same inequalities on the reversed list.
In the unitary case assume $t_0\ge E$ and
$t_1,\ldots,t_{s-1}\ge E+1$. There is no restriction on the
last positive gap. Then every label has homology only at $l=s$.
The actual character in that position is the alternating sum
of face characters with the finest face positive, independent
of the parameters. In particular its cohomological degree is
$n-1+e-s$ or $m_t+p+E-s$, respectively.
\end{corollary}
\begin{proof}
Every starting index before the last one has $d_j=0$.
If the final gap is itself a segment, its assignment must
fit there. This proves the result by Theorem~\ref{gap:profile}.
In type $A$ one can read from the other end by reversing the
path of the simple generators, which preserves all labels and
takes the exterior subspaces and inclusions to the reversed
ones.
\end{proof}

\begin{example}\label{gap:example}
Take the unitary series with $p=9$, $E=2$ and $S=\{1,4,7\}$.
The gaps in our order are $(2,3,3,1)$. Every constituent is
in degree $m_t+8$ and weight $m_t+4$. For example the
multiplicity of the full sign after twisting is zero, since
the central factor would have to be a negative column and
each split factor a column. These conditions require seven
split factors, more than the three available. In the split
case take the gaps $(3,5,1)$ and $e=2$. The only possible
degree is $8$. For the transposed label $(7,1,1)$ the
hook rule of Proposition~\ref{prf:hooks} counts the unmarked
cut complex with two moving marks. Its counts at zero, one
and two cuts are $1,4,3$, respectively, so that this label
has multiplicity zero.
\end{example}

\subsection{Unitary gaps with short ends}
\label{guend:section}

Use the unitary gaps \(t_0,t_1,\ldots,t_s\) of
Section~\ref{gap:section}, numbered from the unitary end.
For an indexed face the parameter \(E\) counts its marks.
The terminal unmarked action means adjoining a split block
of trivial type and merging it into the outermost block.
When the face has no cuts it is the unmarked central attachment.

\begin{theorem}\leavevmode\label{guend:wide}
Assume \(s\ge2\), and \(t_i\ge E+1\) for \(1\le i<s\).
If \(t_0\ge1\) or \(t_1\ge E+2\), there is homology only
at \(l=s\). The same conclusion holds for \(E=0\) without
either extra condition. In particular \(t_s\) may be any
positive integer. The full character in degree
\(m_t+p+E-s\) and weight \(m_t+2E\) is the alternating sum of
the face characters with the finest term positive.
\end{theorem}

We prove the result by keeping the outermost size variable.
Write \(N_E(n)=N_{E,n-E}\) for \(n\ge E\) and zero otherwise,
and put \(M_j(r)=0\) for \(j\ge r\) when \(r>0\).
For fixed \(t_0,\ldots,t_{s-1}\) write \(C_s^E(r)\) for the
complex with final gap \(r\ge1\), setting its terms at
\(r=0\) to zero. The terminal unmarked action makes it a
complex of right \(P\)-modules with grading \(r\). This
follows from the unoriented merger squares, also at a purely
central block. We write \(X_s^E(r)=H_s(C_s^E(r))\).

In this calculation a module of rank \(r\) can have an initial
type \(B\) factor on a fixed number \(a\) of additional strands.
It then belongs to the type \(B_{a+r}\) category and \(\star\)
on the right means induction with the new type \(A\) factor.
The usual regularity rules over \(P\) apply with grading \(r\).
Indeed, the free modules are still \(U\star P\), projective
by adjunction and semisimplicity. A module supported in one
degree \(d\) is linear there, by the Koszul resolution of the
augmentation module on its right. Thus all the truncation
and exact-sequence rules follow from the same bar and Tor
arguments. In particular regularity at most \(d\) implies
that the truncation in every degree \(b\ge d\) is linear
there, allowing the zero module.

For later use the module
\[
               r\longmapsto N_E(a+r),\qquad r\ge1,
\]
is linear starting in degree \(\max(1,E-a)\).
Indeed in its normalized bar calculation against the
augmentation, evaluation in each simple gives precisely
\eqref{guint:diagram} with fixed \(h=E\) and all remaining
blocks unmarked. The terminal positive row starts at
\(\max(0,a+1-E)\). The two-colour module
\(P^{\ge\max(0,a+1-E)}\boxtimes\mathbf k\) is linear in
total colour rank by the external product resolution. The
colour rank at grading \(r\) is \(a+r-E\), which proves
the assertion in the specified grading.

\begin{lemma}\leavevmode\label{guend:base}
For \(E\ge1\), put \(a=t_0\). The one-cut complex has
\[
 H_0(C_1^E(r))=
 \begin{cases}
 N_E(E)&r=E-a\ge1,\\
 0&\text{otherwise}.
 \end{cases}
\]
Its top module satisfies
\(\operatorname{reg} X_1^E\le E+1+\mathbf1_{a=0}\).
\end{lemma}
\begin{proof}
The map is
\[
       \bigoplus_{j=0}^E N_{E-j}(a)\star M_j(r)
             \longrightarrow N_E(a+r).
\]
For \(a+r>E\) the choice \(j=\max(0,E-a)\) is admissible
and surjects by Theorem~\ref{stair:mixed}. For \(a+r=E\)
no choice is admissible, and below this the target is zero.
The domain has regularity at most \(E+1\) by
Lemma~\ref{mid:linear}, with the unmarked factor truncated
at one. The target has regularity \(\max(1,E-a)\) if
nonzero. The two exact sequences through the image thus give
\[
 \operatorname{reg}X_1^E\le
 \max\{E+1,\ 1+\max(1,E-a),\ E-a+2\},
\]
where the last term can be dropped when \(a\ge E\).
This is the claimed bound.
\end{proof}

\begin{lemma}\leavevmode\label{guend:propagate}
Let \(s\ge2\) and \(d=t_{s-1}\). Suppose that for each
\(0\le j\le E\) the complex \(C_{s-1}^j(v)\) has only top
homology for \(v\ge d\) and that
\(\operatorname{reg}X_{s-1}^j\le d\).
Then \(C_s^E(r)\) has only top homology for all \(r\ge1\).
If \(E\ge1\) then \(\operatorname{reg}X_s^E\le E+1\).
\end{lemma}
\begin{proof}
The subcomplex omitting the last cut has last gap \(d+r\).
The quotient retaining it is the direct sum over the marks
of the last block of the preceding complex at \(d\) induced
with that block, shifted one step. Thus the two possible
homology groups are the kernel and cokernel of
\begin{equation}\label{guend:cone}
      \bigoplus_{k=0}^E X_{s-1}^{E-k}(d)\star M_k(r)
         \longrightarrow X_{s-1}^{E}(d+r).
\end{equation}
The map is induced by the last merger. It is a map of
right \(P\)-modules, and the \(k=0\) part is the right
action, up to the incidence sign. The truncation at \(d\)
is generated there, so this part is onto. The source has
regularity at most \(E+1\). The target, truncated at
\(d+1\) in the old grading and reindexed, is linear starting
at one in the new grading. The kernel therefore has
regularity at most \(\max(E+1,2)\).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{guend:wide}]
In weight index zero, all the successive kernels are linear
starting at one. Indeed for any module \(Y\) with truncation
at \(d\) linear there, the kernel of
\(Y(d)\star P\to Y[d]\), with \(Y[d](r)=Y(d+r)\) for
\(r\ge0\), is linear starting at one by its minimal
presentation. This applies first to the unmarked central
module at \(t_0\) and then successively to the unmarked
versions of \eqref{guend:cone}, since the kernel at zero
is zero. For \(E\ge1\) the first interior gap meets the
bounds of Lemma~\ref{guend:base} for every \(j\le E\).
Now apply Lemma~\ref{guend:propagate} successively for all
these \(j\). The regularity bound at each subsequent step
is at most \(E+1\), as needed. The assertion about the
character and the grading follows from
Theorem~\ref{stair:complex}.
\end{proof}

\begin{example}\label{guend:small}
For \(p=3,\ E=1,\ S=\{1,3\}\) the gaps are \((0,2,1)\).
The twisted label with positive shape \((1)\) and negative
shape \((2)\) has multiplicity one at \(l=1\).
Indeed the empty face is zero on that label. The two
single-cut faces each have one copy, and the two-cut face
has one copy. These counts follow by Pieri. The component
from the two-cut face to the no-centre split block is onto
by Theorem~\ref{split:edge} and exactness of induction.
This gives the asserted lower term.
\end{example}

\subsection{The critical first gap}
\label{gucrit:section}

The two-cut calculation improves the preceding bound by one.
In the following theorem the shapes are in the twisted
convention, positive first.

\begin{theorem}\leavevmode\label{gucrit:main}
Suppose \(E\ge2,\ s\ge2\), and every interior gap has
\(t_i\ge E+1\). Both end gaps are arbitrary, including
\(t_0=0\). There is homology only at \(l=s\), with the sole
exception
\[
                        (t_0,t_1,t_2)=(0,E+1,1),\quad s=2 .
\]
In this exception there is one additional term at \(l=1\),
the simple of shapes \(((1),(2,1^{E-1}))\). The top character
is always the alternating sum of the face characters with
the finest term positive, plus the lower character if present.
For \(E=1\) the same conclusion holds when \(s=2\) or when
\(s\ge3\) and \(t_2\ge3\).
\end{theorem}

\begin{proof}
By Theorem~\ref{guend:wide} we may take \(t_0=0\) and
\(t_1=c=E+1\). The proof will work with \(E\ge1\) through
the two-cut calculation. Denote by \(A_j(n)\) the induction
of the split hook \(M_j(n)\) from \(\mathfrak S_n\) to
type \(B_n\) at the given parameters. Thus for \(n>j\),
\[
                   X_1^j(n)=\ker(A_j(n)\to N_j(n)).
\]
At the sizes \(c\) and \(c+r\) the one-cut calculation has
only top homology for \(0\le j\le E\), so the only lower
term of \(C_2^E(r)\) is
\begin{equation}\label{gucrit:coker}
 D(r)=\operatorname{coker}\left(
 \bigoplus_{k=0}^E X_1^{E-k}(c)\star M_k(r)
                 \longrightarrow X_1^E(c+r)\right).
\end{equation}
By Lemma~\ref{guend:base} the target as a module in \(r\ge1\)
is linear starting at one. Thus \(D\) is generated in degree
one. We compute \(D(1)\) and prove \(D(2)=0\).

For \(r=1\) only the unmarked action enters
\eqref{gucrit:coker}. Compare the two surjections
\[
 A_E(c)\star P_1\to A_E(c+1),\qquad
 N_E(c)\star P_1\to N_E(c+1)
\]
by the central maps. The cokernel on the vertical kernels
is the cokernel of the map from the first horizontal kernel
to the second. The first kernel is the induction of the split
sign \(E_{c+1}\) by Pieri, since \(M_E(c)=E_c\).
The second has the three constituents
\[
 ((1,1),(1^E)),\qquad ((1),(1^{E+1})),\qquad
 ((1),(2,1^{E-1})).
\]
Only the first two have a full split sign. Both are hit.
Indeed in either simple with two columns the split sign
line has nonzero coefficient on every shuffle of its two
columns. A zero coefficient would propagate along adjacent
cross-colour interchanges by the sign eigenvalue equation,
since their off-diagonal coefficients are nonzero. There
is a shuffle with the first \(c\) entries of shape
\(((1),(1^E))\), so the projection through \(N_E(c)\) is
nonzero. This proves the assertion on \(D(1)\).

As \(D\) is generated in degree one, any constituent of
\(D(2)\) occurs in \(D(1)\star P_1\). It must also occur in
\(N_{E-1}(c)\star E_2\). In fact, if absent from the latter,
the whole isotypic part of \(A_{E-1}(c)\star E_2\) is in
\(X_1^{E-1}(c)\star E_2\), and the split merger from
\(A_{E-1}(c)\star E_2\) onto \(A_E(c+2)\) is surjective.
This is the \(k=1\) component of \eqref{gucrit:coker} on
the kernels. The positive row of \(N_{E-1}(c)\) has size
two. Hence the only common possibility is
\[
                        L=((2),(2,1^{E-1})).
\]
It occurs once in \(A_E(c+2)\), by adding a horizontal
strip of size two to \((2,1^{E-1})\) to obtain
\((3,1^E)\). It remains to prove that the map from
\(X_1^{E-1}(c)\star E_2\) is nonzero on this label.

In the dual multiplicity, let
\(f:M_E(c+2)\to L\) be a nonzero type \(A\) intertwiner.
Write the restriction of \(L\) in the positive-shuffle
model \(P_2\star M_{E-1}(E+1)\) of
\eqref{stair:shuffle}, in the twisted convention, and
write \(\pi\) for projection to the identity coset. The
parabolic map \(\pi f\) is, up to nonzero scalar, contraction
by the covector \(t_i\mapsto Q^{c+2-i}\) for \(i\le2\) and
zero otherwise, followed by projection to the exterior power
of the reflection space on the last \(E+1\) positions.
Indeed the covector is invariant for the normalized parabolic
action on the permutation space. The formula below gives a
nonzero component, and the Hom space has dimension one.

In the split merger take the vector
\[
                 z=g_2\wedge\cdots\wedge g_E\wedge g_{E+2}
\]
from \(M_{E-1}(c)\otimes E_2\), omitting the initial string
if \(E=1\). Under the normalized positive shuffle
\(\overline T_2\cdots\overline T_{E+1}\), the first factors
go to \(g_3,\ldots,g_{E+1}\), and the last goes to
\(Q^{-E}t_2-Q t_{E+3}\), by the permutation matrices of
Theorem~\ref{split:edge}. Consequently
\[
             \pi\,\overline T_2\cdots\overline T_{E+1} f(z)
                   \ne0 .
\]
If the desired map on the kernel were zero, the restriction
of \(f\) along this split merger would factor through
\(N_{E-1}(c)\star E_2\) by adjunction. In particular
\(f(z)\) would have both positive entries in its first \(c\)
positions. This condition holds also in the positive-shuffle
coset basis, since those tableaux are spanned by acting on
the sorted subspace with the Hecke algebra of the first
\(c\) positions and that of the last two. The shuffle in
the display moves the negative entry in position \(E+2\)
left to the second position. On crossing \(VH\) it uses a
swap with no stay term, and equal negative colours stay
negative. Hence no term could project to the identity coset,
a contradiction. This proves \(D(2)=0\), and therefore
\(D(r)=0\) for all \(r\ge2\).

The source of \eqref{gucrit:coker} has regularity at most
\(E+1\), its target at most one, and its cokernel exactly
one. The two exact sequences through the image show that
\(\operatorname{reg}X_2^E\le\max(E+1,3)\). For all smaller
weight indices the first interior gap already meets
Theorem~\ref{guend:wide} and the regularity bounds in its
proof. Thus if \(s\ge3\), the condition
\(t_2\ge\max(E+1,3)\) permits
Lemma~\ref{guend:propagate} at the next step. All subsequent
steps require only \(t_i\ge E+1\). This proves the theorem.
\end{proof}

\subsection{Consecutive gaps of size two in the unitary calculation}
\label{guchain:section}

\begin{theorem}\leavevmode\label{guchain:main}
Let \(E=1,\ s\ge2\) and \(t_i\ge2\) for \(1\le i<s\).
There is only top homology except when the gaps are
\[
                  (0,\underbrace{2,\ldots,2}_{s-1},1).
\]
In this exception there is one further simple at \(l=s-1\),
with twisted positive and negative shapes \(((s-1),(s))\).
The top character is the alternating sum with the finest term
positive, plus this additional character when present.
\end{theorem}

For the proof take the gaps \((0,2,\ldots,2,r)\) with
\(j-1\) twos before the last gap. Denote the complexes,
their top modules and the possible lower module by
\[
 C_j^a(r),\qquad X_j^a(r)=H_j(C_j^a(r))\quad (a=0,1),
 \qquad D_j(r)=H_{j-1}(C_j^1(r)).
\]
Use the notation \(L_j=((j-1),(j))\), with a zero part
omitted. We use \(L_j\) also for the module supported in
grading \(r=1\) with this value. We will show that
\begin{equation}\label{guchain:induct}
        D_j=L_j,\qquad
        \operatorname{reg}X_j^1\le3,
        \qquad H_i(C_j^1(r))=0\quad(i<j-1).
\end{equation}
The calculations for \(j=1,2\) are
Lemma~\ref{guend:base} and the proof of
Theorem~\ref{gucrit:main}. We call a type \(B\) label
\emph{a pair of rows} if both shapes are rows, allowing
either to be empty. Its restriction to any type \(A\)
subinterval has at most two rows, by Pieri.

\begin{lemma}\leavevmode\label{guchain:row}
For every \(k\ge1\) the module \(X_k^1(2)\) has no pair
of rows. In \(X_k^1(3)\) and \(X_k^1(4)\) the part on pairs
of rows lies entirely in the term with the mark in the last
split block. For \(k\ge2\) the last merger
\[
             X_k^0(2)\star E_2\longrightarrow X_k^1(4)
\]
is onto on all pairs of rows.
\end{lemma}
\begin{proof}
A top cycle has zero projection under each separate merger.
If the first split block has size two, a mark there is killed
in the cycle. Indeed its merger into the empty centre is the
map from the induction of the split sign to \(N_1(2)\).
Among pairs of rows this map is an isomorphism, since only
one box in each colour admits the split sign. No other
mark position contributes to the same central index. Next
merge the second block of size two with the first one.
If the mark lies on the second block the map is the one
from \(P_2\star E_2\) to \(M_1(4)\). Its kernel has shape
\((2,1,1)\), which cannot contribute to a pair of rows.
The only other possible mark in the merged block has
already been excluded. Induction excludes all successive
size-two blocks preceding the last one and also that block
when its size is two.

For the last assertion the map at the finest term projects
\(P_2\star E_2\) onto \(M_1(4)\) in the last block, hence
is an isomorphism on pairs of rows onto the term just found.
It is injective there after any one merger as well. In fact
the new final block is still split since \(k\ge2\), and
the kernel of \(P_b\star E_2\to M_1(b+2)\), \(b=2\) or
\(4\), is of shape \((b,1,1)\). Consequently the inverse
image of a top cycle is itself a cycle, as required.
\end{proof}

Fix \(j\ge2\) and suppose \eqref{guchain:induct} has been
proved through \(j\). Set \(k=j-1\), \(n=2k\), and
\[
 Y=X_k^0(2),\quad
 G(r)=X_k^1(2)\star P_r\ \oplus\ Y\star M_1(r),
 \qquad B(r)=X_k^1(2+r)\quad(r\ge1).
\]
In particular \(B\) is linear starting at one by truncation.
Throughout the right module calculations we use only the
grading \(r\). Signs in Koszul resolutions denote the
underlying sign modules, with no additional marking convention.
From the last cut we have an exact sequence of modules
\begin{equation}\label{guchain:sequence}
      0\longrightarrow X_j^1\longrightarrow G
        \longrightarrow B\longrightarrow L_j\longrightarrow0 .
\end{equation}
The next lemma controls one of the two components in this
sequence. Write \(P_1\star P\) for the free module generated
by one marked singleton, so
\[
          M_1(r)\ \subset\ P_1\star P_{r-1}
\]
is the usual reflection subspace of the permutation space,
with the identity generator corresponding to \(t_1\).

\begin{lemma}\leavevmode\label{guchain:lift}
The map \(Y\star M_1\to B\) in \eqref{guchain:sequence}
extends to \(Y\star P_1\star P\to B\). On generators the
composite
\[
              \psi:Y\star P_1\longrightarrow B(1)
                             \longrightarrow L_j
\]
is nonzero through each of the two predecessors of \(L_j\).
\end{lemma}
\begin{proof}
Restrict \(C_k^1(3)\) to \(B_n\) on the first \(n\)
positions. In each induction keep the subspace of cosets
represented by elements of \(B_n\). Thus the new last
position stays in the last block, with positive sign.
These subspaces form a subcomplex \(C^+\). Indeed old
minimal coset representatives remain minimal, since the
new final position has maximum value. Each new parabolic
intersects \(B_n\) in the corresponding old one, and the
length-additive factorizations for a merger of these
representatives are the old factorizations.

In the root basis of Theorem~\ref{stair:complex}, each
coefficient space has gained just the vector \(g_n\).
All old generators act trivially on its class modulo the old
space, in the Hecke sense. The coefficient of \(g_n\) thus
gives an exact sequence of complexes of \(B_n\)-modules
\[
       0\longrightarrow C_k^1(2)\longrightarrow C^+
                    \longrightarrow C_k^0(2)\longrightarrow0.
\]
The lower homology of \(C_k^1(2)\) vanishes by induction.
Hence there is a \(B_n\)-equivariant lift of \(Y\) to the
top cycles of \(C^+\). By adjunction it gives a map
\(Y\star P_1\to B(1)\), which we extend freely on the right.

We check its restriction on \(Y\star M_1\) at rank two,
which suffices by right generation. In
\(P_1\star P_1\) the reflection generator is
\((Q-T_{n+1})t_1\) with the two positions shifted by \(n\).
After appending the unmarked singleton to the lift, this
operator kills all old root components and sends \(g_n\) to
a nonzero multiple of \(g_{n+1}\). Indeed it commutes with
the old coset representatives and the last two positions
are in the same final split block at the finest term.
The result is precisely the effect of placing the mark in
the new size-two block and merging it into the preceding
block. A common nonzero rescaling of the lift accounts for
this scalar and the incidence sign.

For nonvanishing put
\[
            A=\{0,2,\ldots,2k-2\},\qquad
            P_A^-=\prod_{i\in A}(T_i-q_i).
\]
The factors commute. Let \(v=P_A^-1\) on the unmarked
finest term for \(C_k^0(2)\), where \(1\) denotes its
trivial generator on the identity coset. This is a top
cycle since after removing cut \(i\) the corresponding
generator \(T_i\) acts on that vector by \(q_i\). A lift
is \(v^+=P_A^-(1\otimes g_n)\), since all the nodes of \(A\)
are nonadjacent to \(n\). Its class in \(L_j\) gives
\(\psi(v)\) up to the common scalar. Two lifts differ by a
cycle from \(X_k^1(2)\), which disappears in this quotient.

We verify that \(v^+\) has nonzero projection to the label
\(L_j\). In the unmarked finest term on gaps
\((0,2,\ldots,2,1)\) with \(k\) twos take
\[
                  w=P_A^-(T_n-Q)1 .
\]
The projection merging the final pair and singleton by
\(P_2\star P_1\to M_1(3)\) sends \(w\) to a nonzero
multiple of \(v^+\). On the three local positions this
follows by applying \(T_n-Q\) to the generator of the
permutation module, giving its last simple root up to
scalar. The kernel is the trivial \(P_3\) summand, which
does not meet the kernel of the ordinary unmarked last
merger. The latter kernel contains \(w\).

To see that \(w\) has nonzero \(L_j\) projection, work
in \(L_j\) and project the alternating colour string
\(HVHV\cdots H\) to the trivial space for the odd nodes
\(1,3,\ldots,2k-1\). The original string retains nonzero
coefficient, and every string now has one of each colour
on each odd pair. Applying \(P_A^-(T_n-Q)\) requires the
first letter to be \(H\) and both colours on each even pair.
Only the original string satisfies both requirements. Its
image is nonzero since each two-colour interchange has
nonzero off-diagonal coefficient. This tests \(w\) by a
map of the unmarked induction to \(L_j\). We have proved
the assertion for \(v^+\) as well. By
Lemma~\ref{guchain:row} no copy of \(L_j\) can come from
\(X_k^1(2)\star P_1\), so this projection survives in
\(D_j(1)\).

Finally the image is in the sign line for the commuting
nodes \(A\cup\{n\}\). Inside \(L_j\) this line has nonzero
coordinates on both choices of the last colour. Indeed it
starts with \(H\) and each consecutive even pair uses the
sign eigenvector on the two orders of \(V,H\), with both
coefficients nonzero. The two final colours are precisely
the two predecessors, proving the lemma.
\end{proof}

\begin{lemma}\leavevmode\label{guchain:tor}
There is a surjection \(L_j\star E_2\to D_{j+1}(1)\)
which kills the image of
\[
       Y\star E_3\ \longrightarrow\ Y\star P_1\star E_2
                    \xrightarrow{\psi\star1} L_j\star E_2.
\]
Moreover the composite
\begin{equation}\label{guchain:three}
 L_j\star E_3\longrightarrow L_j\star E_2\star P_1
     \longrightarrow D_{j+1}(1)\star P_1
     \longrightarrow D_{j+1}(2)
\end{equation}
is zero. The arrows splitting a sign factor here and below
are its natural inclusions.
\end{lemma}
\begin{proof}
Write \(K\) for the middle image in
\eqref{guchain:sequence}. Take Tor against the augmentation
in grading three. Since \(B\) is linear at one and \(G\)
is generated in degrees at most two, the two connecting maps
give surjections
\[
 L_j\star E_2=\operatorname{Tor}_2^P(L_j,\mathbf k)_3
  \longrightarrow \operatorname{Tor}_1^P(K,\mathbf k)_3
  \longrightarrow (X_j^1\otimes_P\mathbf k)_3
                         =D_{j+1}(1).
\]
For the last equality use the last-cut exact sequence in
the proof of Lemma~\ref{guend:propagate} at $d=2$. Its
kernel and cokernel description \eqref{guend:cone} needs
only the concentration of $C_j^a(v)$ for $v\ge2$,
available by induction. In size one the last block can
only be $P_1$. This argument does not use surjectivity
of the merger. For the first
claim compare \(0\to K\to B\to L_j\to0\) with
\[
 0\to Y\star P_1\star P_+\to Y\star P_1\star P
                  \to Y\star P_1\to0
\]
using Lemma~\ref{guchain:lift}. On the left the map
restricts on \(Y\star M_1\) to the component from \(G\).
In grading three the map
\[
 \operatorname{Tor}_1^P(M_1,\mathbf k)_3
 \longrightarrow
 \operatorname{Tor}_1^P(P_1\star P_+,\mathbf k)_3
\]
is \(E_3\hookrightarrow P_1\star E_2\). Indeed these
terms are the respective kernels of the products with a
final singleton in the generating degrees, and inclusion
is the inclusion of the sign line on all three positions.
Naturality of the connecting map and exactness at
\(\operatorname{Tor}_1^P(K,\mathbf k)\) prove the claim.

For \eqref{guchain:three} replace the left coefficient
\(\mathbf k\) by \(T=P/P_{\ge2}\) and use the map
\(\mathbf k\star P_1\to T\) into its degree-one part.
This is a left \(P\)-module map. Taking the two connecting
maps in grading four gives a commutative comparison with
the preceding display tensored on the right by \(P_1\).
At the first term the new Tor group is
\[
               \operatorname{Tor}_2^P(L_j,T)_4
                   =L_j\star((E_2\star P_1)/E_3)
\]
by the Koszul resolution, and the comparison is the quotient.
At the last term it is the product into
\[
          (X_j^1\otimes_P T)_4
            =X_j^1(4)/(X_j^1(2)\cdot P_2),
\]
where the dot denotes the image of the action. Smaller
degrees of \(X_j^1\) give no additional relations since
multiplication in \(P\) is onto. The last quotient maps
onto \(D_{j+1}(2)\) by \eqref{guend:cone}. This proves
\eqref{guchain:three}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{guchain:main}]
We finish the induction. The same last-cut sequence gives
homology only at the top two positions. The inductive
regularity bound $\operatorname{reg}X_j^1\le3$ gives
linearity after truncating at three. The target of
\eqref{guend:cone} at $d=2$ is this truncation reindexed
to start at one, so its quotient $D_{j+1}$ is generated
in grading one. The summands
of \(L_j\star E_2\) add a vertical strip in each colour
with total size two. Each occurs once. Unless both initial
rows are extended, choose a colour whose initial row does
not grow. Removing its end box from \(L_j\) gives a
predecessor through which the full three-box addition is
vertical in the two colours. By
Lemmas~\ref{guchain:lift} and~\ref{guchain:tor} this
constituent is killed in \(D_{j+1}(1)\). Indeed the sign
line for a vertical strip in the two colours has nonzero
coefficient on every admissible path. A zero coordinate
propagates along standard adjacent interchanges by the
eigenvalue equation, and the linear extensions are connected
by such interchanges. There is an admissible path through
the chosen predecessor and \(L_j\). More precisely, take
one simple copy of the predecessor in \(Y\) for which
\(\psi\) is nonzero. On that copy induced with \(P_1\)
it is projection to the unique \(L_j\), up to a nonzero
scalar. Thus the path coordinates through \(L_j\) are
retained as a subspace, with no summation of distinct paths.

The remaining possibility is \(L_{j+1}\), and it occurs.
The construction of \(v^+\) in Lemma~\ref{guchain:lift}
with \(k=j\) gives a cycle in \(X_j^1(3)\) with nonzero
projection to \(L_{j+1}\). The construction and this
projection use no induction hypothesis, and
Lemma~\ref{guchain:row} again excludes any contribution
from \(X_j^1(2)\star P_1\). This proves the degree-one
assertion.

In grading two any possible summand comes from
\(L_{j+1}\star P_1\). If the new box is below the first
row of either colour, the three boxes added to \(L_j\)
form a vertical strip in the two colours. The sign
inclusion in \eqref{guchain:three} has a nonzero projection
through \(L_{j+1}\) on this label, by the same path argument.
Thus the label is killed. On pairs of rows the last
assertion of Lemma~\ref{guchain:row} shows that the
\(k=1\) summand in \eqref{guend:cone} is already onto.
This gives \(D_{j+1}(2)=0\) and generation gives vanishing
in all higher gradings. The regularity bound at the end
of the proof of Theorem~\ref{gucrit:main} applies unchanged,
proving \eqref{guchain:induct}.

For general interior gaps, Theorem~\ref{guend:wide} allows
us to start with \(t_0=0\) and initial twos. If a larger
interior gap occurs, apply Lemma~\ref{guend:propagate} at
its first occurrence, using \eqref{guchain:induct}. The
regularity bound is now two, so all subsequent gaps meet
the condition of that lemma. Otherwise
\eqref{guchain:induct} gives exactly the stated exception.
\end{proof}

\begin{example}[Five outer positions]\label{ex:smallchain}
At $p=5$, $S=\{1,3,5\}$ and $E=1$ the gaps in order from
the centre are $(0,2,2,1)$. The exceptional simple has
twisted shapes $((2),(3))$, hence original quotient
$((1^3),(1^2))$. The extra copy at $l=2$ is in bidegree
$(m_t+4,m_t+2)$. For $S=\{1,3\}$ the initial gap changes
from zero to two and the only possible position is $l=2$,
now the finest face.
\end{example}

\subsection{A neighboring-gap bound at the unitary end}
\label{gupair:section}

Let \(t_0,\ldots,t_s\) be the unitary gaps, with \(s\ge1\).
The capacities at the finest face are
\[
                 c_0=t_0,\qquad c_i=t_i-1\quad(1\le i\le s).
\]
We continue to use twisted labels, writing the positive shape
first. Thus \(V\) denotes the positive colour and \(H\) the
negative colour in a tableau.

\begin{theorem}\leavevmode\label{gupair:main}
Suppose \(E\ge2\), \(t_i\ge2\) for \(1\le i<s\), and
\begin{equation}\label{gupair:bound}
                E\le c_i+c_{i+1}\qquad(0\le i<s).
\end{equation}
Write \(\Xi_E\) for the alternating character of
\eqref{stair:complexeq}, with the finest term positive. Put
\[
 D_E=
 \begin{cases}
  [((1),(2,1^{E-1}))] &\text{if }(t_0,\ldots,t_s)=(0,E+1,1),\\
  0 &\text{otherwise},
 \end{cases}
\]
where square brackets denote a simple character. At weight
\(m_t+2E\) the only characters are
\[
 \begin{array}{c|c}
   \text{cohomological degree}&\text{character}\\ \hline
   m_t+p+E-s&\Xi_E+D_E\\
   m_t+p+E-s+1&D_E .
 \end{array}
\]
In particular these multiplicities are independent of the two
positive Hecke parameters.
\end{theorem}

The proof uses the pairing of Section~\ref{pair:section} in the
order from the centre outwards. Two local calculations are needed.
The first treats a positive central gap. The second treats an
empty centre followed by a split gap of size \(E+1\).

\begin{lemma}\leavevmode\label{gupair:central}
Let \(a\ge1\), \(A\ge2\) and \(1\le b<A\). In the right
\(P\)-module grading \(d\ge0\), the kernel of the attachment
\[
 N_a(a)\star M_b(A+d)\ \longrightarrow\ N_{a+b}(a+A+d)
\]
is generated in degree zero and has regularity at most one.
\end{lemma}

\begin{proof}
The map is onto by Theorem~\ref{stair:mixed}. The two modules
are linear at zero by Lemma~\ref{mid:linear} and the central
calculation preceding Lemma~\ref{guend:base}. Hence the regularity
bound follows, and the Tor sequence reduces generation to
surjectivity on first right Tor in degree one.

Set \(r=A-b\), \(h=a+b\) and \(L=N_h(a+A)=((r),(1^h))\).
The first Tor of the target consists of the three branches
of \(L\star P_1\) other than extension of the positive first
row. They are
\begin{equation}\label{gupair:three}
 ((r,1),(1^h)),\qquad ((r),(2,1^{h-1})),\qquad
 ((r),(1^{h+1})).
\end{equation}
We show that the single submodule
\[
           N_a(a)\star S^{(r,1^{b+1})}
             \ \subset\ N_a(a)\star M_b(A)\star P_1
\]
hits each of these branches. It lies in the first Tor of the
source since the split action retains only the first-row
extension of \((r,1^b)\).

Work in the dual multiplicity of a label \(\nu\) in
\eqref{gupair:three}, using the orthogonal branching paths.
The dual of the degree-zero attachment evaluates \(L\) at
the initial tableau \(H^a\) and selects the split summand
\(M_b(A)\) on the next \(A\) positions. Indeed the continuation
there is \(P_r\star E_b\), with its two constituents
\((r,1^b)\) and \((r+1,1^{b-1})\), by the shuffle description
of \eqref{guint:diagram} and Pieri. A sign line on the last
\(b+1\) of these positions must belong to the former, since
the latter has only \(b\) rows. Such a line is obtained by
fixing the prefix \(H^aV^{r-1}\). The remaining boxes of \(L\)
are one positive box and a negative column of length \(b\).
The path observation of Section~\ref{one:section} applies
in two colours since all cross-colour interchanges are standard
with nonzero off-diagonal coefficient.

From the same prefix to \(\nu\) the \(b+2\) boxes form a
vertical strip in each colour. For the second label in
\eqref{gupair:three} the new negative box in row one is in a
different row from all \(b\) earlier negative additions since
\(a\ge1\). Thus the sign line on these \(b+2\) positions has
nonzero projection through \(L\). That projection still has
sign on the preceding \(b+1\) positions, so it lies in the
copy of \(M_b(A)\) just described. By adjointness its
projection back to the \((b+2)\)-letter sign space is nonzero.
Among the constituents of \(M_b(A)\star P_1\) only
\((r,1^{b+1})\) can contain such a sign. This proves the
assertion for each \(\nu\), including \(r=1\) when the
positive part of the fixed prefix is empty.
\end{proof}

For the second calculation take \(t_0=0\) and \(c=E+1\),
and use the notation \(A_j(n)\), \(X_1^j(n)\) from the
proof of Theorem~\ref{gucrit:main}. Set
\[
 \begin{aligned}
   Y&=X_1^{E-1}(c),\qquad B(v)=X_1^E(c+v),\\
   G(v)&=X_1^E(c)\star P_v\ \oplus\ Y\star M_1(v)
                     \qquad(v\ge1).
 \end{aligned}
\]
Take \(B(0)=G(0)=0\). Denote by \(K\) the kernel of the
last merger \(G\to B\) in \eqref{gucrit:coker}, retaining
only the indicated two summands.

\begin{lemma}\leavevmode\label{gupair:empty}
For \(E\ge2\) the cokernel of \(G\to B\) is supported
at \(v=1\), where it is \(L=((1),(2,1^{E-1}))\).
The module \(K[2]\) is generated at zero with regularity
at most one.
\end{lemma}

\begin{proof}
The omitted summands vanish at \(v=1,2\). These two values
of the cokernel are therefore \(L,0\) by the proof of
Theorem~\ref{gucrit:main}. Since \(B\) is linear at one
by Lemma~\ref{guend:base}, this proves the cokernel assertion.
The source has regularity at most two, so the two exact
sequences through the image give \(\operatorname{reg}K\le3\).
It suffices to exclude new generators in degree three.

We first construct a lift as in Lemma~\ref{guchain:lift}.
In \(C_1^E(c+1)\) retain, on restriction to \(B_c\), the
induction cosets represented by elements of \(B_c\).
Here \(B_c\) denotes the signed permutation group on the
first \(c\) positions, and we use its Hecke algebra.
The resulting two-term complex \(C^+\) has the exact sequence
\[
 0\longrightarrow C_1^E(c)\longrightarrow C^+
              \longrightarrow C_1^{E-1}(c)\longrightarrow0 .
\]
Indeed the retained minimal representatives are those of
the old induction. In both coefficient spaces the new root
is \(g_c\). Take the coefficient of the terms with \(g_c\)
wedged last. Modulo the old root space that vector transforms
by the trivial Hecke character, which changes the normalized
exterior action from index \(E\) to index \(E-1\) on the
remaining factors. The inclusion giving the attachment
respects these maps. Since the old attachment is onto,
the top cycles of \(C^+\) surject onto \(Y\).

Choose an equivariant section and induce to obtain
\(Y\star P_1\to B(1)\). Its free extension on the right
restricts to the given map on \(Y\star M_1\), up to a
common nonzero scalar. In fact, after adjoining a singleton,
\(Q-T_{c+1}\) kills the terms involving only old roots
and replaces the final \(g_c\) by a nonzero multiple of
\(g_{c+1}\). It commutes with all the retained coset
representatives. This gives exactly the last merger with
\(E_2\), and \(M_1\) is generated in degree two. Rescale the
section by the required scalar and write
\[
       \psi:Y\star P_1\longrightarrow B(1)\longrightarrow L
\]
for the composite on generators. Two choices of section differ
through \(X_1^E(c)\), which disappears in the last quotient.

We claim that \(\psi\) is nonzero through each predecessor
of \(L\). The three predecessors are
\[
 R_1=(\varnothing,(2,1^{E-1})),\quad
 R_2=((1),(2,1^{E-2})),\quad R_3=((1),(1^E)).
\]
Here is a check of the actual projections. The restriction
of \(L\) to the split algebra on \(c+1\) positions is
\(P_1\star S^{(2,1^{E-1})}\). Only \(M_E(c+1)\) among
its constituents has \(c\) rows, and it occurs once.
Consequently \(A_E(c+1)\) contains \(L\) once. This copy
survives in \(B(1)\) since the central target is
\(N=N_E(c+1)=((2),(1^E))\). It also survives in the
cokernel by the calculation above.

For \(U=L,N\) choose a nonzero split intertwiner
\(f_U:M_E(c+1)\to U\), unique up to scalar. The map for
\(N\) is Frobenius adjoint to the attachment. At a predecessor \(R\)
the projection of the induced map on the retained cosets
is adjoint to \(f_U\) followed by projection onto the paths
through \(R\). This follows by evaluating on the identity
coset, since the retained module is induced from the
restriction of \(M_E(c+1)\) to the first \(c\) split positions.

For \(R_1,R_2\) take the sign line on the last \(c\) positions
after the first letter \(H\) in \(L\). The remaining boxes
are a vertical strip in each colour, and the line has
nonzero coordinates on paths through both predecessors.
It belongs to the image of \(f_L\) by the row count.
Neither predecessor occurs in \(N\), so these components
lie in the kernel of the attachment. Neither occurs in the
old term \(A_E(c)\), which is induced from the split sign.
They thus give nonzero components on the lifted \(Y\).

For \(R_3\) we must separate the two projections. Take a
nonzero vector \(u\) on the sign line of the first \(c\)
positions of \(M_E(c+1)\). In \(L\) the image \(f_L(u)\)
uses only \(R_3\), the unique predecessor for which both
component shapes are columns.
Its coefficient on the path \(H^E V H^*\) is nonzero,
where \(H^*\) is the second box of the first negative row.
The interchanged path \(H^E H^* V\) is absent. Therefore
\(f_L((T_c-Q)u)\) has nonzero coefficient on \(H^E V H^*\),
since the diagonal entry at the interchange is different
from \(Q\). In \(N\) the only path starting with \(H^E\)
ends with two positive boxes in one row. Thus the coefficient
of \(f_N((T_c-Q)u)\) there is zero. Both paths evaluate the
same coordinate \(H^E V\) in the predecessor \(R_3\).
The restricted maps into \(R_3\) are consequently linearly
independent, since the map for \(N\) is nonzero on the
old split sign by the old attachment. By semisimplicity the
map to \(L\) is nonzero on the kernel of the map to \(N\)
at \(R_3\). There is no old top cycle on \(R_3\), since
the unique copy in \(A_E(c)\) maps onto \(N_E(c)=R_3\).
This proves the claim.

Take right Tor against the augmentation in grading three.
The two connecting maps through the image of \(G\to B\)
give a surjection
\[
     L\star E_2\longrightarrow (K\otimes_P\mathbf k)_3 ,
\]
since \(\operatorname{Tor}_1^P(B,\mathbf k)_3=0\) and \(G\)
has no generator in degree three. As in the first assertion
of Lemma~\ref{guchain:tor}, this surjection kills the image of
\[
       Y\star E_3\longrightarrow Y\star P_1\star E_2
                         \xrightarrow{\psi\star1} L\star E_2 .
\]
Indeed the comparison with the free extension of the lift
uses the inclusion \(M_1\subset P_1\star P_+\), whose first
Tor in degree three is \(E_3\hookrightarrow P_1\star E_2\).
Hence the first connecting image from this subspace comes
from the first Tor of the summand \(Y\star M_1\) of \(G\).

Every constituent of \(L\star E_2\) occurs once. Its two
added boxes leave unchanged at least one of the three rows
containing removable boxes of \(L\), distinguishing the
colours. Remove the box of that row to choose a predecessor
\(R_i\). The three additions from \(R_i\) form a vertical
strip in each colour. Choose a copy of \(R_i\) in \(Y\)
on which the adjoint of \(\psi\) has nonzero projection.
The sign line of the three additions projects nontrivially
through \(L\), by the path observation. Thus the displayed
composite hits every constituent. This proves
\((K\otimes_P\mathbf k)_3=0\), as required. The regularity
bound and the absence of new generators in degree three
give generation of \(K[2]\) at zero. Indeed the part
generated at one also factors through degree two, since
\(P_1\star P_{d-2}\to P_{d-1}\) is onto for \(d\ge2\).
The quotient by the terms in degrees at least two is
supported at one. Thus the truncation has regularity at
most three before reindexing, and at most one afterwards.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{gupair:main}]
If \(t_0>0\) start with the original complex. If \(t_0=0\)
we have \(t_1\ge E+1\). First take the differential at the
cut after the empty centre, keeping the other cuts fixed.
For an initial split block of actual size \(w\ge t_1\)
and index \(h\le E\), this leaves \(X_1^h(w)\) in the
position with that cut retained, by Lemma~\ref{guend:base}
and the unmarked calculation. The other mergers act on
these kernels by the commuting squares. There is just one
row in this first calculation. Hence we can use the list
beginning at index \(1\) with this new initial factor,
counting the cut already taken in the degree. For \(s=1\)
the theorem now follows immediately, in either case, from
the one-cut calculation and \eqref{gupair:bound}.

Place all marks of each block at its first elementary gap.
Write \(h_i\) for the resulting counts and make the replacements
\[
                   (c_i,b)\longmapsto(c_i+b,0)\qquad(b>0)
\]
on adjacent counts at \(i,i+1\). Use the pairing filtration
of Theorem~\ref{pair:main} read in reverse order. Explicitly,
compare suffix sums of the resulting lists lexicographically
from left to right. Mergers weakly decrease this index.
The verification in that theorem uses only positivity of
the capacities, the adjacent bounds, and the fact that if
two successive counts are positive then the left one fits
in its elementary gap. These hold here. If \(t_s=1\) its
count is always zero, since no later gap can be absorbed
there. It participates in no replacement, as in the
one-singleton case of Theorem~\ref{pair:ends}. In particular
the only mergers preserving the index are those absorbing
an unmarked block on the right and the displayed replacements.
An entry exceeding its capacity in the resulting list
can be split back uniquely, independently of the other
such entries.

For a fixed index, divide the gaps just before each positive
entry, retaining any unmarked initial segment. At these
divisions the cuts are compulsory. Each piece consists of
an initial block, possibly with the indicated split into
two marked blocks, and an unmarked tail. The complex is
the induction product of the complexes of these pieces,
up to the shifts from the compulsory cuts. The following
calculations keep track of the initial action in each piece.

If the count fits at the initial gap, the initial module
in the additional length \(d\ge0\) is linear at zero by
Lemma~\ref{mid:linear} in a split piece and the central
calculation of Section~\ref{guend:section} at a nonempty
centre. For the new initial factor at an empty centre use
\(X_1^h(t_1+d)\), linear at zero by Lemma~\ref{guend:base}
when \(t_1\ge h+2\), and by the unmarked calculation for
\(h=0\). The only case left over is \(t_1=E+1,\ h=E\).
We treat it below.

For an entry exceeding its capacity take the differential
between the two marked blocks first. The resulting kernel
in the additional length of the second gap is generated at
zero with regularity at most one. In a split piece this is
Lemma~\ref{pair:kernel} with the factors reversed as in
Lemma~\ref{one:tails}. For several marks the same reversal
on the roots is applied to the exterior power, with the
exterior sign for exchanging blocks. At a nonempty centre
use Lemma~\ref{gupair:central}. At an empty centre an
overfull entry at the first split gap is impossible since
\(c_1\ge E\).

Each of these initial modules gives only top homology on
appending the unmarked tail. Indeed generation gives
surjectivity at the next cut. The kernel of this action
as a function of the next size has regularity at most two.
If yet another gap follows, the intervening size is at
least two, so truncation there is linear. The successive
right kernels of Section~\ref{one:section} finish the
calculation. This also explains why a final singleton is
allowed.

It remains to treat the empty centre with \(t_1=E+1\).
The case \(s=2,\ t_2=1\) is exactly the exception in
Theorem~\ref{gucrit:main}. Otherwise \(t_2\ge2\). Keep the
two filtration indices
\[
            (E,0,\ldots,0),\qquad(E-1,1,0,\ldots,0)
\]
together. They are consecutive at the beginning of the
order, since the first suffix after the initial entry has
sum zero or one and the next suffix has sum zero. Neither
list comes from a replacement, as \(c_1=E\) and all the
interior capacities are positive. For any fixed later cuts,
let \(v\) be the size starting at the second split gap and
ending at the next retained cut or the end. The differential
between the first two split gaps in this combined piece is
precisely
\[
  X_1^E(c)\star P_v\ \oplus\ X_1^{E-1}(c)\star M_1(v)
                 \longrightarrow X_1^E(c+v),\qquad c=E+1 .
\]
It is onto for \(v\ge t_2\). Its kernel in the additional
length \(v-t_2\) is generated at zero with regularity at
most one by Lemma~\ref{gupair:empty} and truncation.
The same argument for the unmarked tail proves top
concentration here as well. All pieces of the filtration
now have homology only with every cut retained. Taking the
alternating character proves the formula.
\end{proof}

\begin{example}\label{gupair:example}
For \(E=2\) the gaps \((1,2,2)\) and \((0,3,2,2)\)
have capacities \((1,1,1)\) and \((0,2,1,1)\).
The following are dimensions in the type \(B\) Hecke
category. At \(l\) cuts each face has dimension its
parabolic index times \(\binom{p-l}{2}\) by
\eqref{stair:complexeq}.
\[
\begin{array}{c|rrrr|r}
 \text{gaps}& l=0 & l=1 & l=2 & l=3 &\text{top homology}\\ \hline
 (1,2,2)&10&720&1440&0&730\\
 (0,3,2,2)&21&11580&105280&161280&67559
\end{array}
\]
Both rows have weight \(m_t+4\), with cohomological degrees
\(m_t+5\) and \(m_t+6\), respectively. The second row uses
the combined calculation at the empty centre.
\end{example}

\section{Every set of unitary cuts at weight index one}
\label{guone:section}

Use the gaps \(t_0,\ldots,t_s\) from the unitary end, where
\(t_0\ge0,\ t_i\ge1\) for \(i>0\) and \(\sum t_i=p\ge1\).
Keep the sign twist of Theorem~\ref{stair:complex}. Write characters
in two alphabets \(X,Y\) of \(p\) variables each. The coefficient
of \(s_{\beta'}(X)s_{\alpha'}(Y)\) gives the multiplicity for
the original label \((\alpha,\beta)\). Put \(Z=X\cup Y\).
One can use longer alphabets throughout.

Call \(0\) eligible if \(t_0\ge1\), and \(i>0\) eligible if
\(t_i\ge2\). Take the maximal consecutive runs \(J\) of
eligible indices. For a coarsening of the gaps, keep the first
block even when it has size zero. The unmarked and marked
characters at a block of size \(d\) are respectively
\[
\begin{array}{c|cc}
 &\text{unmarked}&\text{marked}\\ \hline
 \text{first}& h_d(X)& h_{d-1}(X)h_1(Y)\\
 \text{other}& h_d(Z)&s_{(d-1,1)}(Z).
\end{array}
\]
Use zero for a mark on a first block of size zero or another
block of size one. Put \(\Xi_J\) equal to the alternating sum
over all coarsenings, with the finest term positive. At each
coarsening sum the products from this table with a single mark
in a block meeting \(J\). Write \(\Xi\) for the sum without
this last restriction. These are the face characters by
ordinary branching at parameter one and semisimple deformation.

Define \(T_J\) as follows.
\begin{enumerate}
\item If \(0\in J\), put \(T_J=\Xi_J\).
\item Suppose \(\min J=1\), so \(t_0=0\).
Again put \(T_J=\Xi_J\) unless the gaps have the form
\((0,2^k,\delta)\), with \(J=[1,k]\) and \(\delta\) nonempty.
In that case set
\begin{equation}\label{guone:first}
\begin{split}
 B_k(b)&=\sum_{i=0}^{b-1} h_{k+i}(X)h_{k+b-i}(Y),\\
 T_J&=\Xi_J+
    \sum_{\gamma}(-1)^{\ell(\delta)-\ell(\gamma)}
         B_k(\gamma_1)\prod_{i>1}h_{\gamma_i}(Z),
\end{split}
\end{equation}
where \(\gamma\) ranges over the lists of sums in all
coarsenings of \(\delta\).
\item Suppose \(\min J\ge2\). Write \(a=t_0,\ g=t_1\).
For \(r\ge1\), form the split character
\[
                 F_r=(\chi_J+D_J)(Z)
\]
of Section~\ref{one:section} on the list
\((r,t_2,\ldots,t_s)\), with the original indices \(1,\ldots,s\).
Only the indicated indices \(J\) are eligible in this calculation,
even when increasing \(r\) would join it to the run.
Use \eqref{one:correction} if \(J\) is internal and consists of
twos, and \(D_J=0\) otherwise.

In the expressions of Section~\ref{one:section} expand
the two functions
\[
 m_d=h_{d-1}h_1-h_d,\qquad
 L_k(c,b)=h_{c+k}h_{b+k}-h_{c+b+k}h_k .
\]
Both identities follow from Pieri. Each summand of \(F_r\)
now contains exactly one factor \(h_{r+c}(Z)\) depending
on \(r\), with \(c\ge0\). In particular if the first block
is marked it contains at least one gap of size two or more
besides \(r\). Define \(G_r\) by changing just that factor
to \(h_{r+c}(X)\), leaving all other factors on \(Z\). Set
\begin{equation}\label{guone:late}
              T_J=h_a(X)F_g-G_{a+g}.
\end{equation}
\end{enumerate}

\begin{theorem}\leavevmode\label{guone:main}
For \(E=1\) the complete unitary answer in the staircase series,
at weight \(m_t+2\), is
\[
\begin{array}{c|c}
 \text{cohomological degree}&\text{character in twisted labels}\\ \hline
 m_t+p+1-s&T=\displaystyle\sum_J T_J\\[2pt]
 m_t+p+2-s&T-\Xi .
\end{array}
\]
These multiplicities are independent of the two Hecke
parameters in the positive range. In particular they hold at
every field size and every staircase in Theorem~\ref{stair:complex}.
\end{theorem}

By Lemma~\ref{stair:band}, only the top two positions can occur.
At the finest face a mark belongs to a unique run. Images
of different runs under a single merger occupy disjoint
summands, since two distinct elementary gaps contributing the
same mark after that merger would be consecutive eligible gaps.
Thus the top kernel is the sum of the top kernels with a mark
restricted to a block meeting one given \(J\). Each restriction
defines a subcomplex. We will prove that its top kernel has
character \(T_J\). The unrestricted alternating sum then gives
the second line of the theorem.

\subsection{Runs beginning at the unitary end}

Use right modules and the rank grading of
Section~\ref{guend:section}. Use the term pair of rows as in Section~\ref{guchain:section},
allowing an empty row.
Subspaces supported on the other labels form submodules by
the containment rule for induction. Quotienting by these
submodules retains just the pairs of rows.

\begin{lemma}\leavevmode\label{guone:rows}
Let \(W\) be any fixed type \(B\) module. In the right module
\[
                     W\star M_1[2],
       \qquad M_1[2](u)=M_1(2+u)\quad (u\ge0),
\]
both the submodule away from pairs of rows and the quotient
on pairs of rows are linear starting in degree zero.
\end{lemma}
\begin{proof}
It suffices to use one simple \(W\). The entire module is
linear with Tor in degree \(i\) equal to \(W\star E_{i+2}\),
by contraction as in Lemma~\ref{mid:linear}. Suppose \(W\)
is a pair of rows of sizes \(A,B\), since otherwise the
quotient is zero. Write \(L\) for the pair of rows of sizes
\(A+1,B+1\). The quotient is generated by \(L\) in degree zero,
and is exactly the quotient of \(L\star P\) on pairs of rows.
Indeed in degree \(u\) the pairs of rows of \(W\star M_1(2+u)\)
are obtained by adding at least one box in each colour, with
multiplicity one. This follows by restricting the hook to two
rows in separate colours and applying Pieri. These are also
the pairs of rows in \(L\star P_u\).

In the right Koszul calculation for this quotient the Tor
in degree \(i\) is
\begin{equation}\label{guone:pairtor}
         \bigoplus_{f+h=i}
                \bigl((A+1,1^f),(B+1,1^h)\bigr)
\end{equation}
in internal degree \(i\). In fact, for a fixed final pair of
shapes all boxes below the two first rows must lie in the
first columns. The boxes in the first rows added after \(L\)
may be put into the trivial factor, with the last box in
each growing row optionally put into the final sign factor.
These choices are independent and every corresponding
differential is nonzero. To see this, split the chosen box
off first from the vertical strips, then project it onto the
enlarged pair of rows in the trivial product. Both Pieri
lines have nonzero coefficient on this path. The path
argument of Section~\ref{one:section} applies also in two
colours, since cross-colour interchanges are standard with
nonzero coefficients. Taking the differential for any one
growing row first therefore gives zero homology. If neither
row grows there is just the single term in \eqref{guone:pairtor}.

The projection to the quotient is surjective on every Tor.
At the minimum internal degree there are no boundaries,
and the map on cycles uses
\[
          W\star E_{i+2}\longrightarrow W\star E_2\star E_i
                                  \longrightarrow L\star E_i .
\]
Each shape in \eqref{guone:pairtor} is a pair of vertical
strips over \(W\), with an admissible path through \(L\).
The same sign-line observation gives nonvanishing. Exactness
of the Tor sequence now proves linearity of the submodule.
\end{proof}

We first take a run meeting \(0\). Up to the end of that
run the complex is unrestricted. If a split gap occurs here,
the homology is only at the top and the top module in the last
gap has regularity at most two, by Lemma~\ref{guend:base}
and the proof of Theorem~\ref{guend:wide}. Its last gap is at
least two. On adjoining one ineligible outside gap \(b\ge1\),
the map at the last cut is therefore onto by truncation,
since it is just the unmarked action. Its kernel, as a
function of \(b\), is linear starting at one. For a run
consisting just of \(0\), the same argument starts with
\(N_1(t_0+b)\) for \(b\ge0\), linear at zero by the unmarked
central calculation of Section~\ref{guend:section} with
\(t_0\ge1\). Each further outside gap repeats this first
syzygy calculation. Thus only top homology occurs and gives
\(\Xi_J\).

For \(\min J=1\), up to the end of the run the homology is
again only at the top, since its last gap is at least two.
Here use Theorem~\ref{guchain:main} and
Lemma~\ref{guend:base}. If a gap in the run exceeds two,
the regularity bound of three through the initial twos
permits truncation at the first such gap. All subsequent
regularity bounds are two by Lemma~\ref{guend:propagate}.
The preceding argument for adjoining outside gaps applies.
It remains to consider the run \(2^k\) starting just after
an empty centre.

Use \(X_j^1(t)\) from Section~\ref{guchain:section} for the
top module on \((0,2^{j-1},t)\). In \(X_j^1[2]\) denote the
submodule away from pairs of rows by \(H_j\), and the
quotient on pairs of rows by \(U_j\). We claim that \(H_j\)
is linear at zero and \(U_j\) is linear at one, with
\[
        U_j(0)=0,\qquad \operatorname{ch}U_j(b)=B_j(b)
                  \quad (b\ge1).
\]
For the row calculation evaluate at one variable \(x,y\)
in each colour and write \(D=xy\). The desired character
becomes \(yD^j h_{b-1}(x,y)\). For \(j=1\) use
\[
 0\longrightarrow X_1^1(t)\longrightarrow
       N_0(0)\star M_1(t)\longrightarrow N_1(t)\longrightarrow0
                              \qquad (t\ge2).
\]
The target is a pair of rows, and the row calculation is
\(D h_b(x,y)-x^{b+1}y=yD h_{b-1}(x,y)\) at \(t=2+b\),
with \(h_{-1}=0\). Lemma~\ref{guone:rows} gives the
assertion for \(H_1\).

At \(j\ge2\) write \(W=X_{j-1}^0(2)\). Separating the last
cut and using concentration at \(t\ge2\) gives
\[
 0\longrightarrow X_j^1(t)\longrightarrow
 X_{j-1}^1(2)\star P_t\ \oplus\ W\star M_1(t)
     \longrightarrow X_{j-1}^1(2+t)\longrightarrow0.
\]
The first summand covers \(H_{j-1}(t)\) by induction and
has no pairs of rows. Its kernel is a first right syzygy,
linear at one in \(t\). Thus \(H_j\) is an extension of the
submodule in Lemma~\ref{guone:rows} by this kernel truncated
and renumbered at two. Both are linear at zero. The
two-variable character of \(W\) is
\(yD^{j-2} h_1(x,y)\). Indeed the unmarked alternating sum
for \((0,2^{l-1},c)\) is \(yD^{l-1}h_{c-1}(x,y)\) for
\(l,c\ge1\), starting with \(h_c-x^c\) and separating
the last cut by \(h_1h_c-h_{c+1}=D h_{c-1}\).
Consequently the quotient has character
\[
        yD^{j-1}(h_1 h_b-h_{b+1})=yD^j h_{b-1}.
\]
At every step \(X_j^1[2]\) has regularity at most one by
\eqref{guchain:induct}. The quotient bound gives the same
for \(U_j\), which vanishes at zero. This proves the claim.

Now append one ineligible gap \(b\). The last-cut map is
\(X_k^1(2)\star P_b\to X_k^1(2+b)\). Its image is exactly
\(H_k(b)\), so the new lower module is \(U_k(b)\), with
top module the first syzygy of \(H_k\). These are both
linear at one. Appending further gaps therefore acts on
each by the successive right kernels, by the argument of
\eqref{one:outside}. This proves that the lower character
is the correction in \eqref{guone:first} and that all
remaining homology is at the top.

\subsection{Setting a final set of variables equal to zero}

We give the algebra needed for a run preceded by a split gap.
For a left \(P\)-module \(M\) whose term of grading \(r\)
has rank \(c+r\) with a fixed \(c\ge0\), set
\[
          M^{(b)}_r=T(b,c+r)\otimes_{\mathcal H_{c+r}} M(r),
                         \qquad A_b=P^{(b)} .
\]
Use the operators and word weights of Section~\ref{lev:section}.
This evaluation is exact and sends induction to ordinary tensor
product. Indeed the tensor product over the larger Hecke algebra
cancels induction, leaving the word space restricted to the
consecutive blocks. The weight character of the evaluation of
a simple \(S^\lambda\) is the Schur polynomial in \(b\) letters
by Young's rule.

The graded algebra \(A_b\) has generators \(x_1,\ldots,x_b\)
and relations
\[
              x_jx_i=v x_ix_j\quad(i<j),\qquad v=\sqrt Q.
\]
This follows from the word rule and the projection to the
trivial module. The weakly increasing monomials are a basis,
since every word weight in the trivial product has multiplicity
one. Evaluation of the two contraction resolutions in
Lemma~\ref{mid:linear} gives the left and right Koszul
resolutions of the augmentation of \(A_b\). Their generators
in degree \(i\) have weight character \(e_i(x_1,\ldots,x_b)\).
The sign space on any \(i\) distinct letters gives one such
generator. In the differential separating a singleton every
choice of the singleton occurs with nonzero coefficient.
Indeed the sign vector in the induced word space has nonzero
coefficient at all permutations by the two-letter rule,
and its components upon separating a letter already have
sign on the remaining letters. In particular for any graded
left module \(L\) the last right Koszul term computes
\begin{equation}\label{guone:soc}
      \operatorname{Tor}^{A_b}_b(K,L)
        =\bigwedge\nolimits^b K^b \otimes
             \{u\in L:x_1u=\cdots=x_bu=0\},
\end{equation}
where the first factor denotes the one-dimensional weight
\(x_1\cdots x_b\) in grading \(b\). Call the space in
braces the socle. If \(M\) is linear starting at \(d\),
its free resolution evaluates to a free linear resolution
of \(M^{(b)}\), still in the grading \(r\). In particular
its socle can occur only at \(d\).

\begin{lemma}\leavevmode\label{guone:kill}
Let \(M\) be linear starting at \(d\) and \(b\ge m\ge1\).
Use \(A_m\) as a quotient of \(A_b\) by setting the last
\(b-m\) letters equal to zero. Then
\[
 A_m\otimes_{A_b} M^{(b)}
               \quad\text{is linear starting at }d,
\]
and for \(i>0\) the group
\(\operatorname{Tor}^{A_b}_i(A_m,M^{(b)})\) is supported
in grading \(d+i\).
\end{lemma}
\begin{proof}
At each stage we have a linear module \(L\) over \(A_l\)
with the original weight projections and the raising operators
for the first \(l\) letters. Indeed after killing a last
letter the operators on the remaining letters preserve the
submodule divided out, by the tensor rules in
Section~\ref{lev:section}. We show that
\(\ker(x_l:L\to L)\) is supported in grading \(d\).

Take a weight vector \(u\) killed by \(x_{i+1}\), \(1\le i<l\),
and let \(c_u>0\) be the eigenvalue of \(K_i K_{i+1}^{-1}\)
on \(u\). The tensor rule gives
\[
 E_i(x_{i+1}u)=c_u x_i u+x_{i+1}E_i u,
 \qquad E_i(x_i u)=x_i E_i u .
\]
As each application of \(E_i\) multiplies the weight ratio
by \(v^2\), induction gives
\[
 x_{i+1} E_i^a u
    =-c_u(1+v^2+\cdots+v^{2a-2})x_i E_i^{a-1}u
                           \qquad (a\ge1).
\]
The coefficients are nonzero. Commuting the two variables
past one another now expresses \(x_i^a u\) as a nonzero
scalar times \(x_{i+1}^a E_i^a u\). The latter is zero for
large \(a\), since the number of letters \(i+1\) in the
weight decreases at every raising. The same conclusion
holds if \(x_{i+1}^j u=0\) for some \(j\ge1\). Apply the
case just proved to \(x_{i+1}^{j-1}u\), commute a sufficiently
high power of \(x_i\) back past \(x_{i+1}^{j-1}\), and
use induction on \(j\).

Thus a homogeneous weight vector killed by \(x_l\) is killed
by a power of each variable. It generates a finite-dimensional
submodule by the ordered monomial basis and the commutation
relations. If nonzero, that submodule has a nonzero top
graded piece killed by every variable. By \eqref{guone:soc}
this piece lies in degree \(d\). Since \(L\) starts at \(d\),
the original vector also lies there. Weight decomposition
gives the claim for the full kernel.

For \(l>m\) the right resolution of \(A_{l-1}\) over \(A_l\)
is the two-term free resolution given by left multiplication
by \(x_l\), injective by the monomial basis. Thus the only
positive Tor with \(L\) is in degree one, supported in grading
\(d+1\), with trivial action of the positive part of \(A_{l-1}\).
Put \(\bar L=A_{l-1}\otimes_{A_l}L\). To prove its linearity
use the two successive tensor products
\[
     \operatorname{Tor}^{A_{l-1}}_i
       \bigl(B,\operatorname{Tor}^{A_l}_j(A_{l-1},L)\bigr)
               \ \Longrightarrow\ 
                 \operatorname{Tor}^{A_l}_{i+j}(B,L).
\]
This is the double complex obtained from a free right
\(A_{l-1}\)-resolution of \(B\) and a free left \(A_l\)-resolution
of \(L\) reduced to \(A_{l-1}\). The other order gives the
stated abutment because the reduced terms are free.

First take \(B=K\). The row \(j=1\) is supported in grading
\(d+1+i\). The row \(j=0\) starts in grading \(d+i\) by
the Koszul lower bound. The only possible higher differential
from \((i,0)\) goes to \((i-2,1)\), of strictly smaller
grading, and none enters \((i,0)\). Linearity of \(L\)
therefore proves linearity of \(\bar L\).
Now take \(B=A_m\) and induct on \(l-m\). The row \(j=0\)
in positive homological degrees has the claimed support
by induction applied to \(\bar L\). The row \(j=1\) has it
as well, since \(\operatorname{Tor}^{A_{l-1}}_i(A_m,K)\)
is supported in grading \(i\). Indeed \(A_{l-1}\) is free
on the left over the algebra on the last \(l-1-m\) variables,
by ordering these variables first. Extending the right
Koszul resolution of the augmentation of that algebra gives
a free right resolution of \(A_m\). This proves the support
assertion and the lemma.
\end{proof}

\begin{lemma}\leavevmode\label{guone:image}
Suppose a left \(P\)-submodule \(M\subseteq P\star W\) is
linear starting at one, with \(W\) a fixed module of rank
\(c\). Evaluate on \(m+n\) letters in the order \(X,Y\)
and project the first polynomial factor to the algebra on
\(X\). Let \(G_r\) be the weight character of the resulting
image in \(A_m(r)\otimes W^{(m+n)}\) and \(F_r\) the weight
character of \(M^{(m+n)}_r\). Then
\begin{align}
 G_r&=\sum_{j=0}^n(-1)^j e_j(Y)F_{r-j}
                                      &&(r>n+1),\label{guone:high}\\
 0&=\sum_{i=0}^m(-1)^i e_i(X)G_{r+m-i}
                                      &&(r\ge1).\label{guone:low}
\end{align}
In particular if \(F_r\) is a linear combination of
\(h_{r+d}(Z)\) with \(d\ge0\) and coefficients independent
of \(r\), the same combination of \(h_{r+d}(X)\) gives \(G_r\).
\end{lemma}
\begin{proof}
The quotient of \(P\star W\) by \(M\) is linear at zero by
the exact-sequence bounds of Section~\ref{one:section}.
Apply evaluation and reduction to \(A_m\). By
Lemma~\ref{guone:kill} the kernel of the map from the reduced
module \(\bar M=A_m\otimes_{A_{m+n}}M^{(m+n)}\) to the
reduced free module is supported at one, since it comes
from the first Tor of the quotient. This kernel is exactly
the socle of \(\bar M\). It is killed by the positive part,
and a free \(A_m\)-module has no socle since \(m\ge1\).

For \(r>n+1\) all positive Tor of this reduction of \(M^{(m+n)}\)
vanish by the lemma and the \(n\)-step Koszul resolution
on the \(Y\) variables. Its alternating sum gives
\eqref{guone:high}. For \(r\ge1\), take instead the right
Koszul complex on \(X\) with coefficients in \(\bar M\) at
total grading \(r+m\). Linearity at one excludes all
homology if \(r>1\). At \(r=1\) only the last term can
give homology, exactly the socle with its top exterior
factor by \eqref{guone:soc}. Subtracting that homology
replaces the character of \(\bar M_1\) by \(G_1\) in the
last term of the alternating sum. All other terms already
have the image characters. This proves \eqref{guone:low}.

For the final assertion apply the identity
\[
 \left(\sum_{i=0}^{|A|}(-t)^i e_i(A)\right)
 \left(\sum_{j\ge0}t^j h_j(A)\right)=1
\]
first to \(A=Y\) and then to \(A=X\).
Replacing \(h_{r+d}(Z)\) by \(h_{r+d}(X)\) solves
\eqref{guone:high} and obeys \eqref{guone:low} at every
\(r\ge1\). Since \(e_m(X)\ne0\), the latter recursion
determines all remaining values uniquely by descent.
\end{proof}

\subsection{Runs preceded by a split gap}

\begin{proof}[Completion of the proof of Theorem~\ref{guone:main}]
Suppose \(\min J\ge2\). On the split list
\((r,t_2,\ldots,t_s)\) with \(r\ge1\), let \(M(r)\)
be the top kernel with the mark restricted to \(J\).
Thus \(M\) is a submodule of \(P\star W\) by extension of
the first interval, where \(W\) is the direct sum of the
finest split terms on the remaining list with the mark in
\(J\). Set \(M(0)=0\). Its character on \(Z\) is precisely
\(F_r\) by the proof of Theorem~\ref{one:main}. That proof
for a single run prescribes eligible indices and allows
arbitrary positive outside sizes.

This left module is linear starting at one. For an internal
run use Proposition~\ref{one:both} and \eqref{one:outside}.
In detail, adjoining gaps on the left preserves the property
\eqref{one:mixed}, and so does adjoining them on the right.
Each right operation takes a truncation followed by a first
right syzygy as proved just after \eqref{one:mixed}.
In particular left linearity holds for every fixed right
list. If \(J\) touches the right end, filter by the last
elementary gap of the marked block as in
Section~\ref{one:section}. All these gaps are in \(J\),
of size at least two. At each fixed last index the prefix
ends in the split marked module, and the suffix is
unmarked. Taking consecutive left syzygies from the end of
the prefix gives homology only at the top and linearity
at one in \(r\). The suffix is fixed, so induction with its
top module preserves this linearity. The filtration thus
expresses \(M\) by extensions of linear modules with the
same starting degree, proving the assertion in this case too.

At the finest unitary face the mark lies strictly after the
first split interval. The kernel for all mergers between
split intervals is \(N_0(a)\star M(g)\) by exactness of
induction. There is just one more condition, the kernel
of the map
\[
 N_0(a)\star M(g)\longrightarrow
 N_0(a)\star P_g\star W\longrightarrow N_0(a+g)\star W .
\]
Here the first arrow is inclusion and the second is entirely
unmarked at the centre. Its source before imposing this
condition has character \(h_a(X)F_g\).

Apply the two-colour identification \eqref{guint:diagram}
at \(h=0\). The argument for that identification uses no
row bound and works for all labels. In the two-colour
category the map is inclusion followed by projection of
the \(P_g\) factor to pure \(X\) and multiplication by
\(P_a\) in \(X\). Evaluating the two colours on their
respective alphabets identifies this with
\[
 A_m(a)\otimes M^{(m+n)}_g
        \longrightarrow A_m(a+g)\otimes W^{(m+n)} .
\]
For clarity, the identification of the evaluation of
\(\Delta M\) with the single-alphabet evaluation uses
concatenating the \(X\) letters before the \(Y\) letters.
It is an isomorphism by the word induction in
Lemma~\ref{lev:weights}. On products the normalized sorting
shuffle of Section~\ref{guint:section} moves earlier \(Y\)
letters past later \(X\) letters. Applied on the right to
a word sorted by colour, each crossing interchanges an
\(X,Y\) pair and contributes \(v^{-1}\), by the word rule.
Thus the allocation with no \(Y\) letters in the first
factor has scalar one, and every other allocation in that
factor vanishes under the projection in question.

Generation at one gives
\[
              M^{(m+n)}_{a+g}=A_{m+n}(a)M^{(m+n)}_g .
\]
The terms with a \(Y\) letter in the multiplier die on
projecting to the free module over \(A_m\). The image of
the last displayed map is consequently exactly the degree
\(a+g\) image of Lemma~\ref{guone:image}. Its character is
\(G_{a+g}\). Subtraction proves \eqref{guone:late}, including
the case \(a=0,\ g=1\). Since the two alphabets have at least
\(p\) letters, evaluation distinguishes all pairs of
partitions in the answer. This completes the proof.
\end{proof}

\begin{example}[Substituting just the first factor]\label{ex:guone}
Take $p=3$ and gaps $(0,1,2)$, so $S=\{2,3\}$ and the only
run is $J=\{2\}$. Before the change of alphabet one has
\[
   F_r=h_r(Z)e_2(Z)-h_{r+1}(Z)h_1(Z)+h_{r+2}(Z).
\]
Indeed the finest split list is $(r,2)$ with mark on
the second block, and the merged term is $m_{r+2}$.
In particular $F_1=e_3(Z)$. Now
\[
 \begin{aligned}
  G_1&=h_1(X)e_2(Z)-h_2(X)h_1(Z)+h_3(X)\\
     &=e_3(X)+e_2(X)h_1(Y)+h_1(X)e_2(Y).
 \end{aligned}
\]
Thus $T=F_1-G_1=e_3(Y)$. Summing the four face terms gives
\[
 \Xi=F_1-h_1(Y)h_2(Z)-h_1(X)e_2(Z)+h_2(X)h_1(Y).
\]
The lower character is $T-\Xi=s_{(2,1)}(X)+h_1(Y)h_2(Z)$.
Both are actual characters in the two alphabets, in degrees
$m_t+2$ and $m_t+3$, respectively.
\end{example}

\begin{example}[A correction from the first run]\label{ex:firsttwos}
For the gaps $(0,2,1,1)$ we have $J=\{1\}$ and
$\delta=(1,1)$ in \eqref{guone:first}. Its two coarsenings
give
\[
 \begin{aligned}
   T_J-\Xi_J
      &=B_1(1)h_1(Z)-B_1(2)\\
      &=s_{(1,1)}(X)h_2(Y)+h_1(X)s_{(2,1)}(Y).
 \end{aligned}
\]
The term $B_1(2)$ subtracts the contribution of merging
the two singleton gaps. Here $S=\{1,2,4\}$ has two runs
as a set of positions, while the eligible gaps form only
one run. To recover the entire lower character we must
also allow a mark in a block disjoint from $J$. The two
final singleton gaps must then merge, while the first
two gaps may remain separate or merge. Thus
\[
 \Xi_J-\Xi=(h_2(Z)-h_2(X))e_2(Z).
\]
Each of the two displayed constituents of $T_J-\Xi_J$
occurs twice more here, by Pieri. Its total multiplicity
is three in degree $m_t+3$ at weight $m_t+2$.
\end{example}

\section{Column pairs and arbitrary sets of missing cuts}
\label{holes:section}

Consider the staircase series of $\mathrm{GU}_{n_t+2p}(q)$ with
$2$-quotient
\[
        (\alpha,\beta)=((1^A),(1^B)),\qquad p=A+B .
\]
We use $F^2$ and $Q=q^2$.  Write $S\subseteq[1,p]$ for the cuts
where equality is allowed.  For a set $J$ of integers put
\[
 \nu(J)=\sum_{\text{maximal runs }I\text{ of }J}
             \left\lceil |I|/2\right\rceil .
\]
Equivalently $\nu(J)$ is the largest size of a subset of $J$
containing no two consecutive integers.  We give an absolute degree
formula, including the case of arbitrarily interspersed odd and even
holes. A run here is a maximal nonempty interval. The
rank-one attachment suffices when the last position is absent
or belongs to an even run. We use the full attachment theorem
for a final odd run.
\subsection{Inputs and formula}

We specify the geometric inputs so that the range of the result is
explicit.  We use the staircase gallery with its usual decomposition
at a rational outer subflag.  For its open central factor of absorption $b$ the
spectrum in the staircase series is
\begin{equation}\label{holes:base}
 \eta_{h,v}=((h),(1^v)),\quad h+v=b,\qquad
 (i,j)=(m_t+2h+v,m_t+2h),\qquad\text{multiplicity }1 .
\end{equation}
As usual $j$ denotes the weight.  The local input about maps is
\begin{equation}\label{holes:rankone}
 \text{the connecting component from }
 R_{\mathrm{GL}_1\times\mathrm{GU}}^{\mathrm{GU}}
      (\mathbf 1\boxtimes\eta_{h,v})
 \text{ to }\eta_{h,v+1}\text{ is nonzero.}
\end{equation}
Here and below the two unitary factors have absorptions $h+v$ and
$h+v+1$.  By Theorem~\ref{stair:open} both formulas hold for every
$t\ge2$. Only $h=0,1$ and $h+v\ge p-\max S$ enter when
$S$ is nonempty, since the first diagram is a column.
The component increasing $h$ is treated at the end of this
section by Theorem~\ref{stair:mixed}.
For a nonempty $J\subseteq[1,p]$ let $M=\max J$ and
$T=[1,M]\setminus J$.  For $C\subseteq T$, take the positive lengths
$r_1,\ldots,r_{|C|+1}$ between $0$, the ordered elements of $C$
and $M$.  In commuting indeterminates $X,Y$ put
\[
 a_r=\begin{cases}1+XY&r\ \text{even},\\X+Y&r\ \text{odd},\end{cases}
 \qquad
 b_r=\begin{cases}1&r\ \text{even},\\X&r\ \text{odd},\end{cases}
\]
\begin{equation}\label{holes:poly}
 P_J(X,Y)=\sum_{C\subseteq T}(-1)^{|C|}
                   \left(\prod_{i=1}^{|C|} a_{r_i}\right)b_{r_{|C|+1}} .
\end{equation}
For $J=\varnothing$ put $M=0$ and $P_J=1$.

\begin{theorem}\leavevmode\label{holes:main}
With the inputs of Theorem~\ref{stair:open}, suppose
$p\notin S$, or that the final run ending at $p$ has even length.
This includes every $S$ with $\max S\le B$ when $A>0$.
The same conclusion holds for $A=0$ without restriction on $S$.
At weight $m_t+2E$ the only possible cohomological degree is
\begin{equation}\label{holes:degree}
                    i=m_t+p+E-\nu(S).
\end{equation}
For each $h\in\{0,1\}$ with $h\le A$ use $J=S\cap[1,p-h]$
and its $M$ as above.  Set
\[
 k=E-h,\qquad x=A-E,\qquad y=M-A-E+2h,\qquad
 c=M-k-\nu(J).
\]
The actual multiplicity in \eqref{holes:degree} is the sum over
these $h$ of the nonnegative integers
\begin{equation}\label{holes:mult}
        (-1)^c [X^xY^y]P_J(X,Y).
\end{equation}
An index with $\min(x,y,k)<0$ or
$c\notin[0,M-|J|]$ contributes zero.

For arbitrary $S$, including an odd final run at $p$, the same
formula computes the homology of the associated graded complex for
the filtration by $h$, with degree $m_t+p+E-\nu(J)$ on its $h$-th
part.
\end{theorem}

In particular the first assertion covers the entire range
$\max S\le B$ of the two-column question, even if both parities
occur in $T$.  Formula \eqref{holes:poly} may be computed without
listing subsets.  For $j\in T$ in increasing order set
$f_0=1$ and $f_j=-\sum_{i\in\{0\}\cup T,\,i<j}f_i a_{j-i}$.
Then $P_J=\sum_{i\in\{0\}\cup T} f_i b_{M-i}$ for $M>0$.

\subsection{The raw face complex}

The two roles of a cut will be kept separate.  A raw face specifies
the exact set $D\subseteq S$ of equalities.  Later we impose equality
at some missing cuts and allow all other cuts in a prefix.
On a raw face with last cut $i_0=\max(D\cup\{0\})$ there are
$|D|$ open split factors, of total rank $i_0$, and the open
unitary factor with absorption $p-i_0$.  These are induced from the
Levi of the rational subflag.  Fix the column-pair label and weight
$m_t+2E$.  If the split arm indices are $e_j$, then
\[
 h+v=p-i_0,\qquad E=h+\sum_j e_j,\qquad
 i_{\rm coh}=m_t+p+E-|D|.
\]
Thus all differentials after the first in the raw face spectral
sequence vanish, and the resulting multiplicities are actual
cohomology multiplicities.  The incidence differential removes a
cut.  It either merges two split blocks or attaches the last block
to the unitary factor.  In the latter case $h$ increases by the
arm index of the attached block, by conservation of weight.  Only
$h=0,1$ can occur by column branching.  We first retain exactly the
differential preserving $h$.

For this fixed $h$, number the admissible cuts by
$J=S\cap[1,p-h]$ and abbreviate $M=\max(J\cup\{0\})$.
An absorption below $h$ cannot occur.  The last $p-h-M$ vertical
boxes are implicit throughout.
Use the ordinary commutative algebra and module
\begin{equation}\label{holes:rawalgebra}
 \mathcal A=K[\xi,\eta,\zeta]/(\zeta^2),\qquad
 \mathcal L=\mathcal A/(\xi,\zeta)=K[\eta].
\end{equation}
The lengths of the three generators are $1,1,2$.  The letter
$\xi$ uses one $H$ box, $\eta$ uses one $V$ box, and $\zeta$ uses
one of each and has arm index one.  Only $\zeta$ carries an arm
index.  Take total exponents $(x,y,k)$ as in the theorem, so
$x+y+2k=M$.

\begin{lemma}\leavevmode\label{holes:raw}
The fixed-$h$ multiplicity complex, in homological degree $|D|$,
is isomorphic to the following subcomplex of the normalized bar
complex for $(K,\mathcal A,\mathcal L)$.  Use one positive-length
monomial of $\mathcal A$ in each successive gap ending at a cut of
$D$ and one monomial of $\mathcal L$ of length $M-i_0$ at the end.
Keep exactly the total exponents $(x,y,k)$ and the cut sets
$D\subseteq J$.  The differential multiplies neighboring entries,
including the module action at the end, with signs $(-1)^{j-1}$
at the $j$-th cut.
\end{lemma}

\begin{proof}
We give the identification of the maps since agreement of the
dimensions would not suffice.  Work first in the dual multiplicity
spaces, using Frobenius reciprocity.  Realize the type $B$
Harish--Chandra simple in the seminormal bitableau model, numbering
positions from the unitary end.  Its basis consists of words in
$H,V$ of the two fixed totals.  On the central
$\eta_{h,v}$ take the tableau beginning with $H^hV^v$.  Evaluation
there identifies the multiplicity space after restriction to the
central algebra with the span of bitableaux beginning with this
word.  Indeed the central simple acts on the tableaux of its fixed
shape, with one such copy for every continuation.  Evaluation on
the chosen tableau picks the same coordinate in each copy.
After the finite type $A$ sign involution of
Theorem~\ref{split:edge}, this space is the Young permutation module
on the remaining $A-h$ letters $H$ and $B-v$ letters $V$.

To make these choices simultaneously, start with the tableau
$H^h V^B H^{A-h}$ and apply the twisted Hecke
elements for the minimal shuffles of the remaining $V$ and $H$
strings, in the order $V<H$.  The generating vector is trivial for
the two within-string Hecke algebras.  Each adjacent interchange
of different colors is standard, and its off-diagonal seminormal
coefficient is nonzero.  In the type $B$ parameters this also
follows from the opposite signs of the two colors' contents, whose
ratio is neither $Q$ nor $Q^{-1}$.  Expansion of a reduced shuffle
has a nonzero leading coefficient and all other terms have fewer
inversions.  The permutation-module map is therefore an isomorphism.
A shuffle leaving the initial $v$ vertical boxes in place uses just
the later generators.  This identifies the inclusion of the space
with initial $H^hV^{v+1}$ in that with initial $H^hV^v$ with
prefixing a single $V$.  In the dual multiplicity spaces the
rank-one attachment is this inclusion up to a nonzero scalar.
Indeed its adjoint selects the multiplicity-one central branching
line, whose chosen tableau extends the earlier one by $V$.
The scalar is nonzero by \eqref{holes:rankone}.  The choice is
compatible with every remaining split parabolic.

Upon restriction to the successive split blocks the permutation
module is a direct sum by the two color counts in each block.
The order of the blocks may be reversed when working from the
unitary end, which only reverses the order of a finite type $A$
diagram.  In a block of length $r$ the multiplicity of the trivial
representation is one.  That of $V_r$ is one if both colors occur
and zero otherwise.  All higher exterior powers have multiplicity
zero.  This follows by restricting to the two within-color
parabolics, where $V_r$ is the sum of their reflection spaces and,
when both colors occur, one trivial line.  These three possibilities
are exactly the monomials of \eqref{holes:rawalgebra} in a block
of given colors and arm index.

Every allowed component of a split refinement is nonzero.
For index zero the trivial vector is the sum of all words of the
specified colors.  For index one use the permutation space with
basis $t_i$ in the proof of Theorem~\ref{split:edge}.  In the target
word module a generator acts by $Q$ on equal letters, sends $VH$
to $HV$, and sends $HV$ to $Q\,VH+(Q-1)HV$ in the two positions.
Send $t_r$ to the sum of words ending in $H$.  This gives a Hecke
map from that permutation space, since the vector is fixed in the
trivial character of the first $r-1$ positions.  The image of
$t_i$ is the sum of words with $H$ in position $i$, weighted by
$Q$ to the number of $H$ letters strictly after $i$, as follows
by descending induction.  Consequently $g_i=t_i-Q t_{i+1}$ maps to
\[
       \sum_{P,R}Q^{\#H(R)}
              \bigl(P\,HV\,R-Q\,P\,VH\,R\bigr),
\]
where $P,R$ are the possible surrounding words.  On a subblock
this formula is the same formula there tensored with trivial
vectors on the other blocks and multiplied by a nonzero power
of $Q$ for fixed color counts.  By Theorem~\ref{split:edge} the
dual of a split merger uses precisely these inclusions of reflection
spaces.  Thus refinement distributes the two colors and the arm
index in every admissible way, with no other components.

An attachment preserving $h$ must have index zero.  For its dual
map refine the whole attached block of length $r$ into singletons,
temporarily allowing all cuts through $M$.  The route that extends
the central prefix one letter at a time uses $r$ rank-one maps.
The incidence squares identify it, up to sign, with first splitting
off the block of length $r$ and then refining the split block.
All intermediate arm indices on this route are zero.  Refinement
of that block sends a trivial vector to the sum of all its words,
injectively and separately by their color counts.  The rank-one
route contains only the word $V^r$ and has a nonzero coefficient.
This proves that the only surviving attachments in the fixed-$h$
part multiply by powers of $\eta$, exactly as in $\mathcal L$.

It remains to normalize all nonzero scalars simultaneously.  Return
to the direction of merging blocks, and divide out the indicated
incidence signs.  A specified decorated face has at most one
decoration after a prescribed merger.  The products of scalars
along the two sides of each admissible square are equal by
$d_1^2=0$.  Hence any ordered refinement into a word of single
letters $\xi,\eta,\zeta$ with empty terminal monomial has a
well-defined product to the given face.  The letters $\zeta$
occupy two consecutive positions each, with no internal cut.
All such words of the fixed totals occur in the full prefix.

Two words differing by a swap of distinct adjacent letters have a
common face merging the pair.  Use the ratio of the two products
to that face to compare their basis scales.  These comparisons
are consistent.  In sorting a word by adjacent inversions two
choices either commute on disjoint pairs or form the braid on
three strictly decreasing letters.  In both cases the competing
paths have a common coarsening, merging each disjoint pair or
merging the entire triple.  Each such block contains at most one
$\zeta$.  The equal-product property just proved makes the ratios
telescope through this coarsening.  Induction on the inversion
number gives a well-defined scale relative to the sorted word.
Any two words refining the same face are related by such swaps
within its blocks, with the terminal string consisting solely of
$\eta$ letters.  Propagating the scales to this face is therefore
independent of its refinement.  This normalizes every merger,
and restriction to the cut sets in $J$ gives the assertion.
\end{proof}

\subsection{Complete blocks and the maps cutting them}

In this subsection $M>0$.  Let $B$ denote the normalized complex of
Lemma~\ref{holes:raw} with all cuts through $M$.  For $C\subseteq T$
let $B_{\supseteq C}$ be its quotient by the span of decorated faces
whose cut sets fail to contain $C$.  This span is a subcomplex.
There is an exact augmented sequence of complexes
\begin{equation}\label{holes:resolution}
 0\longrightarrow B_J\longrightarrow B\longrightarrow
 \bigoplus_{|C|=1} B_{\supseteq C}\longrightarrow
 \bigoplus_{|C|=2} B_{\supseteq C}\longrightarrow\cdots ,
\end{equation}
where $B_J$ is the subcomplex in Lemma~\ref{holes:raw}, and the
arrows use the alternating quotient maps.  On a single decorated
face this is the augmented simplex on its cuts belonging to $T$,
with the first term handling the empty intersection.  In the
unaugmented part of \eqref{holes:resolution} the total homological
degree is the bar degree minus $|C|$.

Fixing the cuts in $C$ makes the bar complex the tensor product
of complete bars of the prescribed gap lengths.  In every gap
except the last one the right-hand coefficient is $K$, so the last
positive-length factor cannot be removed.  In the last gap it is
$\mathcal L$.  We record the homologies and their maps.

\begin{lemma}\leavevmode\label{holes:complete}
The graded duals of the complete bar homologies with coefficient
$K$ and $\mathcal L$, respectively, are
\[
 R=K\langle X,Y,Z\rangle/
 (X^2,Y^2,XY+YX,XZ+ZX,YZ+ZY),\qquad L=R/(Y).
\]
Use lengths $1,1,2$ for $X,Y,Z$ and bar degree one for each.
The duals of the maps imposing one extra cut are multiplication
in $R$ and its action on $L$, in the specified lengths.
\end{lemma}

\begin{proof}
A free right $\mathcal A$-resolution of $K$ is the tensor product
over $K$ of the two ordinary one-variable Koszul resolutions with
the periodic resolution
\[
 \cdots\xrightarrow{\zeta} K[\zeta]/(\zeta^2)
 \xrightarrow{\zeta}K[\zeta]/(\zeta^2)
 \longrightarrow K .
\]
Exactness of the periodic factor is the equality
$\ker(\zeta)=(\zeta)$.  In the normalized free bar resolution the
basis vector with exponents $(a,b,l)$, $a,b\in\{0,1\}$ and $l\ge0$,
is represented up to sign by the signed sum of the shuffles of
$a$ letters $\xi$, $b$ letters $\eta$ and the ordered string of
$l$ letters $\zeta$.  Repeated $\zeta$'s are never permuted among
themselves.  For a direct check, take the order
$\xi,\eta,\zeta$ and multiply the signed sum by
$(-1)^{l(l-1)/2}$.  Interior products of distinct letters cancel
in pairs and equal adjacent letters have product $\zeta^2=0$.
Moving the final letter into the coefficient gives the three
Koszul signs $1,(-1)^a,(-1)^{a+b}$ for the terms that exist.
This defines a comparison of free resolutions lifting the identity.
Tensoring with $K$ kills every differential.  Tensoring with
$\mathcal L$ leaves the single Koszul differential for $\eta$ on
$K[\eta]$, so representatives use $b=0$ and terminal coefficient
$1$.

Use the unscaled signed sums as homology bases.  Imposing a cut
keeps exactly the words with a break at the specified length and
separates the two subwords.  For prescribed exponent triples on
the two sides this is the tensor of their signed sums times the
sign for crossing distinct letters.  No binomial factor occurs
for the repeated $\zeta$'s.  This proves both the stated
relations and the multiplication rule, including the quotient
killing $Y$ at the terminal end.
\end{proof}

In particular the two positive-length spaces $R_r,L_r$, upon
forgetting powers of $Z$, have character polynomials $a_r,b_r$
as in \eqref{holes:poly}.  In length $2d>0$ the two external
basis vectors are $Z^d,XYZ^{d-1}$, and the terminal one is $Z^d$.
In length $2d+1$ they are $XZ^d,YZ^d$ externally and $XZ^d$ at
the terminal end.  This gives the actual complete-block
restrictions, including the cases in which an odd gap is created.

\subsection{Concentration for every pattern of parities}

Fix the list $\mathbf r=(r_1,\ldots,r_n)$ of gaps determined by
all of $T$.  Use the chain complex $K(\mathbf r)$ obtained by
retaining a subset of the $n-1$ separators.  In degree $c$ retain
$c$ of them, add lengths in each resulting block, use $R$ in its
specified length on the external blocks and $L$ on the last one,
and take the tensor product.  The differential merges blocks by
the alternating multiplications of Lemma~\ref{holes:complete}.
For total exponents $(x,y,k)$ it is the dual complex on bar
homologies in \eqref{holes:resolution}.  All those homologies
have the same bar degree $x+y+k=M-k$.

\begin{lemma}\leavevmode\label{holes:parity}
Put $\epsilon_i=r_i\bmod 2$ in $\{0,1\}$ and
$\rho(\mathbf r)=\sum_{i<n}\epsilon_i-\epsilon_n$.
In multidegree $(x,y,k)$ the homology of $K(\mathbf r)$ can occur
only in degree
\begin{equation}\label{holes:concentration}
                    2c=x+y+\rho(\mathbf r).
\end{equation}
\end{lemma}

\begin{proof}
Multiplication on the first factor by $Z^d$ identifies the
complexes before and after adding $2d$ to the first length, with
the corresponding shift in the exponent of $Z$.  This follows
from the explicit bases in every positive length and associativity.
We prove the assertion by induction together with the following
surjectivity.  If $n\ge2$ and $r_1$ is odd, multiplication on the
left by $XZ^d$, for every $d\ge0$, maps homology onto that for
the list $(r_1+2d+1,r_2,\ldots,r_n)$.  Surjectivity here concerns
the whole graded space, with the indicated shift of exponents.

For $n=1$ the single space is $L_{r_1}$ in degree zero and
\eqref{holes:concentration} holds.  For $n\ge2$ write
$a=r_1$, $b=r_2$, and $\mathbf t=(r_2,\ldots,r_n)$.
Splitting according to retention of the first separator expresses
the complex as the cone of the chain map
\[
 f:R_a\otimes K(\mathbf t)\ \longrightarrow\
               K(a+b,r_3,\ldots,r_n)
\]
given by multiplication.  The source of $f$ is shifted up by one
in the cone.  If $a$ is even, its $Z^{a/2}$ summand maps
isomorphically to the target.  Projection onto the other summand
therefore identifies the cone homology with
\begin{equation}\label{holes:even}
       XYZ^{a/2-1}\otimes H(K(\mathbf t))[1] .
\end{equation}
This adds one to $c$ and two to $x+y$, as required.

Suppose $a$ is odd.  Each of the two source generators
$XZ^{(a-1)/2},YZ^{(a-1)/2}$ adds one to $x+y$.
The shifted source thus satisfies \eqref{holes:concentration},
with $\rho(\mathbf r)=\rho(\mathbf t)+1$.
The target has parameter $\rho(\mathbf t)+1$ or
$\rho(\mathbf t)-1$, according as the parity toggle of $b$
increases or decreases its signed contribution.  In the first
case the target is already in the required cone degree and $H(f)$
is zero by degrees.  In the second case $H(f)$ is onto from the
$X$ summand.  Indeed if $n>2$ then $b$ is odd, and this is the
inductive surjectivity for $\mathbf t$.  If $n=2$ then $b$ is
even, and multiplication by $XZ^{(a-1)/2}$ maps $L_b$ onto
$L_{a+b}$.  The cone exact sequence proves the concentration
in both cases.

It remains to prove the surjectivity assertion at this induction
step.  The projection of the cone homology to the shifted source
has image $\ker H(f)$ by exactness.  This kernel projects onto
the entire $Y$ summand of the source homology, since either
$H(f)=0$ or the $X$ summand alone surjects.  Multiplication on
the left by $XZ^d$ kills the $X$ summand and carries the $Y$
summand isomorphically to the summand in \eqref{holes:even} for
the new even length.  Projection in \eqref{holes:even} commutes
with this computation on the retained first separator.
Consequently the map of cone homologies is onto, completing
the simultaneous induction.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{holes:main}]
For $M>0$ the runs in $J$ have lengths $r_i-1$ for $i<n$,
omitting zeros, and $r_n$ for the last run.  Hence
\[
 \nu(J)=\sum_{i<n}\lfloor r_i/2\rfloor+\lceil r_n/2\rceil
       =\frac{M-\rho(\mathbf r)}2 .
\]
The bar homology in the resolution \eqref{holes:resolution}
occupies a single row of degree $M-k$, so there are no further
differentials after taking the homology in
Lemma~\ref{holes:parity}.  Since $x+y=M-2k$, its unique possible
column is $c=M-k-\nu(J)$.  Its dimension is the signed Euler
coefficient \eqref{holes:mult}, by the explicit bases of $R_r,L_r$.
The total homological degree of $B_J$ is $M-k-c=\nu(J)$.
For $M=0$ the one terminal term gives the same conclusion directly.
Returning to the raw cohomological grading proves the associated
graded assertion.

When $p\notin S$ the two $J$'s coincide.  Removing $p$ from an
even final run also preserves $\nu$.  Therefore at a fixed weight
the two possible values of $h$ contribute in exactly the same
cohomological degree.  Any remaining differential in the
$h$-filtration would raise that degree by one, which is impossible.
For $A=0$ there is only $h=0$.  This proves the formula for actual
cohomology.
\end{proof}

\subsection{Single holes and holes of one parity}

Assume $M=\max S\le B$ and $M>0$.  For $h\in\{0,1\}$ with $h\le A$
write $u=A-h$, $D=A-E$ and
$d_h=m_t+2E+p-h-M$.  The multiplicity in \eqref{holes:mult}
has degree $d_h+c$ and weight $m_t+2E$.

For a single hole $j$ the two polynomials before taking their
difference are $b_M$ and $a_j b_{M-j}$.  Every common monomial
has rank one under restriction by Lemma~\ref{holes:complete}.
Equivalently, in the variables $(u,E-h)$ the two lists are
\[
\begin{array}{c|c|c|l}
 M& j&\text{full prefix}&\text{closed divisor}\\ \hline
 2L&\text{even}&(L,L)&(L,L-1),(L,L)\\
 2L&\text{odd}&(L,L)&(L,L-1),(L+1,L-1)\\
 2L+1&\text{even}&(L+1,L)&(L+1,L-1),(L+1,L)\\
 2L+1&\text{odd}&(L+1,L)&(L,L),(L+1,L)
\end{array}
\]
The fixed-$h$ calculation indeed gives the actual restriction
ranks here.  At fixed weight the full-prefix terms and each
closed-hole intersection have degree $d_h$ for fixed $h$ by
the one-row calculation. Since $d_1=d_0-1$, no differential
raising $h$ from zero to one can raise cohomological degree
by one on this page. The filtration therefore degenerates
on both the full prefix and these intersections.
Their associated graded restriction in any such degree therefore
has just one possible piece in both source and target.

For $m=|T|\ge1$ all even holes give
$P_S=X^{M\bmod 2}(-XY)^m$.  This leaves exactly the allowed
$h=A-\lceil M/2\rceil$, $E=A-(M\bmod2)-m$, $c=m$, with
multiplicity one.  If there is no such $h$ the multiplicity is zero.
For all odd holes, put $U_m=\sum_{j=0}^{m-1}(-XY)^j$.  Then
\[
 P_S=\begin{cases}
  1-X(X+Y)U_m & M=2L,\\
  X-(X+Y)U_m & M=2L+1.
 \end{cases}
\]
Indeed in every nonempty intersection the first gap is odd, all
internal gaps are even and the final parity is opposite to that
of $M$.  After expansion each line in the table has multiplicity one.
Add the contributions in each bidegree.
\[
\begin{array}{c|c|c|c}
 M&u&D&c\\ \hline
 2L&L&0,\ldots,m&D\\
 2L&L+1&2,\ldots,m+1&D-1\\
 2L+1&L&0,\ldots,m-1&D+1\\
 2L+1&L+1&2,\ldots,m&D
\end{array}
\]
An empty interval gives no line.  Since \eqref{holes:degree}
changes parity exactly when $D$ does, the label occurs in both
parities for $M=2L$ precisely if $A\in\{L,L+1\}$ or if
$A=L+2$ and $m\ge2$.  For $M=2L+1$ it occurs in both parities
precisely if $A\in\{L,L+1\}$ and $m\ge2$ or if $A=L+2$ and
$m\ge3$.  In particular one hole gives overlap exactly for even
$M$, odd $j$ and $A\in\{M/2,M/2+1\}$.

\subsection{The remaining endpoint and its mixed differential}

We finish the two-column calculation even when the last cut
$p$ is allowed and the final run has odd length.  Write $N_h(E)$
for the associated graded multiplicity \eqref{holes:mult},
taking it to be zero if $h>A$.

\begin{theorem}\leavevmode\label{holes:endpoint}
Suppose $p\in S$ and the run ending there has odd length.
Put $T=[1,p]\setminus S$ and $m=|T|$.
\begin{itemize}
\item If some hole is odd, the only possible degree at weight
$m_t+2E$ is $m_t+p+E-\nu(S)$, with actual multiplicity
$N_0(E)-N_1(E)$.  The connecting differential from $h=0$ onto
$h=1$ is surjective.
\item If all holes are even, including the empty set of holes,
then $p$ is odd.  There is no contribution unless $A=B+1$.
In that case there are two copies of multiplicity one, at
\[
 \begin{array}{c|c|c}
 E&\text{degree}&\text{weight}\\ \hline
 B-m&m_t+p+E-\nu(S)&m_t+2E\\
 B-m+1&m_t+p+E-\nu(S)+1&m_t+2E .
 \end{array}
\]
\end{itemize}
\end{theorem}

\begin{proof}
We first include the mixed map in Lemma~\ref{holes:raw} using
Theorem~\ref{stair:mixed}.  For $M=p$ use the same algebra
$\mathcal A$, with terminal module
\[
 \mathcal N=K[\eta]u\oplus K[\eta]w,\qquad
 \xi\mathcal N=0,\qquad \zeta u=\eta w,\quad\zeta w=0 .
\]
Here $u,w$ represent $h=0,1$.  Give them exponent triples
$(0,0,0)$ and $(0,-1,1)$ respectively.  The total triple is
$(x,y,k)=(A-E,B-E,E)$ and the length is $x+y+2k=p$.
In particular a negative $y$ is possible at this stage.

We verify the mixed action, since knowing only its local rank
would not identify the maps on the ambient label.  In the
dual shuffle spaces of Lemma~\ref{holes:raw}, fix $v$ initial
$V$ letters and separate the next $r$ positions.  The mixed
attachment has index one, and the central target contains
one $H$ and $v+r-1$ letters $V$. In the notation of
Proposition~\ref{gumix:matrix} the terms $k>1$ vanish.
At $k=0$ the split hook $(r-1,1)$ would have to occur on a
single row, which Pieri excludes. The $k=1$ diagonal is the
nonzero projection for the restriction of this hook to
the product on $r-1$ and one letters. We describe its
normalization explicitly. Start on the target side
with the generating tableau $H V^B H^{A-1}$.  Outside the
first $v+r$ positions its continuation is
$V^{B-v-r+1}H^{A-1}$.  On the source side use the
reflection map in Lemma~\ref{holes:raw} on the $r$ positions
with one $H$, adjoining this same continuation.  This map
lands in the required seminormal continuation space.  Indeed,
starting from $V^B H^A$, the minimal shuffles in this formula
move only the first $H$ to the left.  Every term of their
seminormal expansions keeps the initial $v$ letters $V$,
and either has the designated continuation or has no $H$
in the $r$ positions.  The latter subspace is a sum of
trivial representations of the finite block after the sign
twist, so the projection of the reflection map to it is zero.
Within the prescribed continuation the map is unique up to
scalar and nonzero.  It is therefore the actual adjoint up to
nonzero scalar.  Acting by the finite Hecke generators on the
continuation gives all the other words of the target shuffle
module.  In particular the arrow in the merging direction
uses exactly one $H$ in its last block, and is nonzero on
every resulting matching term.  These are the products
$\eta^s\zeta\cdot\eta^v u=\eta^{s+v+1}w$.

Normalize the two fixed-$h$ parts as in Lemma~\ref{holes:raw}.
After stripping the incidence signs all mixed coefficients
for fixed totals are equal.  A square with a merger in an
earlier block leaves the coefficient unchanged, so earlier
blocks can be refined and their letters reordered.  Refining
the last $\eta^s\zeta$ into single letters, with $\zeta$
last, reduces to attachment of $\zeta$ alone.  The two
refinements of $\eta\zeta$ into $\eta,\zeta$ or $\zeta,\eta$
show that moving one $\eta$ across the final $\zeta$ into the
terminal string leaves this coefficient unchanged.  These
operations connect all mixed edges of the fixed totals in
the full prefix.  A common rescaling of the second part thus
gives the asserted module action, also after restricting $S$.

The complete terminal bar now has graded dual
\begin{equation}\label{holes:dualN}
 N=R u^*+R w^*,\qquad
       Y u^*=0,\quad Yw^*=Z u^* ,
\end{equation}
with $L u^*$ and quotient $L w^*$ as graded spaces.
To check this, use the exact sequence of coefficients with
submodule $K[\eta]w$ and quotient $K[\eta]u$.  All bar classes
of the quotient lift to cycles.  In the signed shuffle convention
of Lemma~\ref{holes:complete}, the class with $l$ letters $\zeta$
and coefficient $u$ lifts, for $l\ge1$, to
\[
 [\zeta|\cdots|\zeta]u+
 (-1)^l\operatorname{Sh}(\eta,\zeta^{l-1})w .
\]
Here $\operatorname{Sh}$ is the signed sum retaining the order
of the repeated $\zeta$'s.  The two last-letter terms cancel.
The same formula with an additional $\xi$ shuffled through
both terms gives the lifts with one $\xi$.  The submodule
classes and these lifts are therefore a basis by exactness.
Cutting the lift for $l=1$ gives $Yw^*=-Zu^*$ before reversing
the sign of $w^*$, giving \eqref{holes:dualN} after that change.
The generators span, since the $X,Z$ words on each recover
the two indicated copies of $L$.  All terms in the homology
of the complete bars still have the same bar degree $p-E$.

Apply \eqref{holes:resolution} with this terminal coefficient.
Denote its dual complex on bar homology by $K_N(\mathbf r)$.
The following refinement of Lemma~\ref{holes:parity} proves the
result.  It is convenient to suppress shifts by $Z$ when a
positive length increases by two, since those maps are
isomorphisms in every positive length.  Call a class ordinary
in this paragraph if it has $2c-x-y=\rho(\mathbf r)$.
All classes are ordinary except when every external length
is even and the terminal length is odd.  In that case there
are two classes, each in degree $n-1$, obtained by putting
$XY$ on all external even factors, with the necessary powers
of $Z$, and using the two odd terminal lines $Xu^*,w^*$.
The second has $2c-x-y=1$ and the first $2c-x-y=-1$.
These descriptions of even-first classes mean their images
under the projection in \eqref{holes:even}.

Here is a verification by cone induction.  On a positive
even terminal length the two basis vectors, suppressing
powers of $Z$, are $u^*,Xw^*$, both ordinary.  On an odd
terminal length they are $g=Xu^*$ and $b=w^*$, with
$XY b$ a nonzero $Z$-shift of $g$.  This proves the
one-block assertion.  For longer lists consider together the
even and odd choices for the first length, with the rest fixed.
We distinguish two possibilities for this pair and prove that they exhaust all cases.
\begin{enumerate}
\item Both are concentrated in their ordinary degrees, and
left multiplication by $X$ from odd to even is onto in homology.
\item All the remaining external lengths are even and the
terminal length is odd.  The even-first homology is the
two lines $g,b$ just described, with $XY b$ a nonzero
$Z$-shift of $g$.  The odd-first homology consists of the two
ordinary lines from $X\otimes g$ and $Y\otimes g$ in the
shifted cone source for the tail.
\end{enumerate}
In the second form $Xb,Yb$ are independent in the odd-first
homology since a dependence multiplied in turn by $X$ and $Y$
would contradict $XY b\ne0$.  They are thus a basis, while
$Xg=Yg=0$ by degrees.  The images of the odd-first homology
under $X$ and under $Y$ each equal the $g$ line.

The even-first projection \eqref{holes:even} holds unchanged.
It transports the action of $Z^{-1}XY$ on the tail to its
negative.  Indeed in first length $2d$ a cycle lifting a tail
cycle $z$ is
\[
  XYZ^{d-1}\otimes z-Z^d\otimes (Z^{-1}XY)z.
\]
The notation $Z^{-1}$ here is the inverse of the length shift
on the positive-length first block of the tail.  Multiplication
by $XY$ kills the first summand, giving the assertion on
projection.

For two blocks with even terminal length the cone map from
the odd first factor has image the $Xu^*$ line in the new
odd terminal length, already hit from $X\otimes u^*$.
Its cokernel is the $w^*$ line, ordinary for this two-block
list.  The shifted kernel is ordinary and projects onto the
entire $Y$ summand of the source, proving surjectivity as in
Lemma~\ref{holes:parity}.  For odd terminal length the map
on $X,Y$ tensored with $b$ is an isomorphism onto the even
terminal space, and it kills the tensors with $g$.  This is
the second form.

For the induction step, if the pair for the tail has the
first form, the proof of Lemma~\ref{holes:parity} applies
verbatim.  If the tail pair has the second form and the
actual first length of the tail is even, the odd-first cone
map on the two tensors with $b$ is an isomorphism onto the
odd tail homology and it kills those with $g$.  Together with
the even-first projection and its $XY$ action this is the
second form again.  If instead the tail begins with an odd
length, the cone map has image the $g$ line of the even
tail, already hit using $X$.  Its cokernel $b$ has
$2c-x-y=1$, exactly the required value for the new list
with two initial odd lengths.  The shifted kernel is ordinary
and projects onto the whole $Y$ summand as before.  This gives
the first form and completes the induction.

The ordinary degree gives face degree $\nu(S)$ as in
Theorem~\ref{holes:main}.  The exceptional pattern occurs
exactly for all holes even and $p$ odd.  In that pattern the
two exponent triples force $A=B+1$ and the two displayed
weights and degrees.  Otherwise the whole homology is in the
face degree $\nu(S)$.  Since deleting $p$ from an odd final
run lowers $\nu$ by one, exactness of the two-step filtration
forces the map onto the entire $h=1$ homology and gives
the difference of multiplicities claimed.
\end{proof}

\begin{example}[Missing positions of both parities]\label{ex:columns}
Let $A=B=3$ and $S=\{1,2,5\}$, so $\nu(S)=2$.
For both choices of $h$ the missing positions below $M=5$
are $3,4$. With $a_r,b_r$ as in \eqref{holes:poly} we have
\[
 \begin{aligned}
 P_S&=b_5-a_3b_2-a_4b_1+a_3a_1b_1\\
    &=-X-Y+X^3+X^2Y+XY^2.
 \end{aligned}
\]
At $E=2$ the triples $(x,y,c)$ for $h=0,1$ are
$(1,0,1)$ and $(1,2,2)$. After the signs both contributions
are one, giving multiplicity two in bidegree $(m_t+6,m_t+4)$.
\end{example}

\begin{example}[A nonzero transfer at the final position]\label{ex:terminalcut}
Take $(A,B)=(3,4)$ and $S=\{1,4,7\}$ with $E=1$.
The two sets $J$ are $S$ and $\{1,4\}$, with $\nu$ equal
to three and two respectively. The recurrence following
Theorem~\ref{holes:main} gives
\[
 \begin{array}{c|ccc|r|r}
 h&x&y&c&[X^xY^y]P_J&N_h(1)\\ \hline
 0&2&3&3&-2&2\\
 1&2&2&2&1&1
 \end{array}
\]
The last position is an isolated run and $3$ is an odd
hole. Hence Theorem~\ref{holes:endpoint} gives a surjection
from two dimensions to one. Exactly one copy remains, with
indices $(m_t+5,m_t+2)$.
\end{example}

\begin{example}[All even holes]\label{ex:evenholes}
Take $p=2s-1$ for any $s\ge2$, $S=\{1,3,\ldots,2s-1\}$
and $(A,B)=(s,s-1)$. We have $m=s-1$ holes and
$\nu(S)=s$. The last assertion of
Theorem~\ref{holes:endpoint} gives the table
\[
\begin{array}{c|ccc}
 E& i&j&\text{multiplicity}\\ \hline
 0&m_t+s-1&m_t&1\\
 1&m_t+s+1&m_t+2&1 .
\end{array}
\]
The second line has $l=s-1$ and recovers precisely the
exception of Theorem~\ref{guchain:main}, including
Example~\ref{ex:smallchain}.
\end{example}

\section{Varying the core and the field together}
\label{fields:section}

There are two unbounded parameters in the unitary series even
when the number of outer pairs is fixed. We give a simultaneous
statement for all cut sets, including the two indices in the
cohomological grading. All multiplicities in this section are
ordinary integers.

Let $q$ be a prime power and $t\ge2$ an integer as above.
Fix $p$ and index a table by $(S,\alpha,\beta,E,l)$ with
$S\subseteq[1,p]$, $|\alpha|+|\beta|=p$ and $0\le E,l\le p$.
Its entry at $(q,t)$ is the multiplicity at
\[
       (\text{degree},\text{weight})=(m_t+p+E-l,m_t+2E)
\]
in Theorem~\ref{stair:complex}. Thus increasing $t$ changes the
partition with a given two-quotient. We compare the tables
using the two-quotient, in the fixed order of runners.

\begin{theorem}\leavevmode\label{fields:grid}
For every $p$ there are computable finite sets $\mathcal Q_p$ of
prime powers and $\mathcal T_p$ of integers $t\ge2$ with the
following properties.
\begin{enumerate}
\item The entire table is constant if $q\notin\mathcal Q_p$
and $t\notin\mathcal T_p$.
\item For each $q\in\mathcal Q_p$ it is constant as $t$ varies
outside $\mathcal T_p$. For each $t\in\mathcal T_p$ it is
constant as $q$ varies outside $\mathcal Q_p$.
\item The table on each part, including the individual pairs
in $\mathcal Q_p\times\mathcal T_p$, is determined by finite
integer polynomials. Every entry is at least its value in the
first part.
\end{enumerate}
In particular both orders of taking the eventual value in
$q$ and $t$ give the same table. The sets can be chosen minimal
under inclusion, simultaneously. For the split problem at
fixed $n$ the corresponding partition of field sizes requires
only one finite set.
\end{theorem}

For example, consider the elementary specialization
$Y^2-X^d$ at $X=q^2$, $Y=q^{2t+1}$. Its zero set is a full
row if $d=2t+1$ for some $t\ge2$ and is empty otherwise.
A factor $X-c$ can instead vanish on a full column.
These examples explain why a one-variable argument at each
fixed staircase would not suffice for the theorem. They make
no assertion about which factors occur for the galleries.

\subsection{One matrix on all positive parameters}

We explain how to use polynomials with rational coefficients,
without choices of orthonormal bases depending on square roots.
Give the ordinary nodes parameter $X>0$ and the exceptional node
parameter $Y>0$. Put $q_i=X$ or $Y$ accordingly.
For two adjacent nodes $i<j$ let $c_{ij}$ be the square of
the absolute inner product in the proof of
Theorem~\ref{stair:complex}, with these parameters. Rescale the
simple vectors successively along the path so that in
\[
 T_i g_j=q_i g_j+(q_i+1)d_{ij}g_i,\qquad
 T_j g_i=q_j g_i+(q_j+1)d_{ji}g_j
\]
one has $d_{ij}=1$, $d_{ji}=c_{ij}$. This is a change of basis
in all parabolic subspaces at once. The Gram form is positive
definite throughout this region. Its $j$th leading principal
minor in the original unit basis in type $B$, starting at
node $0$, is
\[
        \frac{1+Y X^{j-1}}{(1+Y)(1+X)^{j-1}}\qquad(j\ge1).
\]
The two initial cases follow directly, and thereafter the
tridiagonal determinant subtracts $X/(1+X)^2$ times the
penultimate minor from the last one. For a path of ordinary
nodes only the minor of size $j$ is
$(1+X+\cdots+X^j)/(1+X)^j$, by the same recurrence.
Thus all modules and face maps have rational matrices in
the parameters with no poles on the positive quadrant, in
the rescaled exterior bases and the minimal coset bases.

We give details for keeping individual labels. In type $B$
use the two colours with initial contents $Y,-1$. A box in
row $i$, column $j$ has content the initial value times
$X^{j-i}$. In the standard bitableau model the commuting
Murphy elements $J_1=T_0$ and $J_{i+1}=X^{-1}T_iJ_iT_i$
have these eigenvalues. To include $X=1$, whenever two
addable boxes in the same colour are compared use the common
factor $X-1$ in their content difference as explained below.
For $X\ne1$ the projector $e_T$ on the paths with fixed
standard bitableau $T$ is the product over the successive
steps $j$ of
\[
        \prod_{b\ne b_j}\frac{J_j-c(b)}{c(b_j)-c(b)} .
\]
Here $b_j$ is the chosen addable box at that step, the others
are addable to that same prefix, and $c$ denotes content.
The formula follows by induction on prefixes in the seminormal
basis. Distinct addable boxes in one component have distinct
diagonal indices, and the signs distinguish the components.
For the split problem take just one colour, starting with
$J_1=1$. We need only $X>1$ for the field-size assertion.
For completeness the apparent pole at $X=1$ in the projector
can also be removed. After projecting to any given prefix,
first separate the two colours by the relatively prime
polynomials whose roots are the contents of their addable
boxes. On a given colour with initial value $c_0$, the
operator $J_j-c_0$ vanishes at $X=1$ after this separation.
Indeed $J_j$ there is a conjugate of $T_0$ and is semisimple,
and in type $A$ it is the identity. Thus on that projected
summand every numerator for two boxes of the same colour is
divisible by $X-1$ in the local ring, and the quotient of
each denominator by $X-1$ is a unit. This proves the assertion
by induction on the prefix. Equivalently the first separation
is obtained by the polynomial Chinese remainder identity, with
denominators products of differences between opposite colours.

Choose one tableau of the required twisted label. The product
for the empty tableau is the identity. Applying $e_T$
to a module retains exactly one dimension per copy of this
label and annihilates all others. In particular, with $D_l$
the full incidence matrix from position $l$ and $M_l=D_l e_T$,
the dimension $a_l$ of the corresponding term is constant,
and the desired multiplicity is
\begin{equation}\label{fields:entry}
                  a_l-r_l-r_{l+1}.
\end{equation}
To work over the integers, clear the denominators of $M_l$ by a scalar nonzero for
$X>1,Y>0$, obtaining an integer polynomial matrix $A_l$, and put
\begin{equation}\label{fields:det}
        r_l=\deg_z\det(1+zA_l^{\mathsf t} A_l).
\end{equation}
Use $r_l=0$ for missing arrows. Indeed the coefficient of $z^j$
is the sum of the squares of all $j$-rowed minors by
Cauchy--Binet. It is positive precisely when the real rank is
at least $j$. The constant $a_l$ can likewise be computed as
the trace of the projector at any one positive specialization
with $X>1$. Constancy follows either from semisimple deformation
or from continuity of this integer-valued trace. This yields
finitely many integer polynomials, the coefficients in
\eqref{fields:det}, common to every staircase. The rank can
only drop under specialization, which proves the lower bound
in the theorem.

\subsection{The integer grid}

\begin{lemma}\leavevmode\label{fields:integer}
For any finite list of integer polynomials in $X,Y$, their
vanishing patterns on $(q^2,q^{2t+1})$, $q\ge2$, $t\ge2$
integers, are constant on each part of a partition of the
form in Theorem~\ref{fields:grid}.
\end{lemma}
\begin{proof}
Treat one nonzero polynomial $f=\sum a_{ij}X^iY^j$, collecting
equal monomials. Put $D=\deg_X f$ and $B=\sum |a_{ij}|$.
For $2t+1>2D$ the exponents $2i+(2t+1)j$ are distinct.
For arbitrary $t$ collect equal powers of $q$. Unless the
resulting polynomial vanishes identically, divide by the
smallest occurring power of $q$. A positive integral root
must divide the new nonzero constant term, of absolute value
at most $B$. Thus $q>B$ gives no zeros except for entire rows
among the finitely many $t$ with $2t+1\le2D$.
For each $2\le q\le B$ consider $f(q^2,Y)$. Either it vanishes
identically or its nonzero integer roots are bounded by the
absolute value of its first nonzero coefficient in increasing
degree, by the same argument. This detects every remaining
pair. Take unions of the finite sets, keeping identically zero
polynomials as permanent zeros.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{fields:grid}]
Apply Lemma~\ref{fields:integer} to \eqref{fields:det} and use
\eqref{fields:entry}, retaining prime powers in the first
coordinate. To minimize the sets, remove a field size precisely
when its entire function of $t$ agrees with that for the
infinite part of the field-size partition. Compare the finitely
many exceptional $t$ and the one remaining part. Use the
same test in the other coordinate. These tests characterize
the two minimal sets intrinsically, since each comparison is
with the eventual value at the given other coordinate. For
the split case apply the ordinary integer-root test to the
one-variable coefficients.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{summaryVI}]
Theorem~\ref{split:edge} and Theorem~\ref{stair:complex}
identify the two incidence diagrams, with the degree conventions
of \eqref{split:degree} and \eqref{stair:complexeq}. The
first-row bound in Section~\ref{mid:section} and the vertical
bound in Section~\ref{gurow:section} exclude larger lengths.
Theorems~\ref{mid:interval} and~\ref{mid:top}, with
Corollary~\ref{guch:split}, give the interval and boundary
assertions in the split case. For the unitary family use
Theorems~\ref{gurow:answer} and~\ref{guint:answer}.

The split assertions for individual exponents are
Theorem~\ref{one:main} and the calculation of
Section~\ref{edge3:section}. Their unitary counterpart at $E=1$ is
Theorem~\ref{guone:main}. The unitary column cases follow
from Theorems~\ref{holes:main} and~\ref{holes:endpoint}.
The split gap formula is Theorem~\ref{pair:ends}.
For the unitary gap formula apply Theorem~\ref{guend:wide}
at $E=0$, Theorem~\ref{guchain:main} at $E=1$ and
Theorem~\ref{gupair:main} at $E\ge2$. In the last case
adding one to the initial gap makes each adjusted gap
equal to one more than its capacity. The extra labels
in the statement are obtained by transposition in the
split case and by transposition and interchange of the
two diagrams in the unitary case. The assertion on variation
of the field and core is Theorem~\ref{fields:grid}. The
last assertion, including the quotient retaining the
prescribed equalities, is Theorem~\ref{orbits:main}.
\end{proof}

\end{document}